\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\W}{\mathcal W}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\mon}{\mathrm{mon}}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSO}{PSO}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\dens}{dens}

\DeclareMathOperator{\Tr}{Tr}
\title{The second moment of $2$-torsion in class groups of $n$-monogenized cubic fields}
\author{Manjul Bhargava, Arul Shankar, and Ashvin A. Swaminathan}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that, for every positive integer $n$, the average of the square of the size of the $2$-torsion
subgroup $\Cl_2(K)$ of the class group over $n$-monogenized cubic fields $(K,\alpha)$ is $15/8+9\rho/8$ for
totally real fields and $3+3\rho$ for complex fields, where $\rho=\prod(1+p)^{-1}$ over the primes $p$ dividing
$n$ to an odd power, both when the fields are ordered by height and when they are ordered by discriminant. For
monogenized cubic fields these averages are $3$ and $6$. The key ideas and foundations of this work are due to the authors, and the project was completed with the assistance
of AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}

\medskip
\noindent\textit{2020 Mathematics Subject Classification.} Primary 11R29, 11R16; Secondary 11R45, 11E76.

\noindent\textit{Keywords.} Class groups, cubic fields, monogenized fields, second moment, arithmetic statistics.

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

The heuristics of Cohen and Lenstra \cite{CL} and Cohen and Martinet \cite{CM}, adjusted by Malle
\cite{Ma08,Ma10} to the case where the base field contains the relevant roots of unity, predict the distribution
of the $2$-torsion subgroups $\Cl_2(K)\coloneqq\Cl(K)[2]$ of the class groups of cubic fields $K$. Over cubic
fields ordered by discriminant, counted by Davenport and Heilbronn \cite{DH}, Bhargava \cite[Theorem 5]{Bh05} proved that the average of $\#\Cl_2(K)$ is $5/4$
for totally real and $3/2$ for complex fields, also under finitely many local conditions
\cite[Theorem 1]{BV}, and Bhargava, Shankar and Swaminathan \cite[Theorem 1.1]{BSS26}
proved that its second moment, the average of $(\#\Cl_2(K))^2$, is $15/8$ and $3$, as Malle predicted.

Bhargava, Hanke and Shankar \cite{BHS} discovered that monogenicity, a global condition, alters these averages.
Over monogenized cubic fields ordered by height the average of $\#\Cl_2(K)$ is $3/2$ for totally real and $2$ for
complex fields \cite[Theorem 4]{BHS}, so that the nontrivial part of $\Cl_2(K)$ doubles on average, and over
$n$-monogenized cubic fields of fixed index $n$ it is $5/4+\rho/4$ and $3/2+\rho/2$ \cite[Theorems 5 and 7]{BHS},
with $\rho$ as below. In this paper we determine the second moment of $\#\Cl_2(K)$ for $n$-monogenized cubic fields
of every fixed index $n$, ordered by height and by discriminant.

Recall from \cite[\S1.1]{BHS} that an \emph{$n$-monogenized cubic field} is a pair $(K,\alpha)$ of a cubic field
$K$ and an element $\alpha\in\mathcal O_K$, primitive in $\mathcal O_K/\Z$, with $[\mathcal O_K:\Z[\alpha]]=n$,
two pairs being isomorphic if an isomorphism of fields carries $\alpha$ to $\alpha'+r$ with $r\in\Z$. If
$x^3+a_1x^2+a_2x+a_3$ is the characteristic polynomial of $\alpha$, the \emph{height} of $(K,\alpha)$ is
\[
 H(K,\alpha)\coloneqq n^{-2}\max\bigl(|I|^3,J^2/4\bigr),\qquad I=a_1^2-3a_2,\quad J=-2a_1^3+9a_1a_2-27a_3 .
\]
For a family of such fields ordered by height, the \emph{second moment} of the size of $\Cl_2(K)$ is the limit as
$X\to\infty$ of the average of $(\#\Cl_2(K))^2$ over the fields of height less than $X$, and similarly for the
ordering by absolute discriminant. Finally let $\rho\coloneqq\prod_{p:\,v_p(n)\text{ odd}}(p+1)^{-1}$.

\begin{mainthm}\label{thm:height}
Fix $n\ge1$, and let $(K,\alpha)$ run through all isomorphism classes of $n$-monogenized cubic fields, ordered by
height. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the second moment of the size of $\Cl_2(K)$ over totally real fields $K$ is $\frac{15}8+\frac98\rho$;
\item the second moment of the size of $\Cl_2(K)$ over complex fields $K$ is $3+3\rho$.
\end{enumerate}
\end{mainthm}

For monogenized cubic fields ($n=1$, so $\rho=1$) these second moments are $3$ and $6$.

\begin{mainthm}\label{thm:B}
Fix $n\ge1$, and let $(K,\alpha)$ run through all isomorphism classes of $n$-monogenized cubic fields, ordered by
absolute discriminant. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the second moment of the size of $\Cl_2(K)$ over totally real fields $K$ is $\frac{15}8+\frac98\rho$;
\item the second moment of the size of $\Cl_2(K)$ over complex fields $K$ is $3+3\rho$.
\end{enumerate}
\end{mainthm}

\subsection{Further results}\label{sub:intro.1}\label{sub:intro.2}
The quantity $\rho$ is the density $\rho(\Sigma)$ of \cite[\S1.2]{BHS} for the family of all $n$-monogenized cubic
fields \cite[Corollary 4.36]{BHS}, and $\rho^{-1}$ is the sum of the divisors of the squarefree part of $n$, as in
\cite[Theorem 5]{BHS}; in particular $\rho=1$ exactly when $n$ is a square. We use the parametrization of
\cite[Theorem 2.7 and Remark 4.20]{BHS}: isomorphism classes of $n$-monogenized cubic fields correspond bijectively
to the irreducible integral binary cubic forms
\[
 f(x,y)=nx^3+bx^2y+cxy^2+dy^3,\qquad 0\le b<3n,
\]
whose associated cubic ring is maximal, the condition $0\le b<3n$ selecting one form in each orbit of the
translations $f(x,y)\mapsto f(x+ry,y)$, $r\in\Z$. The characteristic polynomial of $\alpha$ is $f(x,n)/n$, so the
invariants of $(K,\alpha)$ are $I(f)=b^2-3nc$ and $J(f)=-2b^3+9nbc-27n^2d$, and $H(f)\coloneqq H(K,\alpha)$. For
$(I,J)\in\R^2$ put $\Delta(I,J)=(4I^3-J^2)/27$. The discriminant of $f$ is $\Delta(f)=n^{-2}\Delta(I(f),J(f))$, and
it equals the discriminant $\Delta(K)$ because $f$ is maximal. We write $\sigma=+$ or $-$, the signature of
$(K,\alpha)$, according as $K$ is totally real or complex, and $h(f)=\#\Cl_2(K)$.

Bhargava, Hanke and Shankar ordered the fields by height, explaining that ``the asymptotic number of monogenic
cubic fields of bounded discriminant is not known, and it is therefore more convenient to order these fields by the
heights of their monic defining polynomials'' \cite[\S1.1]{BHS}. The number of monogenic fields of bounded
discriminant has since been determined by Swaminathan \cite[Theorem 1.8]{Sw}, in every degree, and for cubic fields
independently by Le \cite[Theorem B]{Le1}. Le \cite[Theorems 1.1 and 1.2]{Le2} also counted $n$-monogenized
cubic fields by discriminant under local conditions, with power-saving error terms for conditions of bounded
depth, and proved that the first
moments of Bhargava, Hanke and Shankar are unchanged in the discriminant ordering. The ordering by discriminant in
Theorem~\ref{thm:B} rests on his count, which in our normalization reads as follows. Let
\begin{equation}
 c_n=\frac1{81n^3}\sum_{0\le b<3n}\prod_p\mathfrak m_p(b),                                   \label{eq:cn}
\end{equation}
where $\mathfrak m_p(b)$ is the measure of the set of $(c,d)\in\Z_p^2$ for which $nx^3+bx^2y+cxy^2+dy^3$ is
maximal over $\Z_p$; the product converges because $\mathfrak m_p(b)=1-p^{-2}$ for $p\nmid 3n$. Put
$A_+=2^{1/3}3^{5/2}B(\tfrac16,\tfrac12)n^{5/3}/5$ and $A_-=\sqrt3A_+$, where $B$ is Euler's beta function. By
\cite[Theorem 1.2(a)]{Le2}, in the form of Lemma~\ref{IX.count}, the number $N^\sigma(X)$ of isomorphism classes of
$n$-monogenized cubic fields $(K,\alpha)$ of signature $\sigma$ with $|\Delta(K)|<X$ satisfies
\begin{equation}
 N^\sigma(X)\sim c_nA_\sigma X^{5/6}\qquad(X\to\infty).                                    \label{eq:count}
\end{equation}
Le counts pairs up to the isomorphism recalled above, so that $(K,\alpha)$ and $(K,-\alpha)$ are counted
separately; the number of fields is asymptotic to half of \eqref{eq:count} \cite[Theorem 1.2(b)]{Le2}.

The increase of the second moment over its value for all cubic fields comes from the local behavior at the primes
dividing $n$ to an odd power. Following \cite[\S1.2]{BHS}, for a prime $p\mid n$ the pair $(K\otimes\Q_p,\alpha)$
is \emph{sufficiently ramified} if either $K\otimes\Q_p$ is a totally ramified cubic extension of $\Q_p$, or
$K\otimes\Q_p=\Q_p\times F$ with $F$ a ramified quadratic extension of $\Q_p$ and $\Z_p[\alpha]=\Z_p\times\mathcal O$
for an order $\mathcal O$ of $F$. By \cite[Lemma 4.32]{BHS} this holds exactly when $f\bmod p$ has a triple root
in $\mathbb P^1(\F_p)$ or $f(x,1)\bmod p$ has a double root in $\F_p$. Among the totally real fields, and among
the complex fields, those that are sufficiently ramified at every prime $p$ with $v_p(n)$ odd have density $\rho$,
in the height ordering by the counts of \cite{BHS} with local conditions (Lemma~\ref{II.3}) and in the
discriminant ordering by \cite[Theorem 1.2(a)]{Le2} (Lemma~\ref{IX.count}).

\begin{mainthm}\label{thm:strata}
Fix $n\ge1$, and let $(K,\alpha)$ run through all isomorphism classes of $n$-monogenized cubic fields, ordered
either by height or by absolute discriminant. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the second moment of the size of $\Cl_2(K)$ over the fields that are sufficiently ramified at every prime $p$
 with $v_p(n)$ odd is $3$ for totally real and $6$ for complex fields $K$;
\item if $n$ is not a square, the second moment of the size of $\Cl_2(K)$ over the remaining fields, those that are
 not sufficiently ramified at some prime $p$ with $v_p(n)$ odd, is $15/8$ for totally real and $3$ for complex
 fields $K$, the second moments for all cubic fields \cite[Theorem 1.1]{BSS26}.
\end{enumerate}
\end{mainthm}

Theorems~\ref{thm:height} and \ref{thm:B} are the averages of Theorem~\ref{thm:strata}:
$\rho\cdot3+(1-\rho)\frac{15}8=\frac{15}8+\frac98\rho$ and $\rho\cdot6+(1-\rho)\cdot3=3+3\rho$. As for the first
moment \cite{BHS}, $n$-monogenicity raises the second moment only on the fields that are sufficiently ramified at
every prime dividing $n$ to an odd power, and on these it raises it to the values for monogenized fields. Since
$(h-1)(h-2)$ is the number of surjections from $\Cl(K)$ onto $(\Z/2\Z)^2$ when $h=\#\Cl_2(K)$, the theorems and the
first moments (Lemma~\ref{II.3} and \cite[Theorem 1.2(a)]{Le2}) show that the average number of such surjections is $1/2$ for totally real and $2$
for complex fields in Theorem~\ref{thm:strata}(a), and $1/8$ and $1/2$ in Theorem~\ref{thm:strata}(b). Over all
fields of both signatures the second moment is $\frac{111}{40}+\frac{21}8\rho$ in the height ordering and
$\frac{57-9\sqrt3}{16}+\frac{63-15\sqrt3}{16}\rho$ in the discriminant ordering, since the two signatures occur in
the proportions $1:4$ and $1:\sqrt3$ (\S\ref{sub:VIII.2} and \S\ref{sub:IX.4}).

Besides the arguments of this paper, the proofs use the results of \cite{BHS,BS,BSS21,KMR} and the estimates of
\cite{AAC} for the number of number fields unramified outside a given set of primes and for $2$-torsion in class
groups. Theorem~\ref{thm:B} and the discriminant case of Theorem~\ref{thm:strata} use in addition the count of Le
\cite[Theorem 1.2(a)]{Le2} and his bound \cite[Lemma 3.2(b)]{Le2} for the forms whose invariant $I$ is large
compared with the discriminant, which rest on the $abc$ inequality of \cite{AACabc} and the bound of Chan and
Koymans \cite[Theorem 1.2]{CK} for integral points near the cusp $4I^3=J^2$; Young's bound \cite[Theorem 1.1]{Yo}
in place of \cite{CK} gives, by our argument, these results for the fields with $|\Delta(K)|<X$ and $H(K,\alpha)\le X^{\beta}$, for
every $\beta<5$ (Remark~\ref{IX.young}).

\subsection{The idea of the proof}\label{sub:intro.4}\label{sub:intro.5}
Our approach follows the method by which Bhargava, Shankar and Swaminathan \cite{BSS21} bounded the second moment
of $2$-Selmer groups of elliptic curves. The square of the size of a group is the number of ordered pairs of its
elements, and pairs of classes in the Galois cohomology of the $2$-torsion of an elliptic curve can be counted by
the geometry of numbers in two successive orbit problems, binary quartic forms and pencils of quaternary
quadratic forms, built on the orbit counts of Bhargava and Shankar \cite{BS}. To an $n$-monogenized cubic field we
attach the elliptic curve $E_f\colon y^2=f(x,n)/n$. By class field theory the dual of $\Cl_2(K)$ is the group of
classes in $H^1(\Q,E_f[2])$ that are unramified at every finite place and trivial at infinity, and the quadratic
structure of Klagsbrun, Mazur and Rubin \cite{KMR} describes how these classes sit among the local conditions. At a
prime dividing $n$ to an odd power at which $(K,\alpha)$ is not sufficiently ramified, the theta obstruction does
not vanish on the unramified local classes. This is what distinguishes the problem from that for Selmer groups.

When at most one prime dividing $n$ to an odd power fails to be sufficiently ramified, the dual of $\Cl_2(K)$ is the
Selmer group of local conditions on which the theta obstruction vanishes, and we count its pairs of classes
directly. Otherwise these classes form a fiber, rather than the kernel, of a localization map into an orthogonal
sum of hyperbolic planes over $\F_2$. We then express $\#\Cl_2(K)^2$ through numbers of classes in cosets of the
localization map whose local components are singular. Such classes have vanishing theta obstruction everywhere,
so they have attached binary quartic forms even though they need not be locally soluble, and we count pairs of
them in the two orbit problems, with local masses equal to the relative sizes of the prescribed cosets. For the
lower bound we count pairs of classes whose difference lies in the dual of $\Cl_2(K)$; their second orbits may
live on a quaternion inner form of the split orthogonal group. The upper and lower bounds agree for each pattern
of sufficient ramification at the primes dividing $n$ to an odd power, which gives Theorem~\ref{thm:strata} and
hence Theorems~\ref{thm:height} and \ref{thm:B}. Both orderings are handled by counting the fields whose invariants
$(I,J)$, suitably scaled, lie in a fixed bounded set of the plane: the height ordering is one such set, and the real
invariants enter every count only through the set of integration (Theorem~\ref{thm:region}).

The discriminant ordering requires control of the fields of small discriminant and large height, whose invariants
lie near the curve $4I^3=J^2$. We prove that the second moment over fields with invariants in a thin strip along
this curve is bounded by a constant times the area of the strip, up to a power saving in the height; near the curve
the invariant maps of the two orbit problems remain local diffeomorphisms, so the strips have volume proportional
to their area. Beyond a small power of the discriminant, Le's bound \cite[Lemma 3.2(b)]{Le2} for the number of
forms whose invariant $I$ is large compared with the discriminant gives a power saving, and the second moment
there costs only a factor $X^\epsilon$ by the torsion bound of \cite{AAC}. Le proves this bound by counting
integral points near the cusp with the estimate of Chan and Koymans \cite{CK}, which rests with Young's \cite{Yo}
on Mordell's equation in short ranges, after bounding $I$ by the Hall-type inequality $|x|\ll_\epsilon
|x^3-y^2|^{2+\epsilon}$ \cite[Theorem 3.1]{Le1}, which he deduces from the $abc$ inequality of \cite{AACabc} and
which Hall's conjecture \cite{Ha,La90} predicts. Bounds for the average number of integral points on elliptic
curves, such as those of Alp\"oge \cite{Al} and Alp\"oge and Ho \cite{AH}, concern total counts and do not localize
to short ranges of the invariants.

The counts of fields and the first moments are those of Bhargava, Hanke and Shankar \cite{BHS} in the height
ordering and of Le \cite{Le2} in the discriminant ordering, and the
second-moment bound of \cite{BSS21} for $2$-Selmer groups enters only to bound contributions that are deleted. The
new ingredients are the count of pairs of classes in prescribed local cosets without any solubility condition, the
treatment of the primes at which the dual of $\Cl_2(K)$ is a fiber of the localization map rather than its kernel,
the lower counts in two orbit problems including inner forms, and the resulting equality of the upper and lower
bounds.

\subsection{Organization}\label{sub:intro.6}
Section~\ref{sec:param} recalls the parametrization of $n$-monogenized cubic fields and describes the dual of
$\Cl_2(K)$ and the local quadratic spaces at the primes dividing $n$. Section~\ref{sec:count} counts
$n$-monogenized cubic fields with invariants in a given set and proves the first moments. Section~\ref{sec:upper}
reduces the upper bound for the second moment to a count of pairs of classes, which
Sections~\ref{sec:quartic}--\ref{sec:mainterm} carry out in two orbit problems. Sections~\ref{sec:sieve}--\ref{sec:VII}
prove the matching lower bounds, Section~\ref{sec:VIII} proves Theorem~\ref{thm:region} and from it
Theorems~\ref{thm:height} and \ref{thm:strata} for the height ordering, and Section~\ref{sec:IX} treats the
discriminant ordering: it puts Le's count in our normalization, bounds the second moment of the fields near the
cusp and proves Theorems~\ref{thm:B} and \ref{thm:strata} for this ordering.

\section{Parametrizations and local conditions}\label{sec:param}\label{sec:I}\label{sec:II}\label{ar}

We describe $\Cl_2(K)^*$ inside $H^1(\Q,E_f[2])$ and the local conditions that cut it out.

\subsection{\texorpdfstring{$n$}{n}-monogenized cubic fields and their elliptic curves}\label{sub:I.1}

This subsection recalls the form, the monicization and the elliptic curve of $(K,\alpha)$. We write $U_n(R)$ for the
binary cubic forms over $R$ with leading coefficient $n$, as in \cite[\S4]{BHS}. Let $(K,\alpha)$ have form
$f=nx^3+bx^2y+cxy^2+dy^3\in U_n(\Z)$ \cite[Theorem 2.7 and Remark 4.20]{BHS}. Its monicization
$f^{\mon}(x)\coloneqq n^{-1}f(x,n)=x^3+bx^2+ncx+n^2d$ is the characteristic polynomial of $\alpha$, so
$K=\Q[x]/(f^{\mon})$. Its ring has basis $1,\alpha,(\alpha^2+b\alpha)/n$, contains $\Z[\alpha]$ with index $n$, and
is $\mathcal O_K$; as the discriminant of a binary cubic form equals that of its ring, $\Delta(K)=\Delta(f)$, and $f^{\mon}$ has discriminant
$n^2\Delta(K)$. The curve $E_f\colon y^2=f^{\mon}(x)$ has discriminant $16n^2\Delta(K)$, and since $\alpha+b/3$ is a
root of $x^3-(I(f)/3)x-J(f)/27$ it is isomorphic over $\Q$ to $E^{I(f),J(f)}\colon y^2=x^3-\frac I3x-\frac J{27}$.
At fixed $n$ these discriminants are fixed multiples of one another, so ordering by any of them changes no limit
of a ratio.

Let $P_n$ be the set of primes $p$ with $v_p(n)$ odd, and let
\[
 T(K,\alpha)=T(f)\coloneqq\{p\in P_n:(K\otimes\Q_p,\alpha)\text{ is not sufficiently ramified}\},
\]
with sufficient ramification as in \S\ref{sub:intro.2}. Thus $(K,\alpha)$ is sufficiently ramified at every prime
$p$ with $v_p(n)$ odd exactly when $T(K,\alpha)=\varnothing$, and $\rho=\prod_{p\in P_n}(1+p)^{-1}$. For
$T\subseteq P_n$ we call the $(K,\alpha)$ with $T(K,\alpha)=T$ the family with given $T$, and put
$s=\#T$.

\begin{lemma}\label{lem:cft}
\begin{enumerate}[label=(\alph*)]
\item For a field $k$ of characteristic zero, $f\in U_n(k)$ with $f^{\mon}$ separable and
 $K_k=k[x]/(f^{\mon})$, $H^1(k,E_f[2])\simeq\ker\bigl(K_k^\times/K_k^{\times2}\xrightarrow{\operatorname
 N}k^\times/k^{\times2}\bigr)$.
\item For $f$ maximal and irreducible, let $\mathcal V\subset H^1(\Q,E_f[2])$ consist of the classes unramified
 at every prime and trivial at the real place. Then $\Cl_2(K)^*\coloneqq\Hom(\Cl_2(K),\F_2)\simeq\mathcal V$ and
 $|\mathcal V|=h(f)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The point $(\alpha_i,0)$ of $E_f[2]$, for a root $\alpha_i$ of $f^{\mon}$, corresponds to the sign triple of
product one with $+1$ exactly at $i$, so $E_f[2]$ is the kernel of the norm
$\Res_{K_k/k}\mu_2\to\mu_2$. The diagonal $\mu_2$ splits off because the degree is odd, and Shapiro's lemma and
Kummer theory give (a), the kernel of corestriction on quadratic characters of $K_k$. Class field theory
\cite[Ch.~VI, \S6, Prop.~(6.9)]{N} identifies $\Hom(\Cl_2(K),\F_2)=\Hom(\Cl(K),\F_2)$ with the
characters of $K$ unramified at every finite place and split at the real places. Their corestrictions vanish, as
$\Q$ has class number one, so they form $\mathcal V$, of order $\#\Cl_2(K)$ by duality.
\end{proof}

\subsection{The unramified subgroups and the theta obstruction}\label{sub:II.1}

This subsection determines the unramified subgroups, the theta obstruction on them, and the global structure they
define. Unramified means trivial on inertia, and $\F_2=\Br(\Q_v)[2]$ by the invariant. The theta group is the extension of
$E[2]$ by $\mathbb G_m$ formed by the linear lifts of the translations of $|2O|$, the projective line of the
degree-two system at the origin; its connecting map $q_v\colon H^1(\Q_v,E[2])\to\F_2$ is the \emph{theta
obstruction}. For a quadratic form $q$ with polar form $b^{\rm pol}(x,y)=q(x+y)-q(x)-q(y)$, a vector $x$ is singular
if $q(x)=0$, a subspace is totally singular if $q$ vanishes on it, a Lagrangian is a subspace equal to its
orthogonal, a space is split if it has a totally singular Lagrangian, and a hyperbolic plane has form $xy$ in a
basis of singular vectors.

\begin{lemma}\label{II.1}
Let $f\in U_n(\Z_p)$ be maximal, with $n\ne0$ and nonzero discriminant. Put $E=E_f$, $A_p=\Q_p[x]/(f^{\mon})$ and $U_p=H^1_\ur(\Q_p,E[2])$. For $p\mid n$ let $\ell_p\colon U_p\to\F_2$ be the
Frobenius value on the factor of $A_p$ that carries the root at infinity of $f\bmod p$. Then
$|U_p|=|E[2](\Q_p)|$, and $q_p|_{U_p}$ is $0$ if $p\nmid n$ and $v_p(n)\ell_p$ if $p\mid n$. If $v_p(n)$ is odd,
then $\ell_p\ne0$ if and only if $f\bmod p$ has neither a triple root in $\mathbb P^1(\F_p)$ nor a double root of
$f(x,1)$ in $\F_p$, if and only if $(A_p,\alpha)$ is not sufficiently ramified, $A_p$ being $K\otimes\Q_p$ for global $f$. So for global $f$, $p\in T(f)$ if
and only if $v_p(n)$ is odd and $q_p|_{U_p}\ne0$.
\end{lemma}

\begin{proof}
Write $A_p=\prod_iA_{p,i}$, with $\mathfrak n_p$ field factors of ramification indices $\mathfrak e_i$. An
unramified character of $A_{p,i}$ is determined by its Frobenius value $z_i\in\F_2$, its value on a uniformizer. Decomposing the permutation module by inertia orbits and applying
Shapiro's lemma to the inertia stabilizers identifies $U_p$, under Lemma~\ref{lem:cft}(a), with the unramified
characters of the factors of zero corestriction. By local reciprocity corestriction restricts the character of
$A_{p,i}^\times$ to $\Q_p^\times$, so the condition is $\sum_i\mathfrak e_iz_i=0$. Some $\mathfrak e_i$ is odd, so
$|U_p|=2^{\mathfrak n_p-1}=|E[2](\Q_p)|$ (invariants of the permutation module).

The theta group is also given by the functions with divisor $2[P]-2[O]$ in \cite[proof of Lemma 5.2]{KMR}, and
passing to the dual projective line does not change the Brauer class of order two. By the chord formula,
translation by $(\alpha_i,0)$ is $x\mapsto\alpha_i+(f^{\mon})'(\alpha_i)/(x-\alpha_i)$, with representative
\[
 \begin{pmatrix}\alpha_i&(f^{\mon})'(\alpha_i)-\alpha_i^2\\1&-\alpha_i\end{pmatrix}
 \quad\text{of determinant }-(f^{\mon})'(\alpha_i).
\]
An unramified cocycle is inflated, with Frobenius value some $z\in E[2]^{I_p}$; the obstruction vanishes
for $z=0$, and for $z=(\alpha_i,0)$ it is
\begin{equation}
 q_p=v_p\bigl((f^{\mon})'(\alpha_i)\bigr)\pmod2. \label{eq:II.1}
\end{equation}
Indeed, the projective cocycle factors through an unramified cyclic extension $k_{\mathfrak d}$ of a degree $\mathfrak d$ large enough to define the
inertia-fixed points. The
product of the representative with its $\mathfrak d-1$ successive Frobenius conjugates is a
scalar $\lambda_0$ times the identity, and the connecting class is $\lambda_0$ modulo norms (multiply the lifts
successively around the cyclic group). Taking determinants, $2v_p(\lambda_0)=\mathfrak d\,v_p((f^{\mon})'(\alpha_i))$. The norms from
this extension are the elements of valuation in $\mathfrak d\Z$ (the residue norm and, on the successive quotients
of principal units, the residue trace are surjective, and completeness gives all units), so the class vanishes exactly for even valuation. This
uses
$H^2(C_{\mathfrak d},k_{\mathfrak d}^\times)=(k_{\mathfrak d}^\times)^{C_{\mathfrak d}}/\operatorname Nk_{\mathfrak d}^\times$ and its injection into the Brauer group by Hilbert 90
\cite[Chs.~VIII and X]{LF}.

For a maximal local form, a triple root in $\mathbb P^1(\F_p)$ gives total ramification, a double and a simple root
give a ramified quadratic and a linear factor, and separable reduction gives unramified factors with the residue
degrees of the roots. With a repeated root, an integral substitution moves it to $0$ and a nonroot ($\mathbb P^1(\F_p)$ has three points) to infinity; the
leading coefficient is then a unit and the constant term has valuation one by \cite[Lemma 4.33]{BHS}, and Eisenstein's
criterion applies, after splitting off the simple root by Hensel's lemma in the double case. For distinct roots
Hensel lifting over the unramified splitting extension proves the assertion. In the totally ramified case $U_p=0$. If $p\nmid n$, the only
inertia-fixed root in the ramified case is the simple root, of unit derivative, and in the separable case all
derivatives are units, so \eqref{eq:II.1} vanishes.

Suppose $p\mid n$. The factor at infinity is $A_\infty$ of \cite[Definition 4.19]{BHS}: the irreducible primitive factor
with leading coefficient divisible by $p$ is the one vanishing at infinity after reduction. If $b$ is a unit,
then $f^{\mon}\equiv x^2(x+b)\pmod p$, the simple unit root $\alpha_0$ corresponds to infinity, and the other two
roots are $n$ times the integral roots of $f(x,1)$. If these are distinct modulo $p$, then
$v_p((f^{\mon})'(\alpha_0))=0$ and the other two derivatives have valuation $v_p(n)$. The coordinate of $z$ on the
rational factor at infinity is $0$ for the point indexed by $\alpha_0$ and $1$ for the other two, so
$q_p|_{U_p}=v_p(n)\ell_p$ and $\ell_p\ne0$. This holds even when Frobenius permutes the finite roots: both points are fixed by inertia, and any value in $E[2]^{I_p}$ defines a
continuous cocycle on the procyclic unramified quotient (take a period twice the order of Frobenius). For a double root of $f(x,1)$ the only nonzero
inertia-fixed point is indexed by $\alpha_0$, so $\ell_p$ and the obstruction vanish.

If $p\mid b$, maximality forces $v_p(n)=1$ by \cite[Lemma 4.33]{BHS} (after interchanging $x$ and $y$, a last coefficient divisible by
$p^2$ and a penultimate one divisible by $p$ imply nonmaximality). Unless the root at
infinity is triple, $c$ is a unit, and the simple finite root of $f\bmod p$ gives a rational root $\alpha_0$ of
$f^{\mon}$ divisible by $p$. The other roots have valuation $1/2$, since after removing $x-\alpha_0$ the quadratic
has linear coefficient $b+\alpha_0$ and constant coefficient $nc+\alpha_0(b+\alpha_0)$ of valuation one. Thus
$v_p((f^{\mon})'(\alpha_0))=1$. The nonzero inertia-fixed vector is $1$ at the two ramified roots and $0$ at
$\alpha_0$, and the factor at infinity is now the ramified quadratic, of residue degree one, so $\ell_p\ne0$ and
$q_p|_{U_p}=v_p(n)\ell_p$. This holds at $p=2$; a triple root at infinity
gives $U_p=0$. Finally, sufficient ramification is exactly a triple root in $\mathbb P^1(\F_p)$ or a
double root of $f(x,1)$ \cite[Lemma 4.32]{BHS}.
\end{proof}

Now let $f$ be global, of signature $\sigma$, with $E=E_f$ and $T=T(f)$, and put $t=|T\smallsetminus\{2\}|$, $t_2=\mathbf 1_{2\in T}$, $s=t+t_2=|T|$, and $j=1$ if
$\sigma=-$, $j=2$ if $\sigma=+$. Let $\mathcal K_p=\ker(q_p|_{U_p})$ for every prime $p$ and $\mathcal
K_\infty=0$, with orthogonal complements $\mathcal K_v^\perp$ for the local Tate pairing. Let $\mathcal R\subset
H^1(\Q,E[2])$ consist of the classes localizing in $\mathcal K_v^\perp$ at every $v$, and
\[
 \pi\colon\mathcal R\to\mathcal Q\coloneqq\bigoplus_v\mathcal K_v^\perp/\mathcal K_v
\]
the localization map. For local subgroups $S=(S_v)_v$ the Selmer group $\Sel_S$ consists of the global classes
localizing in $S_v$ for all $v$; thus $\ker\pi=\Sel_{\mathcal K}$ for
$\mathcal K=(\mathcal K_v)_v$.

\begin{proposition}\label{II.1b}
With this notation:
\begin{enumerate}[label=(\alph*)]
\item The forms $q_v$ induce a quadratic form on $\mathcal Q$, and $\pi(\mathcal R)$ is a totally singular
 Lagrangian.
\item $\mathcal Q$ is the orthogonal sum of $s$ hyperbolic planes $H_p$, one for each $p\in T$ and containing the
 nonsingular generator $u_p$ of $U_p/\mathcal K_p$, and of a sum $\mathcal Z=\mathcal Z_2\perp\mathcal Z_\infty$ of
 $j$ hyperbolic planes, where $\mathcal Z_\infty=H^1(\R,E[2])$ and $\mathcal Z_2$ is $\mathcal K_2^\perp/\mathcal K_2$
 if $2\notin T$ and the orthogonal of $H_2$ in it if $2\in T$.
\item With $\mathcal U=\bigoplus_{p\in T}\langle u_p\rangle$, $\pi^{-1}(\mathcal U)=\mathcal V$, and $\mathcal R$
 is finite.
\item The map $\ell\colon\mathcal V\to\F_2^T$, $\ell(\chi)_p=\ell_p(\chi_p)$, is linear, $\pi(\chi)=\sum_{p\in
 T}\ell(\chi)_pu_p$, so $\ker\pi=\ker\ell$, and $\sum_{p\in T}\ell(\chi)_p=0$ for every $\chi\in\mathcal V$.
\item Let $s>0$, choose singular $e_p,f_p\in H_p$ with $u_p=e_p+f_p$, and put $e_*=\sum_{p\in T}e_p$ and
 $h=|\mathcal V|$. Then $\mathfrak A\coloneqq\pi^{-1}(e_*+\mathcal U+\mathcal Z)$ has $2^jh$ elements, giving exactly
 $2^jh(h-1)$ ordered independent pairs $(\xi,\xi+\chi)$ with $\xi\in\mathfrak A$ and $0\ne\chi\in\mathcal V$, and the
 $\mathcal Z$-component of $\pi(\xi)$ is singular.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cite[Theorem 3.1, Definitions 3.2--3.3, the opening of \S5, Lemmas 5.2 and 5.4 and the proof of Theorem
3.9]{KMR}, for an elliptic curve over a number field the local
theta obstructions are quadratic refinements of the perfect local Tate pairings, with totally singular Kummer images
of half dimension, that their sum on a global class is zero, and that for a finite set $S$ of places containing
$\infty$, $2$ and the places of bad reduction, the image of the localization $\operatorname{loc}_S$ into
$\bigoplus_{v\in S}H^1(\Q_v,E[2])$ of the global classes unramified outside $S$ is its own orthogonal (by
Poitou--Tate). We take $S\ni p$ for $p\mid n$. The image of $\operatorname{loc}_S$ is totally singular by reciprocity, and all local spaces are split,
since they have singular Lagrangians.

For a finite extension $k/\Q_p$ the square classes have dimension $2+\mathbf 1_{p=2}[k:\Q_2]$: valuation gives one,
squaring on units has kernel $\{\pm1\}$, and on deep principal units the logarithm (inverse to the exponential on
valuations $>v_k(p)/(p-1)$) identifies squaring with multiplication by $2$ on a full lattice, so through the
finite quotient the cokernel has twice the index of $2$ on the lattice. Subtracting the base from the sum over the factors, with $H^1(k,\mu_2)=k^\times/k^{\times2}$ by
Hilbert 90, gives $\dim H^1(\Q_p,E[2])=2(\mathfrak n_p-1)+2\cdot\mathbf 1_{p=2}$; over $\R$ it gives $2$ if
$\sigma=+$ and $0$ otherwise. By Lemma~\ref{II.1}, $\mathcal K_p$ has dimension $\mathfrak n_p-1-\mathbf 1_{p\in
T}$, and it is totally singular because $q_p|_{U_p}$ is linear, so that its polar form vanishes there; hence $q_p$
descends to $\mathcal K_p^\perp/\mathcal K_p$. Moreover $\mathcal K_p^\perp=\mathcal K_p=U_p$ for $p\notin S$.

Reducing a split space by a totally singular $\mathcal K_0$ gives a split space $\mathcal K_0^\perp/\mathcal K_0$:
for a singular Lagrangian $L$, the image of $L\cap\mathcal K_0^\perp$ is singular of dimension $\dim L-\dim\mathcal
K_0$ by rank. A split space is a sum of hyperbolic planes: take a nonzero singular $x$ in a singular Lagrangian and a partner
pairing to one with it, made singular by adding $x$ if necessary, and repeat. For a prescribed nonsingular $y_0$,
choose a singular $e'$ in a singular Lagrangian with $b^{\rm pol}(e',y_0)=1$, which exists because the Lagrangian
equals its orthogonal and does not contain $y_0$. Then $e'$ and $y_0+e'$ are singular partners, with split orthogonal,
the reduction by $\langle e'\rangle$. With the dimensions this gives (b), including at $2$.

Now take $\mathcal K_0=\bigoplus_{v\in S}\mathcal K_v$. The reduced image
$((\operatorname{im}\operatorname{loc}_S\cap\mathcal K_0^\perp)+\mathcal K_0)/\mathcal K_0$ is exactly $\pi(\mathcal R)$, a singular Lagrangian
by the same rank computation, since $\operatorname{im}\operatorname{loc}_S$ equals its orthogonal; this is (a).
As $\mathcal U$ prescribes $U_p$ at each prime and zero at infinity, $\pi^{-1}(\mathcal U)=\mathcal V$; so
$\ker\pi\subset\mathcal V$ and $\mathcal R$ is finite. For $\chi\in\mathcal V$ and
$p\in T$ the image of $\chi_p$ in $U_p/\mathcal K_p$ is $\ell_p(\chi_p)u_p$, as $q_p|_{U_p}=\ell_p$, and the other
components vanish; this is the formula in (d). By Lemma~\ref{II.1} the local obstructions of $\chi\in\mathcal V$ are
the $\ell(\chi)_p$, so the parity in (d) is Brauer reciprocity \cite[Definition 3.3 and the global metabolic
structure of the two-torsion in \S5]{KMR}.

For (e), $\mathcal U^\perp=\mathcal U+\mathcal Z$. For $y=\sum y_pu_p\in\pi(\mathcal R)\cap\mathcal U$ we have
$b^{\rm pol}(e_*,y)=\sum y_p=q(y)=0$, so $e_*\in(\pi(\mathcal R)\cap\mathcal U)^\perp=\pi(\mathcal R)+\mathcal
U^\perp$, and $e_*+\mathcal U^\perp$ meets $\pi(\mathcal R)$ in a coset of $\pi(\mathcal R)\cap\mathcal U^\perp$.
As $\pi(\mathcal R)$ is its own orthogonal, of dimension $s+j$, the pairing map to $\mathcal U^\vee$ has rank
$s-\dim(\mathcal U\cap\pi(\mathcal R))$, so
\[
 \dim(\pi(\mathcal R)\cap\mathcal U^\perp)=s+j-s+\dim(\pi(\mathcal R)\cap\mathcal U).
\]
Hence, by (c),
$|\mathfrak A|=|\ker\pi|\cdot2^j|\pi(\mathcal R)\cap\mathcal U|=2^j|\pi^{-1}(\mathcal U)|=2^jh$. Since $e_p,f_p\notin\langle u_p\rangle$, $\xi\notin\mathcal V$, so the pairs are independent; the $H_p$-components
of $\pi(\xi)$ are singular, so by (a) its $\mathcal Z$-component is singular.
\end{proof}

\subsection{Kummer images of quadratic twists}\label{sub:II.2}

This subsection describes the Kummer images of the quadratic twists $E^{(u)}$ inside $U_p$ and $\mathcal
K_p^\perp$. For $u\in\Q_v^\times/\Q_v^{\times2}$ let $E^{(u)}\colon y^2=uf^{\mon}(x)$, with $E^{(u)}[2]=E[2]$ via the
roots, and let $L_v(u)\subset H^1(\Q_v,E[2])$ be its Kummer image; $L_v=L_v(1)$, and $\Sel_2(E)$ is the Selmer group of
$(L_v)_v$. Twisting changes neither the action on the quotient by the sign nor the theta obstruction.

\begin{lemma}\label{II.2}
Let $f$ be as in Lemma~\ref{II.1}.
\begin{enumerate}[label=(\alph*)]
\item There is a unit squareclass $u$ with $U_p\cap L_p(u)=\mathcal K_p$; if $p\nmid n$, every unit works.
\item If $p$ and $v_p(n)$ are odd and $\ell_p\ne0$, the images of $L_p(u)$ in $\mathcal K_p^\perp/\mathcal K_p$
 for the two unit squareclasses $u$ are the two singular lines.
\item If $v_2(n)$ is odd and $\ell_2\ne0$, then for the twist $u$ of (a) pairing with a representative of the
 generator of $U_2/\mathcal K_2$ is a nonzero functional on $L_2(u)$, independent of the representative.
\item For fixed $n$ and $p$ these squareclasses can be chosen constant on the sets of a finite partition of the
 maximal forms in $U_n(\Z_p)$ by congruence conditions.
\end{enumerate}
\end{lemma}

\begin{proof}
The Weil pairing is the dot product of sign triples, so by cup compatibility with Shapiro's lemma and
corestriction the Tate pairing is the sum of the Hilbert pairings of the factors, and an unramified class pairs by its Frobenius value times the normalized valuation. On $A_{p,i}$
write $v_i$ for the normalized valuation, $\mathfrak f_i$ for the residue degree and $\alpha_i$ for the component of
the root, so $v_p(\operatorname N_{A_{p,i}/\Q_p}w)=\mathfrak f_iv_i(w)$ and $v_i|_{\Q_p}=\mathfrak e_iv_p$.

By explicit $2$-descent the Kummer image of a point of $y^2=f^{\mon}(x)$ off the roots has component $x-\alpha_i$ on
the factor of $\alpha_i$. For a unit $u$ the monic model of $E^{(u)}$ in the coordinates $(ux,uy)$ has roots
$u\alpha_i$ and components $u(x-\alpha_i)$, of unchanged valuations. The local Kummer image is a Lagrangian \cite[Lemma 5.4]{KMR}, and each coset of doubling has representatives off the
roots and infinity, doubling being open. Hence $z\in U_p$ lies in $L_p(u)$ if and only if
$\sum_iz_iv_i(x-\alpha_i)=0$ for every $x$ with $f^{\mon}(x)\in u\Q_p^{\times2}$.

For the descent formula, write $x'=ux$, $y'=uy$, $\alpha'_i=u\alpha_i$, $w=x'-\alpha'_i$ and $\mathfrak
b=(\alpha'_i-\alpha'_j)(\alpha'_i-\alpha'_k)$ with $i,j,k$ distinct. In $y'^2=w^3+a'w^2+\mathfrak bw$ the duplication
formula gives
\[
 x'(2Q)-\alpha'_i=\left(\frac{w(Q)^2-\mathfrak b}{2y'(Q)}\right)^2,
\]
since the tangent expression for $w(2Q)$ is $(3w^2+2a'w+\mathfrak b)^2/(4y'^2)-a'-2w$. Translation by
$(\alpha'_i,0)$ sends $(w,y')$ to $(\mathfrak b/w,-\mathfrak by'/w^2)$, fixing this square root as a function. Each
two-torsion translation acts on it by a sign, not always positive, since otherwise the square root would descend
through doubling and $(\alpha'_i,0)-(O)$ would be principal on a curve of genus one. So the signs are
the sign-triple coordinates, and evaluating at a half of the point gives the formula; at a rational root take limits
and use the norm equation.

For $v_p(x)<0$, $v_i(x-\alpha_i)=\mathfrak e_iv_p(x)$ and the pairing vanishes. For integral $x$ the
condition $f^{\mon}(x)\in u\Q_p^{\times2}$ makes $\sum_i\mathfrak f_iv_i(x-\alpha_i)$ even. If $p\nmid n$ the monic
order is maximal and $\alpha$ generates the product of the residue rings, so residue roots in distinct factors have distinct minimal polynomials and generate their residue
fields. So at most one valuation is positive, with $\mathfrak f_i=1$, and it is even, whatever $u$.

Let $p\mid n$. If $b$ is a unit, the simple nonzero root modulo $p$ lifts to a unit root $\alpha_0$, the
distinguished factor $\Q_p$ of \cite[Remark 4.20]{BHS}, and $A_p=\Q_p\times A'_p$. The other two roots are $n\beta$ in
the quadratic \'etale algebra $A'_p$, with $\beta$ generating its maximal order: by division by $x-\alpha_0$ the
quadratic factor of $f^{\mon}$ has linear coefficient divisible by $n$ and constant coefficient divisible by $n^2$,
its resultant with $x-\alpha_0$ is a unit, and the index of $\Z_p[n\beta]$ is $p^{v_p(n)}$ both in $\mathcal
O_{A'_p}$ and, by the basis of two elements, in $\Z_p[\beta]$. If $A'_p$ is ramified, the bit on $\alpha_0$ vanishes
by the norm relation, for $x\equiv0\pmod p$ the quadratic valuation is even by the norm condition, and for a unit
$x$ only the even valuation at $\alpha_0$ contributes. This is the sufficiently ramified case.

If $A'_p$ is unramified or split, the two residues of $\beta$ are distinct. The bit on $\alpha_0$ equals the
quadratic bit in the field case and the sum of the two remaining bits in the split case, so it is a nonzero
functional. For $0<v_p(x)<v_p(n)$ the remaining valuations equal $v_p(x)$; for $v_p(x)\ge v_p(n)$ they are
$v_p(n)$ in the field case, and in the split case one equals $v_p(n)$ and both have equal parity. A unit $x$ again
gives zero, so all pairings are multiples of the bit on $\alpha_0$. For odd $v_p(n)$ take $x=0$ in the field case,
and in the split case $x$ at distance of valuation $v_p(n)+2$ from one of the two roots, so that the other valuation
is $v_p(n)$. Then $f^{\mon}(x)$ has even valuation, and prescribing $u$ in its squareclass makes the pairing a
nonzero functional.

For even $v_p(n)$ it suffices to exclude odd $v_p(x)$ with $0<v_p(x)<v_p(n)$. For odd $p$ prescribe $-\alpha_0/u$
nonsquare modulo $p$, since $f^{\mon}(x)/x^2\equiv-\alpha_0\pmod p$. For $p=2$ consider
\[
 \frac{f^{\mon}(x)}{-\alpha_0x^2}=(1-x/\alpha_0)\bigl(1-(n/x)\Tr\beta+(n/x)^2\operatorname N\beta\bigr),
\]
where $\Tr\beta$ is odd since the quadratic reduction is separable. Modulo $4$ the first factor is $-1$ exactly
when $v_2(x)=1$ and the second exactly when $v_2(n)-v_2(x)=1$. For $v_2(n)=2$ the product is $1$ modulo $4$, and we
choose $u/(-\alpha_0)\equiv3\pmod4$. For $v_2(n)\ge4$ either exactly one of the two conditions holds, or
$v_2(x),v_2(n)-v_2(x)\ge3$ and the product is $1$ modulo $8$; choosing $u/(-\alpha_0)\equiv5\pmod8$ excludes both,
because unit squares are $1$ modulo $8$.

If $p\mid b$, then $v_p(n)=1$ by the criterion of \cite[Lemma 4.33]{BHS} for $p^2\mid n$, $p\mid b$. If $p\mid c$
the root at infinity is triple and the cubic is totally ramified by \cite[Lemma 4.32 and its proof]{BHS}, so
$U_p=0$. If $c$ is a unit, the Newton polygon gives two roots of valuation $1/2$ and a rational root $\alpha_0\in
p\Z_p$, possibly zero. The distinguished factor is the ramified quadratic by \cite[Remark 4.20]{BHS}; its bit is
free and the rational bit is zero. Write $f^{\mon}=(x-\alpha_0)\tilde f(x)$ and take
$x=\alpha_0+p^{2N}/\tilde f(\alpha_0)$ with $N$ large. Then $\tilde f(x)/\tilde f(\alpha_0)$ is a square because
squares are open, and the normalized quadratic valuation of $x-\alpha_i$ is $1$, so the pairing is nonzero, with
$u=1$.

So the distinguished bit vanishes on $U_p$ exactly in the sufficiently ramified cases; in the unit-root case
$A'_p$ is ramified exactly when the finite roots of $f\bmod p$ coincide, since the maximal scaled generator has
separable reduction exactly when $A'_p$ is unramified or split; in the other cases the distinction between a triple
root and a double root at infinity is visible in the reduced form. This recovers the root criterion of
Lemma~\ref{II.1}.

The intersection in (a) follows. At a prime with $v_p(n)$ odd and $\ell_p\ne0$, all of $\mathcal K_p$ pairs
trivially with the Kummer image of every unit twist, while a vector of $U_p$ outside $\mathcal K_p$ is not Kummer,
its theta obstruction being nonzero. In the split case $\mathcal K_p$ pairs trivially, the finite bits being
equal and the finite valuations of equal parity. At $p=2$, therefore, a representative of the generator of
$U_2/\mathcal K_2$ does not annihilate the Lagrangian $L_2(u)$, and changing it by $\mathcal K_2$ does not change the
functional; this is (c).

For (b), $|L_p(u)|=|E[2](\Q_p)|=|U_p|$ by the local doubling formula, and the Lagrangian $L_p(u)$ contains
$\mathcal K_p$, so its image is a singular line. If the root at infinity is
rational, an element of $L_p(u)\smallsetminus\mathcal K_p$ is ramified, so some valuation is odd, since at odd primes
even valuation means an unramified quadratic squareclass. The valuation analysis forces $x\in p\Z_p$ (at negative
valuation the square condition forces even valuation), so its rational coordinate is the class of $-u\alpha_0$. This
coordinate is trivial on $\mathcal K_p$, and changing the unit class changes it and hence the line. If the factor at
infinity is quadratic, the rational two-torsion point at the simple root $\alpha_0$ has coordinate
$u(\alpha_0-\alpha_i)$ on the quadratic factor by the same descent function, nonzero there and of normalized
valuation one; changing $u$ changes its squareclass because the ramified quadratic factor has residue field $\F_p$.
So the two images of order two differ, and a hyperbolic plane has exactly two singular lines.

For (d), the choices are clopen on the locus of nonzero discriminant: the separated root varies continuously by
Hensel's lemma, the quadratic type is locally constant, and a fixed witness $x$ works nearby. In the split case
either root may be used, with $x$ that root plus $p^{v_p(n)+2}$; we take the first of the two squareclasses in a fixed
ordering, the unordered pair being locally constant. Near such parameters the roots continue uniquely in a fixed
splitting field, identifying the Galois modules and distinguished factors, and Kummer classes represented off the
roots continue with $x$ fixed, so with constant local sizes the local spaces continue.

The maximal parameters form a compact set. Let $\mathcal O_0$ be the cubic ring over $\Z_p$ in the fixed basis, discriminant
zero allowed. A ring lattice $\mathcal O_0\subsetneq \mathcal O'\subset p^{-1}\mathcal O_0$ exists if and only if a finite test modulo $p^2$
succeeds: choose the nonzero subspace of $p^{-1}\mathcal O_0/\mathcal O_0$ and check the products of basis elements of $\mathcal O_0$ with lifts of
its spanning vectors divided by $p$; after multiplication by $p^2$, membership in $p^2\mathcal O'$ is determined modulo
$p^2\mathcal O_0$. If a larger order $\mathcal O''$ exists, then for the least $i\ge1$ with $p^i\mathcal O''\subset \mathcal O_0$ the ring $\mathcal O_0+p^{i-1}\mathcal O''$ is
such a lattice. If the algebra over $\Q_p$ is not \'etale, it has a nonzero ideal $\mathfrak a$ of square zero (the
last nonzero power of its nilradical, nonzero by the repeated factor of $f^{\mon}$), and $\mathcal O_0+p^{-1}(\mathcal O_0\cap\mathfrak a)$
is such a lattice, since $\mathcal O_0\cap\mathfrak a$ is a nonzero saturated submodule with vanishing products. So the maximal locus
is closed in $\Z_p^3$, with nonzero discriminant, and a finite subcover refined to residue classes suffices. On families of nonzero discriminant that
include nonmaximal orders one restricts instead to compact sets of bounded discriminant valuation.
\end{proof}

\begin{remark}
A locally constant set of primes in $P_n$ with $U_p\subset L_p(u)$ for some unit $u$ at the primes outside it
contains $T(f)$, as $q_p$ vanishes on Kummer images; if each $p$ lies in it with density $p/(p+1)$
(Lemma~\ref{II.3}), it equals $T(f)$, since a strict inclusion would persist on a residue neighborhood of positive
density.
\end{remark}

\section{Counting \texorpdfstring{$n$}{n}-monogenized cubic fields by their invariants}\label{sec:count}

We count $n$-monogenized cubic fields whose scaled invariants lie in a given set, determine the proportions and
first moments of the families with given $T$, and decompose these families into auxiliary families.

\subsection{Conventions and counts over a set of invariants}\label{sub:I.2}\label{sub:I.3}

Both orderings of the introduction are instances of ordering the fields by a set of invariants. A \emph{region} is
a bounded set $\W\subset\R^2$ whose boundary has Lebesgue measure zero. Put $\W^\pm=\W\cap\{\pm\Delta>0\}$ and
$a_\pm(\W)=\area(\W^\pm)/\area(\W)$. For $(K,\alpha)$ with form $f$ put $\nu_X(f)=(X^{-1/3}I(f),X^{-1/2}J(f))$,
and let $F_\W(X)$ be the set of isomorphism classes of $n$-monogenized cubic fields with $\nu_X(f)\in\W$. The sets
used are, for $\kappa>0$,
\[
 \mathcal B_\kappa=\{\max(|I|^3,J^2/4)<\kappa n^2\},\qquad
 \mathcal D=\{0<|\Delta|<n^2\},\qquad \mathcal D_\kappa=\mathcal D\cap\mathcal B_\kappa,
\]
so that $(K,\alpha)\in F_{\mathcal B_\kappa}(X)$ exactly when $H(K,\alpha)<\kappa X$, and $\nu_X(f)\in\mathcal D$
exactly when $0<|\Delta(K)|<X$. The region $\mathcal B_1$ gives the height ordering. The set $\mathcal D$ is
unbounded, with a cusp along $\Delta=0$, while each $\mathcal D_\kappa$ is a region, and so is
\[
 \mathcal D'_\kappa=\bigl\{(I,J)\in\mathcal D:\ \max(|I|^3,J^2/4)<\kappa|\Delta(I,J)|\bigr\},
\]
which selects the fields with $|\Delta(K)|<X$ and $H(K,\alpha)<\kappa|\Delta(K)|$. Both families exhaust
$\mathcal D$ as $\kappa\to\infty$. The main technical result, Theorem~\ref{thm:region}, determines the count, the
proportions of the families with given $T$ and the second moments over $F_\W(X)$ for every region $\W$; it is
proved in Section~\ref{sec:VIII}, and Theorems~\ref{thm:height}--\ref{thm:strata} follow from it.

This subsection fixes conventions and states the cited counts for a general region. In
Sections~\ref{sec:II}--\ref{sec:VIII} a region $\W$ is fixed, and $\W\subset\mathcal B_\kappa$. The scale of the
later counts is $R=X^{1/6}$, up to a fixed factor specified where it is used. Implied constants may depend on $n$,
$\W$ and fixed truncations unless uniformity is stated. Haar measures give integral lattices volume one at
almost all primes, and group measures used at all places come from rational invariant top forms; $\A$ is the adele
ring and $\Q_\infty=\R$. A family defined by finitely many congruence conditions is cut out by $b$ and clopen (open
and closed) conditions at finitely many primes, Boolean combinations being split into disjoint products. Pairs of
classes are ordered, and we say when the diagonal is removed.

Tail estimates are used only as upper bounds, so each one for height below $\kappa X$ bounds the tail on $F_\W(X)$.
The later counts use compactly supported weights and inner and outer approximations of the real region, hence only
that it is bounded with null boundary; the constants of the later counts ($c'_\sigma$, $\area(\Omega)$,
$|\Omega|$) are areas of images of $\W^\sigma$.

\begin{lemma}\label{I.1}
Let $\W$ be a region.
\begin{enumerate}[label=(\alph*)]
\item \cite[Proposition 4.4 and Theorem 4.17]{BHS} hold with $H(f)<X$ replaced by $\nu_X(f)\in\W$ and the volume of
 $U_{n,b}(\R)^\pm_{H<X}$ by $\area(\W^\pm)X^{5/6}/(81n^3)$, the quartic counts there hold with $\operatorname{Vol}(F_A\cdot F_{V_{A,b}}(X))$ replaced by the volume of
 the corresponding set over $\W$, and \cite[Proposition 4.29]{BHS}
 holds for $F_\W(X)$.
\item Let $\mathcal F$ be a family defined by finitely many congruence conditions such that $\#(\mathcal F\cap
 F_{\W_0}(X))=c_{\mathcal F}\area(\W_0)X^{5/6}+o(X^{5/6})$ for every region $\W_0$, with $c_{\mathcal F}>0$
 independent of $\W_0$. Let $0\le\phi\le h^2$ on $\mathcal F$ and $\mu\ge0$. Suppose that for every compact
 $\Lambda\subset\{\sigma\Delta>0\}$ of positive area with null boundary the upper (respectively lower) limit of
 \[
 \sum_{f\in\mathcal F\cap F_\Lambda(X)}\phi(f)\Big/\#(\mathcal F\cap F_\Lambda(X))
 \]
 is at most (respectively at least) $\mu$. Then the same holds for $\W^\sigma$ in place of $\Lambda$.
\item Let $\mathcal E$ be a family of curves $E^{I,J}$, with $(I,J)$ in the normalization of \cite[\S1.1]{BSS21},
 defined by finitely many congruence conditions, let $\Lambda\subset\{\sigma\Delta>0\}$ be compact of positive area
 with null boundary, and let $\mathcal E_\Lambda(X)$ be the set of $E^{I,J}\in\mathcal E$ with
 $(X^{-1/3}I,X^{-1/2}J)\in\Lambda$. Then $\#\mathcal E_\Lambda(X)\sim\dens(\mathcal E)\area(\Lambda)X^{5/6}$, where
 $\dens(\mathcal E)$ is the product of the local densities, and
 \[
 \lim_{X\to\infty}\frac{\sum_{E\in\mathcal E_\Lambda(X)}|\Sel_2(E)|}{\#\mathcal E_\Lambda(X)}=3,\qquad
 \limsup_{X\to\infty}\frac{\sum_{E\in\mathcal E_\Lambda(X)}|\Sel_2(E)|^2}{\#\mathcal E_\Lambda(X)}\le15.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At fixed $b$ the map $(c,d)\mapsto(I,J)$ is affine with determinant $81n^3$, and the condition
$\nu_X(f)\in\W$ describes the weighted dilate of $\W$ by $X^{1/6}$. We approximate $\W$ from inside and outside by finite
unions of rectangles whose areas differ by less than $\epsilon$, which is possible because the boundary is null; the
dilated rectangles have sides $\asymp X^{1/3}$ and $X^{1/2}$ in $c$ and $d$. Then the number of lattice points in the
dilate satisfying finitely many congruence conditions is $\area(\W)X^{5/6}/(81n^3)$ times the density, plus
$o(X^{5/6})$. The bound \cite[Lemma 4.3]{BHS} for nongeneric
forms and the tail estimate \cite[Proposition 4.18]{BHS} hold for all forms of height below $\kappa X$, hence on
$F_\W(X)\subset F_{\mathcal B_\kappa}(X)$, and the squarefree sieve in the proof of
\cite[Theorem 4.17]{BHS} applies unchanged.

In the quartic counts of \cite[proof of Theorem 4.12]{BHS} the region enters in three places: the bound
$O(\kappa^{1/6}X^{1/6})$ for the coefficients on the fundamental set; Davenport's lemma applied to the translates,
which holds for semialgebraic regions and so, by
approximation by rectangles, for every region; and the cusp estimate, which concerns the group variable only. The volume formula
\cite[Proposition 4.27]{BHS} holds for any integrable function of the invariants, so the Jacobian factor and the
ratio in \cite[Proposition 4.29]{BHS} are unchanged.

(b) For $\tau>0$ let $\Lambda_\tau$ be the closure of $\W^\sigma\cap\{27|\Delta|\ge\tau\}$ and put
$\W^\sigma_\tau=\W^\sigma\cap\{27|\Delta|<\tau\}$. Then $\Lambda_\tau\subset\{27\sigma\Delta\ge\tau\}$ is compact
with boundary in the null set $\partial\W\cup\{27|\Delta|=\tau\}$, and its area is at most $\area(\W^\sigma)$ and tends to it as
$\tau\to0$, because $\W$ is bounded and $\{\Delta=0\}$ is null. Every form of $F_{\W^\sigma}(X)$ lies in
$F_{\Lambda_\tau}(X)$ or in $F_{\W^\sigma_\tau}(X)$, so as $0\le\phi\le h^2$,
\[
 \sum_{\mathcal F\cap F_{\W^\sigma}(X)}\phi\ \le\ \sum_{\mathcal F\cap F_{\Lambda_\tau}(X)}\phi
 \ +\sum_{f\in F_{\W^\sigma_\tau}(X)}h(f)^2.
\]
We divide by $\#(\mathcal F\cap F_{\W^\sigma}(X))\sim c_{\mathcal F}\area(\W^\sigma)X^{5/6}$. In the upper limit the
first term then contributes at most $\mu\area(\Lambda_\tau)/\area(\W^\sigma)\le\mu$, and the second tends to $0$ as $\tau\to0$ by Proposition~\ref{V.strip}. For the lower limit let
$\epsilon>0$. The interior of $\W^\sigma\cap\{27|\Delta|>\tau\}$ contains a finite union $\Lambda'$ of closed squares
with $\area(\Lambda')\ge\area(\W^\sigma)-\area(\W^\sigma_\tau)-\epsilon$, compact in $\{\sigma\Delta>0\}$, and as $\phi\ge0$ the lower limit is at
least $\mu\area(\Lambda')/\area(\W^\sigma)$. Let $\epsilon\to0$ and $\tau\to0$.

(c) The normalization of \cite[\S1.1]{BSS21} requires $3\mid I$, $27\mid J$ and, for every prime $p$, not both
$3p^4\mid I$ and $27p^6\mid J$. The count follows from the lattice-point count in (a), applied to the congruence
conditions and to the normalization at the primes $p\le Z$, with the bound
$O(X^{5/6}Z^{-9}+X^{1/2})$ for the pairs in the dilate of $\Lambda$ with $p^4\mid I$ and $p^6\mid J$ for some $p>Z$;
there are no such pairs with $p>CX^{1/12}$, for a constant $C$ depending on $\Lambda$, because
$(0,0)\notin\Lambda$. We may assume that every local set of $\mathcal E$ has positive measure, so that
$\dens(\mathcal E)>0$; then $\mathcal E$ is a large family in the sense of \cite[\S3.1]{BS}.

The first mean is \cite[Theorem 3.19]{BS} for this ordering. Its proof counts locally soluble
$\PGL_2(\Z)$-orbits of integral binary quartic forms with invariants in the region, weighted by the reciprocal of the
multiplicity function of \cite{BS}, by \cite[Theorems 2.5, 2.12 and 2.21]{BS} and \cite[Theorem 2.13]{BS} (the
weight is acceptable by \cite[Proposition 3.18]{BS}, with local integrals \cite[Propositions 3.6 and 3.9]{BS}). The
region enters as in (a): through the bound $O(X^{1/6})$ for the coefficients in the sets of \cite[(17)]{BS}, through
Davenport's lemma \cite[Proposition 2.6]{BS}, extended to $\Lambda$ by approximation by rectangles as the counts are
monotone in the region, and through the volume formula \cite[Proposition 2.8]{BS}, stated for any measurable
function. The cusp estimate \cite[Proposition 2.7]{BS} uses the region only through $\lambda\ll(\kappa X)^{1/24}$,
and the uniformity estimate holds for all heights below $\kappa X$. In the limit \cite[(71)]{BS} the archimedean factor is the average over the
region of $|E^{I,J}(\R)/2E^{I,J}(\R)|/|E^{I,J}(\R)[2]|$, which is $1/2$ at every point, so the limit is the same
as for the height ordering, and the mean of $|\Sel_2(E)|-1$ is $2$ \cite[\S3.6]{BS}.

For the second moment, \cite[Theorem 7.14]{BSS21} states that for every smooth compactly supported function
$\mathfrak h\ge0$ on $\{\sigma\Delta>0\}$ the sum over $E\in\mathcal E$ of $\sum_{0\ne\xi\in\Sel_2(E)}(|\Sel_2(E)|-2)$,
weighted by $\mathfrak h(2^4I/X^{1/3},2^6J/X^{1/2})$, is at most $(8+o(1))2^{-10}\dens(\mathcal
E)\widehat{\mathfrak h}(0)X^{5/6}$, where $\widehat{\mathfrak h}(0)=\int\mathfrak h$ and $2^{-10}\dens(\mathcal E)$ is
the density of the pairs $(2^4I,2^6J)$, so the bound is $8+o(1)$ times the weighted number of curves;
families defined by congruence conditions are included \cite[\S1.1]{BSS21}. Let $\Lambda^{(2)}$ be the image of $\Lambda$ under $(I,J)\mapsto(2^4I,2^6J)$, of area
$2^{10}\area(\Lambda)$. As $\Lambda^{(2)}\subset\{\sigma\Delta>0\}$ is compact, for each $\epsilon>0$ there is such an $\mathfrak h$ with $\mathfrak h\ge1$ on $\Lambda^{(2)}$ and
$\int\mathfrak h\le(1+\epsilon)\area(\Lambda^{(2)})$. Every term $|\Sel_2(E)|-2$ with $\xi\ne0$ is nonnegative, and
\[
 |\Sel_2(E)|^2=1+3(|\Sel_2(E)|-1)+\sum_{0\ne\xi\in\Sel_2(E)}(|\Sel_2(E)|-2).
\]
As in the last display of \cite[\S7.4]{BSS21}, the first mean and the count give the upper limit
$1+3\cdot2+8(1+\epsilon)$ for the second mean over $\mathcal E_\Lambda(X)$. Let $\epsilon\to0$.
\end{proof}

\begin{remark}\label{rem:I.1}
Parts (b) and (c) give \eqref{eq:II.4} for an arbitrary region: (c) proves it for compact sets and (b) passes to
$\W^\sigma$. Part (b) uses Proposition~\ref{V.strip}, whose proof uses only Lemmas~\ref{II.1} and~\ref{II.2}, the
count of Lemma~\ref{II.3} and the first mean over generic forms in its proof, which come from part (a),
\cite[Lemma 4.3]{BHS}, the torsion estimate of \cite{AAC} and Lemmas~\ref{V.1}--\ref{V.6}; the proof of
Proposition~\ref{V.thin} uses only Lemmas~\ref{II.1}, \ref{II.2}, \ref{V.1}--\ref{V.6} and elementary counts. None of
these uses part (b) or \eqref{eq:II.4}.
\end{remark}

\subsection{Counts, proportions and first moments}\label{sub:II.3}

This subsection proves the counts, the proportions $w(T)$, the first moments and the bound \eqref{eq:II.4}. Fix
$\sigma$ with $\area(\W^\sigma)>0$ and put $m=m_\sigma=1/|E(\R)[2]|$ ($1/4$ or $1/2$), the mass of the
condition $\mathcal K_\infty=0$. For $T\subset P_n$, $\mathbb E_X$ denotes the
average over the $f\in F_{\W^\sigma}(X)$ with $T(f)=T$ (or over a family specified in the text), and $\mathbb
E^{S_3}_X$ the same average restricted to $f$ whose cubic field has Galois closure with group $S_3$. Limits are taken
as $X\to\infty$ at fixed $n$ and fixed family, before any auxiliary exhaustion. Put $Q(y)=(y-1)(y-2)$, let
$\omega(n)$ be the number of prime divisors of $n$, and for families $\mathcal C\subset\mathcal P$ defined by finitely
many congruence conditions let $\dens_{\mathcal P}(\mathcal C)$ be the limit of $\#(\mathcal C\cap
F_{\W^\sigma}(X))/\#(\mathcal P\cap F_{\W^\sigma}(X))$, which exists by the count below.

\begin{definition}\label{def:aux}
Let $\mathcal C$ be a family defined by finitely many congruence conditions, and let $P^{(1)},\dots,P^{(L)}$ be
disjoint finite sets of \emph{auxiliary primes}, greater than $3$ and prime to $n$ and to the primes of the conditions
of $\mathcal C$, each with a prescribed splitting type of $f^{\mon}$. The $k$-th \emph{auxiliary family} consists of
the $f\in\mathcal C$ for which $f^{\mon}$ has the prescribed types modulo all primes of $P^{(k)}$ but not modulo all
primes of $P^{(k')}$ for any $k'<k$. These families are disjoint and defined by finitely many congruence conditions.
\end{definition}

\begin{lemma}\label{II.3}
Let $T\subset P_n$ and $s=|T|$.
\begin{enumerate}[label=(\alph*)]
\item The number of $f\in F_{\W^\sigma}(X)$ with $T(f)=T$ is of order $X^{5/6}$, and its proportion among all
 $f\in F_{\W^\sigma}(X)$ tends to $w(T)>0$, given by \eqref{eq:II.3}.
\item In every family of positive density defined by finitely many congruence conditions, the proportions of the forms of
 $F_\W(X)$ of signatures $+$ and $-$ tend to $a_+(\W)$ and $a_-(\W)$.
\item With $\ell$ as in Proposition~\ref{II.1b},
 \begin{equation}
 \lim_X\mathbb E_X(h-1)=m(1+\mathbf 1_{s=0}),\quad
 \lim_X\mathbb E_X(|\ker\ell|-1)=2m2^{-s},\quad
 \limsup_X\mathbb E_XQ(|\ker\ell|)\le8m^24^{-s}. \label{eq:II.2}
 \end{equation}
\item The sum of $h(f)^2$ over the $f\in F_{\W^\sigma}(X)$ whose cubic field is cyclic is $o(X^{5/6})$.
\item For all families $\mathcal C\subset\mathcal P$ defined by finitely many congruence conditions, with
 $\mathcal P$ of positive density,
 \begin{equation}
 \limsup_X\frac{1}{\#(\mathcal P\cap F_{\W^\sigma}(X))}\sum_{f\in\mathcal C\cap F_{\W^\sigma}(X)}h(f)^2
 \le15\cdot16^{\omega(n)}\dens_{\mathcal P}(\mathcal C). \label{eq:II.4}
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove the count underlying (a) and (b). By \cite[Lemma 4.3, Proposition 4.4 and Theorem 4.17]{BHS} and
Lemma~\ref{I.1}(a), for
fixed $b\in[0,3n)$ and clopen local conditions of null boundary admitting every $f$ with $p^2\nmid\Delta(f)$ for
almost all $p$, the number of generic $f\in F_{\W^\sigma}(X)$ satisfying them is
\[
 \frac{\area(\W^\sigma)}{81n^3}X^{5/6}\prod_p\vol(S_p)+o(X^{5/6}),
\]
where $S_p\subset\Z_p^2$ is the allowed set of $(c,d)$, the full plane having volume one; for $\W=\mathcal B_1$ this
is $C_\sigma X^{5/6}/(405n^{4/3})\prod_p\vol(S_p)$ with $(C_+,C_-)=(8,32)$, as in \cite[Proposition 4.4]{BHS}.
Nongeneric forms of nonzero discriminant number $O_{n,\epsilon}(X^{1/2+\epsilon})$. The local conditions are
maximality (a congruence condition at each prime by \cite[Lemma 4.33]{BHS}, automatic when the discriminant has
valuation at most one), the conditions of Lemmas~\ref{II.1} and~\ref{II.2}, and finitely many auxiliary congruence
conditions.

Next we prove (a) and (b). At $p\mid n$ the sufficiently ramified forms have relative density $1/(1+p)$ among all maximal $(b,c,d)$
\cite[Corollary 4.36]{BHS}. For translation-invariant conditions the area of the slice at $b$ is constant on
$b+3n\Z_p$, since $x\mapsto x+ry$ acts on $(c,d)$ by an affine map of determinant one, so summing the slices over
$b\bmod3n$ realizes independent Haar averages by the Chinese remainder theorem. As $p\in T(f)$ depends only on
$f\bmod p$ (Lemma~\ref{II.1}), the families with $T(f)=T$ have proportions
\begin{equation}
 w(T)=\prod_{p\in T}\frac p{1+p}\prod_{p\in P_n\smallsetminus T}\frac1{1+p}, \label{eq:II.3}
\end{equation}
and the signature proportions are $a_\pm(\W)$, the local factors being the same for both signs.

For (e) and \eqref{eq:II.2} we compare with elliptic curves. The input concerns the curves $E^{I'',J''}$ with integral $(I'',J'')$ such that $3^4\mid I''$, $3^6\mid J''$, not
both $3^9\mid I''$ and $3^{15}\mid J''$, and not both $p^4\mid I''$ and $p^6\mid J''$ for any $p\ne3$. Such a curve is
$E^{I_E,J_E}$ in the normalization of \cite[\S1.1]{BSS21}, with $(I_E,J_E)=(I'',J'')$ if $3^5\nmid I''$ or $3^9\nmid
J''$ and $(I_E,J_E)=(3^{-4}I'',3^{-6}J'')$ otherwise, as one checks at $3$; on each subfamily fixed by this congruence
at $3$ the passage to $(I_E,J_E)$ is a fixed diagonal scaling. The families below have local sets closed off
$\{\Delta=0\}$, of positive measure and null boundary, containing every pair with $p^2\nmid\Delta(I'',J'')$ for almost
all $p$, and real cut the image of a compact $\Lambda\subset\{\sigma\Delta>0\}$ of positive area with null boundary
under a diagonal map with positive entries. Bounds proved for $\Lambda$ pass to $\W^\sigma$ by Lemma~\ref{I.1}(b).

For a collection $S=(S_v)_v$ of local subgroups let the mass $\mathcal M(S)$ be the product over $v$ of the averages
of $|S_v|/|E(\Q_v)[2]|$ over the local coefficient sets. For the Kummer images, $\Sel_S=\Sel_2(E)$ and $\mathcal
M(S)=1$ by the local doubling formula: relative to the rational two-torsion the Kummer image has size ratio $1$ at
odd primes, $2$ at $2$ and $1/2$ at the real place. This follows at finite primes from the formal logarithm on a small open subgroup and equality of kernel and
cokernel sizes on its finite quotient, and at
the real place from surjectivity of doubling on the identity component, there being at most two components. By
Lemma~\ref{I.1}(c) the mean of $|\Sel_2(E)|$ is then $1+2\mathcal M(S)=3$ and its upper second mean is at most
$1+6\mathcal M(S)+8\mathcal M(S)^2=15$. For $\mathcal K=(\mathcal K_v)_v$ we have $\Sel_{\mathcal
K}=\ker\pi=\ker\ell$ and $\mathcal M(\mathcal K)=m2^{-s}$, and the same two formulas are proved at the end.

We next construct the elliptic families. For a fixed positive integer $\delta$ put $(I'',J'')=(3^4\delta^2I/l^4,3^6\delta^3J/l^6)$, with $l$ the largest
positive integer for which $3^{-4}I''$ and $3^{-6}J''$ are integers. Then $\delta(9\alpha+3b)/l^2$ is a root of
$x^3-(I''/3)x-J''/27$, so $E^{I'',J''}$ is the twist of $E_f$ by $\delta$. This normalization satisfies the conditions
above and prevents repetitions. The root is integral and its order has index $3^6\delta^3n/l^6$ by change of basis on $1,\alpha,\alpha^2$, also locally. Hence $l^6\mid3^6\delta^3n$, and
only finitely many normalizing congruence conditions occur. For fixed $b,l,\delta$ the map $(c,d)\mapsto(I'',J'')$ is invertible affine over $\Q$ by the triangular
formulas for $I,J$. The condition $\nu_X(f)\in\W^\sigma$ becomes
\[
 (I''/X^{1/3},J''/X^{1/2})\in\{(3^4\delta^2I/l^4,3^6\delta^3J/l^6):(I,J)\in\W^\sigma\},
\]
with unchanged sign, and for $\W=\mathcal B_1$ it is $\max(|I''|^3,J''^2/4)<3^{12}\delta^6n^2X/l^{12}$. Non-open
$\W$ is handled by inner and outer approximation.

The local images are compact open before removing $\{\Delta=0\}$, and of null boundary after. Away from $6n\delta$ and the auxiliary primes the affine map is an integral bijection of
unit determinant changing the discriminant by a unit, so maximality and normalization admit every required pair.
Conversely, an integral pair satisfying all local image conditions has integral inverse coefficients, with the same
normalizing factor. For the upper bound through Kummer images we use all maximal forms
on each slice, reducible ones (negligible in number) included. Nonempty open congruence slices allowing maximality have positive density, the maximal density being $1-p^{-2}$
away from finitely many primes \cite[Proposition 4.34]{BHS}, after translating $b$. We work separately on each
subfamily with fixed residue sets and $l$.

We now prove (e). Intersect $\mathcal V$ with the conditions $L_p$ at the primes dividing $n$. By the criterion in
the proof of Lemma~\ref{II.2} the result lies in $\Sel_2(E_f)$, with index at most $\prod_{p\mid
n}|U_p|\le4^{\omega(n)}$, so $h(f)^2\le16^{\omega(n)}|\Sel_2(E_f)|^2$. Take $\delta=1$, a subfamily of $\mathcal C$
with fixed $b$, $l$ and congruence at $3$, and $\Lambda$. For $Z>3$ larger than the primes dividing $n$ and
those of the conditions of $\mathcal C$, let $\mathcal E_Z$ be the set of curves $E^{I_E,J_E}$ whose pair lies, at
every $p\le Z$, in the closure of the local image of the subfamily. It is defined by congruence conditions, and $f\mapsto(I_E,J_E)$ maps the forms of the subfamily in $F_\Lambda(X)$ injectively into $\mathcal E_Z$,
with real cut the image $\Lambda'$ of $\Lambda$, compact in $\{\sigma\Delta>0\}$. As $E_f\simeq E^{I_E,J_E}$,
Lemma~\ref{I.1}(c) bounds the sum of $|\Sel_2|^2$ over these forms by $(15+o(1))\#(\mathcal E_Z)_{\Lambda'}(X)$. At
$p>Z$ the affine map is an integral bijection of unit determinant, the image of the maximal pairs has density
$1-p^{-2}$, and the normalized pairs have density $1-p^{-10}$; at the other places the determinants of the real and
local maps cancel by the product formula. So $\#(\mathcal E_Z)_{\Lambda'}(X)$ divided by the number of these forms tends to $\prod_{p>Z}(1-p^{-10})(1-p^{-2})^{-1}$, which tends to $1$ as
$Z\to\infty$. Multiplying by $16^{\omega(n)}$, summing over the subfamilies of $\mathcal C$ and passing from
$\Lambda$ to $\W^\sigma$ by Lemma~\ref{I.1}(b) with $\phi=h^2\mathbf 1_{\mathcal C}$ gives \eqref{eq:II.4}, the counts
of maximal forms of the subfamilies having the same limits as the counts of fields.

Toward (c) and (d) we choose local twists. For every prime dividing $n$ we choose a unit squareclass as in Lemma~\ref{II.2}. By the continuity argument in the
proof of Lemma~\ref{II.2}(d) and compactness, these choices are constant on finitely many residue classes once the
discriminant valuations are bounded; the complement has density tending to zero as the bounds grow, the zero set of
the discriminant being Haar-null, and \eqref{eq:II.4} applies at each fixed bound.

On each resulting family we take auxiliary primes (Definition~\ref{def:aux}) in pairs $P^{(k)}=\{q_1,q_2\}$, prime
to the primes already used, with $q_1$ in the chosen unit squareclasses at the primes dividing $n$; they exist by the
Chinese remainder theorem and Dirichlet's theorem, prescribing classes modulo the odd primes and modulo $8$. The prescribed types are $f^{\mon}$ irreducible
modulo $q_1$ and separable with factors of degrees $1$ and $2$ modulo $q_2$. Their proportions modulo $p$ are $(1-p^{-2})/3$
and $(1-p^{-1})/2$, there being $(p^3-p)/3$ and $p(p^2-p)/2$ such monic cubics. For $p>3$ translation is transitive on the slices of
fixed $b$, and both types imply local maximality, so $f^{\mon}$ has the prescribed types at each pair with conditional density at least $16/125$
at fixed $b$, whatever the earlier outcomes. We take $L$ pairs, let $X\to\infty$, then let $L\to\infty$; by
\eqref{eq:II.4} the $h^2$-weight of the complement of the auxiliary families, divided by the count of the family,
tends to zero. A cyclic cubic field has no unramified Frobenius transposition, so the same sieve by the primes $q_2$,
run on the whole family without the twist prescriptions, proves (d).

On an auxiliary family with pair $(q_1,q_2)$ the unramified group at $q_1$ is zero, so the twist by $q_1$, a unit
elsewhere, creates no obstruction. Hence $\ker\ell$ is exactly the
Selmer group of the structure given by $U_p\cap L_p(q_1)$ at $p\mid n$, $U_p$ at the other primes and $0$ at
infinity, with local size ratios $1/2$ at the primes of $T$, $1$ at the other primes and $m$ at infinity (the
rational two-torsion having order $4$ or $2$). Each of these subgroups lies in the Kummer image of
$E^{(q_1)}\colon y^2=q_1f^{\mon}(x)$: at $p\nmid nq_1$ by Lemma~\ref{II.2}, as $q_1$ is a unit there, at $p\mid n$ by
construction, and trivially at $q_1$ and at infinity. Its mass is $m/2^s$. These families carry the lower counts of
Section~\ref{sec:III}. The bound for $Q(|\ker\ell|)$ in \eqref{eq:II.2} is Proposition~\ref{V.kernel}, whose proof uses from the present lemma only the count, the choice of local twists and
\eqref{eq:II.4}, which do not depend on it.

Finally we prove the first two assertions of \eqref{eq:II.2}. For the first means we follow the proof of \cite[Theorem 7]{BHS}. For maximal generic forms,
\cite[Theorem 2.15 and (49)--(50)]{BHS} count the nonzero elements of $\Cl_2(K)^*$ by generic orbits of quartic rings
of real type $0$ or $1$ respectively with the given cubic resolvent, the unramified quadratic algebra over $K$ being
that of the character. The first ternary quadratic form of the pair is
good at the primes dividing $n$ \cite[Lemma 4.24]{BHS}, and its invariant $\varsigma_p$ is $+1$ or $-1$ according as
the distinguished factor splits or stays inert \cite[proof of Corollary 4.26]{BHS}, so the sign condition can be
imposed on these orbits. The good genera with real isotropic form occurring here are indexed by sign vectors
$(\mathfrak s_p)_{p\mid n}$ with $\prod_{v_p(n)\text{ odd}}\mathfrak s_p=1$ \cite[(48) and the genus argument
following it]{BHS}, which gives the parity in Proposition~\ref{II.1b}(d), including the zero character. For a fixed
good genus, \cite[Proposition 4.29 and (49)--(50)]{BHS} give the limit of the orbit count over the count of generic
forms as
\[
 2m\prod_{p\mid n}\frac{1+\mathfrak s_p\mathfrak r_p}2,
\]
where $\mathfrak r_p$ is the sufficiently ramified fraction within the local conditions and $2m$ is $1/2$ or $1$
according as $\sigma=+$ or $-$. It applies to maximality and the conditions $T(f)=T$, which satisfy the
hypotheses checked above, with fractions taken within the prescribed local sets. At odd valuations $\mathfrak r_p$ is $1$ off $T$ and $0$ on $T$, so
the signs off $T$ are forced to be positive and each prime of $T$ gives a factor $1/2$. Summing over the two signs at
each even valuation, whose factors sum to one, the mean number of nonzero $\chi\in\mathcal V$ with any prescribed even
value of $\ell(\chi)$, including zero, tends to $2m2^{-s}$; the argument of (d) removes the cyclic fields even with
the weight. There are $2^{s-1}$ even vectors for $s\ge1$ and one for $s=0$; summing gives the first assertion of
\eqref{eq:II.2}, and the zero vector gives the second. If $2\in T$ and $s\ge2$, half of the even vectors have
$\ell(\chi)_2=0$, so the mean number of nonzero $\chi$ with $\ell(\chi)_2=0$ tends to $2^{s-2}\cdot2m2^{-s}$. With
Proposition~\ref{V.kernel} this proves \eqref{eq:II.2}. Since $Q(y)=y^2-1-3(y-1)$, it says that $\Sel_{\mathcal
K}$ has mean $1+2\mathcal M(\mathcal K)$ and upper second mean at most $1+6\mathcal M(\mathcal K)+8\mathcal
M(\mathcal K)^2$.
\end{proof}

At fixed $b$ the map $(c,d)\mapsto(I,J)$ has determinant $81n^3$, and at the scale $(X^{1/3},X^{1/2})$ the areas of
the two signatures are $\area(\W^\pm)$. For $\W=\mathcal B_1$ they are $8n^{5/3}/5$ and $32n^{5/3}/5$: the positive
one integrates $4I^{3/2}$ from $0$ to $n^{2/3}$, and the rectangle has area $8n^{5/3}$; for the discriminant region
they are computed in Lemma~\ref{IX.1}. So every open residue neighborhood of a form has positive limiting proportion in its signature.

\subsection{Auxiliary families with several twists}\label{sub:II.4}

This subsection refines the families with fixed $T$ into auxiliary families carrying one twist for each choice
of singular lines. Fix $T\subset P_n$ with $t=|T\smallsetminus\{2\}|$, and let $N(X)$ be the number of $f\in F_{\W^\sigma}(X)$ with
$T(f)=T$. By Lemma~\ref{II.2}(b) there are $2^t$ choices of singular lines of the $H_p$, $p\in T$ odd, given by
unit squareclasses.

\begin{lemma}\label{II.4}
For each fixed $L$ there are finitely many disjoint auxiliary families of positive density, with convergent
proportions, whose complement $\mathcal G_L$ in the family with $T(f)=T$ satisfies
\begin{equation}
 \limsup_X\frac{1}{N(X)}\sum_{f\in\mathcal G_L\cap F_{\W^\sigma}(X)}h(f)^2\le15\cdot16^{\omega(n)}(1-c_t)^L,\qquad
 c_t=(8/25)^{2^t}(2/5). \label{eq:II.5}
\end{equation}
Each of these families carries $2^t$ auxiliary primes $\delta$, one for each choice of singular lines at the odd
primes of $T$, and is a finite union of subfamilies with fixed $b$ and, for each $\delta$, fixed scaling $u$.
\end{lemma}

\begin{proof}
We use the local twists of Lemma~\ref{II.2} with one common choice at $2$. Each $P^{(k)}$ consists of $2^t$ primes
$\delta$, one for each choice of singular lines, each realizing the chosen classes at all primes dividing $n$ and with
$f^{\mon}$ irreducible modulo $\delta$, and of one prime with the type of $q_2$ in the proof of Lemma~\ref{II.3}. These conditions have proportions at least $8/25$ and
$2/5$, independently at fixed $b$. At a prime modulo which $f^{\mon}$ is irreducible, the unramified group and the
whole Kummer image vanish, also for the ramified twist. On the auxiliary families the Galois group is $S_3$. The complement has proportion at most $(1-c_t)^L$, and
\eqref{eq:II.4} applied to it gives \eqref{eq:II.5}.

For a chosen $\delta$ put $(I',J')=(3^4\delta^2I/u^4,3^6\delta^3J/u^6)$, with $u$ the largest positive integer for
which $I'/3$ and $J'/27$ are integers. The curve $E'=E^{I',J'}$ arises from $E_f$ by depressing the cubic, twisting
by $\delta$ and scaling. Its root $\delta(9\alpha+3b)/u^2$ is integral, so the index $3^6\delta^3n/u^6$ is integral; this holds
locally too, so $u$ takes finitely many values, specified by divisibility conditions. Put
\[
 X'=4\cdot3^9\delta^6n^2u^{-12}X,\qquad
 \W'=\bigl\{\bigl(3^4\delta^2(X/X')^{1/3}I/u^4,\,3^6\delta^3(X/X')^{1/2}J/u^6\bigr):(I,J)\in\W^\sigma\bigr\}.
\]
The condition $\nu_X(f)\in\W^\sigma$ is exactly $(I'/X'^{1/3},J'/X'^{1/2})\in\W'$, which for $\W=\mathcal B_1$ is
$\max(|I'|^3,J'^2/4)<27X'/4$. At fixed $b,\delta,u$ the affine map $(c,d)\mapsto(I',J')$ is injective with
determinant $3^{14}n^3\delta^5/u^{10}$; the changes of real area and local measures cancel by the product formula. Away from the exceptional primes the map is an integral
isomorphism, and the image conditions invert exactly, since a rational inverse integral at every prime is integral.
Thus a subfamily has $c'_\sigma X'^{5/6}\prod_p\varrho_p+o(X'^{5/6})$ elements, with $c'_\sigma=\area(\W')$ and $\varrho_p$
the measure of the image in $\Z_p^2$. The images of different subfamilies are counted separately.
\end{proof}

\section{The upper bound for the second moment}\label{sec:upper}\label{sec:IV}\label{inc}

In this section we bound the second moment of $h$ on the family of $(K,\alpha)$ with $T(K,\alpha)=T$ by averages of
numbers of pairs of classes satisfying prescribed local conditions, which are bounded in
Sections~\ref{sec:quartic}--\ref{sec:mainterm}. Throughout, $s=|T|\ge2$, $t=\#(T\setminus\{2\})$, $t_2=\mathbf 1_{2\in T}$,
and $m=m_\sigma$, the mass of the condition $\mathcal K_\infty=0$.

\subsection{The set \texorpdfstring{$\mathfrak A$}{A} and two incidence identities}\label{sub:IV.1}

We first express $h^2$ through the numbers of classes with prescribed image under localization. Let
$T(K,\alpha)=T$, and let $\mathcal K_v$, $\mathcal R\subset H^1(\Q,E_f[2])$ and $\pi\colon\mathcal R\to\mathcal Q$
be as in \S\ref{sub:II.1} (Proposition~\ref{II.1b}). The image of $\pi$ is totally singular and equal
to its orthogonal complement for the sum $q$ of the forms $q_v$, and
\[
 \mathcal Q=\mathop{\perp}_{p\in T}H_p\perp\mathcal Z,\qquad \mathcal Z=\mathcal Z_2\perp\mathcal Z_\infty,
 \qquad j\coloneqq\begin{cases}1,&\sigma=-,\\2,&\sigma=+,\end{cases}
\]
where $H_p$ has singular dual basis $e_p,f_p$ and $u_p=e_p+f_p$ generates $U_p/\mathcal K_p$, the plane
$\mathcal Z_2$ at $2$ is formed after $H_2$ is split off when $2\in T$, and $\mathcal Z_\infty=0$ if $\sigma=-$.
Fix singular dual bases $e'_2,f'_2$ of $\mathcal Z_2$ and $e'_\infty,f'_\infty$ of $\mathcal Z_\infty$. For
$\mathcal U=\bigoplus_{p\in T}\langle u_p\rangle$ one has $\pi^{-1}(\mathcal U)=\mathcal V$. Write $b^{\rm pol}$
for the polar form of $q$, and $q_{\mathcal Z}$, $b^{\rm pol}_{\mathcal Z}$ for the restrictions to $\mathcal Z$. For $z\in\mathcal Z$ and $i\in\F_2^T$ put $e_*=\sum_{p\in T}e_p$ and
\[
 \mathfrak A=\pi^{-1}(e_*+\mathcal U+\mathcal Z),\qquad
 C_{z,i}=\#\Bigl\{\xi\in\mathcal R:\pi(\xi)=\sum_{p\in T}(e_p+i_pu_p)+z\Bigr\},
 \qquad C_z=\sum_{i\in\F_2^T}C_{z,i}.
\]
As $e_p+u_p=f_p$, the number $C_z$ counts the $\xi\in\mathfrak A$ whose image has $\mathcal Z$-component $z$.

\begin{lemma}\label{IV.1}
The set $\mathfrak A$ is disjoint from $\mathcal V$ and has $2^jh$ elements, and each $C_z$ equals $0$ or $h$. The
points $z$ with $C_z=h$ form an affine $j$-plane $\mathfrak P\subset\mathcal Z$ on which $q_{\mathcal Z}$
vanishes. If $\sigma=-$, then $\mathfrak P$ consists of two of the three singular points of $\mathcal Z_2$. If
$\sigma=+$, then $\mathfrak P$ is either the product of an affine line of singular points of $\mathcal Z_2$ and an
affine line of singular points of $\mathcal Z_\infty$, or the graph of an affine bijection
$\mathcal Z_2\to\mathcal Z_\infty$ preserving quadratic values.
\end{lemma}

\begin{proof}
The size of $\mathfrak A$ is given by Proposition~\ref{II.1b}. The $H_p$-components of $\pi(\mathfrak A)$ are $e_p$ or
$f_p$, which do not lie in $\langle u_p\rangle$, so $\mathfrak A$ misses $\pi^{-1}(\mathcal U)=\mathcal V$. Elements
of $\mathfrak A$ with equal $\mathcal Z$-components differ by elements of $\mathcal V$, and translation by
$\mathcal V$ preserves $\mathfrak A$ and $\mathcal Z$-components, so the nonempty fibers of the
$\mathcal Z$-component on the coset $\mathfrak A$ are cosets of $\mathcal V$ and its image $\mathfrak P$ is an affine
subspace with $2^j$ points. The $H_p$-components are singular and
$\pi(\mathcal R)$ is totally singular, so $q_{\mathcal Z}$ vanishes on $\mathfrak P$. Adding its values at
$z,z+x,z+y,z+x+y\in\mathfrak P$ gives $b^{\rm pol}_{\mathcal Z}(x,y)=0$ for $x,y$ in the direction
$\vec{\mathfrak P}$ of $\mathfrak P$.

In a singular dual basis the form on a hyperbolic plane over $\F_2$ is $xy$, so the sum of the basis vectors is
its only nonsingular point. This gives the case $\sigma=-$. Let $\sigma=+$. Neither projection of
$\vec{\mathfrak P}$ vanishes, for otherwise $\vec{\mathfrak P}$ would be one of the two planes, on which
$b^{\rm pol}_{\mathcal Z}$ is nondegenerate. If one projection is a line, its kernel is a line in the other plane
and the other projection lies in the orthogonal complement of that line, which is the line itself. Then
$\mathfrak P$ is a product of affine lines in $\mathcal Z_2$ and $\mathcal Z_\infty$. As $q_{\mathcal Z}$ vanishes on
it, $q$ takes equal values on the two factors, so it is constant on each line, hence zero, as each plane has one
nonsingular point. Otherwise both projections are bijective, and $\mathfrak P$ is the graph of an affine
bijection, which preserves quadratic values because $q_{\mathcal Z}$ vanishes on $\mathfrak P$.
\end{proof}

Let $\Sigma_2=\{0,e'_2,f'_2\}$ be the set of singular points of $\mathcal Z_2$; fix a cyclic ordering of $\Sigma_2$
and write $a^+$ for the successor of $a$. If $\sigma=+$, let $\Sigma_\infty=\{e'_\infty,f'_\infty\}$ be the set of
nonzero singular points of $\mathcal Z_\infty$, and write points of $\mathcal Z$ as pairs $(a,r)$.

\begin{lemma}\label{IV.2}
We have
\begin{equation}
 \begin{aligned}
 h^2&=\sum_{\{a,a'\}\subset\Sigma_2,\ a\ne a'}C_aC_{a'}&&\text{if }\sigma=-,\\
 h^2&=\frac12\sum_{a\in\Sigma_2,\ r\in\Sigma_\infty}C_{(a,0)}C_{(a^+,r)}
 +\frac14\sum_{a\in\Sigma_2,\ r\in\Sigma_\infty}C_{(a,r)}^2&&\text{if }\sigma=+.
 \end{aligned}\label{eq:IV.1}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{IV.1} each product in \eqref{eq:IV.1} is $h^2$ or $0$, so it suffices that the nonzero products
have total weight one. If $\sigma=-$, exactly one pair lies in $\mathfrak P$. Let $\sigma=+$. If $\mathfrak P$ is a
product whose line in $\mathcal Z_\infty$ is $\{0,r\}$, its two points in $\Sigma_2$ are $a,a^+$ for exactly one
$a$, which gives one pair of the first sum and two squares. If that line is $\Sigma_\infty$, there is no pair and
there are four squares. If $\mathfrak P$ is a graph, exactly one $a\in\Sigma_2$ lies over $0$ and the other two
points of $\Sigma_2$ lie over $\Sigma_\infty$, which gives one pair and two squares. Finally $1/2+2/4=4/4=1$.
\end{proof}

\subsection{Local conditions and the count of pairs}\label{sub:V.1}

We count the $(K,\alpha)$ in $F_{\W^\sigma}(X)$ with $T(K,\alpha)=T$, of every Galois group. Divide each
auxiliary family of Lemma~\ref{II.4} into subfamilies on which $b$ and the scalings attached to its twists are fixed, and on each subfamily choose one of its positive twists
$\delta$. With $u$ as in Lemma~\ref{II.4}, put
\[
 (I',J')=\Bigl(\frac{3^4\delta^2I}{u^4},\frac{3^6\delta^3J}{u^6}\Bigr),\qquad
 E'=E^{I',J'},\qquad X'=4\cdot3^9\delta^6n^2u^{-12}X,\qquad R=X'^{1/6}.
\]
The real condition is $(I'/X'^{1/3},J'/X'^{1/2})\in\W'$; for $\W=\mathcal B_1$ it is
$\max(|I'|^3,J'^2/4)<27X'/4$. For fixed $b,\delta,u$ the pair $(I',J')$ determines $f$, and by
Lemmas~\ref{II.3} and~\ref{II.4} the number of $(K,\alpha)$ in a subfamily $\mathcal C_0$ given by a product of
local conditions is
\begin{equation}
 N_{\mathcal C_0}(X)\sim c'_\sigma R^5\prod_p\varrho_p, \label{eq:V.1}
\end{equation}
where $c'_\sigma=\area(\W')$ and $\varrho_p$ is the measure in $\Z_p^2$ of the image of the local coefficient sets,
maximality included; $\varrho_p=1-p^{-2}$ for all but finitely many $p$. The conditions at the auxiliary primes force a
three-cycle and a transposition on the roots of $f^\mon$, so every $(K,\alpha)$ in an auxiliary family has Galois
group $S_3$.

The pairs of counts in \eqref{eq:IV.1} are as follows. If $\sigma=-$, let $z,z'$ be distinct points of $\Sigma_2$,
in either order. If $\sigma=+$, let $(z,z')$ be $((a,0),(a^+,r))$ or $((a,r),(a,r))$ with $a\in\Sigma_2$ and
$r\in\Sigma_\infty$. For each such $(z,z')$ take all $i,i'\in\F_2^T$ with
\begin{equation}
 \sum_{p\in T}(i_p+i'_p)=b^{\rm pol}_{\mathcal Z}(z,z'). \label{eq:IV.3}
\end{equation}
The conditions $\pi(\xi)=\sum_p(e_p+i_pu_p)+z$ and $\pi(\zeta)=\sum_p(e_p+i'_pu_p)+z'$, with zero component in every
quotient $\mathcal K_v^\perp/\mathcal K_v$ not named, form a pair of local conditions
$\mathfrak c=(\mathfrak c_v)_v$, $\mathfrak c'=(\mathfrak c'_v)_v$ on classes $\xi,\zeta\in\mathcal R$. Let $L_v$ be
the image of the Kummer map of $E'$, whose two-torsion is identified with $E_f[2]$ through the roots.

\begin{lemma}\label{V.1}
The following hold.
\begin{enumerate}[label=(\roman*)]
\item Each $\mathfrak c_v$ and $\mathfrak c'_v$ is a coset of $\mathcal K_v$ in $\mathcal K_v^\perp$ on which $q_v$
vanishes. The set of classes satisfying $\mathfrak c$ has $0$ or $k=|\ker\pi|\le h$ elements and misses
$\mathcal V$. For each $\xi$ at most $k$ classes $\zeta\ne\xi$ satisfy $\mathfrak c'$, also when $z'\ne z$.
\item The products over all places of $|\mathfrak c_v|/|L_v|$ and of $|\mathfrak c'_v|/|L_v|$ equal $m2^{-s}$,
and $|L_v|/|E'[2](\Q_v)|=|2|_v^{-1}$.
\item If $\xi,\zeta$ satisfy $\mathfrak c,\mathfrak c'$, then $b^{\rm pol}_v(\xi_v,\zeta_v)$ is $i_p+i'_p$ at odd
$p\in T$, is $b^{\rm pol}_{\mathcal Z_2}(z_2,z'_2)+t_2(i_2+i'_2)$ at $2$, where $z_2,z'_2$ are the
$\mathcal Z_2$-components, and vanishes elsewhere, infinity included; these values sum to zero. For
$\beta\in\ker\pi$ all $q_v(\beta)$ and $b^{\rm pol}_v(\xi_v,\beta_v)$ vanish.
\end{enumerate}
\end{lemma}

\begin{proof}
The classes satisfying $\mathfrak c$ miss $\mathcal V$ as in Lemma~\ref{IV.1}. Translation by $\mathcal K_v$ preserves $q_v$ on
$\mathcal K_v^\perp$, and every prescribed component is singular. The classes satisfying $\mathfrak c$ form a fiber
of $\pi$, of size $0$ or $k$ for every $z$, and $\ker\pi\subset\mathcal V$ gives $k\le h$. The values in (iii) follow
by bilinearity and $b^{\rm pol}_{\mathcal Z_\infty}(0,r)=b^{\rm pol}_{\mathcal Z_\infty}(r,r)=0$, their sum vanishes
by \eqref{eq:IV.3}, and the last assertion holds because $\mathcal K_v$ is totally singular and orthogonal to
$\mathcal K_v^\perp$.

If $K\otimes\Q_p$ has $\mathfrak n_p$ field factors, Lemma~\ref{II.1} and the proof of Proposition~\ref{II.1b}
give $|E'[2](\Q_p)|=2^{\mathfrak n_p-1}$, $|\mathcal K_p|=2^{\mathfrak n_p-1-\mathbf 1_{p\in T}}$ and
$|L_p|=2^{\mathfrak n_p-1+\mathbf 1_{p=2}}$; at infinity $|E'[2](\R)|=4,2$ and $|L_\infty|=2,1$ for $\sigma=+,-$. So each odd $p\in T$ contributes $1/2$, the prime $2$
contributes $2^{-1-t_2}$, also when $t_2=0$ since no Kummer condition is imposed on $\mathcal Z_2$, and infinity
contributes $2m$. This proves (ii).

The bases are chosen locally constant under continuation of the roots: on compact subfamilies of nonzero
discriminant, continue the roots in a common finite splitting field on disjoint balls, preserving the Galois
action, the inertia and the distinguished factor. The theta group acts on the projective line through translation
on $E'/\{\pm1\}$; the lifts of the four projective matrices can be normalized locally to determinant one in a fixed
finite extension, and their products and Galois discrepancies are locally constant signs. Hence the connecting
cocycles and the forms $q_v$, $b^{\rm pol}_v$ are identified along the continuation. The distinguished bit and the
Kummer choices may also be fixed by the finite selection of Lemma~\ref{II.2}. Choose the same bases on such
neighborhoods, respecting the chosen singular lines of the Kummer images, and pass by compactness (which holds by
maximality and Section~\ref{sec:count}, or by fixed bounds on valuations) to a finite disjoint refinement by residue
classes. At infinity order the real roots when $\sigma=+$; the real coefficient region of either signature is
connected (parametrize roots with sum zero), and the same continuation applies, invariantly under positive
scaling. These choices are fixed from now on.
\end{proof}

\begin{theorem}\label{V.upper}
Let $\mathcal C$ be an auxiliary family of positive density, and let $\overline{\mathbb E}_{\mathcal C}$ be the
limit superior as $X\to\infty$ of a sum over the $(K,\alpha)$ in $\mathcal C$ divided by their number. Then for
every pair $(z,i),(z',i')$ as above
\[
 \overline{\mathbb E}_{\mathcal C}\,C_{z,i}\le 2m2^{-s}\qquad\text{if }\sigma=+\text{ and }z=(a,r)
 \text{ with }a\in\Sigma_2,\ r\in\Sigma_\infty,
\]
\begin{equation}
 \overline{\mathbb E}_{\mathcal C}\bigl(C_{z,i}C_{z',i'}-\mathbf 1_{(z,i)=(z',i')}C_{z,i}\bigr)\le8m^24^{-s}.
 \label{eq:V.2}
\end{equation}
\end{theorem}

For equal local conditions \eqref{eq:V.2} counts ordered pairs of distinct classes. As the constants do not depend on the subfamily, the bounds pass by
addition to finite disjoint unions, so it suffices to prove them for subfamilies $\mathcal C_0$ of positive
density. This is done in Sections~\ref{sec:quartic}--\ref{sec:mainterm}, which also prove
Proposition~\ref{V.kernel}, used in Lemma~\ref{II.3}. The binary quartic form of the first class is
constructed without assuming that the class is in the image of the Kummer map, the local conditions are imposed
on each class, so their difference need not lie in $\mathcal V$, and the tails are removed by bounding the number
of second classes by $k$ (Lemma~\ref{V.1}(i)).

\subsection{The upper bound}\label{sub:IV.2}

We combine Theorem~\ref{V.upper} with the identities of Lemma~\ref{IV.2}.

\begin{lemma}\label{IV.3}
On the family of $(K,\alpha)$ in $F_{\W^\sigma}(X)$ with $T(K,\alpha)=T$,
\begin{equation}
 \limsup_{X\to\infty}\mathbb E_Xh^2\le
 \begin{cases}3,&\sigma=-,\\15/8,&\sigma=+.\end{cases} \label{eq:IV.2}
\end{equation}
\end{lemma}

\begin{proof}
Fix an auxiliary family $\mathcal C$ of positive density, with the choices of Lemma~\ref{V.1}, and write
$\mathbb E_{\mathcal C,X}$ for the average over its members. For each pair of local conditions $\mathfrak c,\mathfrak c'$ of
\S\ref{sub:V.1}, Theorem~\ref{V.upper} gives
\begin{equation}
 \limsup_X\mathbb E_{\mathcal C,X}\bigl[C_{z,i}C_{z',i'}-\mathbf 1_{(z,i)=(z',i')}C_{z,i}\bigr]\le8m^24^{-s},
 \qquad
 \limsup_X\mathbb E_{\mathcal C,X}C_{z,i}\le2m2^{-s}\ \text{ for squares}. \label{eq:IV.4}
\end{equation}
Indeed, the local conditions and denominators are those of \S\ref{sub:V.1}, of relative size
$2^{-t}2^{-1-t_2}|L_\infty|^{-1}=m2^{-s}$, because $f\mapsto(I',J')$ is injective for fixed $b,\delta,u$,
images for different parameters are kept apart, and the roots identify $E'[2]$ with $E_f[2]$ compatibly with the
theta obstructions, which twisting does not change (\S\ref{sub:II.2}).

A product $C_{z,i}C_{z',i'}$ vanishes unless \eqref{eq:IV.3} holds, because $\pi(\mathcal R)$ is totally singular
and the polar form on $H_p$ takes the value $i_p+i'_p$ on the prescribed components, the value of
$b^{\rm pol}_{\mathcal Z_2}$ being added at $2$ when $t_2=1$. As $s>0$, each $(z,z')$ admits $2^s2^{s-1}$ pairs
$(i,i')$ satisfying \eqref{eq:IV.3}. Different conditions are satisfied by disjoint sets of nonzero classes, so the
subtracted term removes exactly the diagonal. Summing, each pair of \eqref{eq:IV.1} has upper
mean at most $2^{2s-1}\cdot8m^24^{-s}=4m^2$, and each square at most $4m^2+2^s\cdot2m2^{-s}=4m^2+2m$. By
\eqref{eq:IV.1} the upper mean of $h^2$ on $\mathcal C$ is at most
\[
 3\cdot4m^2=3\quad(\sigma=-),\qquad
 \tfrac62\cdot4m^2+\tfrac64(4m^2+2m)=18m^2+3m=\tfrac{15}8\quad(\sigma=+).
\]
For a fixed depth $L$ in Lemma~\ref{II.4}, weight these bounds by the limiting shares of the disjoint auxiliary
families, which sum to at most one. By \eqref{eq:II.5} the remaining contribution, divided by the count of the
family, tends to zero as $L\to\infty$. This proves \eqref{eq:IV.2}.
\end{proof}

\section{Binary quartic forms and pencils of quaternary quadratic forms}\label{sec:quartic}\label{sec:V}\label{up}

We attach to a class satisfying the first local condition of a pair in Lemma~\ref{V.1} an orbit of integral binary
quartic forms with prescribed invariants, with no solubility hypothesis, and to a class satisfying the second an
orbit of pencils of quaternary quadratic forms, split or quaternionic, with integral representatives.

Fix a subfamily (\S\ref{sub:V.1}) with trace $b$, twist $\delta$ and scaling $u$, and put
$(I',J')=(3^4\delta^2I/u^4,3^6\delta^3J/u^6)$ and $E'=E^{I',J'}$. As $E'$ is the twist of $E_f$ by
$\delta$, $E'[2]=E_f[2]$. For $F=\Q$ or $\Q_v$ let $q_F\colon H^1(F,E'[2])\to\Br(F)[2]$ be the theta
obstruction of \S\ref{sub:II.1}, so that $q_{\Q_v}=q_v$. Cup products use the Weil pairing;
their local invariants are the cup bits of Lemma~\ref{V.1}(iii).

\subsection{Binary quartic forms attached to classes}\label{sub:V.2}

The group $\PGL_2$ acts on binary quartic forms $g(x,y)=ax^4+bx^3y+cx^2y^2+dxy^3+ey^4$ by
$(\gamma\cdot g)(v)=\det(\gamma)^2g(\gamma^{-1}v)$ on column vectors, so that $\gamma$ moves the roots by $\gamma$,
with invariants
\[
 I(g)=12ae-3bd+c^2,\qquad J(g)=72ace+9bcd-27ad^2-27b^2e-2c^3,\qquad \Delta(g)=(4I(g)^3-J(g)^2)/27.
\]

\begin{lemma}\label{V.2}
There is a positive integer $\vartheta$, divisible only by finitely many primes fixed with the subfamily, such that
for every $(K,\alpha)$ in the subfamily every class $\xi$ satisfying a first local condition of \S\ref{sub:V.1}
corresponds to a $\PGL_2(\Q)$-orbit of binary quartic forms containing an integral $g$ with
\begin{equation}
 I(g)=\vartheta^2I',\qquad J(g)=\vartheta^3J'. \label{eq:V.3}
\end{equation}
Distinct classes give distinct orbits, irreducible with trivial stabilizer in $\PGL_2(\Q)$. Over each $\Q_v$ the
orbits with invariants \eqref{eq:V.3} correspond bijectively to the classes
$\xi_v$ with $q_v(\xi_v)=0$, with stabilizer $E'[2](\Q_v)$; the roots form an $E'[2]$-torsor of class $\xi_v$,
under which the partitions of the roots into two pairs correspond to the nonzero points of $E'[2]$.
\end{lemma}

\begin{proof}
Invariance of $I$ and $J$ is checked on diagonal matrices, the interchange of $x$ and $y$, and the shears,
which act by $4a\partial_b+3b\partial_c+2c\partial_d+d\partial_e$; the formula for $\Delta(g)$ is the
resultant. Put $g_0=y(x^3-\frac{I'}3xy^2-\frac{J'}{27}y^3)$, which has invariants $(I',J')$. Over $\overline\Q$ every such
form is a translate of $g_0$: send a simple root to $(1:0)$, translate to make $c=0$ and scale
to make $b=1$; the invariants force $d,e$. This is unique for a chosen root, so the geometric stabilizer has four
elements, the translations by $E'[2]$ on the $x$-line:
translation by $(r,0)$ is $x\mapsto r+(3r^2-I'/3)/(x-r)$ by the addition law, and this substitution, with the
determinant factor, fixes $g_0$. They move $(1:0)$ to each other root. Replacing $g_0$ by $\vartheta g_0$
changes neither the action nor the roots, and gives \eqref{eq:V.3}.

If $g=\gamma\cdot(\vartheta g_0)$, then $\gamma^{-1}\sigma(\gamma)\in E'[2]$. For $F=\Q$ or $\Q_v$
twisting \cite[Chap.~I, \S5]{GC} identifies the $\PGL_2(F)$-orbits with invariants \eqref{eq:V.3} with the kernel
of $H^1(F,E'[2])\to H^1(F,\PGL_2)$: a cocycle in the kernel yields such a $\gamma$, and changing it by a coboundary,
or $\gamma$ on the left by $\PGL_2(F)$, keeps the orbit. The projective action is the action on $|2O|$, so by
definition of the theta group the composite with the boundary map to $\Br(F)$ is $q_F$ (the dual line only negates a
class of order two). The boundary map is injective, by Hilbert~90 for $\GL_2$ \cite[Chap.~III, \S1]{GC} and since quaternion algebras
with equal Brauer classes are isomorphic. Global Brauer classes are detected locally
\cite[Chap.~14]{Voi}, so every class with $q_v=0$ everywhere, in particular every $\xi$ of the lemma
(Lemma~\ref{V.1}(i)), has a rational orbit. The stabilizer is unchanged, $E'[2]$ being abelian, and twisting the
roots of $g_0$ adds the cocycle as translations, which gives the torsor and partitions.

The classes $\xi$ are nonzero (Lemma~\ref{V.1}(i)), and $K$ is an $S_3$-field. The restriction of $\xi$ to
$\Gal(\overline\Q/\Q(E'[2]))$ has $S_3$-invariant image, hence image $E'[2]$, the only
$S_3$-invariant subgroups of $E'[2]$ being $0$ and $E'[2]$, since otherwise $\xi$ inflates from
$H^1(S_3,E'[2])=0$ (restrict to $C_3$; $E'[2]^{C_3}=0$). So Galois acts on the roots through $S_4$, transitively, and
$E'[2](\Q)=0$.

For integrality, first take $\vartheta=1$ locally. At $p\nmid6n\delta u$ outside the primes specified by the
subfamily, $x^3-\frac{I'}3x-\frac{J'}{27}$ is maximal, its roots differing from those of $f^\mon$ by an integral
affine map of unit slope, and $\xi_p$ is unramified. Its cocycle may be inflated from the unramified
quotient, with values in $E'[2]^{I_p}$. At unit discriminant the translation matrices are integral and invertible
over the unramified integers. For a tame transposition the only nonzero invariant point lies
over the non-colliding root $r$, where $3r^2-I'/3$ is a unit since maximality separates the unramified linear and
ramified quadratic factors modulo $p$; a three-cycle has no nonzero invariant point. So the cocycle is integral over a finite unramified extension; the $\PGL_2$-torsor over $\Z_p$ it defines has a point
on its special fiber by Lang's theorem \cite{Lang}, lifting by Hensel's lemma to an integral cobounding matrix and so an integral local form.

At each remaining prime $p$ the invariants range over a compact set with $\Delta\neq0$ (proof of Lemma~\ref{II.2}), and the
construction is uniform, without Kummer hypothesis. The map
$(\gamma,I',J')\mapsto\gamma\cdot g_0$ is \'etale at $\gamma=1$: moving $(1:0)$, scaling and translating move the
first three coefficients with triangular pivots $\pm1,\pm1,\pm3$, and the last two vary with $(I',J')$.
Equivalently, wherever $\Delta\neq0$ the invariant map is a submersion whose differential has the orbit tangent as
kernel. At a center continue a representative of each class with $q_p=0$ (finitely many by Lemma~\ref{II.1}) by the
inverse function theorem. Its class persists: the roots and the projectivity matching them continue, normalized at
$(1:0)$, over a fixed extension, so the permutations and the translation cocycle are fixed. As the classes with $q_p=0$ are locally constant
(Lemma~\ref{V.1}), these sections exhaust the nearby classes; a finite subcover bounds the denominators.

Let $\vartheta$, divisible only by these primes, clear the denominators. A rational $g_1$ of class $\xi$ has local
transports $\gamma_p\in\PGL_2(\Q_p)$ to integral forms, almost all equal to $1$. Every such tuple of left cosets $\PGL_2(\Z_p)\gamma_p$ comes from a unique left coset $\PGL_2(\Z)\gamma$ in $\PGL_2(\Q)$: lift to
matrices, intersect the local row lattices with $\Q^2$ and take a $\Z$-basis; the completions agree by the Chinese
remainder theorem, and homotheties differ by a rational scalar times local units. Then $\gamma\cdot g_1$ is integral.
\end{proof}

\subsection{Pencils of quaternary quadratic forms}\label{sub:V.3}

For $a\neq0$ the monicization is $g^\mon(x,y)=a^{-1}g(x,ay)=x^4+bx^3y+acx^2y^2+a^2dxy^3+a^3ey^4$, and
$g^\mon(x)=g^\mon(x,1)$. Let $\theta$ be the image of $x$ in $\mathfrak L_g=\Q[x]/(g^\mon(x))$, let $\lambda$
extract the coefficient of $\theta^3$ in the power basis, and put $\mathcal A_g(v,w)=\lambda(vw)$ and
$B_0(v,w)=-\lambda(\theta vw)$, so that $\Theta_{B_0}=-\mathcal A_g^{-1}B_0$ is multiplication by $\theta$. $\PSO_{\mathcal A_g}$ acts on
$B$ by congruence without similitude factor, and on $\Theta_B=-\mathcal A_g^{-1}B$ by conjugation. Let $\mathcal A$ be
the split form with antidiagonal identity Gram matrix. A ruling line of a pencil $x\mathcal A'+yB$, with $\mathcal A'$ a quaternary
quadratic form, is a line on $\{\mathcal A'=0\}$; it is tangent if it is tangent to $\{\mathcal A'=B=0\}$.

\begin{lemma}\label{V.3}
Let $g$, of class $\xi$, be as in Lemma~\ref{V.2}, with $a\neq0$. Then $\det(x\mathcal A_g+yB_0)=g^\mon(x,y)$. The form
$\mathcal A_g$ is split, and the stabilizer of $B_0$ in $G_2=\PSO_{\mathcal A_g}\simeq\PGL_2^2$ consists
geometrically of the even sign changes on the four eigenlines of $\Theta_{B_0}$ modulo simultaneous sign; it is
$E'[2]$. Order the factors of $G_2$ so that the first acts on the ruling containing $\mathbb P\langle1,\theta\rangle$.
Then for $F=\Q$ or $\Q_v$ the induced map $H^1(F,E'[2])\to H^1(F,G_2)\hookrightarrow\Br(F)[2]^2$ is
\[
 \beta\longmapsto\big(q_F(\beta),\,q_F(\beta)+\xi\smile\beta\big).
\]
Thus every class $\zeta$ satisfying the second condition of a pair of local conditions of \S\ref{sub:V.1} corresponds to a rational orbit of $\PGL_2\times\PGL_1(D)$ on $W_D=\Q\oplus(\mathfrak{sl}_2\otimes D^0)$, the inner
form attached to $(0,[D])$, where $D$ is ramified exactly at the finite places with cup bit one and $D^0$ consists of
the elements of reduced trace zero; the stabilizer has no nontrivial rational point. For split $D$ no rational ruling
line is tangent, both for the distinct pairs in \eqref{eq:V.2} and for $(\xi,\beta)$ with $0\neq\beta\in\ker\pi$.
\end{lemma}

\begin{proof}
The Gram matrix of $\mathcal A_g$ is anti-triangular with ones on the antidiagonal, so $\det(x\mathcal A_g+yB_0)$ is
the norm of $x-y\theta$, and $\langle1,\theta\rangle$ splits $\mathcal A_g$. In the split model (the determinant on
two-by-two matrices) left and right projective transformations preserve the rulings and exhaust the group preserving
them, since they act independently on the two lines of the Segre quadric and an element fixing it pointwise is
trivial. Over
$\overline\Q$ the $B$ with $\det(x\mathcal A_g+yB)=g^\mon$ form one orbit, by orthogonal eigenbases, adjusting the
orientation by one sign change. A nontrivial even sign change is determined by the partition given by its two
negative signs, and the partition module is $E'[2]$ by Lemma~\ref{V.2}. The inverse transpose relating the two
conventions on a factor is inner (conjugation by the alternating matrix), so the tensor action and the action on
the rulings give the same ordered classes.

Let $\mathfrak C=\{\mathcal A_g=B_0=0\}$ with origin $O=[1]$. The quadrics are diagonal in the eigenbasis with distinct
ratios, so proportional gradients at a common zero would put it on one eigenline; thus $\mathfrak C$ is smooth, and by
the Koszul resolution and adjunction it is connected of genus one with trivial canonical bundle, the quadrics
containing it being exactly the pencil. The line $\mathbb P\langle1,\theta\rangle$ lies on
$\{\mathcal A_g=0\}$ and cuts $\mathfrak C$ in $2O$, since $B_0(1+x\theta,1+x\theta)=-x^2$, and the other ruling cuts
out $|O+\Xi|$ for a point $\Xi\in\mathfrak C(\Q)$. By Riemann--Roch each degree-two bundle $N$ has two
base-point-free sections. The rulings of a smooth member restrict to $N$ and $N'=\mathcal O_{\mathfrak C}(1)N^{-1}$,
and conversely multiplication of sections gives the Segre model, with kernel $H^0(N'N^{-1})$ by the base-point-free
pencil trick, an isomorphism unless $N^2=\mathcal O_{\mathfrak C}(1)$, when the three symmetric products
give a cone. So the double cover parametrizing rulings is $\operatorname{Pic}^2\mathfrak C$, extended over the four
branch values by smooth completion. Identified with $\mathfrak C$ via $2O$,
its involution is $x\mapsto\Xi-x$, with branch torsor $[2]^{-1}\Xi$, the root set of $g^\mon$; hence the Kummer image
of $\Xi$ is $\xi$. Over the generic pencil the rulings are permuted by the square class of the determinant: a geometric
isometry to a split form has determinant a square root of the determinant up to a rational factor, and reflections
exchange the rulings while determinant-one isometries preserve them. So the double cover is
$y^2=g^\mon(x)$, with Jacobian $\mathfrak C$, and since $g^\mon(ax)=a^3g(x,1)$ this is the twist of $E'$ by $a\vartheta$.

The even sign changes act on $\mathfrak C$ by translations by $\mathfrak C[2]$, since a nontrivial one could fix only
points on two eigenlines, excluded by the diagonal equations, and fixed-point-free automorphisms of genus one curves
are translations. For the Jacobian twist and the comparison with the partitions, lift the substitution taking $\vartheta g_0$ to $g$ to the double covers,
with denominator squared and determinant factor; the $E'[2]$-ambiguity acts by translations up to sign, and the
corrected lift preserves $dx/y$, so it is a translation (in characteristic zero an automorphism fixing the origin with
derivative one is trivial). The only other signs come from $\sqrt\vartheta$ and $\sqrt a$. Directly, an even sign change fixes each singular member of the pencil (a cone of rank three has one
ruling), and the partition module of the four singular parameters maps to the two-torsion by differences of branch
points. For global pencils of the subfamily the two identifications of $E'[2]$ with $\mathfrak C[2]$ differ by an
automorphism of the standard $S_3$-module, hence agree, and likewise in every local family with $\Delta\neq0$, as finite
\'etale morphisms over the monic quartics with $\Delta\neq0$ agreeing generically (four indeterminate roots have group
$S_4$), the equalizer being open and closed.

On the first ruling the action is that on $|2O|$, with connecting map $q_F$, since quadratic twisting acts trivially
modulo sign. Translation by a half of $\Xi$ identifies the two degree-two systems geometrically, up to translations by
$E'[2]$, so the second action is the first twisted by $\xi$. In $\GL_2$,
conjugation by a lift of one translation multiplies a lift of another by their Weil pairing (trace-zero lifts of the
three involutions anticommute, as commuting ones would be simultaneously diagonal). So the connecting cocycles differ at $(\sigma,\tau)$ by the Weil pairing of $\xi_\sigma$ and
$\sigma\beta_\tau$, as claimed.

A rational isometry to the standard split space taking the ruling through $\mathbb P\langle1,\theta\rangle$ to the
first exists by hyperbolic bases, unique up to $\PSO$, which fixes the order of factors throughout. For a
pair counted in Theorem~\ref{V.upper} put $\beta=\zeta$. Locally the first obstruction vanishes and the second has invariant half the cup bit of
Lemma~\ref{V.1}(iii); by Brauer reciprocity \cite[Chap.~14]{Voi} these invariants determine $D$, and since
$q_\Q(\zeta)=0$ the ambient torsor has class $(0,[D])$. Twisting $G_2/E'[2]$ gives a rational orbit on $W_D$, as
$\operatorname{Sym}^2(U\otimes U')$ is the scalars plus $\operatorname{Sym}^2U\otimes\operatorname{Sym}^2U'$, with
determinant factors; the coefficients of $\det(x\mathcal A+yB)$, of degrees $1,2,3,4$, descend. For a cocycle $\mathfrak z$ of class $(0,[D])$ the $\beta$
mapping to $[\mathfrak z]$ correspond bijectively to the twisted rational orbits over $g^\mon$: if
$\gamma^{-1}\mathfrak z_\sigma\sigma(\gamma)=\beta_\sigma$ in the stabilizer, $\gamma B_0$ is twisted-rational, and
changing choices gives exactly orbit equivalence. The abelian stabilizer stays $E'[2]$, and all this
commutes with localization.

The ramification points of the projections of $\mathfrak C$ from the two rulings are $\mathfrak C[2]$ and
$[2]^{-1}\Xi$. Twisting by $\beta$ adds $\beta$ to both torsors, so their classes are $\beta$ and $\beta+\xi$, in this
order, also when the second ruling is a conic. In the split case a rational tangent ruling line exists if and only if one of them
vanishes. Both are nonzero for the distinct pairs in \eqref{eq:V.2} and for $0\neq\beta\in\ker\pi$, since $\xi\notin\mathcal V\supseteq\ker\pi$ (Lemma~\ref{V.1}(i)). A rational ruling line on which the second form restricts to a
singular binary form is tangent, as a zero restriction would put the line in the curve. For $\beta\in\ker\pi$ both obstructions
vanish locally (Lemma~\ref{V.1}(iii)), hence globally: the ambient torsor is split.
\end{proof}

\subsection{Integral representatives}\label{sub:V.int}

The second invariant factor of a symmetric matrix over $\Z_p$ or $\Z$ is the second entry of its Smith normal form.
A symmetric matrix over $\Z_p$ has rank at most one modulo $p^m$ if it is congruent modulo $p^m$ to a multiple,
possibly zero, of $vv^t$ with $v$ primitive; this holds exactly when $p^m$ divides the second invariant factor,
because after removing a common power of $p$ a primitive symmetric matrix of rank one modulo $p$ has a unit diagonal
entry, also for $p=2$, at which we pivot. The condition is preserved by invertible congruences and unit multiples, and
for $m\ge2$ is stronger than the vanishing of the two-by-two minors modulo $p^m$.

\begin{lemma}\label{V.4}
Let $g$ be integral as in Lemma~\ref{V.2}. At every prime $p$ outside a finite set fixed with the subfamily, every
unramified class has a representative integral for $\mathcal A$ over $\Z_p$, of second invariant factor divisible by
$p^{v_p(a)}$. There is a positive integer $k_0$, independent of $a$ and $g$, such that for
every $\beta\in\ker\pi$ the rational orbit of class $\beta$ has a representative $B$ with $k_0B$ integral over $\Z$,
of second invariant factor divisible by $|a|$, and
$\det(x\mathcal A+k_0B)=(k_0g)^\mon(x)=x^4+k_0bx^3+k_0^2acx^2+k_0^3a^2dx+k_0^4a^3e$.
\end{lemma}

\begin{proof}
Take $\left(\begin{smallmatrix}r_1&r_2\\ r_3&r_4\end{smallmatrix}\right)\in\SL_2(\Z_p)$ and put
$g_r(x)=g(r_1x+r_2,r_3x+r_4)$, with leading coefficient $c_r=g(r_1,r_3)\neq0$. In $\Q_p[x]/(g_r)$ put
$\mathfrak u=r_1x+r_2$ and $\mathfrak v=r_3x+r_4$. Evaluating $g_r$ at $-r_4/r_3$ (or directly if $r_3=0$) gives
$\operatorname{N}(\mathfrak v)=a/c_r$. For $a\neq0$ the root of $g^\mon$ is $\theta=a\mathfrak u/\mathfrak v$, and
$(g^\mon)'(\theta)=a^2g_r'(x)/\mathfrak v^2$. Since $\lambda(vw)=\Tr(vw/(g^\mon)'(\theta))$, $v\mapsto(a/\mathfrak v)v$
gives
\[
 \mathcal A_r(v,w)=\Tr\big(vw/g_r'(x)\big),\qquad B_r(v,w)=-\mathcal A_r(\Theta v,w),\qquad
 \Theta=a\mathfrak u/\mathfrak v=c_r\,\mathfrak u\operatorname{adj}(\mathfrak v),
\]
with $\operatorname{adj}$ the adjugate of multiplication in the power basis, also for $a=0$. Eigenlines correspond
root by root, so classes are transported exactly. By Lagrange interpolation $\sum_jx_j^i/g_r'(x_j)$ is $0$ for $i<3$
and $1/c_r$ for $i=3$, so $\mathcal A_r$ extracts the coefficient of $x^3$ divided by $c_r$; it is split, of
determinant $c_r^{-4}$. Both orientations of an isometry to the split space are allowed until the order of
Lemma~\ref{V.3} is imposed.

Call $p>3$ good if it divides neither $n$, the twist, nor the fixed coordinate changes. Then $\Delta(g)$ has
the valuation of $\Delta(K)$ by \eqref{eq:V.3}, at most two by tameness, so $g$ is primitive, and as a nonzero quartic
cannot vanish on $\mathbb P^1(\F_p)$ we may take $c_r$ a unit. The order $\Z_p[x]$ is maximal: as $\xi_p$ is
unramified (Lemma~\ref{V.1}(i)), with a ramification point of the double cover as origin inertia acts on the roots as on $E'[2]$, fixing
one and acting on the others as on the cubic roots; the tame discriminant exponent is the degree minus the
number of inertia orbits, so the maximal order has the discriminant valuation of $g_r$. Hence $\mathcal A_r$ is
unimodular on the power lattice, split by the span of $1$ and $x$. If $p\mid a$, then $r_3$ is a unit and
the cokernel of $\mathfrak v$ is cyclic (dividing by $r_3x+r_4$ eliminates $x$) of order of valuation $v_p(a)$, so its
Smith exponents are $(0,0,0,v_p(a))$, those of the adjugate $(0,v_p(a),v_p(a),v_p(a))$, and $B_r$ has rank at most
one modulo $p^{v_p(a)}$. If $p\nmid a$ only integrality is needed.

Represent an unramified $\beta_p$ by a cocycle trivial on inertia, valued in invariant even sign changes modulo
sign. Inertia acts on the roots trivially, by a transposition, which fixes a root, so that invariant classes
have invariant representatives, or by a three-cycle, which has no nonzero invariant class. These sign changes are
constant on inertia orbits, so they preserve the lattice, a product of rings of integers over the maximal
unramified extension. So the cocycle is integral in
$\PSO_4\simeq\PGL_2^2$ over a finite unramified extension, and as in Lemma~\ref{V.2} it is the coboundary of an
integral change of coordinates, by Lang's theorem and smoothness. It acts by integral congruence up to a unit in the
tensor model and takes $B_r$ to a representative of $\beta_p$ satisfying the rank condition; interchanging two paired
hyperbolic basis vectors gives the required order of the rulings.

At each remaining prime $v_p(\Delta(g))$ is bounded, since by \eqref{eq:V.3} $\Delta(g)$ is a fixed nonzero multiple of
$\Delta(I',J')$, whose valuation maximality bounds on the compact local sets of the subfamily (proof of Lemma~\ref{II.2}); at
good primes the multiplier is a unit and $\Delta(I',J')$ has the valuation of $\Delta(K)$. We claim that for every
class mapping to the trivial ambient torsor one power $p^l$, uniform in the unbounded $v_p(a)$, makes some
representative integral and of rank at most one modulo $p^{v_p(a)}$ after multiplying the second matrix by $p^l$. Cover the
compact set of integral quartics with this bound, which may meet $a=0$, by finitely many small neighborhoods in the
chart with $c_r$ bounded away from zero. On each, continue the roots by Hensel's lemma in a fixed splitting field and
normalize the orthogonal eigenvectors of $\mathcal A_r$ by square roots in a further fixed extension; their Galois
matrices are locally constant signed permutations. Comparison with the frame at the center, using both
orientations, gives a rational isometry taking the four eigenlines to fixed ones, with bounded entries and inverse;
it uses $g_r$, whose roots stay distinct at $a=0$.

The stabilizer embeddings are then constant. For each class in $H^1(\Q_p,E'[2])$ mapping to the trivial
torsor (finitely many, as local square classes are finite) fix a cobounding element of the geometric projective group. In the fixed coordinates the second matrix is the sum of the eigenvalues
$-a\mathfrak u(x_j)/\mathfrak v(x_j)$ times the transported orthogonal projectors, fixed rank-one matrices over a
finite extension with bounded denominators. If the center has $a\neq0$, shrink so that $v_p(a)$ is constant and
clear denominators. At a center with $a=0$ exactly one root has $\mathfrak v=0$; it is rational and simple and continues
rationally, with eigenvalue bounded by $\operatorname{N}(\mathfrak v)=a/c_r$, and the other three
eigenvalues are $a$ times bounded quantities. Its summand is rational, as the descent cocycle fixes each projector and
Galois fixes the root, so the rational matrix is $\mathfrak R_0+a\mathfrak R_1$ with $\rk\mathfrak R_0\le1$ and $\mathfrak R_0,\mathfrak R_1$ bounded,
and clearing both denominators proves the claim, also at $2$. Maxima over the finite cover give the uniformity.

For $\beta\in\ker\pi$ the ambient torsor is split everywhere (Lemma~\ref{V.3}) and $\beta_p\in\mathcal K_p$ is
unramified. Let $k_0$ be the product of the powers $p^l$, and scale a rational second matrix of class $\beta$ by
$k_0$, so that $\det(x\mathcal A+k_0B)=k_0^4g^\mon(x/k_0)=(k_0g)^\mon(x)$. The local transports are almost all trivial, and as $\PGL_2^2$ has class number one their finite adele is an integral adele times a rational $\gamma$, by
the lattice argument of Lemma~\ref{V.2} on each factor. The integral groups preserve both conditions in the tensor
lattice, so $\gamma$ works; at $2$ it is the tensor model, $\mathcal A$ being the polarized determinant, on
whose factors integral invertible matrices act by integral congruence up to a unit. Scaling by
$k_0$ is injective on rational orbits and preserves the absence of rational tangent ruling lines. For a nonsplit
torsor only the first assertion is used, at the good primes outside the fixed set where it splits; these suffice
for the second classes needed.
\end{proof}

\subsection{Orbits over a field}\label{sub:V.inner}

\begin{lemma}\label{V.inner}
Let $F$ be $\Q$ or a completion, $I,J\in F$ with $\Delta(I,J)\neq0$, $E=E^{I,J}$, and $q_F$ the theta obstruction
of $E$ over $F$.
\begin{enumerate}[label=(\alph*)]
\item The $\PGL_2(F)$-orbits of binary quartic forms with invariants $(I,J)$ correspond bijectively to the classes $\xi\in H^1(F,E[2])$ with $q_F(\xi)=0$; the stabilizers are $E[2]$, and the roots form an $E[2]$-torsor of
class $\xi$.
\item Let $g$ be such a form of class $\xi$ with $a\neq0$, and $D$ a quaternion algebra over $F$. The orbits of
$G_D=\PGL_2\times\PGL_1(D)$ on $W_D=F\oplus(\mathfrak{sl}_2\otimes D^0)$ (factors ordered as in Lemma~\ref{V.3})
with invariant polynomial $g^\mon(x,y)$ correspond bijectively to the classes $\zeta\in H^1(F,E[2])$ with $(q_F(\zeta),q_F(\zeta)+\xi\smile\zeta)=(0,[D])$; the stabilizers are $E[2]$.
\end{enumerate}
Both correspondences commute with localization.
\end{lemma}

\begin{proof}
For (a) run the first two paragraphs of the proof of Lemma~\ref{V.2} with $\vartheta=1$ and $(I,J)$ for
$(I',J')$; they use only $\Delta\neq0$. For (b), the proof of Lemma~\ref{V.3} shows that the split geometric fiber
over $g^\mon$ is one orbit with stabilizer $E[2]$ (for every Galois group, by the generic argument there), computes
$H^1(F,E[2])\to\Br(F)[2]^2$, and, by twisting with a cocycle of class $(0,[D])$ and the transporter argument,
matches the orbits on $W_D$ over $g^\mon$ with the classes mapping to $(0,[D])$, with abelian stabilizer $E[2]$.
\end{proof}

\section{Reduction theory and the tails of the count of pairs}\label{sec:trunc}

This section carries out the geometry-of-numbers part of the proof of Theorem~\ref{V.upper}. We unfold the count
of pairs over fundamental domains for $G_1=\PGL_2$ (first quartic forms $g$) and $G_2=\PSO_{\mathcal
A}\cong\PGL_2^2$ (second matrices $B$), and show that, with the actual number of second classes as multiplicity,
the tails of large group parameter, small leading coefficient $a$ of $g$, large squareful part of $a$, and small
$\Delta(g)$ are negligible. The last gives Proposition~\ref{V.strip}. The subfamily, with $R=X'^{1/6}$, is fixed as
in Section~\ref{sec:upper}.

\subsection{Reduction theory and exponential sums}\label{sub:V.4}

Write $\mathbf e(x)=\exp(2\pi ix)$ and $(q,\mathbf k)=\gcd(q,k_1,\dots,k_{10})$ for $\mathbf k\in\Z^{10}$. Let $W_4(\R)$ be the space of real symmetric $4\times4$ matrices and $W_4(\Z)$ the
integral ones. In $\PGL_2(\R)$ we use the Siegel set of products of a bounded lower unitriangular matrix, a
diagonal matrix $\operatorname{diag}(\upsilon^{-1},\upsilon)$ with $\upsilon\gg1$, and an orthogonal matrix,
constructed in the proof below, and fix a fundamental domain for $\PGL_2(\Z)$ inside it.

\begin{lemma}\label{V.5}
Let $\upsilon_1,\upsilon_2$ be the diagonal parameters of $\gamma$ in the product of two such fundamental
domains, and fix $\nu>0$, a box $\Omega_0\subset W_4(\R)$ and an odd
squarefree $q\ll R$ with $R^{1-2\nu}=o(q)$. Let $N_q(\gamma)$ be the number of
$B\in W_4(\Z)\cap\gamma R\Omega_0$ such that $x\mathcal A+yB$ has nonzero discriminant and no rational tangent line
in either ruling (Lemma~\ref{V.3}), and $B$ has rank at most one modulo every prime of $q$. Then
\[
 \int_{\max(\upsilon_1,\upsilon_2)>R^\nu}N_q(\gamma)\,d\gamma=O_\epsilon\bigl(R^{10-2\nu+\epsilon}/q^6\bigr),
\]
also with a fixed denominator prime to $q$. The sum $S_q(\mathbf k)$ of $\mathbf e(\langle\mathbf
k,B\rangle/q)$ over the symmetric $B$ modulo $q$ of rank at most one modulo every prime of $q$ satisfies
$S_q(0)=q^4$ and $S_q(\mathbf k)=O_\epsilon(q^{7/2+\epsilon}(q,\mathbf k)^{1/2})$, also after any invertible
linear change of coordinates modulo the primes of $q$.
\end{lemma}

\begin{proof}
For $\SL_2(\Z)\backslash\SL_2(\R)$, and $\SL_4(\Z)\backslash\SL_4(\R)$ in \S\ref{sub:trunc.simul}, take the rows of
the group element as a lattice basis. Choose a shortest primitive vector, then a shortest one in the projection
orthogonal to it, and iterate, lifting and reducing each earlier component in reverse order to at most half the corresponding
Gram--Schmidt length. This gives a lower unitriangular matrix times a positive diagonal $(x_i)$ times an
orthogonal matrix, with signs chosen for the determinant. As $x_i^2\le x_{i+1}^2+x_i^2/4$, $x_i\ll x_{i+1}$, and the bounded unipotent factor moved through the diagonal to the right stays bounded. Haar
measure has density $\prod_{i<j}x_i/x_j$ against logarithmic diagonal, unipotent Lebesgue and compact Haar
measure, since conjugation by the diagonal on the lower unipotent group has determinant $\prod_{i<j}x_j/x_i$ and left and compact right invariance give the inverse.
This Siegel set suffices for upper bounds; a measurable fundamental set inside it selects one point of each orbit, for instance by minimizing a
proper norm, ties broken lexicographically.

For $\PGL_2$ normalize the absolute determinant to one, allowing reflections, with diagonal
$(\upsilon^{-1},\upsilon)$; then $\upsilon\gg1$ and the measure is $\upsilon^{-2}d^\times\upsilon$. The groups act
linearly on covariant tensors in basis order (on binary forms, substitution by the transpose divided by the squared
determinant, equivalent to the action of Lemma~\ref{V.2} up to the inverse-transpose automorphism), so a point $x$
with $\gamma^{-1}x$ bounded lies in $\gamma$ times that bounded set.

By symmetry let $\upsilon_1\ge\upsilon_2\gg1$, with $\upsilon_1>R^\nu$. In a tensor basis whose first two
coordinates span a line of a ruling, the coordinate weights are
$(1/(\upsilon_1\upsilon_2),\upsilon_2/\upsilon_1,\upsilon_1/\upsilon_2,\upsilon_1\upsilon_2)$ and the unipotents
moved to the right of the diagonal are bounded, so the entries of
$B=(b_{ij})$ are bounded by constant multiples of those of
\[
 R\begin{pmatrix}
 \upsilon_1^{-2}\upsilon_2^{-2}&\upsilon_1^{-2}&\upsilon_2^{-2}&1\\
 &\upsilon_1^{-2}\upsilon_2^2&1&\upsilon_2^2\\
 &&\upsilon_1^2\upsilon_2^{-2}&\upsilon_1^2\\
 &&&\upsilon_1^2\upsilon_2^2
 \end{pmatrix}.
\]
Let $(\hat b_{11},\hat b_{12},\hat b_{22},\hat b_{13},\hat b_{14})
=(R/(\upsilon_1\upsilon_2)^2,R/\upsilon_1^2,R\upsilon_2^2/\upsilon_1^2,R/\upsilon_2^2,R)$ be the scales of
$b_{11},b_{12},b_{22},b_{13},b_{14}$, so $\hat b_{11}\hat b_{22}=\hat b_{12}^2$. The restriction of $B$ to the first
line has determinant $b_{11}b_{22}-b_{12}^2$, nonzero as there is no rational tangent line and divisible by $q$ by
the rank condition, so $\hat b_{12}^2\gg q$. If $b_{11}=0$ then $q\mid b_{12}$ by squarefreeness, impossible since
$0<|b_{12}|\ll\hat b_{12}=o(q)$.

Stratify by $r_0=(b_{11},q)$, so $r_0\ll\hat b_{11}\ll\hat b_{12}\ll\hat b_{13}$ and $r_0$ divides
$b_{12},b_{13},b_{14}$. Write $b_{11}b_{22}=b_{12}^2+j_qq$ with $0<|j_q|\ll\hat b_{12}^2/q$; the right side is
nonzero, since $q\mid b_{12}^2$ would give $b_{12}=0$ and then $j_q=0$. For each $b_{12},j_q$ the divisor bound
gives $O_\epsilon(R^\epsilon)$ factorizations, so there are $O_\epsilon(R^\epsilon\hat b_{12}^3/(qr_0))$ triples
$(b_{11},b_{12},b_{22})$ and $O(\hat b_{13}R/r_0^2)$ choices of $b_{13},b_{14}$. The remaining five entries have
scales $\gg q$. At $p\mid q/r_0$ the first row determines the matrix modulo $p$ by a pivot, and at $p\mid r_0$
there are at most $p^3$ completions, the number of symmetric three-by-three matrices of rank at most one over
$\F_p$. The remaining scales have product $R^{10}/(\hat b_{12}^3\hat b_{13}R)$, so these entries number
$\ll r_0^3q^{-5}R^{10}/(\hat b_{12}^3\hat b_{13}R)$. Multiplying and summing over $r_0\mid q$ gives
$O_\epsilon(R^{10+\epsilon}/q^6)$, and integration against
$\upsilon_1^{-2}\upsilon_2^{-2}d^\times\upsilon_1\,d^\times\upsilon_2$ saves $R^{2\nu}$. The divisor bounds are
uniform, since $\hat b_{12}^2\gg q$ bounds both parameters, and so all integers factored, polynomially in $R$. A fixed denominator prime to $q$ is cleared first.

For the exponential sum take $q=p$ prime (Chinese remainder theorem). Sum over $v\in\F_p^4$ at
$cvv^t$, for the two representatives $c$ of the nonzero square classes, with the factor $1/2$; the zero matrix and
each nonzero point occur twice. A nonzero functional pulls back to a nonzero quadratic form in $v$ since $p$ is
odd, and a form of rank $r$ has Gauss sum of absolute value $p^{4-r/2}$ by diagonalization (squaring a
one-variable sum and differencing gives $p$). A linear change of coordinates only changes the functional.
\end{proof}

\subsection{The unfolded count}\label{sub:V.5}

For an integral quartic form $g$ with $\Delta(g)\ne0$ put
\[
 \operatorname{wt}(g)=\prod_p\#\bigl\{\gamma\in\PGL_2(\Z_p)\backslash\PGL_2(\Q_p):\gamma g\text{ is
 integral}\bigr\}^{-1}.
\]
Each factor is finite, and $1$ for almost all $p$: in the elementary divisor decomposition a nontrivial diagonal
displacement of length $l$ forcing integrality makes the first two coefficients of the form transformed by the
compact factor divisible by $p^{2l}$ and $p^l$, so $p^l\mid\Delta(g)$, as $\Delta$ vanishes when these two
coefficients do; where the valuation of $\Delta(g)$ is bounded, only finitely many such cosets occur. By class
number one and trivial rational stabilizers, $\operatorname{wt}$ sums to one over the $\PGL_2(\Z)$-orbits in one
rational orbit: each local factor is constant on a rational local orbit, by right translation of transporting
cosets; every tuple of local cosets comes from a unique global coset (the lattice argument in the proof of
Lemma~\ref{V.2}); and the integral representatives modulo $\PGL_2(\Z)$ correspond to the tuples of transporting
cosets.

Let $\psi_0\ge0$ be smooth and compactly supported on real quartic forms, invariant under the maximal compact
subgroup, with orbital integral at least one on each real orbit with normalized invariants in range. It exists
since every such form has a representative with bounded coefficients: with a real root, normalize as in
Lemma~\ref{V.2} over $\R$; without one, a real fractional linear transformation sending the endpoints of the
geodesic through the two roots in the upper half-plane to $0$ and $\infty$, followed by a scaling, puts the roots
on the imaginary axis with reciprocal imaginary parts, giving $a(x^4+y^4)+cx^2y^2$ with $12a^2+c^2$ bounded. Take
$\psi_0$ large on a fixed group neighborhood of these representatives, and put
\[
 \psi(x)=\psi_0(x)\Big/\max\Bigl(1,\int_{\PGL_2(\R)}\psi_0(\gamma x)\,d\gamma\Bigr)
\]
where $\Delta(x)\ne0$, and $\psi=0$ elsewhere. The integral is finite on orbits with $\Delta\ne0$, which are closed
with finite stabilizer, since over a compact part of a fiber of the invariants the projectivities matching three
roots stay in a compact set. Thus $\psi$ is bounded and measurable, with orbital integral one on the orbits
counted and at most one everywhere.

Let $\mathfrak F$ be a fundamental domain for $\PGL_2(\Z)$ in the Siegel set of Lemma~\ref{V.5}, with diagonal
parameter $\upsilon$, and fix a pair of local conditions as in \eqref{eq:V.2}. As rational stabilizers are trivial,
each integral orbit unfolds to its whole real orbital integral, and the number of pairs in \eqref{eq:V.2} is at
most
\begin{equation}
 \int_{\mathfrak F}\sum_g\operatorname{wt}(g)\,\psi(\gamma^{-1}g/R)\,\#\{\text{second classes of $g$ satisfying
 the second local condition}\}\,d\gamma, \label{eq:V.4}
\end{equation}
where $g$ runs over the integral representatives, without quotient, of the first classes satisfying the first
local condition; for the first classes alone the last factor is one. For $\upsilon\asymp\Upsilon\gg1$ in a dyadic
range the measure is $O(\Upsilon^{-2})$ and the coefficient of $x^{4-i}y^i$ in $g$ is $O(R\Upsilon^{2i-4})$;
bounded ranges of $\Upsilon$ are absorbed in the constants. As $a\ne0$ by irreducibility, $\Upsilon\ll R^{1/4}$.

For the tails we drop $\operatorname{wt}(g)\le1$, bound either multiplicity by $k=|\ker\pi|$
(Lemma~\ref{V.1}(i)) and replace the second classes by all $\beta\in\ker\pi$ for the field of $g$, obtaining
\begin{equation}
 \int_{\mathfrak F}\sum_{(g,\beta)}\psi(\gamma^{-1}g/R)\,d\gamma. \label{eq:trunc.kernel}
\end{equation}
Its part at fixed $\gamma$ and $a$ is the \emph{slice} at $(\gamma,a)$. In a slice $\beta=0$
contributes $O(R^4\Upsilon^4)$, by the sizes of the other four coefficients. Every other $\beta$ is independent of
$\xi$ (Lemma~\ref{V.1}), and Lemmas~\ref{V.3}--\ref{V.4} realize it by an integral $B$ of rank at most one modulo
$|a|$, with first form $\mathcal A$, $\det(x\mathcal A+yB)=(k_0g)^{\mon}(x,y)$ irreducible, and no rational tangent
line in either ruling. At fixed $a$ distinct $(g,\beta)$ give distinct rational orbits of $B$: $(k_0g)^{\mon}$
recovers $g$, \eqref{eq:V.3} recovers $f$, hence $(K,\alpha)$, and the orbit recovers $\beta$. Put
\[
 n_0=|a|,\qquad Z=R/\Upsilon^2,\qquad \hat a=n_0\Upsilon^4/R\ll1,
\]
and let $\lambda_1,\dots,\lambda_4$ be the roots of $\det(x\mathcal A+B)$ divided by $Z$. The coefficients of
$\prod_j(x-\lambda_j)$ in degrees $4-i$, $1\le i\le4$, are $O(\hat a^{i-1})$, so every coefficient of
$\prod_j(\hat az-\lambda_j)$ is $O(\hat a^3)$, and its Mahler measure, the geometric mean of its modulus on the
unit circle, gives
\begin{equation}
 \prod_j\max(\hat a,|\lambda_j|)\ll\hat a^3. \label{eq:V.5}
\end{equation}

\subsection{Simultaneous reduction}\label{sub:trunc.simul}

We bound each slice by simultaneous reduction under $\SL_4(\Z)$. Put
\[
 X_1=\max(1,\hat a^{-1/4}),\qquad Y_1=Z\hat aX_1=n_0\Upsilon^2X_1,
\]
so that $Y_1\ge n_0X_1$, $X_1\asymp R^{1/4}n_0^{-1/4}/\Upsilon$ and $Y_1\asymp R^{1/4}n_0^{3/4}\Upsilon$.

\begin{lemma}\label{lem:trunc.initial}
The terms with $\beta\ne0$ of the slice at $(\gamma,a)$, with $\upsilon\asymp\Upsilon$, number
\begin{equation}
 \ll_\epsilon R^\epsilon X_1^9Y_1^{10}/n_0^6\ll_\epsilon R^{19/4+\epsilon}\Upsilon n_0^{-3/4}. \label{eq:V.6}
\end{equation}
\end{lemma}

\begin{proof}
We choose real representatives. Over $\R$ the operator $\Theta_B$, self-adjoint for $\mathcal A$, splits the
space into real eigenlines and blocks for conjugate pairs, orthogonal for $\mathcal A$. On a real line normalize the
first form to $\pm1$; on a conjugate pair take the real and imaginary parts of a normalized complex eigenvector,
rescaled to give $\operatorname{diag}(1,-1)$, so that the operator is complex multiplication up to sign. The change
of basis has determinant $\pm1$, made $1$ by a sign choice. Scale each basis vector by $\sqrt{d_j}$, with
$d_j>0$ equal on conjugate pairs, $\prod_jd_j=1$ and
\[
 d_j\ll\min\bigl(X_1,Y_1/(Z|\lambda_j|)\bigr)=X_1\hat a/\max(\hat a,|\lambda_j|);
\]
this is possible as the product of these upper endpoints is
$X_1^4\hat a^4/\prod_j\max(\hat a,|\lambda_j|)\gg X_1^4\hat a\ge1$ by \eqref{eq:V.5} (enlarge the endpoints by a
fixed constant and shrink proportionally). The two forms then have entries $O(X_1)$ and $O(Y_1)$.

It suffices to count $\SL_4(\Z)$-orbits of integral pairs $(A,B)$, with $A$ an integral first form, as equivalent pairs with the same first form
are rationally projectively equivalent. A fixed neighborhood of the identity works in a fixed enlargement of these
boxes, so unfolding the box count over $\SL_4(\Z)\backslash\SL_4(\R)$ majorizes the number of orbits up to a
constant, the stabilizer having bounded order (diagonal signs). The determinant of the first form $A$, the rank condition, irreducibility and the absence of rational tangent
lines are invariant.

Use the Siegel set of Lemma~\ref{V.5} for $\SL_4$, with diagonal $x_1\le\dots\le x_4$ of product one, comparisons
holding up to absolute factors. Put $y_1=(x_1x_2)^{-1}$, $y_2=(x_1x_3)^{-1}$, $y_3=(x_1x_4)^{-1}$, so
$y_1\gg y_2\gg1$ and $1/y_2\ll y_3\ll y_2$. The entries of $A=(a_{ij})$ and $B=(b_{ij})$ have scales $X_1$ and $Y_1$
times those of
\[
 \Pi=\begin{pmatrix}
 (y_1y_2y_3)^{-1}&y_1^{-1}&y_2^{-1}&y_3^{-1}\\
 &y_2y_3/y_1&y_3&y_2\\
 &&y_1y_3/y_2&y_1\\
 &&&y_1y_2/y_3
 \end{pmatrix},
\]
with product of weights one; the inverse density in logarithmic coordinates is proportional to
$\prod_{i<j}x_j/x_i=y_1^4y_2^2$. The number of first matrices divided by $X_1^9y_1^4y_2^2$ is bounded by the last
column of this table:
\[
 \begin{array}{c|c|c|c}
 \text{row} & \text{zero entries} & \text{nonzero entries} & \text{ratio bound}\\ \hline
 1 & \text{none required} & 11 & 1/(y_1^4y_2^3)\\
 2 & 11 & 12 & y_3/(X_1y_1^3y_2^2)\\
 3 & 11,12 & 13,22 & y_3/(X_1^2y_1^2y_2^2)\\
 4 & 11,12,22 & 13 & 1/(X_1^3y_1y_2^3)\\
 5 & 11,12,13 & 22 & y_2y_3/(X_1^4y_1^3)\\
 6 & 11,12,13,22 & \text{none required} & 1/(X_1^5y_1y_2)
 \end{array}
\]
In rows 1--4 all remaining lengths are $\gg1$, and one of the cofactors in positions $24,34,44$ is nonzero, since
otherwise the last row of $A^{-1}$ forces the first row of $A$ to be supported in position $4$. Split according to
such a choice and omit that variable, of length $\gg X_1y_2$; the determinant equation has at most two roots, its
derivative being nonzero at the counted point, and multiplying the remaining lengths gives the first four ratio
bounds. In rows 5--6, $a_{14}=\pm1$ and $a_{22}a_{33}-a_{23}^2=-1$; in row 5 choose $a_{22},a_{23}$ and determine
$a_{33}$, in row 6 $a_{23}=\pm1$, and count the free entries by their lengths.

In rows 1--4, $y_2\ll X_1$ because one of $11,12,13$ is nonzero; with
$y_1\gg y_2$ and $1/y_2\ll y_3\ll y_2$ this bounds the remaining lengths from below, except possibly $22$, which in
rows 1--2 uses $y_1\ll X_1$, is nonzero in row 3 and is omitted in row 4. In rows 5--6, $y_3\ll X_1$ comes from $14$
and $1/y_3\ll X_1$ from $22$ or $23$, and then the length of $33$ is $\gg1$. The last two ratio bounds are the
products of the lengths of $22,23,24,34,44$ and of $33,24,34,44$. In row 6, $y_2\le O(y_1)$ and the determinant
bound control the remaining parameters.

For the second matrix, fix the first row of $B$ modulo $n_0$ and put $n_1=\gcd(n_0,b_{11},b_{12},b_{13},b_{14})$,
$n_2=\gcd(n_0,b_{11})$. The completions of rank at most one modulo $n_0$ number
\[
 \ll_\epsilon n_0^\epsilon\min\bigl(n_2n_1^2,\ n_0^{1/2}n_1^3,\ n_0n_1^2\bigr).
\]
Indeed, for $p^l\parallel n_0$ stratify by the content $p^j$ of the matrix modulo $p^l$, the zero matrix
contributing one. After division by $p^j$ the matrix is $c\,zz^t$ modulo $p^{l'}$, $l'=l-j$, with $c$ a unit.
Normalize a unit coordinate of $z$ to one and put $r=\min(l',v_p(z_1))$, so $v_p(n_1)=j+r$ and
$v_p(n_2)=j+\min(2r,l')$. If the unit coordinate is the first, the row determines everything. Otherwise the row
fixes $cz_1$ and the other two free coordinates modulo $p^{l'-r}$, and $cb'_{11}=(cz_1)^2$ for the divided entry
leaves at most $p^{\min(2r,l')}$ choices for $c$. As $\min(2r,l')-r\le l'/2$ and the numbers of strata and pivot
choices are divisor-bounded, the bound follows.

The scales of positions $14,23,24,33,34,44$ are $\gg n_0$, so once the first row and a
completion modulo $n_0$ are fixed, position $22$ is the only entry whose count can exceed its volume divided by the
modulus. Put $\mu_0=\max(1,n_0y_1/(Y_1y_2y_3))$. The count divided by $R^\epsilon Y_1^{10}/n_0^6$ is $\ll\mu_0$
times the factor
\[
 \begin{array}{c|c}
 b_{11}\ne0 & 1\\
 b_{11}=0,\ b_{12}\ne0 & \sqrt{n_0}\,y_1y_2y_3/Y_1\\
 b_{11}=b_{12}=0 & n_0y_1^2y_2y_3/Y_1^2 .
 \end{array}
\]
Fix $n_1,n_2$ at divisor cost; a nonzero first entry saves $n_2$ in its length, the other nonzero entries of the row
save $n_1$, and positions of length $\gg n_0$ save $n_1$ even when zero is allowed. In the first case all lengths in
the row are $\gg n_2$ by the ordering; in the second the last three are $\gg n_1$; in the third, $13$ and $14$ have
length $\gg n_1$. This holds in rows 1--4. In rows 5--6, if the first three entries of the first rows of $A$ and $B$
all vanished, expansion would give the pencil determinant a rational linear factor, so $b_{13}\ne0$ in the third
case. Then apply the three completion bounds, omitting the lengths of the forced zeros.

Combining the counts: in rows 1--3 and 5, $y_1\ll X_1y_2y_3$, hence $\mu_0\ll1$ (in rows 1--2 from
$y_1\ll X_1$). In rows 1--3 each ratio is $\ll y_3/(y_1^2y_2^2)$, since $y_2y_3\gg1$, and its products with the last
two factors are $\ll\sqrt{n_0}\,y_3^2/(Y_1y_1y_2)$ and $\ll n_0y_3^2/(Y_1^2y_2)$, bounded as $y_2\ll X_1\ll Y_1/n_0$.
In row 5, $y_2\ll Y_1$, and the two products are $\sqrt{n_0}\,y_2^2y_3^2/(X_1^4y_1^2Y_1)$ and
$n_0y_2^2y_3^2/(X_1^4y_1Y_1^2)$, bounded as $y_3\ll X_1$ and $y_2\ll y_1$. The bounds $y_2\ll Y_1$ and
$y_1\ll X_1y_2y_3$ in row 5 come from the first rows and irreducibility: if $b_{11},b_{12},b_{13}$ all vanish,
expansion gives the pencil determinant a squared rational linear factor.

In rows 4 and 6 the span of the first two coordinate vectors is totally isotropic for $A$, and the absence of
rational tangent lines applies to it, so by the rank condition the upper left two-by-two minor of $B$ is a nonzero
multiple of $n_0$; by the weights $\Pi$ it is $O(Y_1^2/y_1^2)$. Thus $y_1\ll Y_1/\sqrt{n_0}$ and the third case
cannot occur. Both ratios are $\ll1/(X_1^3y_1y_2)$; multiplication by $\mu_0$ alone is harmless as $y_2y_3\gg1$, and
with the second factor we get $\ll\sqrt{n_0}\,y_3/(X_1^3Y_1)+n_0^{3/2}y_1/(X_1^3Y_1^2y_2)$, bounded as $y_3\ll X_1$.
Integral changes do not interchange the two rational rulings, since transformations between two
representatives with the same standard first form are isometries of determinant one.
The same inequalities bound all diagonal parameters polynomially on nonempty boxes, which justifies the
logarithmic integrations, and after cancellation of $y_1^4y_2^2$ they cost only logarithms.
\end{proof}

We sum \eqref{eq:V.6} over the slices, using $\psi$ only through the coefficient sizes of its translates. Put
$\epsilon_0=1/10000$. Since $n_0\Upsilon^4\ll R$, \eqref{eq:V.6} dominates the term $O(R^4\Upsilon^4)$ of
$\beta=0$. As $X_1^9Y_1^{10}/n_0^6\asymp(R/(n_0\Upsilon^4))^{19/4}n_0^4\Upsilon^{20}$, after the factor
$\Upsilon^{-2}$ and summation over $n_0\ll R/\Upsilon^4$ a dyadic range of $\Upsilon$ contributes
$O_\epsilon(R^{5+\epsilon}\Upsilon^{-2})$, and $O_\epsilon(R^{5-\epsilon_0/4+\epsilon}\Upsilon^{-1})$ for
$n_0<R^{1-\epsilon_0}$. With $\operatorname{sqful}(a)=\prod_{p^l\parallel a,\,l\ge2}p^l$, we have
$\sum_{j\le L}\operatorname{sqful}(j)^{1/4}\ll L$, by summing over the exact squareful part with weight its
$(-3/4)$-th power, whose Euler product converges; partial summation saves $R^{\epsilon_0/4}$ in the dyadic bound
for $\operatorname{sqful}(a)>R^{\epsilon_0}$. Hence the part of \eqref{eq:trunc.kernel} with
$\upsilon>R^{\epsilon_0}$ is $O_\epsilon(R^{5-2\epsilon_0+\epsilon})$, the parts with $n_0<R^{1-\epsilon_0}$ and
with $\operatorname{sqful}(a)>R^{\epsilon_0}$ are $O_\epsilon(R^{5-\epsilon_0/4+\epsilon})$, and the whole is
$O_\epsilon(R^{5+\epsilon})$; in particular these three parts contribute $o(R^5)$.

\subsection{The range of large leading coefficient}\label{sub:trunc.near}

On the remaining slices, with $\upsilon\le R^{\epsilon_0}$, $n_0\ge R^{1-\epsilon_0}$ and
$\operatorname{sqful}(a)\le R^{\epsilon_0}$, we fix the first form and use Poisson summation. There $n_0\ll Z\le R$
and $\hat a\ge R^{-\epsilon_0}$. Let $d_0$ be $\operatorname{sqful}(a)$, times $2$ if $2\parallel a$, and
$q=n_0/d_0$; then $q$ is odd and squarefree, $q\gg R^{1-2\epsilon_0}$ and $d_0\le2R^{\epsilon_0}$.

The integral points of $G_2$ preserve the rank conditions and give the integral model at $2$, acting on
$\operatorname{Mat}_2$ (with the determinant as quadratic form) by left and right changes of basis divided by the
similitude factor, a unit. We unfold over the product of two fundamental domains of Lemma~\ref{V.5},
restricted to $B$ with $x\mathcal A+yB$ of nonzero discriminant and without rational tangent lines; rational
stabilizers are trivial on the orbits counted. The following test function has orbital integral bounded below by
an absolute positive constant on every real orbit counted.

In the block description of the proof of Lemma~\ref{lem:trunc.initial}, the singular values of the second matrix
divided by $Z$ are the $|\lambda_j|$ up to bounded factors, since one of finitely many transformations, with a
reflection if needed, takes the orthonormal model of the first form to $\mathcal A$. On a fixed group neighborhood
of such a representative the singular values $s_1\ge\dots\ge s_4$ of the normalized second matrix satisfy
$\prod_j\max(\hat a,s_j)\le C\hat a^3$ by \eqref{eq:V.5}. This region is bounded independently of $\hat a$, with
volume $O(\hat a^6)$: for $\hat a\le1$ put each $\max(\hat a,s_j)$ in a dyadic interval of scale $\hat aL_j$, with
$L_j\ge1$ and $\prod_jL_j\ll1/\hat a$; as real symmetric diagonalization has Jacobian proportional to the absolute
Vandermonde determinant of the signed eigenvalues (differentiate the conjugation map), each box contributes $O(\hat a^{10}L_1^4L_2^3L_3^2L_4)$; sum
over $L_1$ and then use the convergent dyadic sums with weights $L_2^{-1}L_3^{-2}L_4^{-3}$. For $\hat a\ge1$ use
boundedness. Smooth the indicator function of an enlarged region with a probability bump of radius $R^{-2\epsilon_0}$; a
fixed enlargement suffices, as singular values move by at most the operator norm of the perturbation. The majorant has the same volume bound and derivatives of order $j$ of size $O_j(R^{2j\epsilon_0})$ in
normalized coordinates.

\begin{lemma}\label{lem:trunc.near}
Each of these slices of \eqref{eq:trunc.kernel}, with $\upsilon\asymp\Upsilon$ and the term $\beta=0$ included, is
\begin{equation}
 O(R^4\Upsilon^4)+O(R^{4-1/100}). \label{eq:V.7}
\end{equation}
\end{lemma}

\begin{proof}
By injectivity at fixed $a$ the slice is $\ll$ this unfolded count. The
symmetric matrices of rank at most one modulo $p^l$ number exactly $p^{4l}$: in the primitive case there are
$p^{4l}-p^{4l-4}$ primitive columns, and the unit multiplier is cancelled by the free scaling of the column by units
(use a unit pivot); the imprimitive case is the same set, after division by $p$, modulo $p^{l-1}$. The density is
therefore $n_0^{-6}$, and the zero frequency contributes $\ll Z^{10}\hat a^6/n_0^6=R^4\Upsilon^4$.

Where $\max(\upsilon_1,\upsilon_2)>R^{1/100}$, drop the condition at $d_0$ and apply
Lemma~\ref{V.5} with $\nu=1/100$ and box size $R$; the range $R^{1-2\epsilon_0}\ll q\ll R$ suffices because the
entry of length $R/\upsilon_1^2$ is $o(q)$. The error is $O_\epsilon(R^{4+12\epsilon_0-2/100+\epsilon})$.

On the remaining domain apply Poisson summation to the ten entries modulo $n_0$. Fourier series on $n_0\Z^{10}$ give
the prefactor $(Z/n_0)^{10}\ll R^{10\epsilon_0}$, both factors of the group having determinant one on the
representation. By Lemma~\ref{V.5} the complete sum at a nonzero frequency $\mathbf k$ is $\ll_\epsilon
d_0^{10}q^{7/2+\epsilon}(q,\mathbf k)^{1/2}$, the rank count at $d_0$ being used only at zero and the trivial bound
$d_0^{10}$ elsewhere. The largest inverse weight is $O(R^{4/100})$. As $1\ll Z/n_0\le R^{\epsilon_0}$ and smoothing
costs $R^{2\epsilon_0}$ per derivative, for $|\mathbf k|>R^{0.041}$ the decay factor is
$O(R^{0.04+2\epsilon_0}/|\mathbf k|)$ to an arbitrary power, and integration by parts makes these
frequencies contribute $O_A(R^{-A})$ for every $A$. For the other nonzero frequencies $(q,\mathbf k)\le|\mathbf
k|$, and the total is $\ll_\epsilon R^{7/2+20\epsilon_0+10.5(0.041)+\epsilon}\ll R^{3.99}$. With the term
$\beta=0$ this proves \eqref{eq:V.7}.
\end{proof}

\subsection{The tails of the unfolded count}\label{sub:trunc.tails}

\begin{lemma}\label{V.6}
Fix a pair of local conditions as in \eqref{eq:V.2}, and take \eqref{eq:V.4} for the pairs of \eqref{eq:V.2} or
for the first classes alone. For every $\epsilon>0$ there are $\Upsilon_0$ and $\epsilon_1,\epsilon_2>0$ such that,
for $X$ large, the part of \eqref{eq:V.4} with $\upsilon>\Upsilon_0$, or $|a|<\epsilon_1R$, or
$\operatorname{sqful}(a)>\Upsilon_0$, or $|\Delta(g)|<\epsilon_2R^6$ is at most $\epsilon R^5$. The same holds for
any fixed bounded compactly supported test function with uniformly bounded orbital integrals in place of
$\psi$.
\end{lemma}

\begin{proof}
We bound the parts of \eqref{eq:trunc.kernel}. The errors in \eqref{eq:V.7} are uniform, so summing
$O(R)$ slices against bounded total measure preserves a power saving. The principal term of \eqref{eq:V.7}
contributes $\Upsilon^{-2}R^4\Upsilon^4(R/\Upsilon^4)=R^5/\Upsilon^2$ per dyadic range, and the squareful sum gives
the factor $\Upsilon_0^{-1/4}$. With the end of \S\ref{sub:trunc.simul}, the tails are $O(R^5/\Upsilon_0^2)$ for
$\upsilon>\Upsilon_0$, $O(R^5/\Upsilon_0^{1/4})$ for $\operatorname{sqful}(a)>\Upsilon_0$, and
$O_{\Upsilon_0}(\epsilon_1R^5)$ for $n_0<\epsilon_1R$ with $\upsilon\le\Upsilon_0$, all up to $o(R^5)$.

On the remaining compact ranges $|\Delta(g)|<\epsilon_2R^6$ implies
$|\operatorname{disc}(\det(x\mathcal A+B/Z))|\ll_{\Upsilon_0,\epsilon_1,k_0}\epsilon_2$, since the discriminant of
$(k_0g)^{\mon}$ is $k_0^{12}a^6\Delta(g)$. Insert this invariant cutoff in the test function before smoothing, with
twice the implied width, for fixed $\epsilon_2>0$ and $R$ large. The new volume is $o_{\epsilon_2\to0}(1)$, the zero
set of a nonzero polynomial on a bounded box being null, and the derivative and cusp bounds persist. Here
$n_0\asymp R$, so the zero frequency summed over the slices contributes $o_{\epsilon_2\to0}(1)R^5$. For $\beta=0$
use Riemann sums on the bounded five-dimensional box of quartic forms. Choose $\Upsilon_0$, then $\epsilon_1$, then $\epsilon_2$; the valuation bounds at the exceptional primes stay
fixed.
\end{proof}

\subsection{Strips near the discriminant locus}\label{sub:trunc.strip}

\begin{proposition}\label{V.strip}
Let $\W$ be a region and $\sigma\in\{+,-\}$, and for $\tau>0$ put $\W^\sigma_\tau=\W^\sigma\cap\{27|\Delta|<\tau\}$.
Then
\[
 \lim_{\tau\to0}\ \limsup_{X\to\infty}\ X^{-5/6}\sum_{(K,\alpha)\in F_{\W^\sigma_\tau}(X)}\#\Cl_2(K)^2=0.
\]
\end{proposition}

\begin{proof}
$\W^\sigma_\tau$ is a region, its boundary lying in $\partial\W\cup\{\Delta=0\}\cup\{27|\Delta|=\tau\}$,
and $\area(\W^\sigma_\tau)\to0$ as $\tau\to0$. Write $h=\#\Cl_2(K)$. By Lemma~\ref{II.3} and the first moment over
generic fields in its proof, both from \cite{BHS} through Lemma~\ref{I.1}(a), the number of elements of
$F_{\W^\sigma_\tau}(X)$ and the sum of $h$ over the generic ones are $O_n(\area(\W^\sigma_\tau)X^{5/6})+o(X^{5/6})$.
The $O_\epsilon(X^{1/2+\epsilon})$ nongeneric ones \cite[Lemma~4.3]{BHS}, each with $h\ll_\epsilon X^\epsilon$
\cite{AAC} (\S\ref{sub:III.1}), contribute $o(X^{5/6})$.

For generic $(K,\alpha)$, so that $K$ has Galois group $S_3$, put $k=|\ker\pi|$ ($\pi$ as in
Lemma~\ref{II.1}). Since $\mathcal V=\pi^{-1}(\mathcal U)$, $k\le h\le2^{|T|}k\le2^{\omega(n)}k$. Sorting the pairs
$(\xi,\beta)\in(\ker\pi)^2$ according as $\xi=0$, or $\xi\ne0$ and $\beta\in\{0,\xi\}$, or neither, gives
\[
 k^2=k+2(k-1)+Q(k),\qquad Q(k)=(k-1)(k-2)=\#\{(\xi,\beta)\in(\ker\pi)^2:\ \xi\ne0,\ \beta\notin\{0,\xi\}\},
\]
so $h^2\le4^{\omega(n)}(3h+Q(k))$, and it remains to prove the proposition with $\#\Cl_2(K)^2$ replaced by $Q(k)$ on generic elements.

Fix $b$ and $u$ (finitely many values, Section~\ref{sec:count}) and take $\delta=1$, so that
$(I',J')=(3^4I/u^4,3^6J/u^6)$, $X'=4\cdot3^9n^2u^{-12}X$ and $R=X'^{1/6}$. The subfamily has Galois group $S_3$,
fixed $b$, $\delta$, $u$, and local coefficient sets at the finitely many exceptional primes that are compact and
avoid $\Delta=0$ (proof of Lemma~\ref{II.2}). A class $\xi\in\ker\pi\smallsetminus\{0\}$ localizes in
$\mathcal K_v\subset\mathcal K_v^\perp$ at every place, so it is unramified ($\mathcal K_p\subset U_p$) and has
vanishing theta obstruction ($q_p$ vanishes on $\mathcal K_p$, and $\mathcal K_\infty=0$). For the pairs counted by
$Q(k)$, $\beta\in\ker\pi$, and $\beta$ and $\beta+\xi$ are nonzero, and the local cup products $\xi\smile\beta$ vanish because
$\mathcal K_v\perp\mathcal K_v^\perp$, so the ambient torsor is split at every place, as for the split pairs of
Lemma~\ref{V.4}. Lemmas~\ref{V.2}--\ref{V.4} and the bounds for \eqref{eq:trunc.kernel} use only these properties.

So Lemma~\ref{V.2} attaches to each $\xi\in\ker\pi\smallsetminus\{0\}$ an integral quartic form $g$ with
invariants \eqref{eq:V.3}, irreducible with trivial rational projective stabilizer, distinct classes giving
distinct orbits. The sum of $Q(k)$ over the subfamily is at most \eqref{eq:V.4} with first classes in
$\ker\pi\smallsetminus\{0\}$, multiplicity $\#(\ker\pi\smallsetminus\{0,\xi\})\le k$ and second classes
$\beta\in\ker\pi\smallsetminus\{0,\xi\}$, hence at most \eqref{eq:trunc.kernel} without its term $\beta=0$. By
\eqref{eq:V.3}, with $I=I(f)$ and $J=J(f)$,
\[
 \Delta(g)=\frac{4I(g)^3-J(g)^2}{27}=3^{12}\vartheta^6u^{-12}\Delta(I,J),
\]
while $R^6=4\cdot3^9n^2u^{-12}X$. Hence $\nu_X(f)\in\W^\sigma_\tau$, that is $27|\Delta(I,J)|<\tau X$, implies
$|\Delta(g)|<3^9\vartheta^6u^{-12}\tau X=\epsilon_2R^6$ with $\epsilon_2=\vartheta^6\tau/(4n^2)$.

By the proof of Lemma~\ref{V.6}, for $\Upsilon_0$ and $\epsilon_1>0$ the first classes with $\upsilon>\Upsilon_0$,
with $\operatorname{sqful}(a)>\Upsilon_0$, or with $|a|<\epsilon_1R$ and $\upsilon\le\Upsilon_0$ contribute
$O(R^5/\Upsilon_0^{1/4})+O_{\Upsilon_0}(\epsilon_1R^5)+o(R^5)$, and on the remaining compact ranges
$|\Delta(g)|<\epsilon_2R^6$ gives $o_{\epsilon_2\to0}(1)R^5+o(R^5)$ for fixed $\Upsilon_0,\epsilon_1$. Choosing $\Upsilon_0$, then $\epsilon_1$, then
$\tau$ makes the total at most any given multiple of $R^5\asymp X^{5/6}$ for large $X$ on each of the finitely
many subfamilies.
\end{proof}

\section{Thin strips and the main term of the count of pairs}\label{sec:mainterm}

In this section we bound the second moment of $\#\Cl_2(K)$ on thin strips along $\Delta=0$, for use in
Section~\ref{sec:IX}, and complete the proofs of Theorem~\ref{V.upper} and Proposition~\ref{V.kernel} by an adelic count
of the main term of Section~\ref{sec:trunc}.

\subsection{The second moment on thin strips}\label{sub:thin}

For a set $\mathcal X$ in a Euclidean space and $r>0$ let $\mathcal X^{(r)}$ be the set of points at distance at most
$r$ from $\mathcal X$.

\begin{proposition}\label{V.thin}
Let $\W$ be a region whose closure does not contain $(0,0)$, and for $0<\tau\le1$ put
$\W_\tau\coloneqq\W\cap\{(I,J):27|\Delta(I,J)|<\tau\}$. Then for $0<\tau\le1$ and $Y\ge1$,
\[
 \sum_{f\in F_{\W_\tau}(Y)}h(f)^2\ \ll\ \tau\,Y^{5/6}+\tau^{-11}\,Y^{5/6-1/480000},
\]
where the implied constant depends only on $n$ and $\W$.
\end{proposition}

\begin{proof}
For every compact set $\mathfrak K\subset\R^2\smallsetminus\{(0,0)\}$,
\begin{equation}
 \area\bigl(\mathfrak K\cap\{27|\Delta|\le t\}\bigr)\ll_{\mathfrak K}t\qquad(t>0). \label{eq:Vt.1}
\end{equation}
Indeed, choose $i_1,j_1>0$ such that no point of $\mathfrak K$ has both $|I|<i_1$ and $|J|<j_1$. As
$27\Delta=4I^3-J^2$, at fixed $J$ the points of $\mathfrak K$ with $|I|\ge i_1$ and $27|\Delta|\le t$ have $4I^3$ in an
interval of length $2t$, on which its derivative is at least $12i_1^2$, so $I$ lies in a set of measure at most
$t/(6i_1^2)$; at fixed $I$ the points with $|J|\ge j_1$ have $J^2$ in an interval of length $2t$, so $J$ lies in a set
of measure at most $2t/j_1$. Integrate over the other coordinate.

Choose $i_0,j_0$ for $\overline\W$ as $i_1,j_1$ for $\mathfrak K$. Then
$\#F_{\W_\tau}(Y)=O(\tau Y^{5/6}+Y^{1/2})$: $b$ takes $3n$ values, and at fixed $b$ the map $(c,d)\mapsto(I,J)$ is
injective; the forms with $|I|\ge i_0Y^{1/3}$ satisfy $|4I^3-J^2|<\tau Y$, so at fixed $J$ the integer $I$ lies in an
interval of length at most $\tau Y^{1/3}/(6i_0^2)$, while $J$ takes $O(Y^{1/2})$ values; and for the forms with
$|J|\ge j_0Y^{1/2}$ the integer $J$ lies, at fixed $I$, in two intervals of total length at most $2\tau Y^{1/2}/j_0$,
while $I$ takes $O(Y^{1/3})$ values. As $|\Delta(f)|\ll Y$ on $F_\W(Y)$, the nongeneric forms
contribute $O_\epsilon(Y^{1/2+\epsilon})$, as in the proof of Proposition~\ref{V.strip}. For generic $f$, with
$k=|\ker\pi|$, $h\le2^{\omega(n)}k$ and $h^2\le4^{\omega(n)}(3h+Q(k))\le4^{\omega(n)}(3\cdot2^{\omega(n)}k+Q(k))$,
and the sum of $k$ is the number of forms plus the sum of $k-1$. It suffices to show, for the generic forms of
$F_{\W_\tau}(Y)$ in each subfamily of the proof of Proposition~\ref{V.strip},
\begin{align}
 \sum\bigl(k(f)-1\bigr)&\ll\tau Y^{5/6}+Y^{3/4}, \label{eq:Vt.2}\\
 \sum Q\bigl(k(f)\bigr)&\ll\tau Y^{5/6}+\tau^{-11}Y^{5/6-1/480000}. \label{eq:Vt.3}
\end{align}

Fix a subfamily, with the integers $\vartheta$ and $k_0$ of Lemmas~\ref{V.2} and~\ref{V.4}, and let $R$ be as in the
proof of Proposition~\ref{V.strip} with $Y$ in place of $X$, so that $R^6=4\cdot3^9n^2u^{-12}Y$. For $f$ in the
subfamily and $\xi\in\ker\pi\smallsetminus\{0\}$ let $g$ be an integral representative of the orbit attached to $\xi$ by
Lemma~\ref{V.2}. By \eqref{eq:V.3} the invariants of $g/R$ are the image of $\nu_Y(f)$ under
$(I,J)\mapsto(3\vartheta^2(4n^2)^{-1/3}I,\,3^{3/2}\vartheta^3(2n)^{-1}J)$, which multiplies $\Delta$ by
$c_\vartheta\coloneqq3^3\vartheta^6/(4n^2)$, the cube of the first factor and the square of the second. Choose
$r_1\in(0,1]$ such that this image of $\overline\W$ lies in $\mathfrak K\coloneqq\{r_1\le|I|+|J|\le r_1^{-1}\}$, let
$\mathfrak K'\coloneqq\{r_1/2\le|I|+|J|\le 2/r_1\}$, and put
$\mathfrak K_t\coloneqq\mathfrak K\cap\{27|\Delta|\le t\}$ and $\mathfrak K'_t\coloneqq\mathfrak K'\cap\{27|\Delta|\le t\}$. The
invariants of $g/R$ lie in $\mathfrak K_{c_\vartheta\tau}$.

Let
$g_{I,J}\coloneqq y(x^3-\tfrac I3xy^2-\tfrac J{27}y^3)$, of invariants $(I,J)$. Since
$\xi\in\ker\pi$ and $\mathcal K_\infty=0$, the class $\xi_\infty$ vanishes, so by Lemma~\ref{V.2} the real orbit of $g$
is that of $\vartheta g_0=\vartheta y(x^3-\tfrac{I'}3xy^2-\tfrac{J'}{27}y^3)$. The substitution
$(x,y)\mapsto((R/\vartheta)^{1/2}x,(\vartheta/R)^{1/2}y)$ followed by division by $R$ carries this form to $g_{I,J}$
with $(I,J)$ the invariants of $g/R$, so $g/R$ lies in the $\PGL_2(\R)$-orbit of $g_{I,J}$. Put
$\iota_1(\gamma,(I,J))\coloneqq\gamma\cdot g_{I,J}$ for $\gamma\in\PGL_2(\R)$. At $\gamma=1$ the derivatives of $\iota_1$,
for the substitution action, along the basis $x\partial_y$, $y\partial_x$, $x\partial_x-y\partial_y$ of
$\mathfrak{sl}_2$ and along $I$ and $J$ are the rows of
\[
 \begin{pmatrix}
 1&0&-I&-4J/27&0\\ 0&0&3&0&-I/3\\ 0&2&0&2I/3&4J/27\\ 0&0&0&-1/3&0\\ 0&0&0&0&-1/27
 \end{pmatrix},
\]
whose determinant is $-2/27$; the left action changes only signs. As $\PGL_2(\R)$ acts with
determinant $\pm1$, the Jacobian of $\iota_1$ with respect to Haar measure and $dI\,dJ$ is constant, and $\iota_1$ is
a local diffeomorphism everywhere, including where $\Delta=0$.

Let $\mathcal G$ be the image in $\PGL_2(\R)$ of $\{\gamma\in\SL_2(\R):\|\gamma-1\|\le r_2\}$ for a small $r_2>0$, and
put $\mathcal S_t\coloneqq\iota_1(\mathcal G\times\mathfrak K_t)$, a semialgebraic family of compact semialgebraic sets. By the
inverse function theorem, with radius made uniform on compact sets by the contraction argument, a point
within a small distance $r$ of $\mathcal S_t$ is $\iota_1(\gamma_1,(I_1,J_1))$ with $(\gamma_1,(I_1,J_1))$ within
$O(r)$ of $\mathcal G\times\mathfrak K_t$. With a fixed compact neighborhood $\mathcal G'$ of $\mathcal G$ this gives
$\mathcal S_t^{(r)}\subset\iota_1(\mathcal G'\times\mathfrak K'_{t+Cr})$ for $r$ small and a constant $C$, so by the
Jacobian and \eqref{eq:Vt.1}
\begin{equation}
 \vol(\mathcal S_t)\ll t,\qquad \vol\bigl(\mathcal S_t^{(r)}\bigr)\ll t+r
 \qquad(t>0,\ 0<r\le1), \label{eq:Vt.4}
\end{equation}
the second being trivial for $r\gg1$. If $g/R=\gamma_0\cdot g_{I,J}$ with
$(I,J)\in\mathfrak K_{c_\vartheta\tau}$, then $\gamma^{-1}g/R\in\mathcal S_{c_\vartheta\tau}$ for all
$\gamma\in\gamma_0\mathcal G^{-1}$, so the orbital integral of $\mathbf 1_{\mathcal S_{c_\vartheta\tau}}$ at $g/R$ is
at least $\vol(\mathcal G)$.

Let $\mathfrak F$ be the fundamental domain of \eqref{eq:V.4}, with diagonal parameter
$\upsilon$ and measure $\upsilon^{-2}d^\times\upsilon$ in the diagonal coordinate. Distinct pairs $(f,\xi)$ give
distinct integral orbits with trivial stabilizer (Lemma~\ref{V.2}; the invariants determine $f$), and
integral representatives have $a\ne0$ by irreducibility. Unfolding gives
\[
 \sum\bigl(k(f)-1\bigr)\le\vol(\mathcal G)^{-1}\int_{\mathfrak F}\#\bigl\{g\in\Z^5:\ a\ne0,\
 \gamma^{-1}g/R\in\mathcal S_{c_\vartheta\tau}\bigr\}\,d\gamma .
\]
For $\gamma$ with parameter $\upsilon$ the set $\gamma R\,\mathcal S_{c_\vartheta\tau}$ lies in a box with sides of
order $R/\upsilon^4$, $R/\upsilon^2$, $R$, $R\upsilon^2$, $R\upsilon^4$, so for $\upsilon\ge C_0R^{1/4}$ it contains
no point with $a\ne0$. These sets form a semialgebraic family in $(\gamma,R,\tau)$, and by Hardt's triviality
theorem \cite{Hardt}, applied to their intersections with lines parallel to the coordinate axes and to the same family
for their coordinate projections, these intersections consist of a bounded number of intervals, uniformly in $(\gamma,R,\tau)$. For $\upsilon<C_0R^{1/4}$ Davenport's lemma \cite{Dav} gives the count
$R^5\vol(\mathcal S_{c_\vartheta\tau})+O(R^4\upsilon^4)$, the error being the largest projection of the box. By
\eqref{eq:Vt.4} the integral is $O(\tau R^5+R^4\int_{\upsilon_0}^{C_0R^{1/4}}\upsilon^2\,d^\times\upsilon)=O(\tau
R^5+R^{9/2})$, where $\upsilon_0$ is the lower bound for $\upsilon$ on $\mathfrak F$; as $R^6\asymp Y$, this is
\eqref{eq:Vt.2}.

For \eqref{eq:Vt.3}, as in the proof of Proposition~\ref{V.strip} the sum of $Q(k(f))$ over the subfamily is at most
\begin{equation}
 \vol(\mathcal G)^{-1}\int_{\mathfrak F}\sum_g\mathbf 1_{\mathcal S_{c_\vartheta\tau}}(\gamma^{-1}g/R)\,
 \#\bigl(\ker\pi\smallsetminus\{0,\xi\}\bigr)\,d\gamma, \label{eq:Vt.5}
\end{equation}
where $g$ runs over all integral forms in the orbits attached to the pairs $(f,\xi)$. This is \eqref{eq:trunc.kernel}
with $\psi$ replaced by $\mathbf 1_{\mathcal S_{c_\vartheta\tau}}$, supported in a fixed bounded set, so by
Lemma~\ref{lem:trunc.initial} and the summation after it \eqref{eq:Vt.5} is $O_\epsilon(R^{5+\epsilon})$, its part with $\upsilon>R^{\epsilon_0}$ is
$O_\epsilon(R^{5-2\epsilon_0+\epsilon})$, and its parts with $n_0=|a|<R^{1-\epsilon_0}$ and with
$\operatorname{sqful}(a)>R^{\epsilon_0}$ are $O_\epsilon(R^{5-\epsilon_0/4+\epsilon})$, where $\epsilon_0=1/10000$.
With $\epsilon=\epsilon_0/8$ these three parts are $O(R^{5-\epsilon_0/8})$. If $\tau<R^{-1/2}$, then
$R^{5+\epsilon}\le\tau^{-11}R^{5-\epsilon_0/8}$ and \eqref{eq:Vt.3} holds; so let $\tau\ge R^{-1/2}$.

There remain the slices at $\gamma\in\mathfrak F$ with $\upsilon\le R^{\epsilon_0}$ and at $a$ with
$n_0\ge R^{1-\epsilon_0}$ and $\operatorname{sqful}(a)\le R^{\epsilon_0}$. Fix such $\gamma$ and $a$, and let
$Z=R/\upsilon^2$, $\hat a=n_0\upsilon^4/R$, $d_0$ and $q$ be as in \S\ref{sub:trunc.near}, with the bounds there;
in particular $R^{-\epsilon_0}\le\hat a\ll1$. Moving the bounded unipotent factor through the diagonal, as in the proof of Lemma~\ref{V.5}, write
$\gamma=\operatorname{diag}(\upsilon^{-1},\upsilon)\,\gamma'$ with
$\gamma'$ in a fixed compact set. For $g=(a,b,c,d,e)$ in the slice put
$x(g)\coloneqq(a\upsilon^4/R,\,b\upsilon^2/R,\,c/R,\,d/(R\upsilon^2),\,e/(R\upsilon^4))$, so that $x(g)\in\gamma'\mathcal S_{c_\vartheta\tau}$ and $|x_0|=\hat a$. As in
\S\ref{sub:V.5}, each pair $(g,\beta)$ gives an integral symmetric $B$ with first form $\mathcal A$, of rank at most one
modulo $n_0$, with $\det(x\mathcal A+B)=x^4+k_0bx^3+k_0^2acx^2+k_0^3a^2dx+k_0^4a^3e$ of nonzero discriminant and no
rational tangent line on either ruling, distinct pairs giving distinct integral orbits with trivial stabilizers. The
monic polynomial $\det(x\mathcal A+B/Z)$ has the coefficients
\begin{equation}
 \bigl(k_0x_1,\ k_0^2x_0x_2,\ k_0^3x_0^2x_3,\ k_0^4x_0^3x_4\bigr),\qquad x(g)=(x_0,\dots,x_4). \label{eq:Vt.6}
\end{equation}
Identify $\mu(x)=x^4+\mu_1x^3+\dots+\mu_4$ with $(\mu_1,\dots,\mu_4)\in\R^4$, and let
$\mathfrak E_{\gamma,a}\subset\R^4$ be the set of vectors \eqref{eq:Vt.6} with $x\in\gamma'\mathcal S_{c_\vartheta\tau}$
and $x_0=a\upsilon^4/R$.

For a monic quartic $\mu$ let $\mathfrak L_\mu=\R[x]/(\mu)$, let
$\theta$ be the class of $x$, and let $\lambda$ extract the coefficient of $\theta^3$. In the power basis the forms
$\lambda(vw)$ and $-\lambda(\theta vw)$ of Lemma~\ref{V.3} have Gram matrices with polynomial entries, the first being
$\mathcal A+N_\mu$ with $\mathcal A$ the antidiagonal matrix with unit entries and $N_\mu$ supported strictly below the
antidiagonal. Then $\mathcal AN_\mu$ is strictly upper triangular, and $\gamma_\mu\coloneqq(1+\mathcal AN_\mu)^{-1/2}$,
the finite binomial series, is upper unitriangular with polynomial entries. Symmetry of $\mathcal A+N_\mu=\mathcal
A(1+\mathcal AN_\mu)$ gives $\mathcal A(1+\mathcal AN_\mu)^t\mathcal A=1+\mathcal AN_\mu$, so the anti-automorphism given
by transposition followed by conjugation by $\mathcal A$ fixes every polynomial in $\mathcal AN_\mu$, in particular $\gamma_\mu$, and
$\gamma_\mu^t(\mathcal A+N_\mu)\gamma_\mu=\mathcal A\gamma_\mu(1+\mathcal AN_\mu)\gamma_\mu=\mathcal A$. Let $B_\mu$ be
the congruence transform by $\gamma_\mu$ of the Gram matrix of $-\lambda(\theta vw)$. Then $(\mathcal A,B_\mu)$ is
isometric to the reference pencil of $\mu$, and $\det(x\mathcal A+B_\mu)=\mu(x)$ by the identity of Lemma~\ref{V.3},
polynomial in the coefficients and so valid for real $\mu$. Preserving the span of $1$
and $\theta$, $\gamma_\mu$ carries the ruling through $\mathbf P\langle1,\theta\rangle$ to the ruling of $\mathcal A$ containing
the line spanned by the first two basis vectors. The permutation matrix exchanging the second and third basis vectors
is an isometry of $\mathcal A$ exchanging the two rulings; composing $\gamma_\mu$ with it on the right if necessary, we
may assume that $\gamma_\mu$ carries the ruling through $\mathbf P\langle1,\theta\rangle$ to the first ruling in the
order of Lemma~\ref{V.4}, keeping $\gamma_\mu$ polynomial and the identities above. The operator $\mathcal
A^{-1}B_\mu$ is conjugate to the transpose of multiplication by $-\theta$ on $\mathfrak L_\mu$, hence cyclic.

Let $G_2$ act on symmetric matrices with $\mathcal A$ fixed, as in \S\ref{sub:trunc.near}, and put
$\iota_2(\gamma_2,\mu)\coloneqq\gamma_2\cdot B_\mu$ for $\gamma_2\in G_2(\R)$. The Lie algebra acts through
$\mathfrak{so}(\mathcal A)$ by $\dot\gamma\mapsto\dot\gamma^tB'+B'\dot\gamma$. If $B'=-\mathcal A\Theta_{B'}$ with
$\Theta_{B'}$ cyclic, then $\dot\gamma^tB'+B'\dot\gamma=\mathcal A[\dot\gamma,\Theta_{B'}]$, so an element $\dot\gamma$
of the kernel is a polynomial in $\Theta_{B'}$; then $\mathcal A\dot\gamma$ is both symmetric and alternating, and
$\dot\gamma=0$. So the orbit map at $B_\mu$ is injective on the Lie algebra; its image lies in the kernel of the
differential of $B\mapsto\det(x\mathcal A+B)$, which is surjective at $B_\mu$ because $\mu\mapsto B_\mu$ is a section;
this kernel has dimension $6$, so it is the image, and the derivatives of $B_\mu$ along $\mu$ map onto $\R^4$. Hence
$\iota_2$ is a local diffeomorphism, with Jacobian (for Haar measure and $d\mu$) continuous, nowhere zero and
independent of $\gamma_2$.

Every $B$ of the slice satisfies $B/Z\in G_2(\R)\cdot B_\mu$, with $\mu$ given by \eqref{eq:Vt.6}:
$\beta_\infty=0$, because $\beta\in\ker\pi$ and $\mathcal K_\infty=0$. In the proof of Lemma~\ref{V.4}, $B$ is $k_0$
times the image under an element of $G_2(\Q)$ of a rational matrix $B_\beta$ in the orbit of $\beta$. By
Lemma~\ref{V.3} over $\R$, $(\mathcal A,B_\beta)$ lies in the $G_2(\R)$-orbit of the reference pencil of its
determinant polynomial, transported to $\mathcal A$ by a real isometry carrying the ruling through $\mathbf
P\langle1,\theta\rangle$ to the first ruling; two such isometries differ by an element of $G_2(\R)$, as in the proof of
Lemma~\ref{V.3}, and $\gamma_\mu$ is one. For $\omega_0>0$ the substitution $\theta\mapsto \omega_0\theta$ followed by
multiplication by $\omega_0^{3/2}$ carries the reference pencil of $\omega_0^4\mu(x/\omega_0)$ to $(\lambda(vw),-\omega_0\lambda(\theta
vw))$ and preserves $\langle1,\theta\rangle$. As $G_2(\R)$ acts linearly, $\omega_0=k_0/Z$ gives the claim.

Let $\mathcal G_2$ be a fixed compact neighborhood of $1$ in $G_2(\R)$, put $\mathcal
X_{\gamma,a}\coloneqq\iota_2(\mathcal G_2\times\mathfrak E_{\gamma,a})$ and $\epsilon_3\coloneqq c_3\min(1,\hat a)^3\tau$
with a small constant $c_3>0$, and let $\Phi_{\gamma,a}$ be the convolution of $\mathbf 1_{\mathcal
X_{\gamma,a}^{(\epsilon_3)}}$ with a fixed smooth probability density on $\R^{10}$ rescaled to support in the ball of
radius $\epsilon_3$. Then $\Phi_{\gamma,a}\ge1$ on $\mathcal X_{\gamma,a}$, has fixed bounded support and derivatives of order $j$ of size $O_j(\epsilon_3^{-j})$, $\int\Phi_{\gamma,a}=\vol(\mathcal X_{\gamma,a}^{(\epsilon_3)})$,
and by the previous paragraph its orbital integral at $B/Z$ is at least $\vol(\mathcal G_2)$. Unfolding over
$\mathfrak F\times\mathfrak F$ as in \S\ref{sub:trunc.near}, the slice at $(\gamma,a)$ (the inner sum of
\eqref{eq:Vt.5} over the $g$ with leading coefficient $a$) is at most $\vol(\mathcal G_2)^{-1}$ times
\[
 \int_{\mathfrak F\times\mathfrak F}\ \sum_{B}\Phi_{\gamma,a}(\gamma_2^{-1}B/Z)\,d\gamma_2,
\]
the sum being over the integral symmetric $B$ of rank at most one modulo $n_0$ for which $(\mathcal A,B)$ has nonzero
discriminant and no rational tangent line on either ruling. Where the largest split cusp parameter exceeds
$R^{1/100}$, Lemma~\ref{V.5} with $\nu=1/100$ bounds this by $O_\epsilon(R^{4-1/50+12\epsilon_0+\epsilon})$, as in the
proof of Lemma~\ref{lem:trunc.near}. On the remaining part, of bounded measure, drop the last two conditions and apply
Poisson summation to the ten entries modulo $n_0$ as in that proof: the zero frequency is
$Z^{10}n_0^{-6}\int\Phi_{\gamma,a}$ times the measure of this part, and at $0\ne\mathbf k\in\Z^{10}$ the complete sum
is $O_\epsilon(d_0^{10}q^{7/2+\epsilon}(q,\mathbf k)^{1/2})$, with prefactor $(Z/n_0)^{10}\le R^{10\epsilon_0}$ and
entries of $\gamma_2^{-1}$ of size $O(R^{4/100})$. As $\epsilon_3\gg R^{-3\epsilon_0}\tau$,
integration by parts makes the frequencies with $|\mathbf k|>R^{0.041}\tau^{-1}$ contribute less than any fixed
negative power of $R$, and since $(q,\mathbf k)\le|\mathbf k|$ the others contribute
\[
 \ll_\epsilon R^{20\epsilon_0}R^{7/2+\epsilon}\bigl(R^{0.041}\tau^{-1}\bigr)^{21/2}\ll R^{3.94}\tau^{-21/2}.
\]

By the inverse function theorem for $\iota_2$ on a compact neighborhood of $\mathcal
G_2$ times a bounded set containing every $\mathfrak E_{\gamma,a}^{(1)}$, there is a constant $C'$ with $\mathcal
X_{\gamma,a}^{(\epsilon_3)}\subset\iota_2\bigl(\mathcal G_2^{(C'\epsilon_3)}\times\mathfrak
E_{\gamma,a}^{(C'\epsilon_3)}\bigr)$, so $\int\Phi_{\gamma,a}\ll\vol(\mathfrak E_{\gamma,a}^{(C'\epsilon_3)})$. A
point within $C'\epsilon_3$ of the vector \eqref{eq:Vt.6} of $x$ is the vector \eqref{eq:Vt.6} of
$(x_0,x'_1,\dots,x'_4)$ with $|x'_i-x_i|\le C'\epsilon_3\max(1,\hat a^{-3})\le\tau$, once $c_3\le1/C'$. The map from
$(x_1,\dots,x_4)$ to \eqref{eq:Vt.6} is linear of determinant $k_0^{10}x_0^6$, so $\vol(\mathfrak
E_{\gamma,a}^{(C'\epsilon_3)})\le k_0^{10}\hat a^6V(x_0)$, where $V(t)$ is the $4$-dimensional volume of the slice at
first coordinate $t$ of $(\gamma'\mathcal S_{c_\vartheta\tau})^{(2\tau)}$, since a vector of $\R^4$ with coordinates of
absolute value at most $\tau$ has length at most $2\tau$. As $Z^{10}n_0^{-6}\hat a^6=R^4\upsilon^4$, the slice at
$(\gamma,a)$ is
\[
 \ll R^4\upsilon^4\,V(a\upsilon^4/R)+R^{3.94}\tau^{-21/2}+R^{4-1/50+12\epsilon_0+\epsilon}.
\]

The points $a\upsilon^4/R$ are spaced $\upsilon^4/R\le R^{-1+4\epsilon_0}\le\tau$ apart, and translating the slice at $t_0=a\upsilon^4/R$ in the first coordinate by at most $\upsilon^4/R$ moves it into the
corresponding slice of $(\gamma'\mathcal S_{c_\vartheta\tau})^{(3\tau)}$, so $V(t_0)$ is at most $R\upsilon^{-4}$ times
the integral over $[t_0,t_0+\upsilon^4/R]$ of the slice volumes of $(\gamma'\mathcal S_{c_\vartheta\tau})^{(3\tau)}$.
These intervals are disjoint for distinct $a$, so $\sum_aR^4\upsilon^4V(a\upsilon^4/R)\le R^5\vol((\gamma'\mathcal
S_{c_\vartheta\tau})^{(3\tau)})$, which is at most $R^5\vol(\mathcal S_{c_\vartheta\tau}^{(C\tau)})\ll\tau R^5$ by
\eqref{eq:Vt.4}, because $\gamma'$ lies in a compact set and has determinant $\pm1$. Summing the errors over the $O(R)$
values of $a$ and integrating over $\gamma$, a set of bounded measure, the slices contribute $O(\tau
R^5+\tau^{-21/2}R^{4.94}+R^{5-1/60})$. With the three parts bounded before, \eqref{eq:Vt.5} is $O(\tau
R^5+\tau^{-11}R^{5-\epsilon_0/8})$ for $\tau\ge R^{-1/2}$. As $R^6\asymp Y$ and $\epsilon_0/48=1/480000$, this is
\eqref{eq:Vt.3}, and the proposition follows, since $Y^{3/4}\le\tau^{-11}Y^{5/6-1/480000}$.
\end{proof}

\subsection{The adelic count of pairs}\label{sub:V.6}

We count adelically the rational orbits of $G_D=\PGL_2\times\PGL_1(D)$ on $W_D=\Q\oplus(\mathfrak{sl}_2\otimes D^0)$,
with $D$ as in Lemma~\ref{V.3}, that carry the second classes of Theorem~\ref{V.upper}. For $D$ a division algebra the
following lemma replaces reduction theory.

\begin{lemma}\label{V.6a}
Let $D$ be a quaternion division algebra over $\Q$ split at infinity, and $\mathcal O$ an order (a full integral
lattice closed under multiplication and containing $1$) in $D$. Form the restricted product of the groups
$\PGL_1(D)(\Q_v)=D_v^{\times}/\Q_v^\times$ using the images of $\mathcal O_p^\times$ at the finite places. Then some
compact subset of $\PGL_1(D)(\A)$ maps onto $\PGL_1(D)(\Q)\backslash\PGL_1(D)(\A)$. The same holds for
$\PGL_1(D)^2$.
\end{lemma}

\begin{proof}
Lift an adele to invertible quaternions $\gamma=(\gamma_\infty,(\gamma_p))$, with $\gamma_p\in\mathcal O_p^\times$ for
almost all $p$, and normalize real volume so that $\mathcal O$ has covolume one. Right
multiplication by $z$ has determinant $N(z)^2$ for the reduced norm $N$: after splitting it acts on the two rows by the
same matrix, and this polynomial identity descends. The lattice $\mathfrak I\coloneqq\{y\in D:y\gamma_p\in\mathcal
O_p\ \forall p\}$ has completions $\mathcal O_p\gamma_p^{-1}$ and covolume $\prod_p |N(\gamma_p)|_p^2$: sandwich
all local lattices between $q_0\mathcal O_p$ and $q_0^{-1}\mathcal O_p$ for one positive integer $q_0$ and use the
Chinese remainder decomposition of $q_0^{-1}\mathcal O/q_0\mathcal O$, local indices multiplying with the indicated
determinant scaling. Hence $\mathfrak I\gamma_\infty$ has covolume $C_\gamma\coloneqq|N(\gamma_\infty)|^2\prod_p
|N(\gamma_p)|_p^2$. Choose $0\ne y\in\mathfrak I$ with $\|y\gamma_\infty\|\ll C_\gamma^{1/4}$ as the difference of two
points of a cube of volume $2C_\gamma$ congruent modulo this lattice, which exist by integrating the multiplicity over a
fundamental parallelepiped; $y$ is invertible because $D$ is a division algebra. The integer
\[
 \prod_p[\mathcal O_p:\mathcal O_p y\gamma_p]=\prod_p |N(y\gamma_p)|_p^{-2}=|N(y\gamma_\infty)|^2/C_\gamma,
\]
computed by the product formula for $N(y)$, is at least $1$ and bounded because $N$ is quadratic. So
$C_\gamma^{-1/4}y\gamma_\infty$ lies in a fixed closed bounded set on which $|N|\ge1$, compact in the invertibles. At
the finite places $y\gamma_p\in\mathcal O_p$, with indices bounded by a fixed constant and equal to one for larger
primes. Index one gives a left inverse in $\mathcal O_p$, so the inverse lies there; at the finitely many other
primes the integral elements of bounded index form a compact subset of the invertibles, the norm being bounded below. The product of these compact sets with the unit groups elsewhere is compact, since in this countable product
a diagonal subsequence converges in every coordinate. After projection the real scalar normalization disappears, and
$y$ acts by a rational left translation. Taking products gives the assertion for $\PGL_1(D)^2$.
\end{proof}

The ranges of $a$, $\gamma$ and the invariants left by Lemma~\ref{V.6} are called retained. The thin real strip around $\Delta=0$, an invariant condition, is removed with its entire weight by
Lemma~\ref{V.6} with the crude test. For the remaining real invariants $(I'/R^2,J'/R^3)$ take
a nonnegative smooth $\varphi$, at least one on the retained range, compactly supported in $\{\sigma\Delta>0\}$, with
integral at most $c'_\sigma+\epsilon$; it exists because the closure of the region has null boundary, so a small
neighborhood of it has area at most $c'_\sigma+\epsilon$. On normalized binary quartic forms take a
smooth compactly supported $\psi$ with real orbital integral $\varphi$ on the allowed orbits and zero on the others: on
small patches of invariants take a smooth section (Lemma~\ref{V.2}), push forward a smooth bump on the group of Haar
integral one by summing its values at all preimages on the orbit of the section and dividing by the order of the
finite real stabilizer (this has orbital integral one, the preimages on the orbit being the translates by the
stabilizer), multiply by $\varphi$ and a partition of unity on the base, and extend by zero. As the orbit map is locally
invertible, the pushforwards are smooth and compactly supported; the real test on pencils is built in the same way. Lemma~\ref{V.6} is applied again to this $\psi$, with the resulting cutoffs fixed as $R$ grows.

Choose a finite set $S_0$ of primes containing $2$, $3$, the primes at which the subfamily imposes conditions, the
primes dividing $n\delta u\vartheta$, the primes excluded in the rational models of Lemmas~\ref{V.2}--\ref{V.4}, and
every prime up to the bound on $\operatorname{sqful}(a)$. For $D$ a division algebra, the compact representatives
of Lemma~\ref{V.6a} are chosen first, with a maximal order, and their finitely many exceptional primes included;
its proof gives integral units outside a fixed finite set. $S_0$ may be enlarged by further fixed primes. On the retained slices $|a|\asymp R$ and $v_p(a)$ is bounded for $p\in S_0$; now put
$q\coloneqq\prod_{p\mid a,\ p\notin S_0}p\asymp R$, which is odd and squarefree. At $p\notin S_0$ use the indicator
function of the integral lattice of symmetric matrices in $W_D$, with rank at most one modulo $p$ if $p\mid q$. In the
split tensor description $\operatorname{Sym}^2$ decomposes by symmetrizing in the two indices of each factor: the
alternating--alternating summand is the scalar line, and the symmetric--symmetric summand is a pair of binary quadratic
forms tensored together (with determinant corrections), identified with trace-zero matrices by multiplying by the
alternating form. These coordinate changes are integral and invertible at odd split places with a maximal matrix order. For $D$ use a fixed rational basis and an order; outside finitely many primes it gives the split matrix
order after local identification, since a maximal order in the split algebra is the endomorphism ring of a lattice
(take the lattice generated by the order acting on the standard lattice and use maximality). Changes of split
identification by conjugation affect only orbit representatives, so Lemma~\ref{V.4} represents locally at these primes
every second class counted, both local classes being unramified there. The count uses no scaling $k_0$.

\begin{lemma}\label{V.7}
Use local Haar and additive measures attached to rational invariant top forms, normalize the additive coordinates by
rational bases, and include the finitely many exceptional primes below in $S_0$. For each retained $a$ and $\gamma$ in
the truncated domain there is a nonnegative product test $\Phi=\prod_v\Phi_v$ on $W_D(\A)$, equal to the function above
outside $S_0$, with uniformly bounded compactly supported tests of fixed level at $S_0$ and a uniformly smooth compactly
supported real test in $x/R$, such that the corresponding slice of \eqref{eq:V.4} is at most $C_2(S_0)$ times
\eqref{eq:V.9} below, where
\[
 C_j(S_0)\coloneqq\prod_{p\notin S_0}(1-p^{-2})^{-j} .
\]
The orbital integrals of $\Phi_v$ for $v\in S_0\cup\{\infty\}$ are prescribed in the proof.
\end{lemma}

\begin{proof}
Choose rational top forms on $G_D$ and $W_D$, with local measures $d\gamma_{2,v}$ and $dx_v$, and standard measures
$dc_m$ on the four coefficients $c_m$ of $\det(x\mathcal A+B)$. On fibers with nonzero discriminant,
\begin{equation}
 \int\Phi_v(x)\,dx_v
 = |J_D|_v\int\sum_{[x]}
    \frac{\int_{G_D(\Q_v)}\Phi_v(\gamma_2x)\,d\gamma_{2,v}}{\#\operatorname{Stab}(x)(\Q_v)}\,dc_m , \label{eq:V.8}
\end{equation}
the inner sum running over the $G_D(\Q_v)$-orbits with given monic polynomial, where $J_D\in\Q^\times$ is independent
of the fiber. Indeed, over the algebraic closure take the first form to be the identity and the second diagonal with entries $\theta_i$: the six infinitesimal
rotations give the off-diagonal entries with multipliers $\theta_i-\theta_j$ up to sign, and the Jacobian from the
diagonal entries to the coefficients is the same Vandermonde up to sign; these cancel on the diagonal locus with
distinct entries, which meets every geometric orbit with nonzero discriminant. The invariant forms and the orbit map
descend, so no constant depending on the discriminant or the place enters, and $\prod_v|J_D|_v=1$. In section
coordinates the change of variables counts each preimage in the group, whose number is the stabilizer order, in every
section. Points with zero
discriminant have measure zero, and all tests at $S_0\cup\{\infty\}$ are supported away from them. The parallel formula
for binary quartic forms holds with $\PGL_2$, the invariants $(I',J')$ of \eqref{eq:V.3} and a constant
$c_1\in\Q^\times$: at $\vartheta g_0$ the five pivots of Lemma~\ref{V.2} have product a nonzero rational constant
independent of $(I',J')$ (the five columns acquire the factor $\vartheta$), which suffices by geometric transitivity,
both representations having determinant one and the groups being unimodular. Any fixed scaling of the binary quartic
forms therefore enters the volume through one rational constant at all places.

At $p\in S_0$ let $w_p(g)=1/m_p(g)$ on the integral binary quartic forms satisfying the conditions of the subfamily on
the invariants and the local condition at $p$ on the first class, and $w_p(g)=0$ otherwise, including the fixed
valuation cutoffs, and caps on $v_p(a)$ at or above the retained maximum besides those on the invariants. At fixed $a$
the inverse of monicization $c_m\mapsto g$ is defined over $\Q_p$. On an orbit in $W_D(\Q_p)$ prescribe the orbital
integral $w_p(g)$ if its class satisfies the local condition at $p$ on the second class, and zero otherwise. The first
class is recovered from the torsor of roots of $g$, identified by partitions, and the second from the ramification
torsor on the first ruling as in Lemma~\ref{V.3}, that ruling being split, so these are tests on individual classes.
Only local classes that occur enter, so the number of orbits is at most the size of the prescribed set.

To realize these prescriptions: on the cut-off parameter set of $(a,c_m)$ the valuations of $a$ are bounded
and the discriminants stay away from zero, so the parameter set is compact and the orbits admit local analytic sections
by the implicit function theorem. On a small neighborhood continue the roots and a normalized frame of eigenvectors of the trace model over a fixed
finite extension, as in the proof of Lemma~\ref{V.4}; the continuation of roots identifies $E'[2]$ as a Galois module,
the Galois matrices of the frame are locally constant signed permutations, so the stabilizer cocycle stays fixed, and
frames at two parameters differ by a rational isometry of the split spaces carrying the subgroups of sign changes to
each other. The two
projective actions therefore vary by conjugacy over the splitting field with the same descent data, and choosing the
orientations continuously identifies the maps from $H^1(\Q_p,E'[2])$ to $H^1(\Q_p,G_D)$. Hence the classes of the
orbits are locally constant in the sections, no new local orbits appear nearby, and the orbit differential supplies
sections for all of them. For the images of the Kummer map, continue representatives in the smooth
elliptic curve and their halves through the \'etale multiplication-by-two map; these give all nearby classes, because
their number $|2|_p^{-1}\#E'[2](\Q_p)$ is constant there. The unramified conditions and the distinguished factor at the
primes dividing $n$ are constant under the same identifications. The coset count $m_p$ is locally constant where the
discriminant is nonzero, and by the argument for its finiteness in the proof of Lemma~\ref{V.6} (in the Cartan
decomposition) only finitely many cosets occur on the compact set, so a finite cover suffices. The parameter sets may be
taken compact open in the full finite coordinate spaces: integrality, the caps and the congruence conditions are open
and closed, inverse monicization is continuous on the caps for $a$, the lower bound on the discriminant separates the
support from $\Delta=0$, and the conditions on classes are locally constant there.

For each chosen section take its saturation under a sufficiently small compact open subgroup $\mathcal H$, open over
the parameter neighborhood by the orbit differential and compact after shrinking to a compact open base. Its orbital
integral on that section is $\vol(\mathcal H)\,\#\operatorname{Stab}(x)(\Q_p)/\#(\mathcal
H\cap\operatorname{Stab}(x)(\Q_p))$. Shrink so that these orders are constant, and rescale the indicator function to the desired weight. Distinct classes give disjoint sets, and finite compact open partitions
patch the tests together into a compactly supported locally constant function of $(a,x)$ of fixed modulus; the
construction applies equally at a prime where $D$ ramifies.

At infinity use the same construction with smooth sections in the coordinates $(a/R,x/R)$, in slightly enlarged compact
ranges away from $a=0$ and $\Delta=0$: for the allowed second classes prescribe the orbital integral
$\psi(\gamma^{-1}g/R)$ times a smooth cutoff, at most one and equal to one on the retained range, and omit all other
classes. These tests have bounded derivatives for fixed truncations and $\gamma$ in the truncated domain, and the
real test on pencils specifies a single local class, possibly different from the first. Positive scaling takes
$g^\mon(x)$ to $R^{-4}g^\mon(Rx)$, so the classes in the scaled tests agree with the original ones. The first test at
infinity is read on $g$ itself, before the real motion $\gamma$ in $\psi$, and this motion and the positive
normalization preserve the first class. For the normalization, the reference form of the scaled invariants is obtained
from $\vartheta g_0/R$ by the substitution $x\mapsto Rx$ with determinant correction, and the scaling of monic
polynomials preserves the order of the rulings, since it maps $\theta$ to a positive multiple of $\theta$ in the trace
model and rescales the pairing by a positive square.

Let $\Phi$ be the product of the tests (depending on $a$, $R$, $\gamma$). With $[G_D]\coloneqq G_D(\Q)\backslash
G_D(\A)$ consider
\begin{equation}
 \int_{[G_D]}\ \sum_{x\in W_D(\Q)^*}\Phi(\gamma_2^{-1}x)\,d\gamma_2 , \label{eq:V.9}
\end{equation}
where $W_D(\Q)^*$ consists of the points with nonzero discriminant, with every orbit removed, when $D$ is split, that
has a rational line on the first quadric tangent to the base curve in either ruling. Such tangencies do not arise from
the pairs counted, whose two ramification torsors have the nonzero classes $\zeta$ and $\zeta+\xi$.

Unfolding a rational orbit in \eqref{eq:V.9} gives the product of its local orbital integrals divided by the order of
the rational stabilizer, which is one: the sum over the orbit is indexed by $G_D(\Q)$, and integrating translates of a
fundamental set gives the full adelic orbital integral by nonnegativity. For the lower bound one may equally integrate
over a product of transporting hyperspecial cosets outside $S_0$, equal to the hyperspecial groups at almost all primes
for each rational point, and over the full groups at $S_0$ and at infinity. At $p\notin S_0$ each orbital integral on an
admissible orbit is at least $\vol(G_D(\Z_p))=(1-p^{-2})^2$, by a single representative; this volume follows from
smooth reduction and $\#\PGL_2(\F_p)=p^3-p$ for each factor, with a generator of the integral top forms, which our
rational forms are away from finitely many primes. At almost every prime of each rational point the whole orbital
integral is the hyperspecial volume: where the monic discriminant is a unit, the two self-adjoint operators before and
after an integral transport define \'etale eigenline decompositions over an unramified splitting extension, each
orthogonal eigenline is unimodular, and over a further extension the projective transport lifts to an isometry whose
multipliers on corresponding primitive eigenvectors have valuation zero, so it is integral, and integrality descends to
the projective group. For fixed $a$ there is no multiplicity from varying the binary quartic form, as in the proof of
Lemma~\ref{V.6}, and the rational orbit of the pencil recovers the second class by the twisted stabilizer
construction, so a lower bound for one product of orbital integrals per orbit suffices. The omitted factors of the first weight outside $S_0$ are at most one. Hence the retained slice of \eqref{eq:V.4} at $a$ is at most
\eqref{eq:V.9} times $C_2(S_0)$, which tends to one as $S_0$ grows.
\end{proof}

\begin{lemma}\label{V.8}
For the tests of Lemma~\ref{V.7} and fixed cutoffs,
\begin{equation}
 \eqref{eq:V.9} \ \le\ 4\int_{W_D(\A)}\Phi(x)\,dx+o(R^4) \label{eq:V.10}
\end{equation}
uniformly for the retained $a$ and $\gamma$, where $4$ is the Tamagawa number of $G_D$.
\end{lemma}

\begin{proof}
We use Weil's theorem \cite[Ch.~IV, \S4.5]{W}, also for the count of first classes, that for a nondegenerate quadratic
space of dimension at least three over a number field the special orthogonal group has adelic quotient of volume two in
Tamagawa measure; we need only ternary spaces over $\Q$. Both $\PGL_2$ and $\PGL_1(D)$ are identified by conjugation with
the special orthogonal group of the reduced norm on the trace-zero quaternions: over the algebraic closure the kernel
before projectivization consists of the scalars and both connected groups have dimension three, and the isomorphism
descends. The norm is nondegenerate, by splitting. Semisimple groups need no convergence factors and $\Q$ has discriminant one, so products of rational top forms
are Tamagawa measures, and the volumes multiply to four.

For the split factors the reduction to maximal compact finite components is the lattice argument of Lemma~\ref{V.2}:
choose finite components in the product of maximal compact subgroups and a real modular domain for the remaining
rational integral subgroup. For a division factor Lemma~\ref{V.6a} gives a measurable fundamental set inside a compact
set, with finite components integral units outside the primes already chosen. Rational points are discrete in the
adeles (use a faithful rational representation), so compact sets meet each orbit in finitely many points, and ties are
resolved measurably by a countable separating family of Borel sets. This gives
representatives in the product of the specified domains with no loss in the main term, and covering domains for the
errors. At $S_0$ the translates of the test by the bounded finite components stay supported in fixed
lattices of fixed level, uniformly in $a$, by compactness and local constancy, and outside $S_0$ the group preserves the
lattice and the cone of matrices of rank at most one. Hence for each group variable the lattice sum runs over one rational
lattice, with weights of fixed level and rank at most one modulo $q$: the good lattices and fixed bounds on denominators
meet the rational space in a lattice equal to a fixed coordinate lattice at almost all primes, so the Chinese remainder
theorem gives the prescribed completions, and weights of fixed level are sums of indicator functions of residue classes
modulo a fixed integer prime to $q$. The additive covolume
is exactly the product of the local additive volumes, by the product formula for the determinant in a rational lattice
basis, and the group acts with determinant one.

Put $\nu=1/100$. With two split factors and larger parameter above $R^\nu$, Lemma~\ref{V.5} with this $\nu$ applies
after clearing fixed denominators, and its bound $O_\epsilon(R^{10-2\nu+\epsilon}/q^6)$ is $o(R^4)$ uniformly. With
one split factor the other factor is bounded. In its cusp write $\upsilon\gg1$ for the diagonal coordinate, with
measure proportional to $\upsilon^{-2}d^\times\upsilon$ and bounded unipotent and compact coordinates. In
coordinates $(z,v_1,v_2,v_3)\in\Q\oplus(D^0)^3$, adapted in a rational cusp to the split factor, the support lies up to
constants in a box of sizes $R$, $Z=R/\upsilon^2$, $R$, $R\upsilon^2$.
At good primes a symmetric matrix has the block form
\[
 \begin{pmatrix}\hat v_1&\hat v_2+z\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\\[2pt]
 \hat v_2-z\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)&\hat v_3\end{pmatrix},
\]
where $\hat v_i$ is the symmetric $2\times2$ matrix attached to $v_i$, and after excluding finitely many primes $\det\hat v_1$ is a unit multiple of the
ternary norm $N(v_1)$, by the equivariant identification of the adjoint representation with binary quadratic forms. At
infinity and over $\Q$ the invariant pencil has the same block description after splitting $D$.

If $v_1=0$, the determinant of the pencil is a square because its upper left block vanishes. Where the discriminant is
nonzero, therefore, $v_1\ne0$, so $N(v_1)\ne0$ by anisotropy, and $q\mid N(v_1)$ after clearing fixed denominators. For
$Z\gg1$ each nonzero value of $N(v_1)$ of absolute value $\ll Z^2$ is taken by $O_\epsilon(Z^{1+\epsilon})$ vectors.
Indeed, diagonalize over $\Q$ and fix one coordinate; the remaining binary part is anisotropic, hence a fixed
multiple of the norm form of a quadratic field, and clearing denominators produces algebraic integers. There are at most $\prod_{p^j\parallel\mathfrak n}(j+1)$ ideals of norm $\mathfrak n>0$, by prime
factorization in degree two, and generators of an ideal differ by units. In an imaginary quadratic field the unit group
is finite. In a real quadratic field the logarithms of the absolute values of one embedding form a
discrete subgroup of $\R$ up to signs (both embeddings are bounded in any bounded logarithmic interval), and a nonzero
integral norm with both embeddings $O(Z)$ confines the logarithm to an interval of length $O(\log(2Z))$, so generators
in the box differ by $O(\log(2Z))$ powers of a unit. A zero residual norm gives only the zero binary vector. Bounded $Z$
is harmless, and small $Z$ gives no vectors. There are thus $O_\epsilon(Z^{3+\epsilon}/q)$ possible first
blocks.

Take the coordinates on each copy of $D^0$ in a fixed rational basis, clearing denominators at $S_0$; the compact factor
acts by bounded matrices with bounded inverses, and at good primes the identification with symmetric binary forms is
invertible on each block. For a fixed first block there are at most $p^2$ completions modulo each
$p\mid q$: for a nonzero first block of rank one a pivot determines the completion from two entries, and for the zero
first block only the last symmetric block of rank at most one remains, with $p^2$ choices. At good primes the remaining
seven coordinates are independent linear coordinates with the first block fixed, of lengths $\gg q$, so the total count
is
\[
 \ll_\epsilon (Z^{3+\epsilon}/q)\,q^2 R^4(R\upsilon^2)^3/q^7\ll_\epsilon R^{10+\epsilon}/q^6,
\]
and integration over $\upsilon>R^\nu$ saves $R^{2\nu-\epsilon}$ relative to $R^{10}/q^6$.

Where all split coordinates satisfy $\upsilon_i\le R^\nu$, drop the star and apply Poisson summation. The zero frequency
is at most the full group volume times the adelic additive integral, by positivity and invariance. By
Lemma~\ref{V.5}, also after the linear changes of coordinates used here, the Fourier sum of the cone modulo $q$ is
$O_\epsilon(q^{7/2+\epsilon}(q,\mathbf k)^{1/2})$ at $\mathbf k\ne0$; fixed moduli cost only constants. The largest inverse weight is $O(R^{4\nu})$ with two split factors and $O(R^{2\nu})$ with one, so smooth
decay permits restriction to $|\mathbf k|\ll R^{4\nu+\epsilon}$ with negligible error, since $q\asymp R$. The
prefactor $R^{10}/q^{10}$ is bounded. The trivial count of frequencies in ten variables and $(q,\mathbf
k)\le|\mathbf k|$ give $O_\epsilon(R^{7/2+42\nu+O(\epsilon)})=o(R^4)$ for $\nu=1/100$ and $\epsilon$ small, which
proves \eqref{eq:V.10}.
\end{proof}

\subsection{Local masses and the proof of Theorem~\ref{V.upper}}\label{sub:V.7}

Put $a_v\coloneqq\#\mathfrak c_v/\#L_v$ and $b_v\coloneqq\#\mathfrak c'_v/\#L_v$, so that $\prod_va_v=\prod_vb_v=m2^{-s}$
by Lemma~\ref{V.1}(ii), and $\alpha_v\coloneqq\#L_v/\#E'[2](\Q_v)=|2|_v^{-1}$, so that $\alpha_\infty=1/2$ and $\prod_v\alpha_v=1$. Let $N_{\mathcal C_0}(X)$,
$c'_\sigma$ and $\varrho_p$ be as in \eqref{eq:V.1}.

\begin{lemma}\label{V.9}
For the fixed cutoffs, the limit superior as $X\to\infty$ of the retained count of pairs of Lemma~\ref{V.7} divided by
$N_{\mathcal C_0}(X)$ is at most
\[
 8\,\frac{c'_\sigma+\epsilon}{c'_\sigma}\,
 \frac{C_1(S_0)C_2(S_0)}{\prod_{p\notin S_0}\varrho_p}\prod_v a_v b_v,
\]
and the same quantity for the retained number of first classes is at most
\[
 2\,\frac{c'_\sigma+\epsilon}{c'_\sigma}\,
 \frac{C_1(S_0)}{\prod_{p\notin S_0}\varrho_p}\prod_v a_v .
\]
\end{lemma}

\begin{proof}
Write $g=(a,b,c,d,e)$ and put
\[
 \mathfrak f_p(a)\coloneqq\int_{\Z_p^4} w_p(a,b,c,d,e)\,d(b,c,d,e),\qquad
 \mathfrak f_\infty(a;\gamma)\coloneqq\int_{\R^4}\psi(\gamma^{-1}(a,b,c,d,e)/R)\,d(b,c,d,e) .
\]
The Jacobian of $(b,c,d,e)\mapsto(b,ac,a^2d,a^3e)$ at fixed $a$ is $|a|_v^6$, and stabilizers of pencils have order
$\#E'[2](\Q_v)$. By \eqref{eq:V.8} the local additive volumes of the test on pencils at
$v\in S_0\cup\{\infty\}$ are at most $|J_D|_v |a|_v^6 \alpha_v b_v \mathfrak f_v(a)$, with argument $\gamma$ at
infinity; at the other primes the volume is exactly $|a|_p^6$ by the count of matrices of rank at most one, $a$ being
squarefree there. With $|J_D|_p=1$ outside $S_0$ (enlarging $S_0$), $J_D$, the powers of $|a|_v$ and
$\prod_v\alpha_v$ cancel by the product formula. By \eqref{eq:V.9} and \eqref{eq:V.10}, summed over the $O(R)$ slices,
the retained count is at most
\[
 4 C_2(S_0)\Big(\prod_v b_v\Big)
 \int_{\mathfrak F_0}\sum_a \mathfrak f_\infty(a;\gamma)\prod_{p\in S_0}\mathfrak f_p(a)\,d\gamma+o(R^5),
\]
with $\mathfrak F_0\subset\mathfrak F$ the truncated domain. Extending the nonnegative sum to all integers, the finite tests by zero off their ranges of bounded valuation,
enlarges it, the Jacobian having cancelled on the retained slices. The $\mathfrak f_p$ are periodic with fixed finite periods and $\mathfrak
f_\infty(a;\gamma)=R^4\mathfrak f_{\infty,1}(a/R;\gamma)$, with $\mathfrak f_{\infty,1}$ the value at $R=1$, so Riemann
summation in residue classes, uniformly on the compact domain, bounds the integral and sum by
\[
 R^5\vol(\mathfrak F)\|\psi\|_1\prod_{p\in S_0}\int_{\Z_p^5} w_p(g)\,dg+o(R^5),
\]
by invariance of additive measure.

Let $c_1\in\Q^\times$ be the orbit Jacobian of the quotient map on binary quartic forms in the coordinates $(I',J')$,
including the fixed change from the invariants of $g$ to $(I',J')$ in \eqref{eq:V.3}. The orbit formula for binary quartic forms gives
\[
 \int_{\Z_p^5}w_p(g)\,dg\le|c_1|_p\,\vol(\PGL_2(\Z_p))\,\alpha_p a_p\varrho_p,\qquad
 \|\psi\|_1\le |c_1|_\infty\,\alpha_\infty a_\infty(c'_\sigma+\epsilon),
\]
because each admitted integral local orbit has orbital integral at most $\vol(\PGL_2(\Z_p))$, $m_p$ counting its
transporting cosets, at infinity the prescribed orbital integral is $\varphi$ on the allowed orbits, and the local
stabilizers have order $\#E'[2](\Q_v)$ in both applications. So a single allowed real second class contributes the
fraction $1/\#L_\infty$ to the integral over pencils. With the standard rational measure on $\PGL_2$, class number one
and Tamagawa number two give
\[
 \vol(\mathfrak F)\prod_{p\in S_0}\vol(\PGL_2(\Z_p))=2C_1(S_0),\qquad C_1(S_0)=\prod_{p\notin S_0}(1-p^{-2})^{-1}.
\]
Enlarging $S_0$ so that $|c_1|_p=1$ outside it, $c_1$ and the first set of $\alpha_v$ cancel. Since the number of fields is asymptotic to $c'_\sigma R^5\prod_p\varrho_p$ by \eqref{eq:V.1}, the
first bound follows. Outside $S_0$ the remaining condition is maximality, of local density $1-p^{-2}$, since $p\nmid
6n$ and the twist and scaling are units.

For the number of first classes use \eqref{eq:V.4} without the count of second classes, truncated, and drop all
restrictions on the integral forms except $w_p$ at $S_0$ and the real test $\psi$, and extend the sum to
$\Z^5$ on the compact range of the group. These finite weights are bounded and periodic of fixed
modulus, the group preserves additive measure, and in scaled coordinates the smooth compactly supported tests have
common support and bounded derivatives on the compact range, so Riemann sums in the residue classes give, uniformly on
that range, the upper bound
\[
 R^5\vol(\mathfrak F)\|\psi\|_1\prod_{p\in S_0}\int_{\Z_p^5} w_p(g)\,dg+o(R^5)
\]
after integration. The inequalities above and \eqref{eq:V.1} give the second bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V.upper}]
Fix a subfamily of positive density, with $\asymp R^5$ fields. First impose any necessary fixed caps on the valuations of the invariants: by Lemma~\ref{II.3} and \eqref{eq:II.4} the sum of
$h^2$ over the discarded fields, divided by this number, can be made arbitrarily small, and Lemma~\ref{V.1} bounds each
count by $h^2$. Remove the thin real strip around $\Delta=0$ by Lemma~\ref{V.6}, choose the test $\psi$, and then the
remaining truncations for it by the same lemma. Enlarge $S_0$ to contain all primes up to an arbitrarily large fixed
bound. If new caps on the invariants are needed, discard the corresponding fields by \eqref{eq:II.4}; the previous upper
bounds for the tails persist by positivity. At each stage take the limit superior as $X\to\infty$ before removing cutoffs. The tail products in Lemma~\ref{V.9} tend to one because $\varrho_p=1-p^{-2}$ away from fixed primes. Letting
all tolerances tend to zero and using Lemma~\ref{V.1}(ii) proves \eqref{eq:V.2} and the bound for $C_{z,i}$.

These bounds apply to every pair of local conditions of \S\ref{sub:V.1}, including two equal ones, for which ordered
pairs of distinct classes are counted, and so to all cross terms needed in Section~\ref{sec:upper}; no class whose
components at $2$ and at $\infty$ are nonsingular is counted. The quaternion algebra $D$ may be ramified at $2$
even when $2\notin T$, since neither the local test nor its volume uses solubility at $2$. The cusp estimate of Lemma~\ref{V.5}
enters with $\nu=1/100$, at the moduli $q\gg R^{0.9998}$ of the truncation and at $q\asymp R$ in the final count, where
its bound $O_\epsilon(R^{9.98+\epsilon}/q^6)$ is $O(R^{3.9812+\epsilon})$ and $O(R^{3.98+\epsilon})$ respectively, a
power saving against $R^4$.
\end{proof}

\subsection{Pairs of classes in the Selmer group of the subgroups \texorpdfstring{$\mathcal K_v$}{K\_v}}\label{sub:kernel}

The same count bounds the pairs of classes in $\ker\pi$ for every $T$, giving the upper bound for $Q(|\ker\ell|)$ in
Lemma~\ref{II.3}.

\begin{proposition}\label{V.kernel}
Let $T\subseteq P_n$, put $s=\#T$, suppose that $\area(\W^\sigma)>0$, and let $\pi$ be as in
Lemma~\ref{II.1}. Then, over the family of $(K,\alpha)$ in $F_{\W^\sigma}(X)$ with $T(K,\alpha)=T$,
\[
 \limsup_{X\to\infty}\mathbb E_XQ(|\ker\pi|)\le 8m^24^{-s}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{II.1}, $\ker\pi\subseteq\mathcal V$ and $\pi(\chi)=\sum_{p\in T}\ell_p(\chi)u_p$ for $\chi\in\mathcal V$,
so $\ker\pi=\ker\ell$ and $|\ker\pi|\le h$. As in the proof of Proposition~\ref{V.strip}, $Q(|\ker\pi|)$ counts the
ordered pairs $(\xi,\beta)$ in $\ker\pi$ with $\xi\ne0$ and $\beta\notin\{0,\xi\}$, and the nongeneric fields
contribute $o(X^{5/6})$. Fix $b$ and $u$, take $\delta=1$, and divide the family into subfamilies as for Theorem~\ref{V.upper}, with caps on the valuations imposed at small normalized cost in $h^2$ by
\eqref{eq:II.4}; the sums run over the generic fields, whose Galois closures have group $S_3$. For
$\delta=1$ the count \eqref{eq:V.1} follows from Lemma~\ref{II.3} and the affine change of variables in the proof of
Lemma~\ref{II.4} with $\delta=1$. As $Q(|\ker\pi|)\le h^2$ and the bound does not depend on the subfamily, it
suffices to treat subfamilies of positive density.

The assumption $s\ge2$ of \S\ref{sub:V.1} and the auxiliary families enter Lemmas~\ref{V.2}--\ref{V.9} and the proof of
Theorem~\ref{V.upper} only through the properties listed in the proof of Proposition~\ref{V.strip}, through
Lemma~\ref{V.1}(i), which guarantees $\xi\ne0$ and $\xi+\beta\ne0$, and through \eqref{eq:V.1}. Run that proof with both local conditions equal to $(\mathcal K_v)_v$, the first classes $\xi$
running over $\ker\pi\smallsetminus\{0\}$ and the second classes $\beta$ over $\ker\pi\smallsetminus\{0,\xi\}$, which
takes the place of Lemma~\ref{V.1}(i). The proof of Proposition~\ref{V.strip} verifies the properties that
Lemmas~\ref{V.2}--\ref{V.4} use. In the tails of Lemma~\ref{V.6} the second classes are the
$\beta\in\ker\pi\smallsetminus\{0,\xi\}$, so the multiplicity is the count \eqref{eq:trunc.kernel} bounded in the proof
of Proposition~\ref{V.strip}, and the argument there applies verbatim.

Lemmas~\ref{V.7}--\ref{V.9} use in addition the following facts. Outside $S_0$ the local second
classes are unramified, since $\mathcal K_p\subseteq U_p$, so Lemma~\ref{V.4} represents them locally. Since $\mathcal K_\infty=0$, the real test on pencils specifies a single class. The ambient torsor is split at every place, because
$q_v$ vanishes on $\mathcal K_v$ and the local cup product of two classes of $\mathcal K_v$ vanishes by $\mathcal
K_v\perp\mathcal K_v^\perp$; so the group on pencils is $\PGL_2^2$ and no division algebra occurs in Lemmas~\ref{V.7}
and~\ref{V.8}. As $\xi_v\in\mathcal K_v$, the condition $\beta_v\in\mathcal K_v$ is invariant under $\beta\mapsto\beta+\xi$, so the
order of the rulings plays no role. A first class has at most $|\ker\pi|$ second
classes. The pairs removed by the star in \eqref{eq:V.9} are those with a rational tangent line, by Lemma~\ref{V.3}
exactly those with $\beta\in\{0,\xi\}$, so the count is the sum of $Q(|\ker\pi|)$. Finally $a_v=b_v=\#\mathcal
K_v/\#L_v$ in Lemma~\ref{V.9}. If the cubic algebra has $l$ factors at $p$, the dimensions in the proof of
Lemma~\ref{V.1} give $\#\mathcal K_p=2^{l-1-\mathbf 1_{p\in T}}$ and $\#L_p=2^{l-1+\mathbf 1_{p=2}}$, while $\#\mathcal
K_\infty=1$ and $\#L_\infty=2$ or $1$ in the real or complex signature. Hence
\[
 \prod_va_v=\prod_vb_v=2^{-s}\cdot2^{-1}\cdot(\#L_\infty)^{-1}=m2^{-s},
\]
and Lemma~\ref{V.9} with the proof of Theorem~\ref{V.upper} bounds the limit superior of the mean on the subfamily by
$8(m2^{-s})^2=8m^24^{-s}$.
\end{proof}

\section{A squarefree sieve for pairs of forms}\label{sec:sieve}\label{sub:III.1}

In this section we prove a squarefree sieve from below for pairs $(a,B)$ of an integer $a$ and an integral
symmetric $4\times4$ matrix $B$ of size $O(R)$ whose monicized determinant polynomial has bounded invariants and discriminant $\gg R^6$,
using a bound for pairs with fixed invariants (Lemma~\ref{III.3}) that rests on two estimates of Alp\"oge,
Anonymous and Claude \cite{AAC}. Throughout, $R\ge1$ is a parameter tending to infinity.

For an integer $N_1\ge1$ let $C_{N_1}=\operatorname{tower}_6((N_1+2)^{27})$, where $\operatorname{tower}_6$ is the
sixfold iterate of $x\mapsto2^x$. By \cite{AAC}, for $m_0>0$ and $1\le d'\le N_1$ at most $C_{N_1}m_0^{1/(N_1+1)}$ subfields of
$\overline\Q$ of degree $d'$ are unramified outside the primes dividing $m_0$; and for $1\le\ell'\le N_1$ and every number field $L$ of degree at most $N_1$,
\[
 \#\Cl(L)[\ell']\le C_{N_1}|\Delta(L)|^{1/(N_1+1)},
\]
with $\Delta(L)$ the discriminant. We use degrees at most $24$ and $\ell'=2$; with $N_1$ large in terms of
$\epsilon$, both bounds are $O_\epsilon(R^\epsilon)$ when $m_0,|\Delta(L)|$ are polynomially bounded in $R$.

\subsection{The setting}

Let $\mathcal A$ be the split quaternary quadratic form with Gram matrix the antidiagonal
$4\times4$ matrix of ones, $B$ an integral symmetric $4\times4$ matrix, and $\Theta_B\coloneqq-\mathcal
A^{-1}B$, which is self-adjoint for $\mathcal A$. Fix an integer $k_0\ge1$. For $a\ne0$, $(a,B)$ determines a
binary quartic form $g=(a,b,c,d,e)$ by
\[
 \det(x\mathcal A+yB)=(k_0g)^{\mon}(x,y)=x^4+k_0b\,x^3y+k_0^2ac\,x^2y^2+k_0^3a^2d\,xy^3+k_0^4a^3e\,y^4,
\]
so that $\Delta((k_0g)^{\mon})=k_0^{12}a^6\Delta(g)$. We require $g$ integral and $\Delta(g)\ne0$, where
$\Delta(g)=(4I(g)^3-J(g)^2)/27$ with $I(g)=12ae-3bd+c^2$ and $J(g)=72ace+9bcd-27ad^2-27b^2e-2c^3$. We work in an
arbitrary fixed range
\begin{equation}
 |a|\asymp R,\qquad \|B\|\ll R,\qquad \|g\|\ll R,\qquad |\Delta(g)|\gg R^6, \label{eq:III.1}
\end{equation}
with $\|\cdot\|$ the maximum norm on coefficients.

Fix integers $k_1\ge1$ and $S$ exceeding all exceptional primes below, among them those dividing $6k_0$, and put
$\eta=1/1000$. The \emph{preliminary constraints} are $v_p(a),v_p(\Delta(g))\le k_1$ for $p\le
S$, and for $p>S$ that $p^2\nmid a$ and $\rk(B\bmod p)\le1$ when $p\mid a$. By the minors of $B$,
the rank condition makes $g$ integral at $p$.

\begin{definition}
A prime $p>S$ is \emph{bad} for $(a,B)$ if
\begin{equation}
 \begin{cases}
 p^2\mid\Delta(g),&p\nmid a,\\
 p\mid b\,\Delta(g),&p\mid a.
 \end{cases} \label{eq:III.2}
\end{equation}
\end{definition}

For the integral pairs in \eqref{eq:III.1} with the preliminary constraints we prove
\begin{equation}
 \lim_{M_0\to\infty}\limsup_{R\to\infty}R^{-5}
 \#\{(a,B):\text{no }S<p\le M_0\text{ is bad, some }p>M_0\text{ is bad}\}=0. \label{eq:III.3}
\end{equation}
Implied constants depend on $S$, $k_1$ and \eqref{eq:III.1}; additive Haar measures give the integral
lattice volume one.

\subsection{Local densities and the geometric sieve}

\begin{lemma}\label{III.1}
Among the integral pairs satisfying \eqref{eq:III.1} and the preliminary constraints, those with a bad prime
$M_0<p\le R^\eta$ number $O(R^5/M_0)+o(R^5)$. For fixed congruence conditions on $(a,B)$, the pairs satisfying them and the preliminary
constraints with $(a/R,B/R)$ in a compact Jordan measurable region number asymptotically $R^5$ times the integral
of $|a/R|^{-6}$ over the region, times the product over all $p$ of the integrals of
the conditions, preliminary constraints included, against $|a|_p^{-6}\,da\,dB$.
\end{lemma}

\begin{proof}
Write $|a|=a_Sq$, with $a_S\ll1$ supported on $p\le S$ and $q$ squarefree and prime to $S!$. Modulo
$p\mid q$ the symmetric matrices of rank at most one form a cone of $p^4$ elements, the nonzero ones
being $\theta_0vv^t$ ($v$ a projective direction, $\theta_0\ne0$ suitably normalized). Its unnormalized Fourier sum
at a nonzero frequency is $O(p^{7/2})$: sum the maps $v\mapsto\theta_0vv^t$ on $\F_p^4$ for the two square class
representatives $\theta_0$, halve, and diagonalize the resulting nonzero quadratic form, each nonzero diagonal
coordinate giving a Gauss sum of absolute value $\sqrt p$.

Fix $a$, majorize the box smoothly, and add an arbitrary condition
modulo $p^2$ at one varying prime $p$; let $q'$ be $q$ with $p$ and any fixed further moduli removed. Poisson summation modulo $q_0=q'q''$, with $q''\ll p^2$ prime to $q'$,
has zero term volume times density; as the gcd of $q'$ and the entries of a frequency $k$ is at most $\|k\|$, the
other terms are
\[
 \ll_\epsilon (R/q_0)^{10}(q'')^{10}(q')^{7/2+\epsilon}
 \sum_{k\in\Z^{10}\setminus\{0\}}\|k\|^{1/2}(1+R\|k\|/q_0)^{-30}
 \ll_\epsilon R^{7/2+\epsilon}p^{22},
\]
as the sum is $O((q_0/R)^{10.5})$, also for $q_0<R$. This sums to $o(R^5)$ over $a$ and $p\le R^\eta$. With only fixed
conditions the same argument applies with $q''$ bounded. The factor $q^{-6}$ is $|a|^{-6}a_S^6$, and reinserting a removed
prime gives exactly the factor $|a|_p^{-6}$ there. Otherwise $a$ need only be squarefree at $p>S$, with factor
$1-p^{-2}$: the $|a|\ll R$ divisible by $p^2$ for some $p>Q_1$ number $O(R/Q_1)$, and the normalized weights
of the other $a$ are bounded. Riemann sums on residue classes and smooth approximation give the product.

We show that badness at $p$ has density $O(p^{-2})$. The polynomial $F_1(B)\coloneqq
\Delta(\det(x\mathcal A+yB))$ is reduced in characteristic zero. Over $\overline\Q$ each characteristic polynomial has finitely many orthogonal orbits of self-adjoint operators:
for a fixed Jordan form two nondegenerate invariant symmetric pairings differ by an invertible commuting self-adjoint operator, whose polynomial square root
(interpolating at the nonzero eigenvalues with derivatives) gives the isometry. So fibers have dimension
at most $6$; polynomials with at most two distinct roots give dimension at most $2+6=8$ of $10$. With one double and two simple roots, a noncyclic operator has a one-dimensional orthogonal group
of the double plane in its stabilizer, giving at most $3+5=8$. Cyclic operators there are smooth on
$F_1=0$: the coefficient map is submersive by the differentials of $\Tr(\Theta_B^j)$, $1\le j\le4$, since
$1,\Theta_B,\Theta_B^2,\Theta_B^3$ are independent and the trace pairing on self-adjoint operators is perfect, and the polynomial
discriminant has a simple zero (vary the constant term of the quadratic factor).

The smoothness test and its failure at noncyclic double roots persist in characteristic $>3$; at a double
eigenspace, $\frac{d}{dx}\det(x-\Theta_B)$ vanishes at the repeated root. Triple roots and two double roots are
singular (Sylvester corank at least two). So $F_1$ and some fixed integral combination
$F_2$ of its partials are coprime, with these patterns in $F_1=F_2=0$. For large $p$ it has
$O(p^8)$ points over $\F_p$, by projection along a direction with nonzero leading coefficient of $F_1$ and the nonzero
resultant, as by induction a nonzero polynomial over $\F_p$ in $N'$ variables has at most its degree
times $p^{N'-1}$ zeros. Smooth zeros of $F_1$ lift modulo $p^2$ with probability $1/p$, so for $p\nmid a$, $p^2\mid\Delta(g)$ has
density $O(p^{-2})$.

For $p\parallel a$, $p\mid b$ has conditional probability $O(1/p)$, by the nondegenerate quadratic form
$v^t\mathcal A^{-1}v$ on rank-one directions ($B\equiv0$ included). Otherwise $\Theta_B$ modulo $p$ has a simple unit
eigenvalue and vanishes on its orthogonal complement. In an adapted unimodular basis
the lower $3\times3$ block of $\Theta_B/p$ (only it divided) is equidistributed among self-adjoint blocks modulo
$p$ as the lift of $B$ modulo $p^2$ varies. Up to a unit change of variable its
characteristic polynomial gives the three finite roots of $g$ modulo $p$: substitute $x=k_0az$ in
$(k_0g)^{\mon}(x,1)$ and divide by $k_0^4a^3$; the off-diagonal blocks, $0$ modulo $p$, do not enter the leading
term. The fourth root of $g$ is simple, at infinity. The ternary discriminant is a nonzero polynomial (diagonalize),
so this case loses $O(1/p)$; with the factor $O(1/p)$ for $p\mid a$ the lemma follows.
\end{proof}

\begin{lemma}\label{III.2}
Among the integral pairs satisfying \eqref{eq:III.1} and the preliminary constraints, those for which some
prime $p>R^\eta$ dividing $a$ is bad, or some prime $p>R^\eta$ not dividing $a$ has
$F_1(B)\equiv F_2(B)\equiv0\pmod p$, number $o(R^5)$.
\end{lemma}

\begin{proof}
Fix $a$, with $q$ as above. At each $p\mid q$ prescribe $B$ modulo $p$ to be zero or in a line $\F_pvv^t$; let
$q_1$ be the product of the primes with a line, and $\mathcal L$ the full inverse image lattice (zero allowed on
the lines). It has index $q^{10}/q_1$, hence
$O(q_1)$ points in the box, as $q\asymp R$. With $\prod_{p\mid q_1}(p^3+p^2+p+1)\ll_\epsilon q_1^{3+\epsilon}$ choices
for fixed $q_1$, $q_1<R^{9/10}$ costs $O(R^{3.6+o(1)})$ for each $a$.

For larger $q_1$ we show that, outside a power-saving proportion of choices, $\mathcal L$ has a basis of
length $\ll R^{1-1/100}$. Here $q\mathcal L^*$ consists of the $k\in\Z^{10}$ with $k\cdot
vv^t\equiv0\pmod p$ at every $p\mid q_1$. For $0<\|k\|\le R^{1/100}$ the proportion of choices with $k\in
q\mathcal L^*$ is $\ll_\epsilon q_1^{-1+\epsilon}\gcd(q_1,k)\le q_1^{-1+\epsilon}R^{1/100}$ by the zero bound for
quadratic forms; sum over the $O(R^{10/100})$ such $k$. For the other choices the last successive minimum of $\mathcal L$ is $\ll
q/R^{1/100}$, by the transference inequality $\lambda_{n'}(\mathcal L')\lambda_1(\mathcal L'^*)\ll_{n'}1$ for Euclidean
lattices $\mathcal L'$ of rank $n'$, $\lambda_i$ denoting the $i$th successive minimum (wedge $n'-1$ independent short vectors, divide by the covolume, apply Minkowski's second theorem). A basis within a constant of that length exists (project along a shortest primitive
vector, induct, and lift with component along it at most half its length). By the bound $O(q_1)$ the
exceptional choices cost a power saving.

Tile the coordinates of such a basis by cubes of side $Z\coloneqq\lfloor R^{\eta/2}\rfloor$; those meeting
the box lie in a fixed enlargement and contain $O(q_1)$ points, and the basis and offsets have polynomially
bounded entries. At $p\mid q$, $p>R^\eta$, zero prescriptions cost
$O(R^{4+o(1)}\sum_{p\mid q,\,p>R^\eta}p^{-4})$ for each $a$, by summing over $q_1\mid q/p$, and isotropic directions
cost $O(R^{4+o(1)}\sum_{p\mid q,\,p>R^\eta}p^{-1})$. On the other lines the coefficient of $vv^t$ is a nonzero
linear form modulo $p$ in the lattice coordinates, and so is the divided ternary block of the proof of Lemma~\ref{III.1}, which takes
all self-adjoint values, since locally $\mathcal L$ contains $p$ times
every symmetric matrix. So that coefficient times the ternary discriminant is a nonzero polynomial modulo $p$,
vanishing at $O(Z^9)$ points of a cube of side $Z<p$. There are $O_\eta(1)$ such prime divisors.

For $p\nmid q$, $p>R^\eta$, the change of basis is invertible modulo $p$. Pull $F_1,F_2$ back to each cube; among
finitely many fixed directions $(1,j_2,\ldots,j_{10})$ with $0\le j_i\le\deg F_1$, one gives a top homogeneous
part of the pulled-back $F_1$ nonzero modulo $p$, by interpolation. Use all of them except those giving zero in
characteristic zero, each completed to a bounded unimodular change (enlarging the cube by a fixed factor). In each direction the resultant is nonzero over $\Q$, by coprimality and the constant
leading coefficient of $F_1$. It vanishes on $O(Z^8)$ transverse tuples, costing $O(Z^9)$ points. Its other
values are nonzero integers $\ll R^{O(1)}$ with $O_\eta(1)$ prime divisors above $R^\eta$, and at each such prime
where the chosen leading coefficient is nonzero only $O(1)$ points of the line qualify. This costs
$O_\eta(Z^9)$ per cube; the power savings absorb $R^{o(1)}$, and summing over $a$ proves the lemma.
\end{proof}

\subsection{Pairs with fixed invariants and the sieve}

Let $\gamma\in\GL_2(\Q)$ act on binary quartic forms by $(\gamma\cdot g)(x,y)=g((x,y)\gamma)/(\det\gamma)^2$.

\begin{lemma}\label{III.3}
Let $(a,B)$ satisfy \eqref{eq:III.1} and the preliminary constraints, and for $p>S$: if $p\mid a$ then
$p\nmid b\Delta(g)$; otherwise $(k_0g)^{\mon}$ modulo $p$ is separable or has exactly one double root and two
simple roots, and $\Theta_B$ modulo $p$ is cyclic. For each fixed $(I(g),J(g))$ there are
$O_\epsilon(R^\epsilon)$ such pairs.
\end{lemma}

\begin{proof}
First count the forms $g$. Their splitting fields have degree at most $24$ and are unramified outside
$\Delta(g)$, as simple projective roots lift over the maximal unramified extension. The first estimate of
\cite{AAC} with $m_0=|\Delta(g)|\ll R^6$ gives $R^{o(1)}$ fields, each with boundedly many rational projective
classes. Numbering the roots and fixing the Galois permutations (boundedly many choices), the cross ratio $z$
takes boundedly many values, since $I(g)^3/\Delta(g)$ is a fixed nonconstant rational function of $z$ of bounded
degree (on $xy(x-y)(x-zy)$ it is $(1-z+z^2)^3/[z^2(1-z)^2]$). Equal cross ratios of numbered roots give a unique
projectivity, rational by equivariance on three points; equality of both invariants then allows at most two
scalar multiples of the form, the invariants not both being zero.

For each rational orbit count local cosets of transformations giving allowed integral forms, modulo integral
projectivities on the output: vertices of the tree of $\PGL_2(\Q_p)$, the homothety classes of
lattices of rank two, neighbors being sublattices of index $p$. By elementary divisors two vertices are
joined by the path of substitutions $(x,y)\mapsto(p^ix,y)$ divided by $p^{2i}$, in suitable integral coordinates,
and integrality at both ends gives it along the path, coefficient valuations being linear in $i$.

A neighbor is integral only in the direction of a multiple root modulo $p$, the last two coefficients in the
corresponding basis being divisible by $p^2$ and $p$. For $p>S$ there is none if $p\nmid\Delta(g)$. If
$p\mid\Delta(g)$, the allowed initial form has exactly one double root, so $I(g)$ is a unit (put the double root
at $0$). This excludes a zero form or triple root at intermediate vertices, leaving at most two
directions and no later branching. Distance $s_0$ forces $p^{s_0}\mid\Delta(g)$: at the start the last two
coefficients are then divisible by $p^{2s_0}$ and $p^{s_0}$, and the discriminant vanishes when both are zero.

So there are at most $1+v_p(\Delta(g))$ vertices at such $p$, and for $p\le S$ the ball of radius $k_1$ suffices.
Transformations with identical local cosets differ by an integral projectivity (clear denominators to a primitive
matrix and check the determinant). By the divisor bound the product of local counts is $R^{o(1)}$.
Each integral orbit gives boundedly many forms in \eqref{eq:III.1}: normalized root configurations lie in a
compact set of quadruples of distinct points of $\mathbb P^1$, projectivities between them
are bounded by their action on triples, and the integral group is discrete.

Fix $g$ and let $L_g=\Q[x]/((k_0g)^{\mon}(x,1))$, an \'etale algebra. Via $\Theta_B$, $\Q^4$ is free of rank one over
$L_g$, and by self-adjointness and trace duality its pairing is $\Tr_{L_g/\Q}(\mathfrak uxy)$ for
some $\mathfrak u\in L_g^\times$, determined up to squares by the choice of generator. Outside $2\Delta((k_0g)^{\mon})$
the order $\Z_p[\Theta_B]$ is \'etale and maximal and the lattice is a principal fractional ideal, so unimodularity
gives even valuations of $\mathfrak u$. The number of possible square classes is at most
\[
 2^{4\omega(2\Delta((k_0g)^{\mon}))}\prod_i|\mathcal O_{L_{g,i}}^\times/\mathcal O_{L_{g,i}}^{\times2}|\,\#\Cl(L_{g,i})[2]
 =R^{o(1)},
\]
with $L_{g,i}$ the field factors of $L_g$ and $\omega$ the number of prime divisors: for fixed parities, ratios have
square principal ideals, and ideal square roots give the class group factor, with kernel the units modulo squares. Dirichlet's unit theorem bounds the unit factors, and $|\Delta(L_{g,i})|\le
|\Delta((k_0g)^{\mon})|\ll R^{12}$, so the second estimate of \cite{AAC} applies.

Fix $\mathfrak u$ and count self-dual stable lattices locally. For $p>S$, $p\nmid a$, a cyclic basis
modulo $p$ lifts (its determinant is invertible), so the lattice is $x\mathfrak o$ with $\mathfrak
o=\Z_p[\Theta_B]$. Self-duality means $\mathfrak ux^2\mathfrak o=\mathfrak o^\vee$ (trace dual), and two solutions
differ by $z$ with $z^2\in\mathfrak o^\times$, modulo $\mathfrak o^\times$. This gives one lattice for maximal
$\mathfrak o$, and at most $16\cdot16$ otherwise: in the map to $\mathfrak o^\times/\mathfrak o^{\times2}$ the
kernel is bounded by the number of square roots of unity in $L_g\otimes\Q_p$, and the image has size at most $16$,
as the kernel of reduction to the product of residue fields is pro-$p$ for odd $p$ and there are at most four
factors. Nonmaximality requires $p\mid\Delta(g)$. At $p>S$ dividing $a$, the simple unit eigenvalue splits off
integrally by coprime factorization, and $\Theta_B/p$ on the complementary lattice is integral by the rank
condition, with separable characteristic polynomial modulo $p$ by the proof of Lemma~\ref{III.1}; so the lattice is
stable under the maximal order of the product and unique by self-duality.

For $p\le S$, $k_p\coloneqq v_p(\Delta((k_0g)^{\mon}))$ is bounded in terms of $S,k_1,k_0$. For the local
maximal order $\mathfrak O$ and the lattice $\mathfrak L$, $p^{k_p}\mathfrak O\mathfrak L\subset\mathfrak L\subset\mathfrak
O\mathfrak L$ by the discriminant-index formula, and dualizing with respect to $\mathfrak u$ gives $(\mathfrak
O\mathfrak L)^*\subset\mathfrak O\mathfrak L\subset p^{-2k_p}(\mathfrak O\mathfrak L)^*$. As $\mathfrak O\mathfrak L$
is a fractional ideal whose dual exponents are fixed integers minus its valuations, these lie in bounded intervals. So there are boundedly many intermediate lattices; local lattices give a global one by intersection.

Each lattice gives at most one integral orthogonal orbit (choose an isometry to $\mathcal A$). By
\eqref{eq:III.1} and $\Delta((k_0g)^{\mon})=k_0^{12}a^6\Delta(g)$, $\Theta_B/R$ lies in a compact set with
separated eigenvalues, and orthogonal transformations between two such operators are uniformly bounded: over $\mathbb C$ the eigenlines are pairwise orthogonal and nonisotropic, and on this compact
set Euclidean unit eigenvectors have self-pairings bounded away from zero and form uniformly invertible bases. A bounded set contains finitely many integral transformations.
\end{proof}

\begin{lemma}\label{III.4}
The estimate \eqref{eq:III.3} holds, also with uniformly bounded weights, such as the finite-level upper
approximations to the local orbit weights of Lemma~\ref{III.8} on the set where the preliminary constraints hold.
\end{lemma}

\begin{proof}
Remove the pairs with a bad prime $M_0<p\le R^\eta$ and the exceptions of Lemma~\ref{III.2}; by
Lemmas~\ref{III.1} and~\ref{III.2} this costs $O(R^5/M_0)+o(R^5)$, and the rest satisfy the hypotheses of Lemma~\ref{III.3} at all $p>S$. For $p\nmid a$ and
$p^2\nmid\Delta(g)$ no excluded reduction occurs: triple or two double roots force $p^2\mid\Delta(g)$ (Sylvester
corank at least two), and at a noncyclic double eigenvalue the lifted
quadratic block is scalar modulo $p$ with discriminant divisible by $p^2$ (split off the coprime factors over an
unramified extension). For larger $p$ use $F_1,F_2$ directly. A remaining bad prime thus has $p>R^\eta$
and $p^2\mid\Delta(g)$.

By \cite[Proposition~3.16]{BS}, uniformly in $p$, there are $O(Y^{5/6}p^{-3/2})$ canonical integral short models of
elliptic curves over $\Q$ of height less than $Y$ with discriminant divisible by $p^2$. Apply it to
$y^2=x^3-3I(g)x-J(g)$, of height $\ll R^6$ and discriminant a fixed multiple of $\Delta(g)$, made minimal under
scaling: write $(3I(g),J(g))=(w_0^4\bar I,w_0^6\bar J)$ with $w_0$ maximal, so at fixed $w_0$ the height is
$O(R^6/w_0^{12})$, and $w_0\ll R^{1/2}$ by nonsingularity. For $w_0>R^\eta$ even the box gives
$O(R^5\sum_{w_0>R^\eta}w_0^{-10})$. Otherwise every offending prime survives scaling, and the proposition gives
$O(R^5\sum_{w_0}w_0^{-10}\sum_{p>R^\eta}p^{-3/2})=O(R^{5-\eta/2})$. Lemma~\ref{III.3} with $\epsilon<\eta/2$ then
proves \eqref{eq:III.3}.
\end{proof}

At each place $v$ put $d\mu_v\coloneqq|a|_v^{-6}\,da\,dB$.

\begin{lemma}\label{III.5}
Let $k_0=1$. Keep \eqref{eq:III.1} and, at $p>S$, the preliminary constraints, including integrality of $a$,
$B$, $g$; at $p\le S$ allow instead $g\in p^{-j}\Z_p^5$ and $B\in p^{-l}\Z_p^{10}$ (fixed $j,l\ge0$) with
$|v_p(a)|,|v_p(\Delta(g))|\le k_1$. Let $\varpi$ be a continuous compactly supported real weight on
\eqref{eq:III.1} in the coordinates $(a/R,B/R)$, and $\varpi_p$ ($p\le S$) bounded nonnegative locally constant
weights on these capped sets. Then $R^{-5}$ times the sum of $\varpi\prod_{p\le S}\varpi_p$ over the rational pairs
$(a,B)$ satisfying these conditions with no bad prime $p>S$ tends to
\begin{equation}
 \int\varpi\,d\mu_\infty\ \prod_{p\le S}\int\varpi_p\,d\mu_p\ \prod_{p>S}c_p,
 \qquad c_p=1+O(p^{-2}), \label{eq:III.4}
\end{equation}
as $R\to\infty$ with all parameters fixed, where $c_p$ is the
$\mu_p$-measure of the set where the preliminary constraints hold at $p$ and $p$ is not bad. For weights
approximated from below by such weights the same holds as a lower limit.
\end{lemma}

\begin{proof}
Multiplying $(a,B)$ by $N_S\coloneqq\prod_{p\le S}p^{\max(j,l)}$ multiplies $g$ by $N_S$ and $\Delta(g)$ by
$N_S^6$. The new pairs are integral, satisfy \eqref{eq:III.1} and enlarged caps, and have exactly the original rank,
divisibility and badness conditions at all $p>S$. Conversely, pull the
conditions back to the integral lattice and divide back. The Jacobian for $d\mu_v$ is
$|N_S|_v^{11-6}=|N_S|_v^5$, with product one over all places.

Apply Lemma~\ref{III.1} with the condition that no $S<p\le M_0$ be bad, read modulo a fixed power of $p$ at
$p\parallel a$ by the cap $v_p(a)=1$. By the count of the rank cone, the omitted factors are the measures
$1-p^{-2}$ of the preliminary constraints. For bounded weights, Lemma~\ref{III.4} makes the difference from the
fully sieved sum negligible as $M_0\to\infty$ after $R\to\infty$. The densities in the proof of
Lemma~\ref{III.1} give $c_p=1-p^{-2}-O(p^{-2})$; integration over real boxes and uniform approximation give
continuous weights.
\end{proof}

\section{The lower bound when \texorpdfstring{$T$}{T} has at most one element}\label{sec:small}\label{sec:III}\label{low}

In this section we determine the means of $Q(h)$ and $h^2$ on the family of $(K,\alpha)$ in $F_{\W^\sigma}(X)$
with $T(K,\alpha)=T$ when $s=|T|\le1$, $T=\{2\}$ included; $m=m_\sigma$ is the mass of the unramified local
condition at infinity and $\mathbb E_X$ the average over the family. An $\F_2$-vector space of order $h$ has $Q(h)$
ordered pairs $(\xi,\zeta)$ with $\xi\ne0$, $\zeta\notin\langle\xi\rangle$, so
\[
 h^2=1+3(h-1)+Q(h).
\]
For $s\le1$ the map $\ell$ of Proposition~\ref{II.1b} vanishes, its image having even weight, so
$\Cl_2(K)^*=\mathcal V=\ker\pi$ and \eqref{eq:II.2} bounds the upper limit of $\mathbb E_XQ(h)$ by $8m^2/4^s$. We
prove the matching lower bound by counting pairs of classes in two split orbit problems, quartic forms $g$ under
$G_1=\PGL_2$ and quaternary forms $B$ with $\det(x\mathcal A+yB)=g^{\mon}(x,y)$ under $G_2=\PSO_{\mathcal A}$, with
the same local subgroup at both stages.

\subsection{Families of fields with prescribed local Selmer conditions}\label{sub:III.2}

Fix $n>1$, let $f=nx^3+bx^2y+cxy^2+dy^3$ with $0\le b<3n$ be the form of $(K,\alpha)$, so $K=\Q[x]/(f^{\mon})$, and
let $w(T)>0$ and $s\le1$. Let $F_T(X)$ be the set of $(K,\alpha)\in F_{\W^\sigma}(X)$ with $T(K,\alpha)=T$, and for a
subfamily $\mathcal C$ put $\mathcal C(X)=\mathcal C\cap F_T(X)$.

\begin{lemma}\label{III.6}
For integers $k_2,N_2\ge1$ there is a finite set $\mathfrak C(k_2,N_2)$ of pairwise disjoint auxiliary families
$\mathcal C\subset F_T$ in the sense of Definition~\ref{def:aux}, each with two auxiliary primes $\delta,\delta'$ and
consisting of fields with Galois group $S_3$, such that
\[
 \lim_{k_2\to\infty}\limsup_{N_2\to\infty}\limsup_{X\to\infty}\frac1{\#F_T(X)}
 \sum_{F_T(X)\setminus\bigcup_{\mathcal C\in\mathfrak C(k_2,N_2)}\mathcal C(X)}h^2=0.
\]
For $(K,\alpha)\in\mathcal C$ let $E$ be the twist of $E_f$ by the prime $\delta$ of $\mathcal C$, so $E[2]=E_f[2]$;
there is a Selmer structure $\mathcal S=(\mathcal S_v)_v$ with $\mathcal S_v$ in the Kummer image of $E$ over $\Q_v$
and $\Sel_{\mathcal S}(E)=\mathcal V$, for which
\begin{equation}
 r_v\coloneqq\frac{|\mathcal S_v|}{|E[2](\Q_v)|}=\begin{cases}m,&v=\infty,\\ 1/2,&v\in T,\\1,&\text{otherwise}.\end{cases}
 \label{eq:III.5}
\end{equation}
An injective map $(K,\alpha)\mapsto z=(z_1,z_2)\in\Z^2$ on $\mathcal C$, with $E\cong E^{z}$, has closed local
images $\Lambda_p\subset\Z_p^2$, of volumes $\varrho_p\coloneqq\vol(\Lambda_p)$, and real region $\Omega$ for $(z_1/R^2,z_2/R^3)$, where $R=X^{1/6}$, and
$N_{\mathcal C}(X)\coloneqq\#\mathcal C(X)$ satisfies
\begin{equation}
 N_{\mathcal C}(X)\sim R^5\area(\Omega)\prod_p\varrho_p. \label{eq:III.6}
\end{equation}
\end{lemma}

\begin{proof}
Fix $b$, impose $v_p(\Delta(f))\le k_2$ at $p\mid n$, and refine into residue conditions on which the unit square
classes of Lemma~\ref{II.2} at these primes are constant. On each, take the auxiliary families of
Definition~\ref{def:aux} for $N_2$ sets $P^{(k)}=\{\delta,\delta'\}$ of two primes, with $\delta$ in the prescribed
unit classes, $f^{\mon}$ being required irreducible modulo $\delta$ and separable with factors of degrees $1,2$ modulo
$\delta'$, and split finite Boolean combinations of tests into disjoint products of local residue conditions. Such a
pair gives irreducibility and a transposition, hence the group $S_3$. By the proof of Lemma~\ref{II.3} each pair has
these factorizations with conditional density at least $16/125$, and by \eqref{eq:II.4} a fixed finite congruence
condition $\mathcal C'$ carries normalized upper $h^2$-weight at most
$15\cdot16^{\omega(n)}\dens_{F_T}(\mathcal C')$. As $X$, then $N_2$, then $k_2$ tend to infinity, the failure densities
decay geometrically and those excluded by the valuation bound tend to zero. The deleted sets contain the cyclic
fields, contributing $o_n(R^5)$ to the sum of $h^2$ by Lemma~\ref{II.3}.

Let $E\colon y^2=\delta f^{\mon}(x)$, with the nonzero points of $E[2]$ identified with the roots, $L_p(\delta)$ its Kummer
image, $\mathcal S_p=L_p(\delta)\cap U_p$ and $\mathcal S_\infty=0$. At $p\mid n$ the chosen unit class gives $\mathcal
S_p=\ker(\ell_p\colon U_p\to\F_2)=\mathcal K_p$, of index two, if $p\in T$, and $\mathcal S_p=U_p$ otherwise; at the
inert prime $\delta$, $U_\delta=0$; at the other $p\nmid n$ the twist is a unit and $\mathcal S_p=U_p$ by
Lemma~\ref{II.2}. As $|U_p|=|E[2](\Q_p)|$ by Lemma~\ref{II.1} and $|E[2](\R)|\in\{4,2\}$, this gives \eqref{eq:III.5},
also at $2$. The classes of $\mathcal V$ are those unramified at all finite places and trivial at infinity, and
$\mathcal S$ adds $\ker\ell_p$ at $p\in T$, so $\Sel_{\mathcal S}(E)=\ker\ell=\mathcal V$, the condition at $p\in T$
remaining part of $\mathcal S_p$.

For a root $\alpha$ of $f^{\mon}$, substitution shows that $\delta(9\alpha+3b)$ is a root of
$x^3-(I'_0/3)x-J'_0/27$, $(I'_0,J'_0)=(3^4\delta^2I(f),3^6\delta^3J(f))$, with new ordinate $27\delta y$. Put
$(I',J')=(I'_0/u^4,J'_0/u^6)$ for the largest positive integer $u$ with $E^{I',J'}$ integral, a rational isomorphism
of short models. The root $\delta(9\alpha+3b)/u^2$ is integral with order index $3^6\delta^3n/u^6$ by the
determinant on the power basis, so $u^6\mid3^6\delta^3n$; this is local on maximal \'etale slices, so the finitely
many $u$ are separated by fixed congruence conditions. Put $z=(2^4I',2^6J')$, the normalization of \cite{BS}:
$E^{z}\cong E^{I',J'}$ by scaling by $2$, and $z=(I(g),J(g))$ for the quartic forms $g$ whose double covers
$w^2=g(x,y)$ have Jacobian $E^{z}$. The deletion bound \eqref{eq:II.4} uses instead $(3^4I,3^6J)$
(Section~\ref{sec:count}).

For fixed $b,\delta,u$ the map $(c,d)\mapsto z$ is rational, affine and invertible, its triangular linear part having
determinant $81n^3$ before the diagonal scaling. Let $\Lambda_p$ be the image of the nonsingular maximal local $(c,d)$
satisfying the residue and normalization conditions, those of the subfamily at its own primes included, and $\Omega$
the image of $\W^\sigma$ under $(I,J)\mapsto(2^43^4\delta^2u^{-4}I,\,2^63^6\delta^3u^{-6}J)$, so that the height
condition reads $(z_1/R^2,z_2/R^3)\in\Omega$. Boundaries are null: the finite conditions are clopen on the nonsingular
locus, maximality being a congruence condition by \cite[Lemma 4.33]{BHS}, and $\Delta=0$ is null. Away from finitely many
primes, those dividing $6n\delta u$ included, the affine map and its inverse are integral of unit determinant and
$\Delta(z)/\Delta(f)$ is a unit, so $v_p(\Delta(z))\le1$ gives membership in $\Lambda_p$, an index contributing its
square. Conversely, a pair in $\Q^2$ in every $\Lambda_p$ inverts to coefficients integral at every prime, hence in
$\Z$, satisfying the conditions of the subfamily, its first pair $(\delta,\delta')$ included, and the substitutions
identify the curve and the module of roots everywhere. Formula \eqref{eq:III.6} follows from the counts of maximal
forms with fixed $b$ in the proof of Lemma~\ref{II.3}, area and measures changing by the absolute values of one rational
determinant, with product one. Subfamilies are kept separate even if their images overlap; nonempty open nonsingular
congruence slices have positive density by Lemma~\ref{II.3}.
\end{proof}

\subsection{Counting pairs in two split orbit problems}\label{sub:III.3}

Let $G_1$ act on binary quartic forms as in Section~\ref{sec:sieve}, and $G_2$ on symmetric matrices by
$\gamma\cdot B=\gamma B\gamma^t$, that is, on $\Theta_B=-\mathcal A^{-1}B$ by conjugation. Identifying
$x_1x_4+x_2x_3$ with $\det\bigl(\begin{smallmatrix}x_1&x_2\\-x_3&x_4\end{smallmatrix}\bigr)$, left and inverse right
multiplication act by proper similitudes and induce an isomorphism $\PGL_2\times\PGL_2\to\PSO_{\mathcal A}$, the
kernel being trivial and both dimensions six. Let $G_1(\Z_p)=\PGL_2(\Z_p)$ and $G_2(\Z_p)$ the image of
$\PGL_2(\Z_p)^2$, which preserves the matrix lattices below and agrees with the split integral model at good primes.
Put $\Gamma_i=G_i(\Q)\cap\prod_pG_i(\Z_p)$, take Haar measures $d\gamma$ from rational invariant top forms, and let
$\mathcal F_i$ be a left fundamental domain for $\Gamma_i$ in $G_i(\R)$. By
\cite[\S7.3, (57)]{BSS21}, or its formula for $\PGL_2$ applied twice,
\begin{equation}
 \vol(\mathcal F_1)\prod_p\vol(G_1(\Z_p))=2,\qquad \vol(\mathcal F_2)\prod_p\vol(G_2(\Z_p))=4, \label{eq:III.7}
\end{equation}
unchanged under rational rescaling of the top forms by the product formula.

\begin{lemma}\label{III.7}
Let $\mathcal C$, $E$, $\mathcal S$, $z$ be as in Lemma~\ref{III.6}. Over $k=\Q$ or $\Q_v$ take the first fiber of
quartic forms $g$ with $(I(g),J(g))=z$ and, for $a\ne0$, the second fiber of symmetric $B$ with
$\det(x\mathcal A+yB)=g^{\mon}(x,y)=a^{-1}g(x,ay)$; retain the $G_1(\Q_v)$-orbits, and over these the
$G_2(\Q_v)$-orbits, whose class lies in $\mathcal S_v$. Then each place has exactly one retained orbit
per class of $\mathcal S_v$, with stabilizer of order $|E[2](\Q_v)|$. The rational orbits retained
everywhere inject into $\mathcal V$, at the first stage and, for fixed rational $g$, at the second, and have trivial
stabilizers. The first class is zero if and only if $g$ has a linear factor over $k$. All assertions concern nonzero
discriminant.
\end{lemma}

\begin{proof}
By \cite[Theorem 3.2]{BS}, over a field $k$ of characteristic not $2,3$ the $G_1(k)$-orbits of soluble forms with
invariants $z$ correspond to $E^{z}(k)/2E^{z}(k)$, the forms with a linear factor over $k$ giving zero, $E^{z}$ being
the Jacobian of $w^2=g(x,y)$; by \cite[Proposition 3.3]{BS} the everywhere locally soluble rational orbits correspond
to $2$-Selmer elements, compatibly with localization. The stabilizer is $E^{z}[2]$ \cite[\S3]{BS}, the $2$-torsion
translations of the double cover modulo its involution, and scaling identifies $E^{z}$ with $E$.

At the second stage, by \cite[Corollary 2.8; \S3.1, (18)--(19), Proposition 3.1]{BSS21} in degree four, for a
separable quartic form with $a\ne0$ over a local field of characteristic zero with soluble double cover (the
first-stage condition) the Kummer classes of its Jacobian give distinct rational orbits of pairs with resolvent
$g^{\mon}$ under $\SL_4/\mu_2$, with split first form, which a change of basis of determinant one (sign corrected by a
reflection) carries to $\mathcal A$ with residual group $G_2$. So there is exactly one split orbit for each class of
$\mathcal S_v$. The geometric stabilizer, the even sign changes on the eigenlines of $\Theta_B$ modulo the
simultaneous sign, is $E[2]$ by the description by partitions in \cite[(19)]{BSS21}.

Classes are defined through the transporter from the basepoint fixed below, orbits being taken modulo $G_2$
only: over a field $k$ of characteristic zero a $k$-point of the fiber gives a class in $H^1(k,E[2])$, and equal
classes give the same $k$-orbit, the transporter being modifiable by the stabilizer so as to descend. This holds in
the split fiber by the residual group assertion, compatibly with completion, so for rational $g$ passing the
first-stage conditions a rational second orbit passing all second-stage conditions gives a global class subject to
the same $\mathcal S_v$. In both representations the stabilizer group scheme, being abelian, is unchanged under
transport, and its only rational point is the identity since $f^{\mon}$ is irreducible. Injectivity into
$\mathcal V$ follows from $\Sel_{\mathcal S}(E)=\mathcal V$.
\end{proof}

The basepoint is fixed throughout: with $t$ the image of $x$ in $\Q[x]/(g^{\mon}(x))$, take the basis
$1,t,t^2,t^3$, multiplication by $t$, and the pairing given by the coefficient of $t^3$ in the product, which is the
model of \cite[\S2, (13)--(14)]{BSS21} with unit parameter up to the sign discussed below, and equals
$\Tr(xy/(g^{\mon})'(t))$ by Lagrange interpolation. It is split, of determinant one by its anti-triangular Gram
matrix, and we fix the orientation of this basis when identifying it with $\mathcal A$.

The opposite orientation gives the same local conditions. Over a separable closure a sign change on one eigenline is
an improper isometry commuting with the operator, so the two orientations differ by the cocycle
$\sigma\mapsto\{i,\sigma i\}$ in even subsets of the roots modulo complements, for a chosen root $i$ (empty if
$\sigma i=i$). This is the first class: for the linear series $D_2$ of degree two on $w^2=g$ the covering map
$P_0\mapsto[2P_0-D_2]$ to the Jacobian has fiber over zero the four ramification points, and choosing one identifies
the differences with pairs of roots, as in \cite[Proposition 3.3]{BS}. So reversing the orientation translates the
second class by the first, preserving independence and each local condition where the first class satisfies it; we
fix one global orientation. In the construction following \cite[(12)]{BSS21},
$\pi_3(\zeta_3)=-1$, so the pairing of the unit model can occur with the opposite sign; negating both forms is
induced by the class of $\sqrt{-1}\cdot\mathrm{Id}_4$ in $(\SL_4/\mu_2)(k)$, of determinant one and rational since its
conjugates differ by central signs, so the section represents the same orbit of pairs, up to orientation.

\subsection{Integral orbits at good primes}\label{good}

This local calculation also serves Sections~\ref{sec:VI} and~\ref{sec:VII}.

\begin{lemma}\label{III.7a}
Let $p$ be a sufficiently large prime, $a\in\Z_p\setminus\{0\}$, and $B$ an integral symmetric $4\times4$ matrix
whose $i\times i$ minors are divisible by $a^{i-1}$ for $2\le i\le4$. Write
$\det(x\mathcal A+yB)=x^4+bx^3y+c'x^2y^2+d'xy^3+e'y^4$ and $g=(a,b,c'/a,d'/a^2,e'/a^3)$. Then $g$ is integral,
$\det(x\mathcal A+yB)=g^{\mon}(x,y)$ and $\Delta(g^{\mon})=a^6\Delta(g)$. Assume \textup{(i)} $p\nmid a$ and
$v_p(\Delta(g^{\mon}))\le1$, or \textup{(ii)} $p\parallel a$ and $v_p(\Delta(g^{\mon}))=6$. Then:
\begin{enumerate}[label=(\alph*)]
\item $g$ is soluble and is, up to $G_1(\Z_p)$, the only integral form in its $G_1(\Q_p)$-orbit;
\item in the second fiber of $g$, the symmetric $B_1$ with $\Theta_{B_1}$ of characteristic polynomial
 $a^3g(x/a,1)$, modulo $G_2(\Q_p)$, the admissible matrices (integral, and of rank at most one modulo $p$ in case
 \textup{(ii)}) are soluble and have multiplicity one in each rational orbit, counted with stabilizer weights;
\item the cubic form with invariants $(I(g),J(g))$ is maximal and not totally ramified, and $U_p$ is the whole
 Kummer image, so the unramified condition imposes nothing further on these soluble classes and the local test at
 $p$ reduces to the indicator function of the admissible representatives.
\end{enumerate}
\end{lemma}

\begin{proof}
Expansion in minors gives integrality, and $g^{\mon}=a^{-1}g(x,ay)$ the discriminant scaling (degree six, weight
twelve), so $v_p(\Delta(g))\le1$. At $p>3$ the invariants determine a cubic form, by inverting the invariant formulas
on a fixed trace slice after undoing fixed unit scalings, of discriminant equal up to a unit by
$\Delta=(4I^3-J^2)/27$; it is maximal, an index contributing its square, and not totally ramified, tame total
ramification giving discriminant exponent two, so any local cubic condition admitting all such forms accepts it. As
$p\nmid n$, $U_p$ lies in the Kummer image of every unit twist by Lemma~\ref{II.2} and has order $|E[2](\Q_p)|$ by the
proof of Lemma~\ref{II.1}, the order of the Kummer image for odd $p$, since doubling is bijective on a small open
pro-$p$ subgroup and has kernel and cokernel of equal order on the finite quotient. This proves (c).

The curve $w^2=g(x,y)$ has a smooth $\Q_p$-point: for unit discriminant its reduction is smooth of genus one, with
a point by the Hasse--Weil bound $|\#C(\F_p)-(p+1)|\le2\sqrt p$; for valuation one the reduction has one double and
two simple roots, as a triple root or two double roots give the Sylvester matrix corank at least two modulo $p$
(after moving infinity off the roots), forcing $p^2$, and removing the squared linear factor leaves a smooth conic
with $p+1$ points over $\F_p$, at most two over the removed root; smooth points lift by Hensel's lemma. By elementary
divisors a nonintegral change of variables is, up to integral ones, $\operatorname{diag}(p^i,1)$, $i\ge1$, with
determinant factor $p^{-2i}$, and integrality would make the last two coefficients divisible by $p^2$ and $p$, hence
$p^2\mid\Delta$ (at the double root the constant coefficient has valuation at least two; equivalently, the
discriminant modulo the constant coefficient contains the square of the linear coefficient). This proves (a).

For (b), let $\Theta=\Theta_B$, self-adjoint for $\mathcal A$, and $\mathfrak L$ the standard self-dual lattice. In
case (i) $\Z_p[\Theta]$ is maximal by the discriminant bound. In case (ii) the characteristic polynomial reduces to
$x^3(x+b)$, $b$ a unit, the root of $g$ at infinity being simple; the coprime factors give an orthogonal integral sum
of ranks one and three (Hensel's lemma, idempotents), $\Theta\equiv0\pmod p$ on the ternary summand by the rank
condition, and $\Theta/p$ generates an \'etale order there, the resultant of the factors being a unit and division of
the three roots by $p$ removing exactly $p^6$ from their discriminant. So $\mathfrak L$, and every admissible lattice,
is stable under the maximal order $\mathfrak O$ (generated in case (ii) by the idempotents and $\Theta/p$ on the
ternary part), some factor of which is unramified (in case (i) with valuation one, a simple residual factor).

The rational space is free of rank one over the quartic algebra, and an $\mathfrak O$-stable lattice is a fractional
ideal, principal on every factor. A rational transporter in $G_2$ between admissible matrices is represented by a
proper similitude, by $\mathrm{GSO}\to\PSO$ and Hilbert's Theorem 90. Pulling back the second lattice gives
$\mathfrak u\mathfrak L$, with dual $\mathfrak u^{-1}\mathfrak L$ by self-adjointness and homothetic to its dual by
the multiplier or its inverse. Thus $2v_i(\mathfrak u)=e_ik_3$ for one integer $k_3$, with $e_i$ the ramification
indices and $v_i$ the normalized valuations of the factors; an unramified factor makes $k_3$ even, so $\mathfrak
u\mathfrak L=p^{k_3/2}\mathfrak L$, and scaled to preserve $\mathfrak L$ the similitude has unit multiplier, so the
transporter, and likewise any stabilizer, lies in $G_2(\Z_p)$. Hence the second multiplicity, the sum over integral
orbits of the ratios of rational to integral stabilizer orders as in \cite[\S7.2]{BSS21}, is one.

For solubility, two such integral matrices in the fiber are conjugate by a special orthogonal transformation over the
maximal unramified extension: identified with $\mathfrak O$, their forms are $\Tr(\mathfrak d_ixy)$ by self-adjointness
and nondegeneracy of the trace, with $\mathfrak d_i\mathfrak O$ the trace dual of $\mathfrak O$ by unimodularity; the
unit $\mathfrak d_1/\mathfrak d_2$ becomes a square after adjoining square roots of residues in each factor (Hensel's
lemma), multiplication by its square root intertwines the operators, and negating an unramified summand of degree
one, after splitting the unramified factors, adjusts the determinant. So, relative to one such orbit, the rational
orbits inject into $H^1_{\ur}(\Q_p,E[2])$, the transporter cocycle being trivial on inertia and cohomologous cocycles
giving rationally conjugate matrices. The geometric stabilizer is $E[2]$ by \cite[Corollary 2.8, \S3.1, (19)]{BSS21},
and the unramified group, the Frobenius coinvariants of the inertia invariants, has order $|E[2](\Q_p)|$.

Conversely, for $g$ separable, primitive, with $a\ne0$ and soluble by (a), \cite{BSS21} gives distinct split
rational orbits for all classes in $E^{z}(\Q_p)/2E^{z}(\Q_p)$, with integral representatives special at the leading
coefficient for large $p$: \S3.1, (18) is injective into orbits of pairs, Proposition 3.1 gives a split first form,
Theorem 3.2 with \S3.2.1 gives integral pairs arising from primitive $g$ for $p>4$, and Theorem 4.2 gives special
representatives after multiplying the second matrix by $3$, undone at these primes. The fixed scaling $(k_0g)^{\mon}(x,y)=g^{\mon}(x,k_0y)$ multiplies the second matrix by a unit and keeps
solubility of $w^2=g$. The integral unimodular first form of determinant one is split over $\Z_p$, its reduction being
split in dimension four with square determinant and a hyperbolic basis lifting by smoothness at odd $p$; a
reflection adjusts the orientation. The Jacobian is the invariant elliptic curve in the normalization of the
descent. These soluble orbits attain the upper bound on their number, proving (b).
\end{proof}

\subsection{Local orbit weights}\label{sub:weights}

We use the change of variables for orbits in the following form (\cite[Proposition 3.12 and Remark 3.14]{BS};
\cite[Theorem 5.2]{BSS21} for nonzero discriminant). The rational polynomial sections are
$x^3y-(I/3)xy^3-(J/27)y^4$ and the power basis model, whose anti-unitriangular Gram matrix is reduced to $\mathcal A$
over the polynomial ring over $\Q$ by pairing the first and last vectors, subtracting half the norm of the last times the
first from the last, projecting the middle vectors orthogonally, and repeating. For nonzero discriminant the
geometric fibers are single orbits (move a root to infinity, remove the $x^2y^2$-coefficient and normalize the
$x^3y$-coefficient; or take orthogonal eigenbases), stabilizers are finite, and the invariant map is submersive by the
sections and transitivity; the second invariants are the nonleading coefficients of $\det(x\mathcal A+yB)$ (also by
restriction to diagonalizable operators). Contracting additive volume by the infinitesimal action of a rational basis
of the Lie algebra gives a form whose ratio to the product of the differentials of the invariants is constant on
orbits and, on the section, a polynomial in the invariants of weight the dimension minus the sum of the invariant
degrees, namely zero. This gives a rational constant $\mathcal J_i\ne0$; dividing a local analytic change of
variables by the local stabilizer order, the number of preimages under the orbit map, gives the formula on rational
local orbits. The argument applies with bounded denominators, uses finite stabilizers only off the discriminant
locus, and over a splitting field gives the constant of a twisted representation, rational since the ratio is
defined over $\Q$.

\begin{lemma}\label{III.8}
Fix $\mathcal C$ and $S$ beyond its exceptional primes and those of Lemmas~\ref{III.1}--\ref{III.4}
and~\ref{III.7a}. For $p\le S$ let $\mathcal X_{1,p}=p^{-j}\Z_p^5$ and $\mathcal X_{2,p}=p^{-l}\Z_p^{10}$; for $p>S$
let them be the integral lattices, with $\rk(B\bmod p)\le1$ when $p\parallel a$. For $x=g$ or $B$ put
\[
 \mathfrak q_{i,p}(x)=\#\{G_i(\Z_p)\gamma:\gamma\in G_i(\Q_p),\ \gamma x\in\mathcal X_{i,p}\},
 \qquad\varpi_{i,p}(x)=1/\mathfrak q_{i,p}(x),
\]
with $g$ fixed for $i=2$, and $\varpi_{i,p}=0$ off the domain or where the local condition fails, the first including
$z\in\Lambda_p$, the second weight being used only where the first condition holds. Then:
\begin{enumerate}[label=(\alph*)]
\item for $p>S$, on pairs satisfying the preliminary constraints for which $p$ is not bad,
 $\varpi_{1,p}\varpi_{2,p}=1$;
\item for $p\le S$, $\varpi_{1,p}\varpi_{2,p}$ restricted to $|v_p(a)|,|v_p(\Delta(g))|\le k_1$ is bounded and
 locally constant, so Lemma~\ref{III.5} applies for fixed parameters, and its integral $\beta_p(j,l,k_1)$ against
 $d\mu_p$ satisfies, with $\mathcal J_i\in\Q^\times$ the constants of \cite[Theorem 5.2]{BSS21},
 \begin{equation}
 \lim_{j\to\infty}\lim_{l\to\infty}\lim_{k_1\to\infty}\beta_p(j,l,k_1)
 =|\mathcal J_1\mathcal J_2|_p\,\vol(G_1(\Z_p))\vol(G_2(\Z_p))\,r_p^2\varrho_p. \label{eq:III.8}
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), the rank condition at $p\parallel a$ makes the $i\times i$ minors divisible by $p^{i-1}$, by multilinearity
after lifting a rank-one matrix. If $p\nmid a$ then $v_p(\Delta(g^{\mon}))\le1$, and if $p\parallel a$ it is six:
the cases of Lemma~\ref{III.7a}, which applies to the cubic of Lemma~\ref{III.6} since $n,\delta,u$ are units at
$p>S$. The inverted coefficients are maximal by Lemma~\ref{III.6}, and $U_p=L_p(\delta)$ for odd $p$, so nothing further is
imposed and both multiplicities are one. At the first stage a nonintegral projectivity between integral forms would
force $p^2\mid\Delta(g)$ by the diagonal substitution, excluding nonintegral stabilizers too; at the second,
Lemma~\ref{III.7a} uses exactly the rank condition at $p\parallel a$.

For (b), the domains at $p\le S$ are $G_i(\Z_p)$-invariant. The number of cosets is positive and finite on each orbit
of nonzero discriminant meeting the domain, independent of the representative, and by the double coset decomposition
equals the sum over $G_i(\Z_p)$-orbits in the domain of the ratios of rational to integral stabilizer orders. It is
bounded uniformly on the caps: for $G_1$ the diagonal decomposition of Lemma~\ref{III.3}, after multiplying both
forms by $p^j$, bounds the distance by $v_p(p^{6j}\Delta(g))$; for $G_2$ the operators in the domain are bounded and have characteristic
discriminant $a^6\Delta(g)$ bounded away from zero, and projective isometries between two of them range over a
compact set. Indeed, for convergent source and target pairs, over a fixed finite splitting extension of the limiting
eigenvalues Hensel's lemma gives continuous roots and eigenvectors, the eigenlines being nonisotropic, with norms
one after a further fixed finite extension (squares form an open subgroup); the lift to an isometry over the
algebraic closure involves only sign choices, so is bounded with bounded inverse, and rational points are closed in
the compact projective image. So finitely many cosets occur, the test of each is clopen, and the caps on
$a,\Delta(g)$ multiply the weight separately.

The local conditions are locally constant for nonzero discriminant. Over a fixed finite extension the roots vary by
Hensel's lemma with unchanged permutation action, identifying the $2$-torsion modules and inertia kernels; the classes
in both orbit spaces are locally constant, by lifting a transporter from a continuous local section (the quartic with
a simple root at infinity, the power basis trace model) over a finite Galois extension, the orbit map in the fiber
having invertible differential (finite \'etale stabilizer, equal dimensions), so that the implicit function theorem
gives nearby transporters and locally constant cocycles. The pairing $\Tr(xy/(g^{\mon})'(t))$ is split, $1,t$
spanning a totally isotropic plane, with a local continuous isometry to $\mathcal A$ in the chosen orientation, and
the identification of the $2$-torsion by partitions varies continuously. The Kummer subgroups are locally constant:
lift representatives off the $2$-torsion by varying their ordinates, keeping the square classes of their differences
from the roots, the order of the Kummer image being fixed, with ratio $|2|_p^{-1}$ to that of the $2$-torsion, by the
formal logarithm on a small open subgroup (or by the local doubling formula of Section~\ref{sec:count}). So are the conditions $z\in\Lambda_p$, and
finite residue refinement on the compact capped sets suffices, also at $2$.

For the integral, let $k_1\to\infty$ first by monotone convergence, omitting the null loci $\Delta=0$, $a=0$. By
\cite[Theorem 5.2]{BSS21}, over $\R$ and $\Q_p$ integration equals $|\mathcal J_i|_v$ times integration over the
invariants of the sum over rational orbits of the group integral of the test over the rational stabilizer order, the
measures being those of the coefficient lattices and of the same rational forms at all places. The invariants are
$(I(g),J(g))$, of degrees $2,3$ in five coordinates, and the nonleading coefficients of $g^{\mon}$, of degrees
$1,2,3,4$ in ten; the degree sums equal the dimensions. This is the formula over a field, for compact tests and then by nonnegative exhaustion. At fixed $a$
the second coefficient substitution has determinant $a^6$, cancelling $|a|_p^{-6}$ and leaving $dg$. For an orbit satisfying its local condition, the group integral of
$\varpi_{i,p}$ is $\vol(G_i(\Z_p))$ if the orbit meets the domain and zero otherwise, the $\mathfrak q_{i,p}$ cosets each
having volume $\vol(G_i(\Z_p))$ by unimodularity. So for fixed $g$ the second orbital sum divided by stabilizer orders increases to
$\vol(G_2(\Z_p))r_p$ as $l\to\infty$, since each class of $\mathcal S_p$ has a rational representative by
Lemma~\ref{III.7} and every rational matrix eventually lies in the domains; fixing $j$ permits this limit inside the
remaining nonnegative integral. Likewise for $g$ as $j\to\infty$, each orbit contributing $\vol(G_1(\Z_p))/|E[2](\Q_p)|$
once it meets the domain; the set $a=0$ is, on each first orbit, the locus where a varying projective direction is a
root, of Haar measure zero. The sum over classes is $\vol(G_1(\Z_p))r_p$, and integration over $z\in\Lambda_p$ gives
\eqref{eq:III.8}. In particular, for $T=\{2\}$ the two stages together give $r_2^2=1/4$.
\end{proof}

\subsection{The lower bound}\label{sub:III.4}

\begin{lemma}\label{III.9}
Fix $\mathcal C$, $S,j,l,k_1$ and the compact range \eqref{eq:III.1}. Among the pairs $(a,B)$ of Lemma~\ref{III.5}
with no bad prime $p>S$ satisfying all local conditions of Lemma~\ref{III.7}, those whose first class $\xi$ and second class $\zeta$
satisfy $\xi=0$ or $\zeta\in\langle\xi\rangle$ number $o(R^5)$, also with uniformly bounded weights.
\end{lemma}

\begin{proof}
At a large prime $p>S$ restrict to $p\nmid a$, of relative preliminary mass $(1-1/p)/(1-1/p^2)$, so that
$B$ is uniform modulo $p$; we use two conditions modulo $p$ of proportion bounded below uniformly in $p$.

The first requires $g^{\mon}$ irreducible modulo $p$; there are $(p^4-p^2)/4$ such monic quartics, by counting
elements of degree four of $\F_{p^4}$. For each, multiplication by $t$ is self-adjoint for the pairing
$\Tr(xy/(g^{\mon})'(t))$, since $\Tr(t^i/(g^{\mon})'(t))$ is $0$ for $i<3$ and $1$ for $i=3$ by interpolation, so the pairing is nonsingular
with an isotropic plane, hence split.
Conjugation by $G_2(\F_p)$, of order $(p(p^2-1))^2$, with geometric stabilizer of order four, gives $\gg p^6$ of the
$p^{10}$ matrices $B$. As $p\nmid a$, $g$ then has no rational root, so $\xi\ne0$.

The second uses the $\binom p4$ split monic quartics with distinct roots $r_i$ and excludes the zero second orbit:
in the ordered eigenbasis of the trace model, with norms $1/(g^{\mon})'(r_i)$, multiply exactly two norms by a fixed
nonsquare. The new form is split, since over an odd finite field the determinant square class determines a
nonsingular form of fixed dimension (alternatively, a nonsingular binary diagonal form represents every nonzero
value, two sets of $(p+1)/2$ translates of squares meeting; diagonalize successively), and its determinant changes by
a square; transport to $\mathcal A$ and take its $G_2(\F_p)$-orbit, of $\gg p^6$ points. The four norm square classes
do not all change by one scalar, so not even a similitude intertwines the operator with the trace model. Any integral
lift has four orthogonal integral rank-one summands, by the eigenprojectors of its separable split reduction, with
unit norms in the prescribed relative square classes; the reference pair is the unit power basis model of the
convention after Lemma~\ref{III.7}, and a common scalar would not change the condition. A projectively rational
conjugacy is represented by a similitude, for example through the two projective factors of $G_2$, which the
nonsquare ratios exclude over $\Q_p$ by reduction of unit square classes; orientation cannot repair this, a sign on
one eigenline reversing it in the split case. As $g$ has a root in $\Q_p$, $\xi$ is zero at $p$, and so would be both
elements of $\langle\xi\rangle$, contrary to the condition.

Use disjoint finite sets of primes for the two conditions, drop the conditions on bad primes and classes (keeping the
preliminary constraints, caps and compact range), and require failure at every prime of one set. Lemma~\ref{III.1}, after clearing denominators as in Lemma~\ref{III.5}, bounds the normalized upper limit by
$O((1-c)^{N'})$ for a set of $N'$ primes and an absolute $c>0$, the other preliminary factors being at most one and
the residue conditions keeping their proportions under the unit substitution. The union bound and
$N'\to\infty$ give the lemma.
\end{proof}

\begin{lemma}\label{III.10}
For each subfamily $\mathcal C$ of Lemma~\ref{III.6} of positive density,
\begin{equation}
 \liminf_{X\to\infty}\frac1{N_{\mathcal C}(X)}\sum_{(K,\alpha)\in\mathcal C(X)}Q(h)\ \ge\ 8m^2\prod_{p\in T}r_p^2.
 \label{eq:III.9}
\end{equation}
\end{lemma}

\begin{proof}
Let $0\le\psi\le1$ be continuous with compact support in the interior of $\Omega$ off $\Delta=0$, and put
$z_R=(z_1/R^2,z_2/R^3)$, $g_R=g/R$, $B_R=B/R$. On each real first orbit of class zero over the support let
$\varphi_1(g_R)\ge0$ be a continuous kernel of integral one along $G_1(\R)$, and $\varphi_1=0$ on other orbits. Take
compact measurable $\mathcal F'_i\subset\mathcal F_i$; their $\Gamma_i$-translates are disjoint up to null sets, so
translates of their interiors are counted at most once. Let $0\le\mathfrak t_{\epsilon_1}\le1$ be continuous, zero on
$[-\epsilon_1,\epsilon_1]$ and one outside $(-2\epsilon_1,2\epsilon_1)$, and over the resulting first support let
$\varphi_2(g_R,B_R)$ be a continuous kernel of integral one along $G_2(\R)$ on the zero orbit only. The second
polynomial is the monicization of $g_R$, as scaling $a,B$ together scales $g$ by the same factor, and the real
classes are unchanged by this positive scaling: the double covers are identified by scaling the ordinate by a square
root, the roots of the monicized polynomial scale together, and the trace section scales up to isometry and a
positive scalar (or use continuity from scale one).

For the kernels, at a point of a zero orbit sum a compact continuous bump of integral one on the group over the
transformations carrying a local continuous section, over a compact base patch, to the point, and divide by the real
stabilizer order; by invariance the group integral is one. Sections exist since the orbit maps are submersive, as in
\cite[(38)]{BSS21}, a compact group support over a compact section has compact image, and the finitely many
transporter branches vary continuously; extend over slightly larger patches, cut off, and use a partition of unity
in the base. So the first translated kernel has compact support over the prescribed $z_R$, and
$\mathfrak t_{\epsilon_1}$ makes the base of the second compact, of nonzero discriminant. The real weight of a pair is
\begin{equation}
 \varpi=\psi(z_R)\,\mathfrak t_{\epsilon_1}(a/R)
 \int_{\mathcal F'_1}\varphi_1(\gamma^{-1}g_R)\,d\gamma
 \int_{\mathcal F'_2}\varphi_2(g_R,\gamma'^{-1}B_R)\,d\gamma', \label{eq:III.10}
\end{equation}
bounded and supported in \eqref{eq:III.1} in scaled coordinates, as $\Delta(g)/R^6$ is bounded away from zero. Use
the local weights of Lemma~\ref{III.8}, with caps at $p\le S$, and at $p>S$ the preliminary constraints and no bad prime. Pairs of nonzero weight invert to elements of $\mathcal C$ by Lemma~\ref{III.6}; Lemma~\ref{III.9}
removes dependent pairs at negligible cost.

The remaining weighted sum is at most the number of independent pairs. Fix a rational $g$ with $\xi\ne0$. At most
$\prod_p\mathfrak q_{2,p}$ of the $\Gamma_2$-orbits in a rational second orbit meet the domains, since for rational
transformations from a fixed representative equality of all local cosets forces the quotient into $\Gamma_2$; this
finite product is constant on representatives in the domains. Within one $\Gamma_2$-orbit the second integral in
\eqref{eq:III.10} sums to at most one, the rational stabilizer being trivial, the translates
$\gamma^{-1}\mathcal F'_2$ disjoint up to null sets and the kernel of integral one over the group; dropping other
restrictions only enlarges a nonnegative sum. So each rational second orbit contributes at most one, and by
Lemma~\ref{III.7} $g$ has at most $h-2$ second classes outside $\langle\xi\rangle$, whatever its representative.
The same argument for first orbits, with $\prod_p\mathfrak q_{1,p}$ and $\psi,\mathfrak t_{\epsilon_1}\le1$, and
the at most $h-1$ nonzero first classes bound the weighted count by $(h-1)(h-2)$ for each $(K,\alpha)$ (for $h=1$ there is no first
class).

Apply \eqref{eq:III.4} with \eqref{eq:III.10} and Lemma~\ref{III.8}: for fixed compact choices and $S,j,l,k_1$, the
lower limit of the number of independent pairs divided by $R^5$ is at least
\[
 \Bigl(\int\varpi\,d\mu_\infty\Bigr)\prod_{p\le S}\beta_p(j,l,k_1)\prod_{p>S}c_p,
\]
$M_0$ having been removed after $X\to\infty$. Let $k_1$, then $l$, then $j$ tend to infinity by \eqref{eq:III.8},
then $S\to\infty$; the product over $p>S$ tends to one and the others converge by \eqref{eq:III.6}, \eqref{eq:III.7}
and the unit factors at almost all primes, giving successive lower bounds for one lower limit. In the real integral,
the change of variables of Lemma~\ref{III.8} for $B_R$ at fixed $a/R$, cancelling the same sixth power, shows by
Fubini's theorem and the kernel normalization that the zero orbit contributes $|\mathcal J_2|_\infty m\vol(\mathcal
F'_2)$. Letting $\epsilon_1\to0$ (the first integrand is integrable on a compact set and $a=0$ is null), the first
disintegration gives $|\mathcal J_1|_\infty m\vol(\mathcal F'_1)\int\psi(z)\,dz$. Exhaust the fundamental domains
by compact sets and $\Omega$ from within by such $\psi$, up to null sets. The Jacobian constants cancel by the
product formula, and division by \eqref{eq:III.6} cancels the coefficient volumes, so the lower bound is
$2\cdot4\cdot m^2\prod_pr_p^2=8m^2/4^s$ by \eqref{eq:III.5} and \eqref{eq:III.7}.
\end{proof}

\begin{lemma}\label{III.11}
Let $n>1$, $w(T)>0$ and $s\le1$. In either signature
\[
 \lim_{X\to\infty}\mathbb E_XQ(h)=8m^2/4^s,\qquad \lim_{X\to\infty}\mathbb E_Xh^2=1+6m/2^s+8m^2/4^s.
\]
\end{lemma}

\begin{proof}
For fixed $k_2,N_2$ sum \eqref{eq:III.9} over $\mathfrak C(k_2,N_2)$, weighted by the counts over $\#F_T(X)$; these
proportions converge by Lemma~\ref{II.3} and \eqref{eq:III.6}, and omitted contributions are nonnegative. The lower
bound is $8m^2/4^s$ times the covered proportion, which tends to one as $N_2$ and then $k_2$ tend to infinity, while
the omitted normalized sum of $h^2$ vanishes by Lemma~\ref{III.6}. By Lemma~\ref{II.3}, the upper limit of the mean of
$Q(|\ker\ell|)$ is at most $8m^2/4^s$ and the mean of $|\ker\ell|-1$ tends to $2m/2^s$; here $\ker\ell=\mathcal V$,
and cyclic fields contribute $o_n(R^5)$ even to the sum of $h^2$. This gives the first limit, and
$h^2=1+3(h-1)+Q(h)$ the second.
\end{proof}

\subsection{The case \texorpdfstring{$n=1$}{n = 1}}\label{sub:III.5}

\begin{lemma}\label{III.12}
The limits of Lemma~\ref{III.11} hold also for $n=1$, where $T=\varnothing$, hence for every $n\ge1$ and every $T$
with $w(T)>0$ and $s\le1$, $T=\{2\}$ included, in either signature.
\end{lemma}

\begin{proof}
For $n=1$ we use $E_f$ itself, without a twist, with the sieve, local weights and unfolding of
Lemmas~\ref{III.1}--\ref{III.10}, changed as follows. On each slice $b=0,1,2$ depress the monic cubic and take
$E^{I',J'}$ with $(I',J')=(I(f),J(f))$ if $b=0$ and $(3^4I(f),3^6J(f))$ if $b\ne0$. These are minimal under scaling:
at $p\ne3$, $p^4\mid I'$ and $p^6\mid J'$ would make the depressed scaled root divided by $p$ integral, contradicting
maximality of the power basis by its linear coefficient; at $3$ the same holds for $b=0$, and $v_3(I')=4$ for
$b=1,2$. Use $z=(2^4I',2^6J')$ as in Lemma~\ref{III.6}. The deletion bound \eqref{eq:II.4} uses $(3^4I,3^6J)$ as in
Section~\ref{sec:count}: for $b\ne0$ the first coordinate has valuation four at $3$, and for $b=0$ the excluded
simultaneous divisibilities would contradict maximality as above.

The affine determinant argument of Lemma~\ref{III.6} gives \eqref{eq:III.6} on each slice, without auxiliary primes.
All $\mathcal S_p=U_p$ lie in the Kummer images by Lemma~\ref{II.2}, $\mathcal S_\infty=0$, and the local ratios at
each stage are one at primes and $m$ at infinity, so Lemmas~\ref{III.7} and~\ref{III.7a} apply unchanged. The first
condition requires an integral quartic form with $z\in\Lambda_p$ and unramified class; the second, for
$(k_0g)^{\mon}$, an integral symmetric $B$ with unramified class, of rank at most one modulo $p$ when $p\parallel a$,
with $k_0$ a fixed enlargement integer as in the definition preceding \cite[(54)]{BSS21}, \S7.2. Replacing $B$ by
$k_0B$ replaces the polynomial by $g^{\mon}(x,k_0y)$, so the identification is by scaling roots. Solubility is
imposed on $w^2=g$ itself, not on a twist by the leading coefficient or by $k_0$.

In the first representation each Kummer class has a local integral representative in our normalization: for
$(x,y)\in E^{I',J'}$, \cite[Theorem 3.2]{BS} applied to $(4x,8y)$, with $t\mapsto2t$ corrected by the determinant,
gives
\[
 t^4-6xt^2+8yt-3x^2+\tfrac43I',
\]
integral for integral points. If $v_p(x)=-2k_4<0$, then $v_p(y)=-3k_4$; with $\mathfrak w=y/x$ and
$\mathfrak y=\mathfrak w^2-x=-I'/(3x)-J'/(27x^2)$, translation by $\mathfrak w$ gives
$(1,4\mathfrak w,6\mathfrak y,4\mathfrak w\mathfrak y,\mathfrak y^2-4J'/(27x))$, integral after $t\mapsto p^{k_4}t$
and division by $p^{2k_4}$, as $v_p(\mathfrak y)\ge2k_4$. The class zero uses the integral section
$x^3y-(I(g)/3)xy^3-(J(g)/27)y^4$, and an integral unimodular substitution avoids a zero leading coefficient, only finitely many directions being roots.

The second lift needs a fixed first lattice: for a separable integral local quartic form with $a\ne0$ and soluble
double cover, each Kummer class of its Jacobian has a representative with first form $\mathcal A$ and second form
satisfying the condition after one fixed enlargement $y\mapsto k_0y$. Start from \cite[\S3.1, Proposition 3.1]{BSS21}
in degree four. \cite[Theorem 3.2]{BSS21} gives an integral pair whose first form need not be our lattice, so we use
its construction: \cite[\S\S3.2.1--3.2.2]{BSS21} give arising pairs for $p>4$, and \cite[\S3.2.3, Lemma
3.10]{BSS21} with the paragraph completing the construction on pp.~18--19 give bounded denominators at small primes,
with first form rationally split of determinant one. Its proof reaches the hyperbolic matrix through finitely many
integral Jordan classes by a change of bounded denominator; use that matrix, reordered to $\mathcal A$, correcting
the determinant $\pm1$ if necessary by the integral isometry exchanging the vectors of one hyperbolic plane, keeping the bound on denominators. The
transformed second matrix has bounded denominators, cleared by a fixed multiplication of that matrix alone (the
scaling of $y$, which keeps the first lattice); the final clearing of denominators there also bounds the matrices of
multiplication by the generators of the order.

For $p>3$, by \cite[Theorem 4.2]{BSS21} the orbit of $(\mathcal A',3B')$, for the integral pair of
\cite[\S\S3.2.1--3.2.2]{BSS21} arising from $g$, has a representative whose second matrix is special at $a$ ($i\times
i$ minors divisible by $a^{i-1}$), possibly with a new first matrix, unimodular and rationally split (a scaled
similitude preserves splitness). Over odd $p$ a primitive isotropic vector, obtained by clearing a rational isotropic
line, has a unit partner; normalize the pairing to one, subtract half the norm of the partner times the first vector,
split off this hyperbolic pair and repeat, then reorder and correct the determinant as before; integral congruence
preserves the divisibilities of the minors. Take a common multiple of the fixed scales, with an extra factor $6$
after integrality of the fixed lattice at $2,3$ so that the second matrix vanishes modulo $p$ there; further integer
scaling preserves the ranks. This gives $k_0$, possibly different from the integer of \cite[Theorem 3.2]{BSS21}. The
set preceding \cite[(54)]{BSS21} imposes the rank condition only at $p\parallel a$, and (54) is a global count, so
specialness is needed only at $p\parallel a$, not at $p^2\mid a$.

On these domains let $\varpi_{i,p}$ be as in Lemma~\ref{III.8}; by the calculation after Lemma~\ref{III.7}, a change
of orientation affects neither condition. The disintegration of Lemma~\ref{III.8} gives
\[
 \int|a|_p^{-6}\varpi_{1,p}\varpi_{2,p}\,da\,dB=|k_0|_p^{10}|\mathcal J_1\mathcal J_2|_p\,\vol(G_1(\Z_p))\vol(G_2(\Z_p))\varrho_p,
\]
the second coefficient substitution having determinant $k_0^{10}a^6$: each allowed class occurs by the lifts above,
its stabilizer denominator cancels against the order of the group of classes, and the reciprocal coset numbers
integrate to the group volumes. At large $p\nmid6k_0$ outside \eqref{eq:III.2} with $v_p(a)\le1$, both weights are
one under the preliminary constraints by Lemma~\ref{III.7a}. At $p\le S$ cap $v_p(a),v_p(\Delta(g))$ at $k_1$; the
weights are locally constant there as in Lemma~\ref{III.8}, the rank condition included, with the cap indicators
outside the reciprocal coset numbers. Lemma~\ref{III.1} with the conditions for $S<p\le M_0$, then
Lemma~\ref{III.4} with all compact truncations fixed, and removal of $M_0$ after $X\to\infty$ give the main term with
real weight \eqref{eq:III.10} and the capped local integrals, times $\prod_{p>S}(1+O(p^{-2}))$; then remove $k_1$ by
monotone convergence and let $S\to\infty$. The real second kernel is taken over $(k_0g_R)^{\mon}$, so
$|k_0|_\infty^{10}$ cancels the finite factors, and the volume calculation of Lemma~\ref{III.10} is otherwise
unchanged.

For the Galois group $S_3$ without auxiliary primes, add to the conditions of Lemma~\ref{III.9} a separable
factorization of type $(3,1)$ at a further good prime; at $p\nmid a$ there are $p(p^3-p)/3$ such monic quartics, each
with the split reference orbit of $\gg p^6$ points, so avoidance again costs nothing in the limit. Types $(4)$ and
$(3,1)$ give a transitive subgroup of $S_4$ containing a $4$-cycle and a $3$-cycle, hence $S_4$ (order divisible by
$12$, not in $A_4$), acting on the three partitions of the roots into pairs as $S_3$ on the roots of the cubic, by the
identification of $2$-torsion. The
split nontrivial condition excludes both dependent classes, even after a change of orientation, so the remaining
pairs of nonzero weight give elements $(K,\alpha)$ with $K$ of Galois group $S_3$ and independent classes. The proof of
Lemma~\ref{III.10} applies, the integral over translates of the compact fundamental subsets being at most one, and
successive removal of the sieve cutoff, caps, threshold $S$ and archimedean
cutoffs gives $2\cdot4\cdot m^2$.

Summing over $b$ gives the lower bound $8m^2$ for the mean over the elements $(K,\alpha)$ with $K$ of Galois group $S_3$, whose proportion
tends to one. Cyclic fields contribute negligibly to the sum of $h^2$ by Lemma~\ref{II.3}; alternatively,
$|\Delta(K)|\ll X$, the second estimate of \cite{AAC} and the nongeneric count \cite[Lemma 4.3]{BHS} bound them by
$O_\epsilon(X^{1/2+3\epsilon})$. The end of the proof of Lemma~\ref{III.11} then proves the case $n=1$ and, with
Lemma~\ref{III.11}, the limits for every $n\ge1$.
\end{proof}

\section{Pairs of classes singular at \texorpdfstring{$2$}{2} and at infinity: the lower bound}\label{sec:VI}\label{sep}

In this section we bound from below, when $s=|T|\ge2$, the average number of ordered pairs $(\xi,\zeta)$ of
classes with $\xi+\zeta\in\mathcal V\smallsetminus\{0\}$ whose components at each $p\in T$ are $e_p$ or $f_p$ and
whose $\mathcal Z$-components are singular in $\mathcal Z_2$ and in $\mathcal Z_\infty$. We count them in two
successive orbit problems. The class $\xi$ is an orbit of binary quartic forms, and $\zeta$ is an orbit on
$W_D=\Q\oplus(\mathfrak{sl}_2\otimes D^0)$ for a quaternion algebra $D$ determined by the local conditions.

\subsection{The family and the local conditions}\label{sub:VI.1}

Fix $n\ge1$, a signature $\sigma$ and a set $T\subset P_n$ with $s=|T|\ge2$. Put $j=2$ if $\sigma=+$ and $j=1$
if $\sigma=-$, and let $m_\sigma=2^{-j}$ be the mass of the unramified condition at $\infty$. We count the generic
$(K,\alpha)$ with $T(K,\alpha)=T$ whose forms $f$ satisfy $\nu_X(f)\in\W^\sigma$, and put $R\coloneqq X^{1/6}$ and
$E=E_f$. We use the notation of Lemma~\ref{II.1}: $q_v$, $\mathcal K_v$, $\mathcal R$,
$\pi\colon\mathcal R\to\mathcal Q$, the hyperbolic planes $H_p$ ($p\in T$) and $\mathcal Z=\mathcal
Z_2\perp\mathcal Z_\infty$, with $\mathcal Z_\infty=0$ if $\sigma=-$. Thus $|U_p|=|E[2](\Q_p)|$, and
$[U_p:\mathcal K_p]=2$ exactly for $p\in T$, the quotient being generated by $u_p=e_p+f_p$, with $q_p(u_p)=1$.

A \emph{pattern} is a choice of $\mathfrak c_p\in\{e_p,f_p\}$ for each $p\in T$, of one of the three singular vectors of
$\mathcal Z_v$ for $v=2$ and, if $\sigma=+$, for $v=\infty$, and of $z\in\F_2^T$ of even sum. It determines
$\mathfrak c_v\in\mathcal K_v^\perp/\mathcal K_v$ at every place, with $\mathfrak c_v=0$ where this quotient vanishes and $\mathfrak c_2$ the
sum of its components in $H_2$ and $\mathcal Z_2$ if $2\in T$. We count the ordered pairs $(\xi,\zeta)$ in
$\mathcal R$ with $\chi\coloneqq\xi+\zeta\ne0$ and
\begin{equation}
 \xi_v\in \mathfrak c_v+\mathcal K_v,\qquad \zeta_v\in \mathfrak c'_v+\mathcal K_v,\qquad
 \mathfrak c'_v=\mathfrak c_v+z_vu_v\ (v\in T),\quad \mathfrak c'_v=\mathfrak c_v\ (v\notin T), \label{eq:VI.1}
\end{equation}
$\mathfrak c_v,\mathfrak c'_v$ also denoting preimages in $\mathcal K_v^\perp$. By Lemma~\ref{II.1}, $\chi$ is then a class in
$\mathcal V$ with components $z_pu_p$ at $p\in T$, and conversely adding any such class to $\xi$ gives a class
$\zeta$ satisfying \eqref{eq:VI.1}. The components at $p\in T$ are not in $\langle u_p\rangle$, so neither class
lies in $\mathcal V$, and the two are linearly independent. Both have zero local obstructions, and
$\xi_v\smile\zeta_v=q_v(\chi_v)=z_v$, with $z$ extended by zero; this uses that the components at $2$ and $\infty$
are singular, also when $2\in T$.

We work on subfamilies with fixed $x^2y$-coefficient of $f$, each a disjoint union of products of local
congruence conditions on which these choices are locally constant. Indeed, near a form of nonzero discriminant
the roots move in a fixed splitting field with unchanged permutations, which identifies the Galois modules and
their cohomology; the projective actions on $|2O|$ vary continuously, and the twisted conics have locally
constant splitting type (or diagonalize the ternary forms and use that square classes are open). Hence the quadratic forms, the
unramified subgroups and the distinguished vectors are locally constant. At $\infty$ we
order the real roots, or identify the data continuously on sets of fixed signs. These choices are compatible with
positive real scaling; alternatively, sum over all choices of the vectors in \eqref{eq:VI.1}.

By Lemma~\ref{II.3}, the number of forms in such a subfamily is asymptotic to
\begin{equation}
 R^5\area(\Omega)\prod_p\varrho_p, \label{eq:VI.2}
\end{equation}
where $\Omega=\W^\sigma$ in the coordinates $(I/R^2,J/R^3)$ and $\Lambda_p\subset\Z_p^2$ is the image of the
local set of coefficients in the $(I,J)$-plane, of volume $\varrho_p\coloneqq\vol(\Lambda_p)$, with $\vol(\Z_p^2)=1$. The determinant $81n^3$ of the affine map from the last two
coefficients of $f$ to $(I,J)$ cancels by the product formula, the map is an integral isomorphism away from $3n$,
$\varrho_p=1-p^{-2}$ outside a finite set, and local inversion recovers exactly the integral forms. We use
only subfamilies of positive density, the family with $T(K,\alpha)=T$ having proportion $w(T)>0$. Local conditions
on forms of nonzero discriminant are exhausted from within by compact open sets off the discriminant locus, the
zero sets being null; Lemma~\ref{II.3} gives their counts, and \eqref{eq:II.4} bounds the second moment over
shrinking congruence deletions. By Lemma~\ref{II.1} at most $2^jh(f)^2$ pairs are counted for each $f$. The lower
bounds use only nonnegativity and the exhaustion of the volume in \eqref{eq:VI.2}.

\subsection{Orbits over fields, including insoluble classes}\label{sub:VI.2}

Let $k$ be $\Q$ or a completion of $\Q$. We use $G_1=\PGL_2$, binary quartic forms $g=(a,b,c,d,e)$, their invariants
$I(g)$, $J(g)$, $\Delta(g)$ and, for $a\ne0$, $g^\mon(x)=a^3g(x/a,1)$, as in Section~\ref{sec:quartic}. For a
quaternion algebra $D$ over $k$, $G_2=\PGL_2\times\PGL_1(D)$ acts on $W_D$ by conjugation. When $D$ is split, $W_D$
is the space of quaternary quadratic forms $B$, $G_2=\PSO_{\mathcal A}$, and the invariant of $B$ is
$g_B(x,y)=\det(x\mathcal A+yB)$, the characteristic polynomial of $\Theta_B=-\mathcal A^{-1}B$; it descends to
every $W_D$. As in Lemma~\ref{V.3}, the reference point over $g^\mon$ is given on $k[t]/(g^\mon(t))$ by the pairing
extracting the coefficient of $t^3$ and by minus multiplication by $t$, and the ruling containing the line spanned
by $1$ and $t$ comes first.

\begin{lemma}\label{VI.1}
Let $k$ be $\Q$ or a completion, let $I,J\in k$ with $\Delta(I,J)\ne0$, and let $E=E^{I,J}$. The $G_1(k)$-orbits
of quartic forms $g$ over $k$ with $(I(g),J(g))=(I,J)$ correspond bijectively to the $\xi\in H^1(k,E[2])$ with $q(\xi)=0$, the four roots forming the $E[2]$-torsor of $\xi$. For
such $g$ with $a\ne0$, the $G_2(k)$-orbits of $B\in W_D(k)$ with $g_B(x,1)=g^\mon(x)$ correspond bijectively to the classes
\begin{equation}
 \zeta\in H^1(k,E[2]),\qquad \bigl(q(\zeta),\,q(\zeta)+\xi\smile\zeta\bigr)=(0,[D]). \label{eq:VI.3}
\end{equation}
Both stabilizers are $E[2]$, compatibly with base change. If $D$ is ramified exactly at the $p\in T$ with
$z_p=1$, every local pair allowed by \eqref{eq:VI.1} occurs at the two stages.
\end{lemma}

\begin{proof}
The first assertions are Lemma~\ref{V.inner}. For the pairs allowed by \eqref{eq:VI.1} the first obstruction is
zero and the second is $z_v$ at each place. Since $z$ has even sum, the local--global classification of quaternion algebras gives such a
$D$, which is split at $\infty$.
\end{proof}

\begin{lemma}\label{VI.2}
Give the coordinate spaces additive measures and the groups Haar measures from rational invariant top forms.
There are rational constants $\mathcal J_1,\mathcal J_2\ne0$ such that disintegration over the invariants off the
discriminant locus gives, for each local orbit, the factor
\[
 |\mathcal J_i|_v\,\frac{d\gamma_i}{|E[2](\Q_v)|},
\]
integrating over all group elements acting on a representative. Over compact sets of invariants off this
locus, each prescribed local orbit is selected by a nonnegative compactly supported function with
group integral one on that orbit and zero on the others; the second may depend on $g$, with $a\ne0$.
\end{lemma}

\begin{proof}
The invariant maps are submersions off the discriminant locus. For the first this follows from the section
$x^3y-Ixy^3/3-Jy^4/27$, and for the second because the traces of $\Theta_B,\dots,\Theta_B^4$ have the independent gradients
$1,\Theta_B,\Theta_B^2,\Theta_B^3$ at an operator with distinct eigenvalues, where the trace pairing is perfect.
This descends under twisting. Contracting the coordinate volume with a rational basis of infinitesimal actions dual
in volume to the Haar form gives, by finiteness of the stabilizers and the count of dimensions, a nonvanishing
multiple of the wedge of the differentials of the invariants. The ratio is invariant, the groups being
semisimple, and homogeneous of degree zero, the degrees of the invariants summing to the dimension. On the
geometric base of nonzero discriminant it descends to an invertible function, the fibers being single geometric
orbits and the maps smooth and surjective (or use local \'etale sections). Its only possible zero or pole on the
affine base is the irreducible discriminant locus: the cusp for quartic invariants, and for monic polynomials the
closure of the image of the polynomials with a prescribed double root. So the ratio is constant by homogeneity and
rational by descent, and a local change of variables and the number of preimages under the orbit map give the
formula.

The submersion gives continuous local sections through each rational representative, and their classes persist
locally: the geometric transporters can be chosen continuously over a fixed finite Galois extension by the inverse
function theorem applied to the orbit maps with varying section, so the cocycle in the finite \'etale stabilizer
has locally constant coordinates. The hyperbolic completion of the second reference is likewise locally
continuous. Sum a compactly supported bump of integral one on the group over the transformations taking the
section to the argument, and divide by the order of the local stabilizer. On a smaller compact set this is
continuous, by the local inverses and compact support, and locally constant at finite places if the bump is, and we patch
by partitions of unity or disjoint compact open sets. There are finitely many local classes (by square classes of
the cubic \'etale algebra, $E[2]$ being a norm kernel), so all required classes can be included, with no
integrality condition at the exceptional places. For fixed $a$ the map $(b,c,d,e)\mapsto(b,ac,a^2d,a^3e)$
contributes $|a|_v^6$, cancelling $|a|_v^{-6}$ in the measure $|a|_v^{-6}\,da\,dB$ used below.
\end{proof}

\subsection{A sieve on the inner form}\label{sub:VI.3}

We adapt the sieve of Section~\ref{sec:sieve} to $W_D$. The split coordinates, in which the rank condition takes
its usual form at almost every prime, may depend on the prime, so we delete large primes in one rational lattice,
and we bound rational orbits by counting the fields of definition of the two torsors of four points.

Choose a rational lattice basis of $W_D$ from $\Z\oplus(\mathfrak{sl}_2(\Z)\otimes\mathfrak O^0)$, where
$\mathfrak O$ is a maximal order of $D$ and $\mathfrak O^0$ its trace-zero part. At every large prime the local
order is a matrix order, since in the split algebra an order preserves the lattice obtained by applying it to a
lattice, and maximality gives the full endomorphism ring. The tensor decomposition over $\Z[1/2]$ then identifies
the local lattice with integral quaternary quadratic forms via the determinant form on $2\times2$ matrices, with
polar form $\mathcal A$ in a signed permutation basis; it uses the projectors interchanging the tensor factors and
the alternating forms on the two planes, and the change to the antidiagonal basis uses only units. Equivalently,
we exclude the fixed primes dividing the denominators and determinant of this rational splitting. Conjugation by
the two integral factors is then the integral action of $\PSO_{\mathcal A}$. For $B\in W_D$ and $a\ne0$ let $g$ be
the quartic form with leading coefficient $a$ and $g^\mon=g_B$, so $g_B=(1,b,ac,a^2d,a^3e)$ and
$\Delta(g_B)=a^6\Delta(g)$. Thus $F_1(B)\coloneqq\Delta(g_B)$ is one rational polynomial in the coordinates of
$B$, even if different primes use different splittings.

Fix a threshold $S$ exceeding all exceptional primes, and a compact real support in
\begin{equation}
 |a|\asymp R,\qquad \|B\|,\ \|g\|\ll R,\qquad |\Delta(g)|\gg R^6. \label{eq:VI.4}
\end{equation}
At $p\le S$ we allow compact open conditions with bounded denominators and two-sided bounds on $v_p(a)$ and
$v_p(\Delta(g))$. At $p>S$ the preliminary conditions are integrality of $a$ and $B$, $p^2\nmid a$, and rank at
most one of $B$ modulo $p$ if $p\mid a$; by expansion of minors they imply integrality of $g$. A prime $p>S$ is
\emph{bad} if
\begin{equation}
 \bigl(p\nmid a\ \text{and}\ p^2\mid\Delta(g)\bigr)\quad\text{or}\quad \bigl(p\mid a\ \text{and}\ p\mid
 b\Delta(g)\bigr). \label{eq:VI.5}
\end{equation}
Let $d\mu_v\coloneqq|a|_v^{-6}\,da\,dB$ in the rational coordinates, in the variables $(a/R,B/R)$ for $\mu_\infty$.

\begin{lemma}\label{VI.3}
For bounded compactly supported locally constant conditions at $p\le S$ and a continuous compactly supported real
weight in \eqref{eq:VI.4}, the number of rational $(a,B)$ satisfying the preliminary conditions and any further
fixed finite congruence conditions is, up to $o(R^5)$, $R^5$ times the product of the local integrals of all these
conditions against $\mu_v$. Outside the fixed primes the preliminary integral is $1-p^{-2}$, and forbidding bad
primes changes it by $O(p^{-2})$. With $\eta=1/1000$ and $M_0>S$, the points with a bad prime $M_0<p\le R^\eta$
number $O(R^5/M_0)+o(R^5)$, the constants depending on the fixed data but not on $M_0$.
\end{lemma}

\begin{proof}
We follow the proofs of Lemmas~\ref{III.1} and~\ref{III.5} in the rational coordinates of $W_D$. Write $a=a'/l$, $B=B'/l$ with $a',B'$ integral and $l$ supported below $S$; this multiplies the local
measures by $|l|_v^{-5}$, of product one, and leaves the conditions at good primes unchanged. For fixed $a$ write
$|a|=a_Sq$ with $a_S$ bounded and supported below $S$, and $q\asymp R$ squarefree and prime to $S!$. In a local
split chart rank at most one modulo $p$ has $p^4$ residues (zero and the nonzero multiples of $vv^t$), so its
density at $p\mid q$ is $p^{-6}$, cancelled in $\mu_p$. The Poisson estimate for the rank cone in the proof of
Lemma~\ref{III.1} applies after invertible changes of coordinates, once the primes of the fixed further conditions
are removed from $q$ and their rank conditions put into the fixed weight. The main factor from the remaining
modulus $q'$ is $(q')^{-6}=|a|^{-6}\prod_p|a|_p^{-6}$, over the removed primes and the $p\le S$, and Riemann sums in
$a$ on residue classes give the scaling $R^{11-6}$ and the local integrals. Squarefreeness away from the fixed
primes follows by inclusion--exclusion, the $0<|a|\ll R$ divisible by some $p^2$ with $p>M_0$ numbering $O(R/M_0)$
and the preliminary points with given $a$ numbering $O(R^4)$ (count residues modulo $q$); this bound also permits
smooth approximation and finite sums of product conditions.

For $p\nmid a$, $p^2\mid\Delta(g)$ has density $O(p^{-2})$ by Lemma~\ref{III.1}. For $p\parallel a$ and rank at
most one, $p\mid\Delta(g)$ has probability $O(p^{-1})$ by Lemma~\ref{III.1}, and so has $p\mid b$, by the
nondegenerate quadratic form $v^t\mathcal A^{-1}v$ on projective directions, counting $B\equiv0$ separately. At
fixed $a$ these conditions depend only on $B$ modulo $p^2$. Indeed, when $b$ is a unit, split the nonisotropic
line from its orthogonal complement in an adapted unimodular basis. Modulo $p$ only the first block of $\Theta_B$ is
nonzero, and substituting $ax$ in $g_B(x,1)$ and dividing by $a^3$ shows that the cubic factor of the reduction of
$g$ carrying its finite roots is a unit times the characteristic polynomial of the complementary block divided by
$a$, the off-diagonal terms being divisible by $p$ in each direction, and the root at infinity is simple. This also
gives the local loss after averaging over $p\mid a$.

For uniformity in $p$, remove $p$ from $q$, leaving $q'$, impose the whole condition at $p$ modulo $p^2$, and
majorize the box smoothly. As in the proof of Lemma~\ref{III.1}, the nonzero frequencies in Poisson summation
modulo $p^2q'$ contribute
\[
 \ll_\epsilon \bigl(R/(p^2q')\bigr)^{10}p^{20}(q')^{7/2+\epsilon}
 \sum_{0\ne \mathbf k\in\Z^{10}}\|\mathbf k\|^{1/2}\bigl(1+R\|\mathbf k\|/(p^2q')\bigr)^{-30}
 \ll_\epsilon R^{7/2+\epsilon}p^{22},
\]
the rank-cone sum at a nonzero frequency modulo a prime $p'\mid q'$ being $O((p')^{7/2})$; invertible changes of
coordinates preserve nonzero frequencies, and the fixed exceptional conditions can be dropped for this upper
bound, keeping $a_S$ bounded. Summed over $a$ and $p$ these errors are $o(R^5)$. The zero frequency contributes
$O(R^4/p^2)$ for each $a$ with $p\nmid a$, and $O(R^4/p)$ for each of the $O(R/p)$ multiples $a$ of $p$.
\end{proof}

\begin{lemma}\label{VI.4}
In \eqref{eq:VI.4}, with the preliminary conditions, the points with a bad prime $p>R^\eta$ dividing $a$, or
with a prime $p>R^\eta$ not dividing $a$ modulo which $F_1$ and its gradient vanish, number $o(R^5)$.
\end{lemma}

\begin{proof}
Over an algebraic closure $W_D$ becomes the split representation, so the analysis of $F_1$ in the proof of
Lemma~\ref{III.1} applies: the self-adjoint operators of fixed Jordan type and characteristic polynomial form one
orthogonal orbit, so the loci with at most two distinct roots, or with a noncyclic double and two simple roots,
have dimension at most $8$, while at a cyclic operator the gradients of the traces are independent and the
polynomial discriminant has a simple zero. Hence $F_1$ is reduced with generically smooth components, and avoiding
finitely many proper linear subspaces and clearing denominators we fix an integral combination $F_2$ of its
partials coprime to it. In large characteristic the operators with a triple root or two double roots are singular
points, the Sylvester matrix having corank at least two, and so are the noncyclic operators with one double and
two simple roots: there the differential of the polynomial discriminant is proportional to evaluation of the
perturbation at the double root (factor the coprime clusters), and the determinant has corank at least two.

The rest is the proof of Lemma~\ref{III.2} with these $F_1,F_2$, in the cleared rational coordinates of
Lemma~\ref{VI.3}: the lines of rank-one forms at $p\mid q$ are pulled back to the fixed rational coordinates, and
the annihilating functionals remain nonzero quadratic forms in $v$ after the change of coordinates. At a prime
$p\mid q$ with $p>R^\eta$ and a nonisotropic line, the argument of Lemma~\ref{III.2} applies with
Lemma~\ref{VI.3} in place of Lemma~\ref{III.1}: the scalar on the line and the
complementary ternary block divided by $p$ are linear modulo $p$ in the lattice coordinates and jointly
surjective, since the local lattice contains $p$ times all symmetric matrices and realizes the line. By the proof
of Lemma~\ref{VI.3}, badness forces the product of this scalar and the discriminant of the ternary characteristic
polynomial to vanish; this polynomial is nonzero (diagonalize with distinct entries), so it has $O(Z^9)$ zeros in
each cube of side $Z=\lfloor R^{\eta/2}\rfloor<p$, and the saving $Z^{-1}$ against $O(R^{4+o(1)})$ for each $a$
proves the lemma.
\end{proof}

\begin{lemma}\label{VI.5}
In \eqref{eq:VI.4}, with the preliminary conditions, suppose $p\nmid b\Delta(g)$ at every $p>S$ dividing $a$, and
that at every $p>S$ not dividing $a$ the reduction of $g_B(x,1)$ is separable or has one double and two simple
roots, with $\Theta_B$ cyclic modulo $p$. Then for every fixed $(I(g),J(g))$ there are $O_\epsilon(R^\epsilon)$
rational points $(a,B)$ in these ranges, for every $\epsilon>0$, depending on the fixed data.
\end{lemma}

\begin{proof}
By the first estimate of \cite{AAC} recalled in \S\ref{sub:III.1}, for each degree at most $24$ and fixed
$N_1\ge24$ there are at most $C_{N_1}N^{1/(N_1+1)}$ subfields of $\overline\Q$ of that degree unramified outside
the primes dividing $N$. A class in $H^1(\Q,E[2])$ gives a permutation action on four points by $x\mapsto\sigma
x+c_\sigma$, and after choosing an origin and numbering the points the permutations determine the cocycle. Because the
splitting field has degree at most $24$ and the permutations can be assigned in boundedly many ways, each
splitting field carries boundedly many classes. If $E[2]$ and the
class are unramified outside $N$, so is the permutation action, a coboundary for a trivial action being zero on
inertia. At the first stage take $N$ supported on the $p\le S$ and the numerator of $\Delta(g)$, outside which the
cubic algebra is \'etale and the quartic has simple projective reduction, so the roots lift over the maximal
unramified extension. This numerator is $O(R^6)$ by bounded denominators, so by Lemma~\ref{VI.1} there are $R^{o(1)}$ rational first
orbits, $R^{o(1)}$ meaning $O_\epsilon(R^\epsilon)$ for every $\epsilon>0$. For each $g$ the second class is
unramified outside these primes and the numerator of $a$, by Lemma~\ref{III.7a} at $p\nmid a\Delta(g)$ in the
split charts. Directly, over the maximal unramified extension the order generated by $\Theta_B$ is split \'etale,
and the integral orthogonal eigenspaces have unit norms and are isometric to the trace reference by square roots of
units, adjusting the determinant by a sign; the identification is by the ordered factors of Lemma~\ref{VI.1}, so
it does not depend on the splitting of $D$. Thus $N\ll R^7$ suffices, and there are $R^{o(1)}$ rational second
orbits.

In either representation, transporters between elements of compact sets of nonzero discriminant with equal
invariants at a fixed place are bounded. At the first stage the projectivity between two triples of the four
uniformly separated projective roots varies continuously. At the second, separated eigenvalues give orthogonal
nonisotropic eigenlines over a splitting field, and the isometries between normalized eigenbases have bounded
entries. Near any pair with equal invariants the eigenvectors can be chosen continuously over a finite extension,
by lifting simple roots and solving linear equations, and normalized to norm one after adjoining square roots and
shrinking, the finitely many choices of signs then sufficing. Compactness gives a finite cover, also over
nonarchimedean fields. The real sets normalized by $R$ are compact of nonzero discriminant by \eqref{eq:VI.4} and
$\Delta(g_B)=a^6\Delta(g)$, as are the sets at $p\le S$, so there the transformations lie in boundedly many left
cosets of a fixed compact open subgroup.

For the first orbit at $p>S$ the left integral cosets of transformations from a fixed admissible $g$ to integral
forms are vertices of the tree of $\PGL_2(\Q_p)$, and the argument in the proof of Lemma~\ref{III.3} gives at most
$1+v_p(\Delta(g))$ of them, and one if $p\nmid\Delta(g)$; uniqueness of the path also follows by normalizing a
sublattice of the initial lattice with cyclic quotient of order $p^k$, whose successive overlattices along that
quotient are unique.

For the second orbit at $p>S$, identify the space of a fixed admissible operator with $\Q_p[t]/(g_B(t,1))$ by a
cyclic vector; by self-adjointness and trace duality the pairing is $\Tr(\lambda_0xy)$ for some
$\lambda_0\in(\Q_p[t]/(g_B(t,1)))^\times$. A
projective proper isometry lifts to a proper similitude, by the central sequence of scalars and Hilbert's
Theorem~90. Up to homothety, the pullback of the standard lattice by this similitude determines the left integral
coset: an invertible lattice-preserving similitude has unit multiplier, and its projective class preserves the split integral
quadric with ordered rulings, hence lies in $\PGL_2(\Z_p)^2$ (the Segre surface over $\Z_p$). The resulting
lattice $N_p$ has trace dual $c_*N_p$ for a rational scalar $c_*$, normalized by homothety so that
$v_p(c_*)\in\{0,1\}$. For $p\nmid a$, cyclicity modulo
$p$ lifts to a cyclic basis, so $N_p=x_0\mathfrak o_p$ with $\mathfrak o_p=\Z_p[t]/(g_B(t,1))$. For $p\mid a$,
split off the simple unit eigenvalue by the coprime factors; on the complement the operator vanishes modulo $p$ by
the rank condition, and divided by $p$ it has separable characteristic polynomial modulo $p$ by the divided-block
calculation of Lemma~\ref{VI.3} (the actual invariant complement gives the same calculation), so it generates the
\'etale maximal order, and again $N_p=x_0\mathfrak o_p$ for the product maximal order $\mathfrak o_p$. In both
cases $\lambda_0x_0^2\mathfrak o_p=c_*^{-1}\mathfrak o_p^\vee$, with $\mathfrak o_p^\vee$ the trace dual. For
either valuation of $c_*$, two solutions $x_0$ have ratio with square in $\mathfrak o_p^\times$, modulo $\mathfrak
o_p^\times$, giving at most $16^2$ possibilities: squaring maps to $\mathfrak o_p^\times/\mathfrak o_p^{\times2}$
with kernel bounded by the sign choices in the factors, and the target has order at most $2^4$, since the kernel of
reduction to the residue fields is pro-$p$ for odd $p$, the order being finite free of rank four. At $p\nmid
a\Delta(g)$ the order is unramified maximal and the starting lattice self-dual, so the scalar has even valuation
and, by the valuations of the components, there is one coset.

By the divisor bound and the bounds at the fixed places, the product of these local counts is $R^{o(1)}$. This
counts points up to a bounded factor: two rational transformations in the same local left cosets have quotient in
the product of the chosen compact open sets and real quotient in a fixed compact set, by the transport argument,
and a compact adelic set meets the rational group in finitely many points, uniformly for this set (embed the
affine group as a closed matrix group and bound entries and denominators). Apply this to quartic forms and then, for each
$g$, to $B$.
\end{proof}

\begin{lemma}\label{VI.6}
On the preliminary set of Lemma~\ref{VI.3}, even with uniformly bounded nonnegative weights, the number of points
with no bad prime $S<p\le M_0$ in the sense of \eqref{eq:VI.5} but with a bad prime $p>M_0$ satisfies
\begin{equation}
 \lim_{M_0\to\infty}\limsup_{R\to\infty}R^{-5}\cdot\#\{\text{such points}\}=0. \label{eq:VI.6}
\end{equation}
Consequently the product formula of Lemma~\ref{VI.3} holds with bad primes forbidden at every $p>S$.
\end{lemma}

\begin{proof}
Fix $M_0$ and let $X\to\infty$. Remove the points with a bad prime $M_0<p\le R^\eta$, by the hypothesis and
Lemma~\ref{VI.3}, and the exceptional points of Lemma~\ref{VI.4}. The hypotheses of Lemma~\ref{VI.5} then hold,
because at $p\nmid a$ the shapes excluded in Lemma~\ref{VI.4} force $p^2\mid\Delta(g)$: for multiple clusters by
the corank of the Sylvester matrix, and for a noncyclic double root because the quadratic block after coprime
splitting is scalar modulo $p$, hence has discriminant divisible by $p^2$. So a remaining bad prime satisfies $p>R^\eta$, $p\nmid a$ and $p^2\mid\Delta(g)$.

Apply \cite[Proposition~3.16]{BS}, as in the proof of Lemma~\ref{III.4}, to the Weierstrass equation
$y^2=x^3+a_4x+a_6$ with $(a_4,a_6)=(-3l_0^4I(g),-l_0^6J(g))$, the fixed integer $l_0$ clearing the bounded
denominators: its discriminant is a fixed nonzero multiple of $\Delta(g)$ and its height $\max(4|a_4|^3,27a_6^2)$ is
$\ll R^6$, and dividing out the maximal $(l_1^4,l_1^6)$ gives canonical short coefficients (no prime $p$ with $p^4\mid a_4$ and $p^6\mid a_6$). For $l_1>R^\eta$ the box
alone contributes $O(R^5\sum_{l_1>R^\eta}l_1^{-10})$, since nonsingularity forces $l_1\ll R^{1/2}$, so rounding
both side lengths is harmless. For smaller $l_1$ the large prime survives, and the proposition gives
\[
 \ll R^5\sum_{l_1\ge1}l_1^{-10}\sum_{p>R^\eta}p^{-3/2}\ll R^{5-\eta/2}.
\]
The scaled pair and $l_1$ recover the invariants, and Lemma~\ref{VI.5} with $\epsilon<\eta/2$ proves
\eqref{eq:VI.6}. The finite-level products converge by Lemma~\ref{VI.3}, and the last assertion follows by
squeezing.
\end{proof}

\subsection{The lower bound}\label{sub:VI.4}

\begin{lemma}\label{VI.7}
Fix a subfamily as in \eqref{eq:VI.2}, a pattern \eqref{eq:VI.1} and its quaternion algebra $D$. Let
$\mathfrak B_i\subset G_i(\A)$ be compact measurable sets projecting injectively, up to Haar-null boundaries, to
$G_i(\Q)\backslash G_i(\A)$, with the Haar measures of Lemma~\ref{VI.2}, and let $0\le\psi\le1$ be continuous with
compact support in $\Omega$ off the discriminant locus. If $\mathcal N(R)$ is the sum over the generic forms $f$ of
the subfamily of the number of pairs $(\xi,\zeta)$ satisfying \eqref{eq:VI.1} with $\xi+\zeta\ne0$, then
\begin{equation}
 \liminf_{R\to\infty}R^{-5}\mathcal N(R)\ \ge\
 \vol(\mathfrak B_1)\vol(\mathfrak B_2)\,m_\sigma^2\, 4^{-s}
 \int_\Omega\psi\,dI\,dJ\ \prod_p\varrho_p. \label{eq:VI.7}
\end{equation}
\end{lemma}

\begin{proof}
Let $G_i(\Z_p)$ be the integral compact groups at the split good primes; outside finitely many primes
$\vol(G_1(\Z_p))=1-p^{-2}$ and $\vol(G_2(\Z_p))=(1-p^{-2})^2$, by counting points of the smooth integral group
modulo $p$ and dividing by $p^{\dim G_i}$, the rational forms generating the top differentials. Take $S$ larger than the exceptional primes, the
primes in $T$, the primes of the exceptional conditions on the invariants, and the primes at which the projections
of the $\mathfrak B_i$ are not contained in these compact groups, a finite set by compactness in the restricted
product; $S$ may be increased below.

At $\infty$ we use $\psi(I(g)/R^2,J(g)/R^3)$, a continuous cutoff in $a/R$ with values in $[0,1]$ vanishing near
$a=0$, and, for $\gamma=(\gamma_1,\gamma_2)\in\mathfrak B_1\times\mathfrak B_2$, the functions of
Lemma~\ref{VI.2}
\begin{equation}
 \varphi_{1,\infty}(\gamma_{1,\infty}^{-1}g/R),\qquad
 \varphi_{2,\infty}(g/R,\gamma_{2,\infty}^{-1}B/R). \label{eq:VI.8}
\end{equation}
Scaling $(a,B)$ by $1/R$ scales $g$ by $1/R$ and the coefficient of index $i$ of $g^\mon$ by $R^{-i}$, which
preserves the classes: the roots of $g$ are unchanged, those of $g^\mon$ scale together, and the isomorphism of real
two-torsion is by corresponding roots (for the second orbit, also by continuity along the scaling path, the trace
reference varying continuously up to ordered isometry). The first function does not depend on the cutoff, and the
second is needed only on the compact set of normalized $g$ allowed by the support of the first and the projection
of $\mathfrak B_1$, on which $|a/R|$ is bounded below. Hence \eqref{eq:VI.4} holds, and the second function can be
taken on a neighborhood of this set, with a compact cutoff equal to one there.

At each $p\le S$ we take the condition on the invariants of \eqref{eq:VI.2}, restricted to a compact open set of
nonzero discriminant, the cap $v_p(a)\le k_1$ on $g$, and
\begin{equation}
 \varphi_{1,p}(\gamma_{1,p}^{-1}g),\qquad \varphi_{2,p}(g,\gamma_{2,p}^{-1}B) \label{eq:VI.9}
\end{equation}
from Lemma~\ref{VI.2}, choosing $\varphi_{2,p}$ over the compact range of $g$ allowed by the cap. This bounds the
denominators and gives the valuation bounds of \eqref{eq:VI.4} and Lemma~\ref{VI.3}, with no integrality required
of the local representatives. Here and at $\infty$ the first function selects exactly the classes $\xi$ allowed by
\eqref{eq:VI.1} and, for each such $g$, the second exactly the allowed $\zeta$, valid orbits by Lemma~\ref{VI.1};
the auxiliary conditions below may restrict the two classes jointly.

At $p>S$ we take the preliminary conditions, forbid \eqref{eq:VI.5}, and divide by
$\vol(G_1(\Z_p))\vol(G_2(\Z_p))$: the first orbital condition is integrality of $\gamma_{1,p}^{-1}g$, the second
integrality of $\gamma_{2,p}^{-1}B$ with the rank condition when $p\mid a$, and the other conditions concern $a$,
$b$ and $\Delta(g)$. On our compact sets of group elements this is exactly the coordinate condition, integral
elements preserving the lattices and the rank, and the first integrality is redundant; the product of the
normalizing constants converges. Here $v_p(\Delta(g))\le1$ if $p\nmid a$, and $v_p(\Delta(g_B))=6$ if
$p\parallel a$, when every minor of $B$ of size $i$ is divisible by $a^{i-1}$ by the rank condition. So
Lemma~\ref{III.7a} applies in the split charts: both classes are unramified, $f$ is maximal, and the local
transporting multiplicities are one. At the first stage this also follows from the diagonal path of the proof of
Lemma~\ref{VI.5}, as distance one forces $p^2\mid\Delta(g)$: the last coefficient is divisible by $p^2$ and the
penultimate by $p$, and the discriminant at last coefficient zero contains the square of the penultimate one.

At the second stage the convention for unramified classes can be checked directly. For $p\nmid a$ the order
$\Z_p[\Theta_B]$, of discriminant valuation at most one, is maximal, and its unimodular pairing differs from
$\Tr(xy/g_B'(t))$ by a unit of that order, hence by a square over the maximal unramified extension. For
$p\parallel a$ the divided block gives the unramified maximal order, and $g_B'(t)$ has component valuations
$0,2,2,2$ after splitting, so again the comparison is a square there; a sign on a simple eigenline adjusts the
orientation. So inertia acts trivially relative to Lemma~\ref{VI.1}, and by Lemma~\ref{II.1} these unramified
subgroups are exactly the conditions \eqref{eq:VI.1} there.

For genericity fix two disjoint finite sets of auxiliary good primes below $S$, requiring an irreducible reduction
of the cubic at some prime of the first and a separable reduction of transposition type at some prime of the
second; the first gives irreducibility, and the second excludes the cyclic group by Frobenius. When $z=0$ add a
third disjoint set, requiring at some prime a separable completely split reduction and $\xi_p\ne\zeta_p$, with the
order of rulings of Lemma~\ref{VI.1} and its localizations throughout; this ensures $\chi\ne0$. Reversing that
order would replace the second class by its sum with the first, as in Lemma~\ref{III.7}, and could change which
representatives pass. For $z\ne0$, $\chi\ne0$ already. These conditions are finite unions of disjoint product
conditions on the invariants and the classes, counted without multiplicity.

The sum of this nonnegative product over rational $(a,B)$ with $a\ne0$, integrated over $\mathfrak
B_1\times\mathfrak B_2$, is at most $\mathcal N(R)$. Indeed, the invariants invert to the required $f$ by the local
conditions on the invariants and on the discriminant at good primes, and the rational stabilizers are trivial
since $E[2](\Q)=0$. Fix the rational $g$ and a global second class. By Lemma~\ref{VI.1} the rational $B$ with
this class form one $G_2(\Q)$-orbit, and the integral over $\mathfrak B_2$ summed over these translates is at most
that over $G_2(\A)$, the translates of $\mathfrak B_2$ being disjoint up to null sets. At good primes the local
integral of the second transporting condition divided by $\vol(G_2(\Z_p))$ is one if the class is represented, by
Lemma~\ref{III.7a} (the number of left integral cosets is the sum over integral orbits of the ratio of the orders
of the rational and integral stabilizers), and at the other places it is one or zero. For an orbit contributing on
the compact domain the conditions at good primes have the required hypotheses on $g$, and other orbits can be
omitted, so the second sum is at most one. That the local integral at good primes is one also follows from increasing
finite restricted products, since at
almost all primes the chosen rational representative is integral and the transporting set is the integral group.
For a given global pair the second class is intrinsic in $H^1(\Q,E[2])$ for each representative $g$ of the first orbit, with
contribution at most one before the first weights enter. Dropping the cutoffs on $a$ and the other extra
restrictions on these representatives, and keeping the first functions and, at good places, the first integrality,
we unfold the first orbit in the same way, with $v_p(\Delta(g))\le1$ fixed on this orbit at all $p>S$, again
obtaining at most one. The second function has $g$ itself as parameter, not $\gamma_1^{-1}g$, so no covariance of
$g^\mon$ in the leading coefficient enters. Every contributing pair satisfies \eqref{eq:VI.1} and
$\chi\ne0$.

Now fix $\gamma$. By Lemmas~\ref{VI.3} and~\ref{VI.6} the sum over coordinates divided by $R^5$ tends to the
product of the local integrals, since the weights below $S$ are bounded and locally constant on compact supports
of nonzero discriminant, the real weight is continuous with support in \eqref{eq:VI.4}, and the product over good
primes has fixed bounded normalization; so \eqref{eq:VI.6} bounds the whole weighted loss. The sums over the
auxiliary conditions are finite, and by Fatou's lemma the integral of these limits over $\mathfrak
B_1\times\mathfrak B_2$ bounds the normalized lower limit from below, with $S$, $k_1$ and the supports fixed. At a
good prime $p>S$ the factor is
\begin{equation}
 \frac{1-p^{-2}+O(p^{-2})}{\vol(G_1(\Z_p))\vol(G_2(\Z_p))}=1+O(p^{-2}) \label{eq:VI.10}
\end{equation}
by Lemma~\ref{VI.3}, with absolute constants outside the fixed primes, so the product over $p>S$ tends to one as
$S\to\infty$; the primes dividing $a$ cause no loss of order $1/p$. At the other places apply
Lemma~\ref{VI.2} first in $B$ with $g$ fixed: $\gamma_2$ preserves the coordinate measure and the invariants, the
factor $|a|_v^6$ cancels, and each allowed second class gives $|\mathcal J_2|_v/|E[2](\Q_v)|$ against the
coefficient measure on quartic forms, the second function depending on $g$ only through the conditions on the
classes.

Let $k_1\to\infty$ at fixed $S$, and let the cutoff in $a/R$ tend to one off zero; the cutoffs are removed by
dominated or monotone convergence, $a=0$ being null and the first function compactly supported, also under
integration in $\gamma$, or by Fatou's lemma for the lower bound. The change of variables by $\gamma_1$ preserves
the coefficient measure, the classes, the invariants and the conditions comparing the classes, and the first
disintegration gives $|\mathcal J_1|_v/|E[2](\Q_v)|$ for each first class against the measure on invariants. We
exhaust the compact open sets of nonzero discriminant at each fixed finite place. Without auxiliary conditions the
factor at $p\le S$ is
\begin{equation}
 |\mathcal J_1\mathcal J_2|_p\,\varrho_p\left(\frac{|\mathcal K_p|}{|E[2](\Q_p)|}\right)^2
 = |\mathcal J_1\mathcal J_2|_p\,\varrho_p\,4^{-\mathbf{1}_{p\in T}}, \label{eq:VI.11}
\end{equation}
also at $p=2$, whether or not $2\in T$, since the prescribed component in $\mathcal Z_2$, with that in $H_2$ if
$2\in T$, fixes one coset of $\mathcal K_2$, not a full Kummer image. At $\infty$ each prescribed class is a single
element and the stabilizer has order $4$ or $2$ as $\sigma=\pm$, giving $|\mathcal J_1\mathcal
J_2|_\infty m_\sigma^2\int\psi$. These factors do not depend on $\gamma$.

The auxiliary conditions in \eqref{eq:VI.11} are probabilities for the invariant measure with uniform independent
local choices of the two classes, because by \eqref{eq:VI.3} each admissible first class has the same second
classes at an auxiliary prime, $q$ and its polarization vanishing on $U_p$. At an auxiliary $p>3$ the fixed
$x^2y$-coefficient gives, by translation, the proportions of separable types of all monic cubics: of the $p^3$
monic cubics over $\F_p$, $(p^3-p)/3$ are irreducible, $p(p^2-p)/2$ of transposition type and $\binom p3$
separable and completely split, by counting elements of degrees three and two and sets of distinct linear factors.
These conditions imply maximality, so for large $p$ each conditional probability is bounded below by an absolute
constant. In the third case $|U_p|=4$, and the two classes differ with probability $3/4$ independently of the
orientation, since $(\xi_p,\zeta_p)\mapsto(\xi_p,\zeta_p+\xi_p)$ permutes $U_p\times U_p$ preserving the uniform
measure. So the relative loss from each set of auxiliary primes decays geometrically in its size. Enlarging $S$
with the auxiliary primes fixed, using \eqref{eq:VI.10}, \eqref{eq:VI.11} and the product formula for $\mathcal
J_1\mathcal J_2$, and then letting the sizes of the auxiliary sets tend to infinity gives exactly \eqref{eq:VI.7},
the denominator being throughout the full count \eqref{eq:VI.2}.
\end{proof}

\begin{theorem}\label{VI.8}
Fix $n$, a set $T\subset P_n$ with $s=|T|\ge2$, a signature $\sigma$, and a pattern of \eqref{eq:VI.1}, chosen on
subfamilies as in \S\ref{sub:VI.1}. Let $f$ run over the forms of the generic $(K,\alpha)$ with $T(K,\alpha)=T$
and $\nu_X(f)\in\W^\sigma$. Then
\[
 \liminf_{X\to\infty}\frac{\sum_{f}\#\{(\xi,\zeta)\ \text{satisfying \eqref{eq:VI.1}}:\
 \xi+\zeta\ne0\}}{\#\{f\}}\ \ge\ 8\cdot4^{-(s+j)}.
\]
In particular, the lower limit of the same average with the count summed over all patterns is at least $9/4$ if
$\sigma=+$ and at least $3$ if $\sigma=-$.
\end{theorem}

\begin{proof}
For the measures from rational invariant forms, $G_1(\Q)\backslash G_1(\A)$ and $G_2(\Q)\backslash G_2(\A)$ have
volumes $2$ and $4$, by Weil's theorem that the special orthogonal group of a nondegenerate ternary
quadratic space over $\Q$, split or anisotropic, has Tamagawa number two \cite[Ch.~IV, \S4.5]{W}. Both $\PGL_2$ and $\PGL_1(D)$ are of this
form, through conjugation on the trace-zero elements with the reduced norm: the kernel before projectivizing is the
scalars, and over a splitting field the adjoint action identifies $\PGL_2$ with $\SO_3$, so the identification
descends. No convergence factors enter for these semisimple groups, the measures are exactly the products from rational
top forms, and volumes multiply for products.

We take the sets $\mathfrak B_i$ of Lemma~\ref{VI.7} with volumes close to these covolumes. The rational group is
discrete, and by local compactness and second countability the quotient has a countable cover by relatively compact
open sets with injective lifts. Partition the cover measurably by first occurrence, keep a finite initial segment,
and take compact subsets of the lifts by regularity of Haar measure; the unions have volumes arbitrarily close to
the covolumes and include all finite adelic classes. We exhaust $\Omega$ from within by functions $\psi$, the
boundary of $\W$ and the discriminant locus being null. Dividing \eqref{eq:VI.7} by \eqref{eq:VI.2} gives
$2\cdot4\cdot m_\sigma^24^{-s}=8\cdot4^{-(s+j)}$ on each subfamily. Summing over finitely many disjoint subfamilies
and exhausting the rest by \eqref{eq:VI.2} proves the bound for the full generic family, the values of the
$x^2y$-coefficient of $f$ being counted separately. There are $2^s3^j2^{s-1}$ disjoint patterns, so the summed
lower limit is at least $2^s3^j2^{s-1}\cdot8\cdot4^{-(s+j)}=4(3/4)^j$, which is $9/4$ for $j=2$ and $3$ for $j=1$.
\end{proof}

\section{Pairs nonsingular at \texorpdfstring{$2$}{2} and at infinity: the lower bound}\label{sec:VII}\label{ns}

In this section we bound from below, for totally real fields, the average number of ordered pairs
$(\xi,\xi+\chi)$ with $\xi$ in the set $\mathfrak A$ of \S\ref{sub:IV.1}, $0\ne\chi\in\mathcal V$, and
$\mathcal Z$-component of $\pi(\xi)$ equal to $(e'_2+f'_2,e'_\infty+f'_\infty)$, the point nonsingular in each
component (Theorem~\ref{VII.9}). We express this number by a signed identity (Lemma~\ref{VII.1}). Its positive terms
are bounded below as in Section~\ref{sec:VI}, and its negative term, a count of pairs different from the incidence
count of Section~\ref{sec:IV}, is bounded above with the same weight as the positive terms.

Throughout, $n\ge1$ is fixed, $\sigma=+$, and $T\subset P_n$ is a set of primes with $s=|T|\ge2$; put
$t_2=\mathbf 1_{2\in T}$ and $R=X^{1/6}$. Let $N_T(X)$ be the number of $(K,\alpha)$ in $F_{\W^+}(X)$ with Galois
group $S_3$ and $T(K,\alpha)=T$; by Lemma~\ref{II.3} this family has proportion $w(T)>0$. Sums run over the
isomorphism classes of $(K,\alpha)$ themselves.
For $(K,\alpha)$ with form $f$ we write $I=I(f)$, $J=J(f)$ and use the notation of \S\ref{sub:IV.1} for $E_f$
($\mathcal R$, $\pi$, $H_p$, $e_p,f_p,u_p$, $\mathcal U$, $\mathcal V$, $h$, $\mathcal Z_v$, $e'_v,f'_v$, $\Sigma_2$,
$\Sigma_\infty$, $\mathfrak A$, $\mathfrak P$, $C_{z,i}$, $C_z$). The only nonsingular point of $\mathcal Z_v$ is
$e'_v+f'_v$. Put
$\Sigma_\infty^0=\Sigma_\infty\cup\{0\}$ and $\mathfrak S=\Sigma_2\times\Sigma^0_\infty$, the nine points
$z=(z_2,z_\infty)$ of $\mathcal Z$ that are singular in each component.

\subsection{A signed identity}\label{sub:VII.1}

\begin{lemma}\label{VII.1}
Let $\mathcal Y_{\rm ns}$ be the number of ordered pairs $(\xi,\xi+\chi)$ with $\xi\in\mathfrak A$, with
$\mathcal Z$-component of $\pi(\xi)$ equal to $(e'_2+f'_2,e'_\infty+f'_\infty)$, and with $0\ne\chi\in\mathcal V$.
Put
\[
 \mathfrak N_1=\sum_{z\in\mathfrak S}C_z,\qquad \mathfrak N_==\sum_{z\in\mathfrak S}C_z(C_z-1),\qquad
 \mathfrak N_{\ne}=\sum_{\substack{z,z'\in\mathfrak S\\ z_2\ne z'_2,\ z_\infty=z'_\infty}}C_zC_{z'}.
\]
Then
\begin{equation}
 3\mathcal Y_{\rm ns}=\mathfrak N_=-\mathfrak N_{\ne}+4\mathfrak N_1-12h. \label{eq:VII.1}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{IV.1}, $C_z=h$ on the four points of $\mathfrak P$ and $C_z=0$ elsewhere, and $\mathfrak P$ is a
product of affine lines of singular points of $\mathcal Z_2$ and $\mathcal Z_\infty$ ($G=0$) or the graph of an affine
bijection $\mathcal Z_2\to\mathcal Z_\infty$ preserving quadratic values ($G=1$). A graph contains $(e'_2+f'_2,e'_\infty+f'_\infty)$ and three points of
$\mathfrak S$ with distinct components at $\infty$, and a product consists of four points of $\mathfrak S$ forming
two pairs with equal components at $\infty$. Hence
\[
 \mathcal Y_{\rm ns}=Gh(h-1),\quad \mathfrak N_1=(4-G)h,\quad \mathfrak N_==(4-G)h(h-1),\quad
 \mathfrak N_{\ne}=4(1-G)h^2,
\]
and substitution proves \eqref{eq:VII.1}.
\end{proof}

For $z\in\mathfrak S$ and $i\in\F_2^T$, the
condition $\pi(\xi)=\sum_{p\in T}(e_p+i_pu_p)+z$ prescribes one coset of $\mathcal K_v$ at every place $v$; this is
the local condition $(z,i)$, satisfied by $C_{z,i}$ classes. Let $l_v$ be the number of local classes satisfying it
at $v$, divided by $\#E_f[2](\Q_v)$.

\begin{lemma}\label{VII.2}
Every $\xi$ satisfying $(z,i)$ has $q_v(\xi_v)=0$ at every place $v$. Let $\zeta$ satisfy
$(z',i')$, with $z_\infty=z'_\infty$. Then $b^{\rm pol}_v(\xi_v,\zeta_v)$ is $i_p+i'_p$ at $p\in T\smallsetminus\{2\}$,
$b^{\rm pol}_{\mathcal Z_2}(z_2,z'_2)+t_2(i_2+i'_2)$ at $2$, and $0$ elsewhere; for global $\xi,\zeta$ the sum over $v$
vanishes, that is,
\[
 \sum_{p\in T}(i_p+i'_p)=b^{\rm pol}_{\mathcal Z}(z,z').
\]
For each such $(z,z')$ there are $2^{2s-1}$ pairs $(i,i')$ satisfying this condition. For each local condition,
\begin{equation}
 l\coloneqq\prod_vl_v=2^{-s}/4. \label{eq:VII.2}
\end{equation}
Distinct classes satisfying $(z,i)$ and $(z',i')$ are independent; if $z=z'$, their sum ranges over all of
$\mathcal V\smallsetminus\{0\}$, including elements with all components $0$ at $T$.
\end{lemma}

\begin{proof}
The conditions are cosets of $\mathcal K_v$ in $\mathcal K_v^\perp$ (Lemma~\ref{II.1}), where $q_v$ and
$b^{\rm pol}_v$ descend. The prescribed components are singular, so $q_v(\xi_v)=0$, and the values of
$b^{\rm pol}_v$ follow from $b^{\rm pol}(e_p,u_p)=1$,
$b^{\rm pol}(e_p,e_p)=b^{\rm pol}(u_p,u_p)=0$, orthogonality of the decomposition, and
$b^{\rm pol}_{\mathcal Z_\infty}(z_\infty,z_\infty)=0$. The sum over $v$ vanishes for global classes by
reciprocity. This is one linear equation in $(i,i')\in\F_2^{2s}$ with a pivot in $i'$, so it has $2^{2s-1}$ solutions. At a finite prime the condition is one coset of
$\mathcal K_p$, of size $\#E_f[2](\Q_p)\,2^{-\mathbf 1_{p\in T}}$ by Lemma~\ref{II.1}; at $\infty$ it is a single
class, and $\#E_f[2](\R)=4$. The component in $\mathcal Z_2$ contributes no further factor, and the product is
$2^{-s}/4$. The $H_p$-components $e_p+i_pu_p$ are not in $\langle u_p\rangle$, so neither class lies in $\mathcal V$, and
distinct classes are independent. If $z=z'$, the two classes differ by an
element of $\pi^{-1}(\mathcal U)=\mathcal V$ with components $(i_p+i'_p)u_p$, and conversely adding any element of
$\mathcal V$ to $\xi$ preserves $z$.
\end{proof}

For a pair of local conditions the product of the local ratios is $l^2$. A pair is \emph{admissible} for
$\mathfrak N_=$ if $z=z'$ (the two classes being distinct) and for $\mathfrak N_{\ne}$ if $z_2\ne z'_2$ and
$z_\infty=z'_\infty$, with $(i,i')$ satisfying the condition of Lemma~\ref{VII.2} in both cases.

\subsection{Orbit parametrizations and measures}\label{sub:VII.2}

Substituting $x-b/3$ for $x$ in $f^\mon$ gives $x^3-(I/3)x-J/27$, so $E_f\cong E^{I,J}$. We use the quartic forms
$g=(a,b,c,d,e)$, $I(g)$, $J(g)$, $\Delta(g)$, $g^\mon$ and the invariant $g_B$ of $B\in W_D$ of \S\ref{sub:VI.2}; from
now on $a,\dots,e$ denote the coefficients of $g$, and $(I(g),J(g))=(I,J)$. For lattice boxes we may
replace $g$ by $ug$ and $(I,J)$ by $(u^2I,u^3J)$ for a fixed positive rational $u$; this twists the reference
cubic quadratically and scales its roots, leaving $E[2]$ and its projective action unchanged; fixed denominators of
lattices are also allowed.

On a fixed subfamily defined by finitely many congruence conditions, with fixed trace of $\alpha$, let
$\Lambda_p\subset\Z_p^2$ be the local sets of invariants (maximality included), of volume $\varrho_p$, and $\Omega$ the image of $\W^+$ in
the coordinates $(I(g)/R^2,J(g)/R^3)$. The number of $(K,\alpha)$ in the subfamily is
\begin{equation}
 R^5\area(\Omega)\prod_p\varrho_p+o(R^5). \label{eq:VII.3}
\end{equation}
This is Lemma~\ref{II.3}, the determinant $81n^3$ of the map to $(I,J)$ cancelling by the product formula. Away from $6n$ the discriminants of $f$, of the depressed cubic and of $g$ differ by units. At large $p$ the set $\Lambda_p$ contains all $(I,J)$ with $p^2\nmid\Delta(g)$, and
$\varrho_p=1+O(p^{-2})$, since the cusp $4I^3=J^2$ is singular modulo $p$ only at the origin. We fix a smooth
$0\le\psi\le1$ with $\int\psi>0$, compactly supported in $\Omega$ off $I(g)J(g)=0$, evaluated on scaled invariants. Since the proof of
Theorem~\ref{VII.9} removes the real cuts by nonnegativity of $\mathcal Y_{\rm ns}$, no estimate near the real
discriminant boundary is needed.

\begin{lemma}\label{VII.3}
Let $k$ be $\Q$ or a completion, and let $\Delta(g)I(g)J(g)\ne0$. For a quaternion algebra $D$ over $k$, let
$G_2=\PGL_2\times\PGL_1(D)$ act on $W_D$. The orbits of the two stages correspond to first classes $\xi$ with $q(\xi)=0$ and, over $g$ with $a\ne0$, to second classes $\zeta$ with
\begin{equation}
 \bigl(q(\zeta),\,q(\zeta)+\xi\smile\zeta\bigr)=(0,[D]), \label{eq:VII.4}
\end{equation}
both stabilizers being $E[2]$. If $f$ is irreducible with Galois group $S_3$ and $\xi,\zeta$ are independent global
classes, then $g$ has Galois group $S_4$, the rational stabilizers are trivial, and, for split $D$, no rational
line on the first quadric is tangent to the intersection of the two quadrics. For the admissible pairs of
Lemma~\ref{VII.2} we use the unique $D$ with local invariants $b^{\rm pol}_v(\xi_v,\zeta_v)/2$; it is split at
$\infty$.
\end{lemma}

\begin{proof}
The correspondences are Lemma~\ref{V.inner}, with the order of the rulings of Lemma~\ref{VI.1}. Lemmas~\ref{V.2} and~\ref{V.3} give the assertions on the
Galois group and on tangent lines, the two ramification torsors having classes $\zeta$ and $\zeta+\xi$, which are
nonzero for independent classes, and the rational stabilizers are $E[2](\Q)=0$. Lemma~\ref{VII.2} gives the quaternion
algebra: the local invariants have sum zero, and the invariant at $\infty$ is $0$.
\end{proof}

\begin{lemma}\label{VII.4}
With Haar measures from rational invariant volume forms, the additive measures of the two representations
disintegrate off the discriminant into orbital integrals with factor $|\mathcal J_i|_v/\#E[2](k)$ per orbit, for
nonzero rational constants $\mathcal J_1,\mathcal J_2$ as in Lemma~\ref{VI.2}, and at fixed $a$ the passage to $db\,dc\,dd\,de$ in the second
stage contributes $|a|_v^6$. The volumes of $G_1(\Q)\backslash G_1(\A)$ and $G_2(\Q)\backslash G_2(\A)$ are $2$ and
$4$. At each place, over compact sets of invariants off the discriminant, there are nonnegative compactly supported
first kernels with orbital integral one on the prescribed orbits and zero on the others, multiplied at $\infty$ by
$\psi$, the finite ones $G_1(\Z_p)$-invariant, and second kernels with the same property for the prescribed second
orbits over $g$.

The kernels can be chosen uniformly in $Y_0\ge2$: at a fixed finite place allow first forms
in a fixed compact set of nonzero discriminant with $|a|_p\ge Y_0^{-1}$. At $\infty$, in the scaled coordinates
$g/R$, $B/R$, $a/R$, allow scaled first forms of norm at most $Y_0$, with $|\Delta(g)|$ bounded below and
$|a|\ge Y_0^{-1}$. There the product of the second kernel and the first test may be taken bounded, supported in $B$-coordinates of
norm $O(Y_0^{O(1)})$ (scaled at $\infty$), with additive precision modulus $O(Y_0^{O(1)})$ at finite places and real
derivatives through any fixed order $O(Y_0^{O(1)})$. At $\infty$ the first
kernel may be precomposed with an element of $G_1(\R)$ whose matrix on quartic forms and its inverse have norm at most
$Y_0$.
\end{lemma}

\begin{proof}
The disintegration, the factor $|a|_v^6$ and the kernels are given by Lemma~\ref{VI.2}, and the volumes by the
proof of Theorem~\ref{VI.8}; outside finitely many primes $\vol(G_1(\Z_p))=1-p^{-2}$ and
$\vol(G_2(\Z_p))=(1-p^{-2})^2$, as in the proof of Lemma~\ref{VI.7}. We average the finite first kernels over
$G_1(\Z_p)$. As in \S\ref{sub:VI.1}, the cohomological data are locally constant, also at $2$:
field factors and Frobenius values continue by matching roots, and theta actions and representatives of the local
classes by the same projective matrices and lifts, as a continuous family of quaternion forms has locally constant
isomorphism type. So coordinates on $\mathcal K_v^\perp/\mathcal K_v$ can be chosen on clopen sets, and at $\infty$ by
ordering the roots. Finitely many exceptional sets of invariants are made compact and of nonzero discriminant by
bounding the valuations of $I(g)$, $J(g)$, $\Delta(g)$; further locally constant data on them need only finite
partitions.

In the uniform version only $a$ may approach zero. Let
$r_1,\dots,r_4$ be the roots of $g^\mon$. They are bounded by a power of $Y_0$, by the root bound for monic
polynomials, and pairwise separated by at least $Y_0^{-c_{(0)}}$ for a fixed $c_{(0)}$, because
$\Delta(g^\mon)=a^6\Delta(g)$; the same holds in normalized variables at $\infty$. We diagonalize over a splitting
extension in a fixed split model of $W_D$. A normalized orthogonal eigenframe is a torsor under the finite group of
signed permutations, modulo an overall sign, with orientation fixed as in Lemma~\ref{VII.3}. Comparison with a fixed
orthonormal basis over a splitting field of the ambient form, through the twisted Galois action on isometries from
the standard diagonal space, gives descent matrices that are signed permutations modulo sign. At each place there are finitely many such data, as their Galois maps have bounded image and a local field has
finitely many extensions of bounded degree (Krasner; over $\R$ use $\mathbb C$).

For each datum we fix one constant frame realizing it; inserting new eigenvalues gives a rational local section
for any ordered eigenvalues with that permutation action. Frames with the same datum differ by a
rational group element, so permuting and changing signs gives a finite table of sections modulo orbits. The section
of a class is read off from the reference eigenframe: in the power basis of
$k[t]/(g^\mon(t))$ its idempotents are $\prod_{j\ne i}(t-r_j)/(r_i-r_j)$, with squared lengths $1/(g^\mon)'(r_i)$.
We normalize by square roots and apply the hyperbolic reduction of the power-basis pairing, which is polynomial
because the pairing between $1,t$ and $t^3,t^2$ is unitriangular (dualize and subtract half the remaining Gram
block). This uses boundedly many field operations, denominators bounded below by negative powers of $Y_0$, and square
roots of quantities with the same bounds; so does the matching of roots at the first stage, with the affine roots $r_i/a$ and the projectivities determined by three points, since the roots of the
reference cubic stay separated on the compact set of invariants. At finite places the first kernel itself has
fixed precision.

Hence at a finite place a perturbation of size $Y_0^{-c_{(1)}}/c_{(1)}$, for a large fixed $c_{(1)}$,
preserves all these choices. Indeed, Hensel's lemma at each simple root uses the square of the norm of its
derivative, and ratios of perturbed arguments of square roots lie in $1+p^{1+2v_p(2)}\Z_p$, or in the corresponding
deeper ideal of the extension, so they have compatible square roots near one. Because the nearby roots and square
roots are matched uniquely in these balls, the descent data are preserved. At $\infty$ the table is locally
constant in the ordered roots, whose derivatives of each fixed order are polynomially bounded by implicit
differentiation. We use one section per orbit on these charts and average on overlaps by a partition of unity on cubes of radius $Y_0^{-c_{(1)}}/c_{(1)}$ with bounded overlap and polynomially bounded derivatives
(disjoint balls in the finite case).

For the precision of the output: in a bounded bump on the group around such a frame, the spectral
projectors of the operator are the same interpolation polynomials in it. For a nearby operator, we project each
old unit eigenvector to the matching eigenline and normalize by the square root, near one, of its new squared
length. The resulting projective transport near the identity respects descent (by uniqueness and sign equivariance), has
determinant one after lifting, and varies with the same polynomial bounds. It
recovers all preimages up to signs, so the pushed bump has the stated precision or smoothness, also at chart edges
by using compactly supported bumps. For the pulled-back first test the chain rule
gives the asserted additional polynomial factors.
\end{proof}

\begin{lemma}\label{VII.5}
Let $p$ be outside a fixed finite set. Take integral quartic forms and integral $B$ whose second elementary
divisor is divisible by $p^{v_p(a)}$. Each unramified global first class has a local
integral representative, and for every such representative each unramified second class has a representative
satisfying the second condition. At fixed integral $a\ne0$ the second condition has additive volume
$p^{-6v_p(a)}$. If $v_p(a)=0$ and $v_p(\Delta(g))\le1$, or $v_p(a)=1$ and $p\nmid b\Delta(g)$, the integral points
satisfying these conditions represent exactly the unramified classes, and each orbital integral equals the volume
of the integral group.
\end{lemma}

\begin{proof}
We use the section $x^3y-(I/3)xy^3-(J/27)y^4$ of the proof of Lemma~\ref{VI.2}, integral at $p\nmid6n$. At a maximal prime outside $6n$ the reduction of the cubic is separable, a
double and a simple root, or a triple root. In the first case the translations fixed by
inertia have integral matrices of unit determinant by the derivative formula \eqref{eq:II.1}; in the second only the
translation by the simple root is needed, and its derivative is a unit; in the third the invariants of inertia
vanish. So the inflated unramified cocycle is projectively integral over an unramified extension, and it untwists
integrally: descend the smooth torsor under $\PGL_2$ or its square over a finite unramified extension, apply
Lang's theorem (a torsor under a connected smooth algebraic group over a finite field has a point), and lift by
smoothness. This proves the first assertion. For the second, make a substitution $g_0(z)=g(x_1,y_1)$ in $\SL_2(\Z_p)$, with $x_1=\gamma_{11}z+\gamma_{12}$ and
$y_1=\gamma_{21}z+\gamma_{22}$, so that $g_0$ has unit leading coefficient $c'$; this is possible since
$v_p(\Delta(g))\le2$ forces primitivity and $p>4$. As the first class is unramified, inertia acts on the roots of
$g_0$ as on $E[2]$ with a fixed origin, so the tame discriminant exponent of the quartic algebra equals that of the
cubic (degree minus number of inertia orbits), and the power order in $z$ is maximal by the discriminant-index
formula. Then $\operatorname{N}(y_1)=a/c'$, $t=ax_1/y_1$ and $(g^\mon)'(t)=a^2g_0'(z)/y_1^2$.
Multiplication by $a/y_1$ transports to the pairing $\Tr(vw/g_0'(z))$ and the operator
$c'x_1\operatorname{adj}(y_1)$, where $\operatorname{adj}(y_1)$ is the adjugate of multiplication by $y_1$. The pairing
is unimodular and split (the top coefficient divided by $c'$, with isotropic summand spanned by $1,z$). For
$v_p(a)>0$ the entry $\gamma_{21}$ is a unit and the cokernel of $y_1$ is cyclic, by eliminating $z$, so the
elementary divisors of the adjugate have exponents $0,v_p(a),v_p(a),v_p(a)$. Interchanging hyperbolic partners sets the
orientation. With a fixed root, the inertia-fixed even sign changes modulo sign have representatives constant on
inertia orbits, which preserve the maximal power lattice over the maximal unramified extension, a product of integer rings. Integral untwisting as before realizes all unramified second classes and
preserves the conditions on elementary divisors, the similitudes being units.

Modulo $p^{v_p(a)}$ a primitive admissible matrix has a unit diagonal pivot (reduce modulo $p$ first) and is
determined by its pivot row: there are $p^4-1$ nonzero choices modulo $p$, each with $p^{4(v_p(a)-1)}$
lifts, and the matrices divisible by $p$ are counted by the condition with $v_p(a)-1$. By induction the number of
residues is $p^{4v_p(a)}$, which gives the volume. For the last assertion we apply Lemma~\ref{III.7a}: the minors
satisfy its divisibilities, and $\Delta(g^\mon)=a^6\Delta(g)$. The local cubic coordinates here are unit changes of
the same integral coordinates at good primes.

An integral first form with $v_p(\Delta(g))\le1$ has a root fixed by inertia: in the separable case all
roots lift unramifiedly, and at valuation one there are one double and two simple projective roots, since worse
collisions are singular points of the discriminant, of valuation at least two by the Sylvester determinant after
moving infinity off the roots. Hence the torsor of roots is unramified. Its integral multiplicity is one even without
a second matrix: by elementary divisors, a nonintegral projective transport to another integral form would make the
last two coefficients divisible by $p^2$ and $p$, whence $p^2\mid\Delta(g)$. This covers the single count for any $v_p(a)$. For the second stage Lemma~\ref{III.7a} gives multiplicity one, and the integral
unramified representatives above exhaust the soluble count of $\#E[2](\Q_p)$ orbits. Directly, over the maximal
unramified extension each admissible lattice is stable under the maximal quartic order (split off the unit eigenvalue
and divide the ternary operator by $p$ in the second case); relative to the reference pairing, unit ratios on
unramified factors become squares, as do units on the ramified quadratic factor when there is one double and one
simple root; and a sign on a simple factor adjusts the orientation. So the projective transport exists over the
maximal unramified extension.
\end{proof}

\subsection{A sieve on the inner form}\label{sub:VII.3}

We adapt the sieve of \S\ref{sub:VI.3}, with its region, preliminary conditions and bad primes, to the counts of
Lemma~\ref{VII.2}, using the bounds of \cite{AAC} recalled in \S\ref{sub:III.1}; in particular
$h\ll_{n,\epsilon}R^\epsilon$, as $|\Delta(K)|\ll_nR^6$.

Fix a threshold $S$ exceeding all exceptional primes and a cap $k_1$ on the valuations of $I(g)$, $J(g)$,
$\Delta(g)$ at the primes $p\le S$. For the lower bound we also bound $v_p(a)\le k_1$ at these primes and $|a|/R$
away from zero; these cuts are removed later. We use fixed compact parts of fundamental domains for
$G_i(\Q)\backslash G_i(\A)$: for $G_1$ the real modular domain times $\prod_pG_1(\Z_p)$, with residual
integral projectivities; this is possible since a finite adelic lattice of rank two comes from a rational lattice by
the Chinese remainder theorem and is free over $\Z$. The same applies to split factors of $G_2$, and for a
division factor we use Lemma~\ref{V.6a}. Finite projections of compact sets are integral outside
a fixed finite set of primes chosen before $S$ (using all of the compact set of Lemma~\ref{V.6a}), and the cover is
partitioned measurably into fundamental representatives, the rational group being countable and discrete.
The finite tests at $p\le S$, bounded and locally constant on compact supports, reduce to finitely many
translates and congruences. At larger primes the lattices are standard in fixed rational bases and related to split matrix coordinates over
$\Z_p$ by invertible linear maps, because outside the discriminant and
the denominators a quaternion order is locally the matrix algebra (reduce the smooth torsor of the split matrix
algebra over the finite field, and lift). We fix a rational basis of $W_D$ and exclude the primes of its denominators; real compact translations change
the boxes by fixed constants.

\begin{lemma}\label{VII.6}
Count the rational pairs $(a,B)$, $B\in W_D(\Q)$, with $g$ recovered from the four coefficients of $g_B$ by undoing
the scaling by $(1,a,a^2,a^3)$, in compact boxes
\begin{equation}
 |a|\asymp R,\qquad \|B\|,\ \|g\|\ll R,\qquad |\Delta(g)|\gg R^6, \label{eq:VII.5}
\end{equation}
with bounded weights at $p\le S$ as above and, for $p>S$, the conditions $p^2\nmid a$, integrality, and the
condition of Lemma~\ref{VII.5}. A prime $p>S$ is bad if $p\nmid a$ and $p^2\mid\Delta(g)$, or $p\mid a$ and
$p\mid b\Delta(g)$, as in \eqref{eq:VI.5}. For fixed boxes and finite data:
\begin{enumerate}[label=\textup{(\alph*)}]
\item The number of points with no bad prime $p\le M_0$ but some bad prime $p>M_0$, divided by $R^5$, has upper
limit as $X\to\infty$ tending to $0$ as $M_0\to\infty$.
\item With no bad prime, the count weighted by a continuous compactly supported function of the scaled coordinates
times the finite tests is $R^5$ times the product of the local integrals with respect to the measures
\begin{equation}
 |a|_v^{-6}\,da\,dB \label{eq:VII.6}
\end{equation}
(in scaled variables at $\infty$), up to $o(R^5)$, with factors $1+O(p^{-2})$ at good primes.
\item Restricting to $f$ with Galois group $S_3$ and to independent pairs of classes changes the count by
$o(R^5)$.
\item The count of first forms alone satisfies (a)--(c) in compact boxes of quartic forms of nonzero discriminant,
with the measure $dg$, requiring only $p^2\nmid\Delta(g)$ at $p>S$ and restricting to $g$ with Galois group $S_4$.
\end{enumerate}
\end{lemma}

\begin{proof}
The region and conditions are those of \eqref{eq:VI.4} and \eqref{eq:VI.5}. Lemma~\ref{VI.3} gives the main term with measures \eqref{eq:VII.6} and the factors
$1+O(p^{-2})$, and bounds the points with a bad prime $M_0<p\le R^\eta$, $\eta=1/1000$, by $O(R^5/M_0)+o(R^5)$.
Lemma~\ref{VI.4} removes the bad $p>R^\eta$ dividing $a$ and the large singular reductions, Lemma~\ref{VI.5} gives
$R^{o(1)}$ points per pair of invariants, and Lemma~\ref{VI.6} treats the remaining $p>R^\eta$ with
$p^2\mid\Delta(g)$, proving (a) and (b). In Lemma~\ref{VI.5} the second orbits are parametrized by Lemma~\ref{VII.3} (equivalently~\ref{VI.1}).

For first forms alone the argument uses only the bound for first points, the large singular locus being removed by
resultants on cubes in the five-dimensional lattice. Its discriminant is
reduced, since one double and two simple projective roots give a smooth point by perturbing the quadratic cluster and
worse multiplicities have dimension at most three by parametrizing the roots, so the argument for intermediate and
small primes applies in dimension five.

For (c) and (d) we force a four-cycle and a three-cycle at two good primes. Each has probability bounded below at
large primes: at $p\nmid a$ there are $\gg p^4$ such monic quartic polynomials,
counting elements of degree four or three over the finite field, each with a split section and an orbit of size
$\gg p^6$ by its stabilizer, and the count of first forms has the same proportions after passing to $g^\mon$. These
separable conditions are compatible with the absence of bad primes, and $p\nmid a$ has relative measure bounded below,
so by (b) avoiding them on a growing finite set of primes costs a proportion tending to zero. The two cycles
force the Galois group $S_4$, as its order is divisible by $12$ and $A_4$ is excluded, so the resolvent cubic has
Galois group $S_3$ and the first class is nonzero. To exclude $\zeta=0$ and $\zeta=\xi$ we use further primes at
which $g$ has four distinct roots in $\F_p$ and the second class is nonzero and unramified. There the first class is
locally zero, and each nonzero class gives an integral orbit with distinct reduction: over the residue field the even
sign stabilizer is constant and Lang's theorem gives its four orbits, each of size $\gg p^6$, and the cocycle of the
reduction lifts unchanged by simple integral orthogonal eigenlines over the maximal unramified extension. Both
dependent choices avoid these positive proportions; letting the sets of primes grow proves (c) and (d). These
errors persist after multiplying by bounded kernels or integrating over compact sets of finite volume, since the
estimates are for unweighted points in containing boxes.
\end{proof}

\begin{lemma}\label{VII.7}
On a fixed subfamily as in \eqref{eq:VII.3}, with the caps at $p\le S$, put
$N_\psi=R^5\int\psi\prod_p\varrho_p$. For a local condition $(z,i)$, and for an admissible pair of local
conditions for $\mathfrak N_=$, the $\psi$-weighted counts divided by $N_\psi$ have lower limits as $X\to\infty$ at
least $2l(1-o_S(1))$ and $8l^2(1-o_S(1))$, with $o_S(1)$ uniform in the caps and the subfamily after $X\to\infty$.
\end{lemma}

\begin{proof}
Let $\mathfrak F_1$, $\mathfrak F_2$ be the fundamental representatives of \S\ref{sub:VII.3}, with variables $\gamma$, $\gamma'$. At the exceptional places we use first kernels $\varphi_{1,v}$ from Lemma~\ref{VII.4}, including
the conditions on the invariants, and second kernels $\varphi_{2,v}$, evaluated on $g$ itself and on the transformed
second point. At good primes we use the integral conditions of Lemma~\ref{VII.5}, at first with no exclusions, divided by
$\vol(G_i(\Z_p))$, so that the orbital integral is one where Lemma~\ref{VII.5} gives uniqueness. Consider
\begin{equation}
 \int_{\mathfrak F_1}\sum_{g\in\Q^5}\varphi_1(\gamma^{-1}g)\int_{\mathfrak F_2}
 \sum_{\substack{B\in W_D(\Q)\\ g_B=g^\mon}}\varphi_2(\gamma'^{-1}B;g)\,d\gamma'\,d\gamma, \label{eq:VII.7}
\end{equation}
with the scalings of Lemma~\ref{VII.4} at $\infty$. For the actual count the first sum runs over $f$ with Galois group
$S_3$ and prescribed first class and the second over the independent prescribed second classes, the kernels
encoding the local conditions. Then $a\ne0$ by
irreducibility, and scaling by $R^{-1}$ preserves the real classes (proof of Lemma~\ref{VI.7}). For classes
alone we omit the inner integral. A rational orbit with trivial stabilizer unfolds over the rational group into its product of local orbital
integrals.

For the lower bound we restrict, on $g$ itself, to the conditions of Lemma~\ref{VII.6} at good primes (no bad prime,
and $a$ squarefree there). As $\gamma_p$ is integral at good primes, this only discards first representatives. On each retained representative the inner unfolding gives exactly one per allowed second class
(Lemmas~\ref{VII.4} and~\ref{VII.5}), a number depending only on the first class. For the first
unfolding, on every retained rational orbit the local multiplicity of integral first representatives at good primes
is one in normalized measures, since the discriminant has valuation at most one. Hence deleting representatives,
restricting to compact domains and imposing cuts on $a$ (invariant under first projectivities or not) give at most
the desired count; for classes alone we use only the conditions on the first discriminant.

At fixed group variables the double sum is a lattice sum over $(a,B)$, $g_B$ recovering the other four coefficients
of $g$. Conversely, by Lemmas~\ref{VII.3} and~\ref{VII.5} and the
exceptional kernels, the generic independent points of this sum that survive the sieve satisfy exactly the required
conditions. Integral matrices recover integral quartic forms by their minors at good primes, and at finite places the
conditions on the invariants put the coordinates of $f$ in $\Z_p$, so these points come from integral forms $f$.

We apply Lemma~\ref{VII.6}: the compact supports and group cuts give \eqref{eq:VII.5}, including the lower bound
on the discriminant, and for fixed cuts all errors are controlled before exhaustion. In the
product integral we translate the second group variable away, by invariance of the additive volume and of $g_B$. At $\infty$ and at $p\le S$, Lemma~\ref{VII.4} integrates the second kernel first; the slice factor cancels
\eqref{eq:VII.6}, and there remains $|\mathcal J_2|_vl_v$ times the first additive measure, with the first test still
evaluated on $\gamma_v^{-1}g$. We remove the real and finite cuts on $a$ by monotone convergence (the hyperplane $a=0$ is
null), translate by $\gamma_v$, and integrate the first kernel, obtaining $|\mathcal J_1|_vl_v$ times the invariant
volume, with $\psi$ at $\infty$. Then we exhaust both group domains. The volumes give $2\cdot4$ by
Lemma~\ref{VII.4}, and the rational constants cancel by the product formula once $S$ contains their prime supports.
The remaining factors at good primes relative to $\varrho_p$, normalizations included, are $1+O(p^{-2})$ by
Lemma~\ref{VII.6}. The same argument with one stage gives $2$ and one copy of
each ratio. The error products do not depend on the caps, and the possible $D$ are finitely many for fixed $n$.
\end{proof}

\subsection{An upper bound for the subtracted count}\label{sub:VII.4}

We bound $\mathfrak N_{\ne}$, with the weight $\psi$ of the positive terms, from above. Since $h\ll R^\epsilon$ at the first stage, truncating at small powers of $R$ costs only an arbitrarily small
power. At the second stage the moving moduli and supports are controlled by the uniform part of Lemma~\ref{VII.4}.

\begin{lemma}\label{VII.8}
On the same capped subfamily and with the same $\psi$, the $\psi$-weighted count of each admissible pair of local
conditions for $\mathfrak N_{\ne}$, divided by $N_\psi$, has upper limit as $X\to\infty$ at most $8l^2(1+o_S(1))$.
\end{lemma}

\begin{proof}
Multiply each term of the entire first unfolding by the actual number of allowed second classes. This majorizes
the count, as by Lemma~\ref{VII.5} the orbital integrals at good primes are at least one, with equality at unit
discriminant and unit $a$, so at almost all primes of each orbit. The second
multiplicity is at most $h=O_\epsilon(R^\epsilon)$ (\cite{AAC}), since allowed second classes differ by elements of
$\mathcal V$. The first kernels are bounded independently of $R$ and
force $g$ to be integral up to a fixed denominator supported at $p\le S$. Let $\upsilon\gg1$ be the diagonal parameter
of the real modular domain for $G_1$, whose measure on dyadic ranges of $\upsilon$ is $O(\upsilon^{-2})$. In a lower
triangular convention the bounds on the coefficients of $g$ are constant multiples of
\begin{equation}
 R/\upsilon^4,\quad R/\upsilon^2,\quad R,\quad R\upsilon^2,\quad R\upsilon^4. \label{eq:VII.8}
\end{equation}
Indeed, use $(\upsilon^{-1},\upsilon)$ on the two variables, a bounded triangular shear preserving the first
coefficient coordinate, and a bounded compact factor on the right; the modular domain has bounded shear and Haar
density proportional to $\upsilon^{-2}d^\times\upsilon$ times bounded factors. As
$a\ne0$, $\upsilon\ll R^{1/4}$, and the elementary lattice count is $O(R^5)$ per box, or $O(R^4\upsilon^4)$ at
fixed $a$.

Take a sufficiently small fixed $\epsilon_1>0$, subject to the inequalities below, and discard
$\upsilon>R^{\epsilon_1}$ at a cost of $O(R^{5-2\epsilon_1+\epsilon})$. In the rest we discard $|a|<R^{1-10\epsilon_1}$,
and the $a$ for which the part of the numerator of $a$ supported at $p\le S$, or the product of the exact prime powers
$p^{v_p(a)}$ with $v_p(a)\ge2$ and $p>S$, exceeds $R^{20\epsilon_1}$. These cost $o(R^5)$: the first cut leaves
$O(R^{1-10\epsilon_1})$ values of $a$, and each of the others $O_S(R^{1-5\epsilon_1})$, by summing the reciprocals of
the divisors above $R^{20\epsilon_1}$ and using the convergence of $\sum m^{-3/4}$ over $S$-smooth numbers and over
powerful numbers (written as $u^2v^3$); we multiply by $O(R^{4+4\epsilon_1+\epsilon})$ and take
$\epsilon<\epsilon_1/2$. Fixed denominators affect only constants. Now
\[
 a_1\coloneqq\prod_{p>S,\ v_p(a)=1}p\ \gg\ R^{1-50\epsilon_1},\qquad a_1\ll R.
\]

For retained $a$ and $\gamma$ we majorize the second count by the inner unfolding in \eqref{eq:VII.7} with all
conditions of Lemma~\ref{VII.5} at good primes, higher powers of $p$ included. We drop the restrictions to generic
points and prescribed classes, keeping the condition $\Delta\ne0$ and, for split
$G_2$, the absence of rational tangent lines of the rulings; by Lemma~\ref{VII.3} no allowed pair is lost. For fixed
$a$ the sum over $B$ is weighted by both kernels on the recovered $g$; at good primes this is integrality of $B$
with the elementary divisor condition, whose $i$-minors are divisible by $p^{(i-1)v_p(a)}$, giving integrality of $g$.

The normalizations at good primes are constant. At $p\le S$ Lemma~\ref{VII.4} applies with
$Y_0\ll R^{O(\epsilon_1)}$, by the cuts on $a$ and the fixed first denominators, and the same holds at $\infty$ by
\eqref{eq:VII.8} and the real cutoff on the invariants. So, for fixed $S$ and caps, there is $c_{(*)}\ge1$,
independent of $\epsilon_1$ and $R$, such that in rational lattice coordinates the denominators at fixed primes and
the additional moduli (including higher powers at good primes) have product at most
$R^{c_{(*)}\epsilon_1}$, the real support has size at most $R^{1+c_{(*)}\epsilon_1}$, and the derivatives through
order $30$ in scaled coordinates are at most $R^{c_{(*)}\epsilon_1}$. The kernels are bounded, and so are the finite group
representatives at the exceptional places (\S\ref{sub:VII.3}); only the split real factors have cusps.

Choose $\epsilon_2>0$ small first and then $\epsilon_1$ much smaller. Where all split
diagonal parameters of the second domain are at most $R^{\epsilon_2}$, we drop the remaining global exclusions. Poisson summation gives the
full additive integral plus $O(R^{7/2+c_{(2)}\epsilon_2+c_{(3)}\epsilon_1+\epsilon})$ for each $a$, uniformly,
with $c_{(2)}$, $c_{(3)}$ independent of $\epsilon_2$, $\epsilon_1$ and $R$. Indeed, clear denominators by an integer $\mathfrak l\le R^{c_{(*)}\epsilon_1}$ prime to $a_1$, so that the remaining finite weight has
modulus $m_1\le R^{c_{(*)}\epsilon_1}$ prime to $a_1$ and Fourier sums $O(m_1^{10})$. By the tensor weights the
inverse real group element has norm at most $c_{(*)} R^{4\epsilon_2}$ and determinant one, and
by the bounds on derivatives and support the scaled real Fourier transform before this action is
$O(R^{c_{(*)}\epsilon_1}(1+\|\mathbf k\|)^{-30})$. So the error is
\[
 O\Bigl(R^{c_{(*)}\epsilon_1}\Bigl(\frac{\mathfrak lR}{a_1m_1}\Bigr)^{10}m_1^{10}a_1^{7/2+\epsilon}
 \sum_{\mathbf k\ne0}\|\mathbf k\|^{1/2}\Bigl(1+\frac{\mathfrak lR\|\mathbf k\|}{c_{(*)} R^{4\epsilon_2}a_1m_1}\Bigr)^{-30}\Bigr),
\]
and the estimate of the sum over $\mathbf k$ in the proof of Lemma~\ref{III.1} gives the claim, for example with
$c_{(2)}=42$. The zero frequency is the additive adelic volume, the covolume accounting for the cleared denominators, and
group translations preserve it.

On the rest of the second domain we clear denominators likewise, keep only the rank condition at the primes of
$a_1$, and use boxes with common scale $R_1=c_{(*)} R^{1+c_{(*)}\epsilon_1}\ge a_1$,
enlarging $c_{(*)}$ if necessary. We show that the count there is
\begin{equation}
 \ll_\epsilon R^\epsilon R_1^{10}/a_1^6. \label{eq:VII.9}
\end{equation}
Use rational tensor coordinates for the split group, the first two basis vectors spanning a rational line of a ruling.
If both factors split, let $\upsilon_1\ge\upsilon_2\gg1$ be their diagonal parameters (after interchanging the
factors), so that $\upsilon_1>R^{\epsilon_2}$. The bounds on the ten upper triangular entries of $B$ are the products
of two, possibly equal, of the four weights $1/(\upsilon_1\upsilon_2)$, $\upsilon_2/\upsilon_1$, $\upsilon_1/\upsilon_2$,
$\upsilon_1\upsilon_2$, times $R_1$, and the lower triangular shear has bounded conjugate when moved to the right. The
entries $B_{11},B_{12},B_{22},B_{13},B_{14}$ have the bounds
\[
 R_{11}=\frac{R_1}{(\upsilon_1\upsilon_2)^2},\quad R_{12}=\frac{R_1}{\upsilon_1^2},\quad
 R_{22}=\frac{R_1\upsilon_2^2}{\upsilon_1^2},\quad R_{13}=\frac{R_1}{\upsilon_2^2},\quad R_1,
\]
so $R_{11}R_{22}=R_{12}^2$. The restriction of $B$ to the first line of the ruling has nonzero determinant
$B_{11}B_{22}-B_{12}^2$, by the retained exclusion of tangent lines (a line in the base locus would contradict
smoothness of the complete intersection), and this determinant is divisible by $a_1$. We choose
$\epsilon_1$ so that $R_{12}=o(a_1)$ throughout this cusp. Then $B_{11}\ne0$, since otherwise squarefreeness gives
$a_1\mid B_{12}$ and so $B_{12}=0$. The integer $a_2=\gcd(B_{11},a_1)\ll R_{11}$ divides $B_{12}$, $B_{13}$, $B_{14}$
by the rank condition. The determinant $B_{11}B_{22}-B_{12}^2$ is $a_1$ times a nonzero integer (by the same squarefree argument) of
absolute value $\ll R_{12}^2/a_1$. For each value of $B_{12}$ and of this integer the
divisor bound gives $O(R^\epsilon)$ factorizations, hence there are $O(R^\epsilon R_{12}^3/(a_1a_2))$ triples
$(B_{11},B_{12},B_{22})$, and $O(R_{13}R_1/a_2^2)$ choices of $(B_{13},B_{14})$. The last five entries have bounds $\gg a_1$, with product $R_1^{10}/(R_{12}^3R_{13}R_1)$. Modulo the primes of $a_1/a_2$ a pivot determines the
completion, and at the primes of $a_2$ the remaining rank cone of order three has $p^3$ elements, giving $O(a_2^3/a_1^5)$ times that product
completions. Summing over $a_2\mid a_1$ with the divisor bound gives
\eqref{eq:VII.9}.

For a division factor only the first factor has a cusp $\upsilon_1>R^{\epsilon_2}$. In coordinates
$(x_0,\mathbf v_1,\mathbf v_2,\mathbf v_3)\in\Q\oplus(D^0)^3$ the bounds are $R_1$, $R_1/\upsilon_1^2$, $R_1$,
$R_1\upsilon_1^2$. Over a split place the symmetric blocks of $B$ are $\mathcal M_1$, $\mathcal M_2+x_0\Psi$,
$\mathcal M_2-x_0\Psi$, $\mathcal M_3$ in reading order, where $\Psi$ is alternating and $\mathcal M_i$ is the binary
symmetric matrix representing $\mathbf v_i$; this is the decomposition into symmetric and alternating tensors of
\S\ref{sub:VI.3}, and $\det\mathcal M_1$ is a unit multiple of the reduced norm outside fixed primes. The first quadric
has zero diagonal blocks, so $\mathbf v_1=0$ would make $g_B$ a square. Otherwise the reduced norm of $\mathbf v_1$ is
nonzero, as $D$ is a division algebra, and divisible by $a_1$ after clearing fixed denominators. Put
$L_*=R_1/\upsilon_1^2$. For each nonzero value $\ll L_*^2$ there are $O_\epsilon(L_*^{1+\epsilon})$ vectors $\mathbf v_1$ when
$L_*\gg1$: diagonalize over $\Q$, fix one coordinate, and count representations by the remaining anisotropic binary
norm. After a fixed scaling, the ideals of each nonzero norm in the fixed quadratic field are divisor-bounded in number,
and their generators in the box differ by $O(\log(2+L_*))$ powers of a unit, by Dirichlet's unit theorem
(both embeddings are bounded above, and below by the reciprocal bound for a nonzero integral norm). A zero residual norm
gives only zero. So the first block contributes $O_\epsilon(R^\epsilon L_*^3/a_1)$, also when no nonzero multiple of
$a_1$ fits. Modulo each prime of $a_1$ at most $p^2$ completions remain, since a nonzero first block fixes all but two
pivot entries and a zero one leaves only the last binary rank cone. The remaining bounds are $\gg a_1$, which gives
$O(a_1^2R_1^4(R_1\upsilon_1^2)^3/a_1^7)$ completions and \eqref{eq:VII.9} in this case.

The split Haar tails are $O(R^{-2\epsilon_2})$ and the division representatives compact, so \eqref{eq:VII.9} contributes $O(R^{4-2\epsilon_2+c_{(4)}\epsilon_1+\epsilon})$ for each $a$, with $c_{(4)}$
independent of $\epsilon_2$, $\epsilon_1$ and $R$. We first choose $42\epsilon_2<1/4$, then $\epsilon_1$ so small that
$c_{(3)}\epsilon_1<1/8$, $c_{(4)}\epsilon_1<\epsilon_2$ and $R_1/R^{2\epsilon_2}=o(a_1)$, and finally
$\epsilon$ small. Both errors are then $o(R^4)$ uniformly, hence $o(R^5)$ after summing over the $O(R)$ values of $a$ and the first
domain.

We evaluate the zero frequency directly at the growing cutoffs, bounding the volume of the second domain by $4$. For each retained $a$, at $\infty$ and $p\le S$, integrating the second variable by Lemma~\ref{VII.4} gives $|a|_v^6|\mathcal J_2|_vl_v$ times the integral of the transformed first test in the last
four coefficients. At the other primes the additive integral, apart from the normalizations of the groups, is exactly
$|a|_p^6$ by Lemma~\ref{VII.5}, also at higher powers. So the factors of $a$ cancel, as do the rational second constants. Besides $4l\prod_{p>S}(\vol(G_1(\Z_p))\vol(G_2(\Z_p)))^{-1}$ there remains the sum, over the $a$
integral away from $p\le S$, of the marginals of the first test, integrated over the part of the first domain with
$\upsilon\le R^{\epsilon_1}$. We extend this nonnegative sum to all such $a$, including $a=0$, where the second kernel, which needs $g^\mon$, no longer appears. The finite marginals are fixed residue conditions from $\varphi_1$, and the real marginal is $R^4\Phi_\gamma(a/R)$, where $\Phi_\gamma$ is the marginal of the unit first test transformed by
$\gamma_\infty^{-1}$.

The total variation of $\Phi_\gamma$ is $O(\upsilon^4)$, by integrating $|\Phi_\gamma'|$ and changing variables by
the first representation, of determinant one, using the norm of its inverse. So the one-dimensional
Riemann sum over residue classes differs from the product integral by $O_S(R^4\upsilon^4)$, with fixed dependence on
the kernel (sum the variation over the intervals of the mesh), which is $o(R^5)$ uniformly. Translating away the
first group elements in the full additive integral and using Lemma~\ref{VII.4} again gives
$R^5l\int\psi\prod_{p\le S}\varrho_p$, and the first domain has volume at most two. Relative to $N_\psi$ the
remaining factor is $\prod_{p>S}(\vol(G_1(\Z_p))\vol(G_2(\Z_p))\varrho_p)^{-1}=1+o_S(1)$.
\end{proof}

\subsection{Proof of the lower bound}\label{sub:VII.5}

\begin{theorem}\label{VII.9}
Let $e_*=\sum_{p\in T}e_p$. Then
\[
 \liminf_{X\to\infty}\frac{1}{N_T(X)}\sum_{(K,\alpha)}
 \#\bigl\{(\xi,\xi+\chi):\ \xi\in\mathcal R,\ \pi(\xi)\in e_*+\mathcal U+(e'_2+f'_2,e'_\infty+f'_\infty),\
 0\ne\chi\in\mathcal V\bigr\}\ \ge\ \frac14,
\]
the sum being over the $(K,\alpha)$ counted by $N_T(X)$.
\end{theorem}

\begin{proof}
The summand is $\mathcal Y_{\rm ns}$. For each large fixed $S$ we impose finite caps on the valuations of $I$, $J$ and
$\Delta(g)$ at all primes $p\le S$, and partition the retained set by the trace of $\alpha$ and by the locally constant
coordinates of \S\ref{sub:VII.2}. By Lemma~\ref{II.3}, maximality and the conditions defining $T(K,\alpha)$ there are congruence conditions, so
the capped subfamilies are finitely many and disjoint. The removed proportion
can be made less than $1/S$, since the zero sets of the three nonzero polynomials have local measure zero and
\eqref{eq:VII.3} gives the actual proportions. The removal is controlled for the weights too: pointwise
$\mathcal Y_{\rm ns}\le h^2$, $\mathfrak N_=,\mathfrak N_{\ne}\le4h^2$ and $\mathfrak N_1\le4h$, and by \eqref{eq:II.4} the
upper limit as $X\to\infty$ of the deleted second moment divided by the count of the family is at most
$15\cdot16^{\omega(n)}/S$ (the cyclic contribution being negligible by Lemma~\ref{II.3}). The real cuts need only first
moments: apply \eqref{eq:VII.1} with $\psi$ throughout, pass to the uncut left side as $\mathcal Y_{\rm ns}\ge0$, and
majorize the subtracted $\psi h$ by the full first moment.

The count $\mathcal Y_{\rm ns}$ is intrinsic also when $2\in T$: pairing to one with $u_2$ selects $e_2,f_2$
independently of the orthogonal splitting, and then $q_2=1$ is exactly the nonsingular point of $\mathcal Z_2$. So the locally constant choices do not change it.

On a fixed subfamily, Lemma~\ref{VII.7} for $\mathfrak N_1$ and $\mathfrak N_=$, and Lemma~\ref{VII.8} for
$\mathfrak N_{\ne}$, give, up to factors $1+o_S(1)$, the coefficients
\[
 9\cdot2^s(2l)=\frac92,\qquad 9\cdot2^{2s-1}(8l^2)=\frac94,\qquad 3\cdot3\cdot2\cdot2^{2s-1}(8l^2)=\frac{18}4,
\]
by \eqref{eq:VII.2} and Lemma~\ref{VII.2}: there are nine points $z\in\mathfrak S$ and $2^s$ vectors $i$, and for
$\mathfrak N_{\ne}$ three components at $\infty$ and six ordered pairs of distinct components at $2$ (including the
pairs of nonzero singular points of $\mathcal Z_2$). Letting $X\to\infty$ first for fixed choices and summing by
\eqref{eq:VII.3}, the aggregate $N_\psi/N_T(X)$ tends to the retained proportion times $\int\psi/\area(\Omega)$;
Lemma~\ref{II.3} gives that the mean of $h$ tends to $5/4$, also over the $(K,\alpha)$ with Galois group $S_3$, by its
estimate for cyclic fields. We then let $S\to\infty$ together with the caps, and finally $\int\psi\uparrow\area(\Omega)$ by
exhaustion, the excluded curves being null. By \eqref{eq:VII.1},
\[
 3\liminf_{X\to\infty}\frac{\sum\mathcal Y_{\rm ns}}{N_T(X)}\ \ge\ \frac94-\frac{18}4+4\cdot\frac92-12\cdot\frac54
 =\frac34 .
\]
The resulting bound $1/4$ equals $2^{2s-1}\cdot8\cdot4^{-(s+2)}$, the value of Theorem~\ref{VI.8} for the $2^s$ components at $T$ and the $2^{s-1}$
differences $\chi$ of even sum, $\chi$ with all components zero included.
\end{proof}

\section{The second moment over a set of invariants and the proof of Theorem~\ref{thm:height}}\label{sec:VIII}

In this section we prove the technical theorem from which the main theorems follow. It orders the fields by a
region of the plane of invariants (\S\ref{sub:I.2}) and gives the count, the proportions of the families with
given $T$ and the second moment on each of them. For $T\subseteq P_n$ let $w(T)$ be as in \eqref{eq:II.3}, so that
$w(\varnothing)=\rho$, and define, in the order $(M_+,M_-)$,
\begin{equation}
 (M_+(T),M_-(T))=\begin{cases}(3,6),&T=\varnothing,\\(15/8,3),&T\ne\varnothing,\end{cases}  \label{eq:M1}
\end{equation}
and the averages $M_\sigma(n)=\sum_{T\subseteq P_n}w(T)M_\sigma(T)$, namely
\begin{equation}
 M_+(n)=\frac{15}8+\frac98\rho,\qquad M_-(n)=3+3\rho.                           \label{eq:M2}
\end{equation}

\begin{theorem}\label{thm:region}
Fix $n\ge1$, let $\W$ be a region and let $\sigma\in\{+,-\}$ with $\area(\W^\sigma)>0$. Then
\[
 \#F_{\W^\sigma}(X)=c_n\area(\W^\sigma)X^{5/6}(1+o(1)),
\]
with $c_n$ as in \eqref{eq:cn}. As $X\to\infty$, the proportion of $F_{\W^\sigma}(X)$ consisting of fields with
$T(K,\alpha)=T$ tends to $w(T)$ for every $T\subseteq P_n$, and the average of $\#\Cl_2(K)^2$ over these fields
tends to $M_\sigma(T)$. The average of $\#\Cl_2(K)^2$ over $F_{\W^\sigma}(X)$ tends to $M_\sigma(n)$, and over
$F_\W(X)$ it tends to $a_+(\W)M_+(n)+a_-(\W)M_-(n)$.
\end{theorem}

We first prove the lower bounds matching Lemma~\ref{IV.3}, in the notation of Section~\ref{sec:upper}.

\subsection{The lower bound for the second moment}\label{sub:VIII.1}

For $s\ge2$ we bound from below the number of pairs of classes in $\mathfrak A$ that differ by an element of
$\mathcal V$.

\begin{lemma}\label{VIII.1}
Let $s\ge2$ and put $\mathcal Y=\#\{(\xi,\xi+\chi):\xi\in\mathfrak A,\ 0\ne\chi\in\mathcal V\}$. These are ordered
pairs of distinct nonzero classes, $\mathcal Y=2^jh(h-1)$, and
\begin{equation}
 \liminf_{X\to\infty}\mathbb E_X\mathcal Y\ \ge\ \begin{cases}3,&\sigma=-,\\5/2,&\sigma=+.\end{cases} \label{eq:VIII.1}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{IV.1}, $\xi$ and $\xi+\chi$ are distinct and lie outside $\mathcal V$, hence are nonzero, and their
sum is $\chi$; this gives the count. The two classes have the same $\mathcal Z$-component, and their
$H_p$-components differ by $\ell(\chi)_pu_p$. Conversely, distinct classes of $\mathfrak A$ with the same
$\mathcal Z$-component differ by an element of $\mathcal V\setminus\{0\}$, so no pair is counted twice.

Let $\mathbb E^{S_3}_X$ be the average over the $(K,\alpha)$ with Galois group $S_3$, and $\mathcal Y_{\rm sing}$
the part of $\mathcal Y$ whose $\mathcal Z$-component is singular in each of $\mathcal Z_2$, $\mathcal Z_\infty$. By
Theorem~\ref{VI.8}, $\liminf_X\mathbb E^{S_3}_X\mathcal Y_{\rm sing}\ge4(3/4)^j$. Indeed, the local conditions of
that theorem fix the vector $i\in\F_2^T$ of the first class, one of the $3^j$ such points of $\mathcal Z$, and a
vector $v\in\F_2^T$ with $\sum_pv_p=0$. The second class has the same $\mathcal Z$-component, its
$H_p$-components are changed by $v_pu_p$, and it differs from the first also for $v=0$. These choices give
$2^s3^j2^{s-1}$ disjoint lower bounds $8\cdot4^{-(s+j)}$.

If $\sigma=+$, let $\mathcal Y_{\rm ns}$ be the part with $\mathcal Z$-component
$(e'_2+f'_2,e'_\infty+f'_\infty)$. Theorem~\ref{VII.9}, summed over all $i$ and all $v$ with
$\sum_pv_p=0$, with $\chi\ne0$ and with its own upper estimate for the subtracted count of mixed pairs, gives
$\liminf_X\mathbb E^{S_3}_X\mathcal Y_{\rm ns}\ge1/4$. Both bounds are for the full averages over Galois group
$S_3$, after the respective exhaustions, with $R=X^{1/6}$ and the condition $(I/R^2,J/R^3)\in\W^\sigma$. Depressing
$f^\mon$ gives $x^3-(I/3)x-J/27$, so the region, the module, the sum over $b$ and maximality agree.

The decomposition is intrinsic. If $2\in T$, pairing to one with $u_2$ selects exactly the $H_2$-components
$e_2,f_2$ with arbitrary $\mathcal Z_2$-component, on which $q_2$ is the value of $q$ on the
$\mathcal Z_2$-component; if $2\notin T$, $q_2$ is already this value. So the two estimates neither overlap nor
omit pairs. By Lemma~\ref{IV.1}, $q_{\mathcal Z}$ vanishes on the $\mathcal Z$-component, so only
$\mathcal Y_{\rm sing}$ occurs if $\sigma=-$, and $\mathcal Y=\mathcal Y_{\rm sing}+\mathcal Y_{\rm ns}$ if
$\sigma=+$. The lower bounds are therefore $4(3/4)=3$ and $4(3/4)^2+1/4=5/2$. As $\mathcal Y\ge0$ and the
proportion with Galois group $S_3$ tends to one, \eqref{eq:VIII.1} follows; moreover $\mathcal Y\le2^jh^2$, so cyclic
fields contribute negligibly by Lemma~\ref{II.3}.
\end{proof}

\subsection{Proofs of the theorems}\label{sub:VIII.2}

The upper bound of Lemma~\ref{IV.3} and the lower bound of Lemma~\ref{VIII.1} now give the limits for $s\ge2$.

\begin{proof}[Proof of Theorem~\ref{thm:region}]
For $s\ge2$, $h^2=2^{-j}\mathcal Y+h$ with \eqref{eq:II.2} and Lemma~\ref{VIII.1} gives lower limits at least
\[
 \frac{5/2}{4}+1+\frac14=\frac{15}{8}\quad(\sigma=+),\qquad\frac32+1+\frac12=3\quad(\sigma=-),
\]
the upper bounds of Lemma~\ref{IV.3}. Section~\ref{sec:small} gives the same limits for $s=1$, and $3$, $6$ for
$s=0$. Subtracting $1+3m$ for $s>0$, the mean of $Q(h)$ tends to $2m^2$. These are limits on $F_{\W^\sigma}(X)$ for
the fixed region $\W$, which proves \eqref{eq:M1}. By Lemma~\ref{II.3} the finitely many families
$T(K,\alpha)=T$ have limiting proportions $w(T)$, independent of $\W$, with $w(\varnothing)=\rho$, and
$\rho M_\sigma(\varnothing)+(1-\rho)M_\sigma(T\ne\varnothing)$ gives \eqref{eq:M2}:
\[
 \rho\cdot3+(1-\rho)\tfrac{15}8=\tfrac{15}8+\tfrac98\rho,\qquad \rho\cdot6+(1-\rho)\cdot3=3+3\rho .
\]
The limits in the two signatures may be pooled with the proportions $a_\pm(\W)$ of Lemma~\ref{II.3}, because both
signatures use the same finite local conditions and their counts are proportional to $\area(\W^\pm)$ with the same
constant $c_n$. This gives the limit $a_+(\W)M_+(n)+a_-(\W)M_-(n)$, and the count of $(K,\alpha)$ is that of
Lemma~\ref{II.3} summed over $b$, which gives \eqref{eq:cn}. All coefficients of $\rho$ are positive, and $\rho=1$
exactly when $P_n=\varnothing$, that is, when $n$ is a square.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height} and of Theorem~\ref{thm:strata} for the height ordering]
The set $\mathcal B_1=\{|I|<n^{2/3},\ |J|<2n\}$ is an open rectangle, hence a region, and $(K,\alpha)$ lies in
$F_{\mathcal B_1}(X)$ exactly when $H(K,\alpha)<X$. In $\mathcal B_1$ the condition $\Delta(I,J)>0$, that is
$4I^3>J^2$, means $0<I<n^{2/3}$ and $|J|<2I^{3/2}$, and then $|J|<2n$ holds automatically. As the curve $\Delta=0$
is null,
\[
 \area(\mathcal B_1^+)=\int_0^{n^{2/3}}4I^{3/2}\,dI=\tfrac85n^{5/3},\qquad
 \area(\mathcal B_1^-)=8n^{5/3}-\tfrac85n^{5/3}=\tfrac{32}5n^{5/3}.
\]
Both are positive, so Theorem~\ref{thm:region} applies to $\mathcal B_1$ in each signature. It shows that the
number of fields of signature $+$ (resp.\ $-$) with $H(K,\alpha)<X$ is $\frac85c_nn^{5/3}X^{5/6}(1+o(1))$ (resp.\
$\frac{32}5c_nn^{5/3}X^{5/6}(1+o(1))$), that the proportion with $T(K,\alpha)=T$ tends to $w(T)$, that the second
moment over the fields with $T(K,\alpha)=T$ is $M_\sigma(T)$, and that the second moment over all fields of
signature $\sigma$ is $M_\sigma(n)$, which by \eqref{eq:M2} is Theorem~\ref{thm:height}. Taking $T=\varnothing$
gives the density $w(\varnothing)=\rho$ stated before Theorem~\ref{thm:strata}, and Theorem~\ref{thm:strata}(a),
since $M_\sigma(\varnothing)=3,6$. If $n$ is not
a square, the sets $T\ne\varnothing$ have proportions $w(T)>0$ summing to $1-\rho>0$, and since $M_\sigma(T)$ takes
the same value $15/8$ or $3$ on all of them, the second moment over their union is that value; this is
Theorem~\ref{thm:strata}(b). With $a_+(\mathcal B_1)=1/5$ and $a_-(\mathcal B_1)=4/5$ the second moment over the
fields of both signatures is
\[
 \tfrac15\bigl(\tfrac{15}8+\tfrac98\rho\bigr)+\tfrac45(3+3\rho)=\tfrac{111}{40}+\tfrac{21}8\rho .\qedhere
\]
\end{proof}

\section{The discriminant ordering and the proofs of Theorems~\ref{thm:B} and~\ref{thm:strata}}\label{sec:IX}

In this section we put Le's count of $n$-monogenized cubic fields by discriminant in our normalization, bound the
number and the second moment of the fields whose invariants lie near the cusp $4I^3=J^2$, and deduce
Theorems~\ref{thm:B} and \ref{thm:strata} for the discriminant ordering from Theorem~\ref{thm:region}. A field
below is an $n$-monogenized cubic field $(K,\alpha)$, with form $f$.

\subsection{Le's count in our normalization}\label{sub:IX.1}

Le's invariants $I,J$ and discriminant of a form with leading coefficient $n$ are those of \S\ref{sub:intro.1},
his $n$-monogenized pairs and their isomorphisms are those of \S\ref{sec:intro}, and he represents each translation
class by the form with $0\le b<3n$ \cite[\S\S1.1 and 2.1]{Le2}. He puts
$\Omega^\pm=\{(I,J)\in\R^2:0<\pm(4I^3-J^2)\le27\}$, and for a prime $p$ he lets $\widetilde\mu_p$ be the probability
measure on the forms $nx^3+rx^2y+cxy^2+dy^3$ with $0\le r<p^{v_p(3n)}$ and $(c,d)\in\Z_p^2$ that is
$p^{-v_p(3n)}$ times counting measure in $r$ times Haar measure in $(c,d)$ \cite[\S2.2]{Le2}. Let $T_p$ be the set of
these forms that are maximal over $\Z_p$.

\begin{lemma}\label{IX.1}
Put $\mathcal D^\pm=\mathcal D\cap\{\pm\Delta>0\}$. Then $\area(\mathcal D^\pm)=n^{5/3}\area(\Omega^\pm)=A_\pm$, with
$A_\pm$ as in \S\ref{sub:intro.1}, so that $A_-/A_+=\sqrt3$. Moreover $\area(\mathcal D^\pm_\kappa)\to A_\pm$, and
$a_+(\mathcal D_\kappa)$ and $a_+(\mathcal D'_\kappa)$ tend to $1/(1+\sqrt3)=(\sqrt3-1)/2$, as $\kappa\to\infty$.
\end{lemma}

\begin{proof}
Since $\mathcal D^\pm=\{0<\pm(4I^3-J^2)<27n^2\}$, the map $(I,J)\mapsto(n^{2/3}I,nJ)$, of determinant $n^{5/3}$,
carries $\Omega^\pm$ onto $\mathcal D^\pm$ up to a null set. The map $(u,v)\mapsto(3u,27v)$, of determinant $81$,
carries $\{0<\pm(4u^3-27v^2)\le1\}$ onto $\Omega^\pm$, and Le computes the area $V_\pm$ of the former set
\cite[Section 10]{Le1}: $V_+=\frac35\cdot\frac{2}{9\sqrt3\cdot2^{2/3}}B(\frac16,\frac12)$ and $V_-=\sqrt3V_+$. Hence
$\area(\Omega^+)=81V_+=2^{1/3}3^{5/2}B(\frac16,\frac12)/5$ and $\area(\Omega^-)=\sqrt3\area(\Omega^+)$, which gives
the first assertion. The sets $\mathcal D_\kappa$ and $\mathcal D'_\kappa$ increase to $\mathcal D$ as
$\kappa\to\infty$, since every point of $\mathcal D$ has finite height and $|\Delta|>0$, and $\area(\mathcal
D)<\infty$, so by monotone convergence the areas of their parts of signature $\pm$ tend to $A_\pm$.
\end{proof}

\begin{remark}\label{IX.rem}
The discriminant ordering does not change the local masses. The local conditions of
Sections~\ref{sec:param}--\ref{sec:VIII} are conditions on $(b,c,d)\in\Z_p^3$, and each count is the area of
$\W^\sigma$ times the same local volumes. The archimedean masses of the orbit counts in \cite{BHS,BS,BSS21} and in
Sections~\ref{sec:upper}--\ref{sec:mainterm}, \ref{sec:VI} and~\ref{sec:VII} depend on the real point only through
its signature, since real orbits, stabilizers and Kummer images are locally constant on $\{\Delta\ne0\}$, whose two
signature components are connected. So the means within a signature do not depend on $\W$, and the mean over
both signatures depends on $\W$ only through $a_\pm(\W)$.
\end{remark}

\begin{lemma}\label{IX.count}
Fix a signature $\sigma$ and $T\subseteq P_n$. The number of fields of signature $\sigma$ with $|\Delta(K)|<X$ and
$T(K,\alpha)=T$ is $w(T)\,c_nA_\sigma X^{5/6}(1+o(1))$. In particular \eqref{eq:count} holds.
\end{lemma}

\begin{proof}
Let $\Sigma=(\Sigma_p)_p$, where $\Sigma_p=T_p$ for $p\notin P_n$, and for $p\in P_n$ the set $\Sigma_p$ consists of
the forms of $T_p$ that are not sufficiently ramified if $p\in T$ and of those that are sufficiently ramified if
$p\notin T$. Whether a form is sufficiently ramified at $p$ depends only on $f\bmod p$ \cite[Lemma 4.32]{BHS}, and
the sufficiently ramified forms have relative measure $1/(1+p)$ in $T_p$ \cite[Corollary 4.36]{BHS}. So each
$\Sigma_p$ is clopen of positive measure, $\Sigma$ is a large collection, clopen modulo $p^2$, in the sense of
\cite[Definition 2.1]{Le2}, and $\prod_p\widetilde\mu_p(\Sigma_p)=w(T)\prod_p\widetilde\mu_p(T_p)$ by \eqref{eq:II.3}.
The fields of the lemma with $0<\sigma\Delta(K)\le X$ form the set $\mathcal F^{\mathrm{pairs},\sigma}_\Sigma(n,X)$
of \cite[\S1.1]{Le2}, and \cite[Theorem 1.2(a)]{Le2} gives their number as $c^\sigma_{n,\Sigma}X^{5/6}+O_\epsilon
(X^{2/3+\epsilon})$, where
\[
 c^\sigma_{n,\Sigma}=\frac{n^{-1/3}}{27}\area(\Omega^\sigma)\prod_p\widetilde\mu_p(\Sigma_p).
\]
The same formula at $X$ and at $X-1$ shows that the fields with $|\Delta(K)|=X$ number $O_\epsilon
(X^{2/3+\epsilon})$.

It remains to show that $c^\sigma_{n,\Sigma}=w(T)c_nA_\sigma$. The translation $x\mapsto x+ry$ with $r\in\Z_p$
replaces $b$ by $b+3nr$, preserves maximality and acts on $(c,d)$ by an affine map of determinant one, so
$\mathfrak m_p(b)$ depends only on $b$ modulo $p^{v_p(3n)}$, and $\mathfrak m_p(b)=1-p^{-2}=\widetilde\mu_p(T_p)$ for
$p\nmid3n$. By the Chinese remainder theorem,
\[
 \sum_{0\le b<3n}\prod_p\mathfrak m_p(b)=\prod_{p\mid3n}\Bigl(\sum_{0\le r<p^{v_p(3n)}}\mathfrak m_p(r)\Bigr)
 \prod_{p\nmid3n}(1-p^{-2})=3n\prod_p\widetilde\mu_p(T_p),
\]
so that $c_n=(27n^2)^{-1}\prod_p\widetilde\mu_p(T_p)$. With $\area(\Omega^\sigma)=n^{-5/3}A_\sigma$
(Lemma~\ref{IX.1}) this gives $c^\sigma_{n,\Sigma}=w(T)c_nA_\sigma$.
\end{proof}

\subsection{Fields near the cusp}\label{sub:IX.2}

We bound the number of fields with $|\Delta(K)|<X$ and $H(K,\alpha)\ge\kappa X$ by Le's slicing bound.

\begin{lemma}\label{IX.2}
Let $f$ be the form of a field with $|\Delta(f)|<X$ and $H(f)\ge\kappa X$, where $\kappa\ge27$. Then $I(f)>0$ and
$I(f)^3\ge\kappa n^2X/2$.
\end{lemma}

\begin{proof}
Write $I=I(f)$ and $J=J(f)$, so that $|4I^3-J^2|=27n^2|\Delta(f)|<27n^2X$ and $\max(|I|^3,J^2/4)=n^2H(f)\ge\kappa
n^2X$. If $I\le0$, then $|4I^3-J^2|=4|I|^3+J^2\ge\max(|I|^3,J^2/4)\ge27n^2X$, which is impossible. Hence $I>0$, and
either $I^3\ge\kappa n^2X$, or $J^2\ge4\kappa n^2X$ and then $4I^3>J^2-27n^2X\ge(4\kappa-27)n^2X\ge2\kappa n^2X$.
\end{proof}

\begin{lemma}\label{IX.4}
For $\kappa\ge27$, $\epsilon>0$ and $X\ge2$, the number of fields with $|\Delta(K)|<X$ and $H(K,\alpha)\ge\kappa X$
is at most $2^{13/6}n^{-1/3}\kappa^{-1/6}X^{5/6}+O_{n,\epsilon}(X^{2/3+\epsilon})$, with an implied constant
independent of $\kappa$.
\end{lemma}

\begin{proof}
The forms of the fields lie in the set $\mathfrak M_n$ of forms with leading coefficient $n$ and $0\le b<3n$, and
$\Delta(f)$ is the discriminant of $f$. By Lemma~\ref{IX.2} they satisfy $I(f)\ge\kappa'n^{2/3}X^{1/3}$ with
$\kappa'=(\kappa/2)^{1/3}\ge2$. For each sign, Le \cite[Lemma 3.2(b)]{Le2} bounds the number of $f\in\mathfrak M_n$
with $0<\pm\Delta(f)\le X$ and $I(f)\ge\kappa'n^{2/3}X^{1/3}$ by
$2n^{-1/3}\kappa'^{-1/2}X^{5/6}+O_{n,\epsilon}(X^{2/3+\epsilon})$. As $\kappa'^{-1/2}=2^{1/6}\kappa^{-1/6}$, the
sum over the two signs is the assertion.
\end{proof}

\begin{remark}\label{IX.young}
The proof of \cite[Lemma 3.2(b)]{Le2} uses the $abc$ inequality and \cite{CK} only for the forms with
$I(f)\ge\frac14(n^2X)^{2/3}$, through \cite[Lemma 3.1(b)]{Le2}. Let $\beta_0>0$. The form of a field with
$H(f)\le X^{5-\beta_0}$ satisfies $|I(f)|^3\le n^2H(f)$, so $I(f)\le n^{2/3}X^{(5-\beta_0)/3}$. Young \cite[Theorem
1.1]{Yo} bounds the number of solutions of $|c_6^2-c_4^3|\le\widetilde X$ with $N_0\le c_6\le2N_0$ and $N_0\gg
\widetilde X^{1/2}$ by $\ll\widetilde XN_0^{-1/3}+N_0^{1/3+\epsilon}$. With $(c_4,c_6)=(4I(f),4|J(f)|)$, so that
$c_4^3-c_6^2=432n^2\Delta(f)$, and $c_4\asymp N_0^{2/3}$ near the cusp, the forms with $Z\le I(f)<2Z$ number
$\ll_{n,\epsilon}XZ^{-1/2}+Z^{1/2+\epsilon}$ for $Z\ge\frac14(n^2X)^{2/3}$, the form stated in \cite[\S1]{CK}.
Summed over dyadic $Z\le n^{2/3}X^{(5-\beta_0)/3}$ this is $O(X^{2/3}+X^{5/6-\beta_0/6+2\epsilon})$. With this bound
in place of \cite[Lemma 3.1(b)]{Le2}, Lemma~\ref{IX.4} holds for the fields with $H(K,\alpha)\le X^{5-\beta_0}$,
with $O(X^{5/6-\beta_0/6+2\epsilon})$ in place of $O(X^{2/3+\epsilon})$, and so does Proposition~\ref{IX.cusp}; Theorem~\ref{thm:region} for $\mathcal D_\kappa$ and Lemma~\ref{IX.4} then give the
count of Lemma~\ref{IX.count} for these fields, letting $X\to\infty$ and then $\kappa\to\infty$, and the proof in
\S\ref{sub:IX.4} gives Theorems~\ref{thm:B} and \ref{thm:strata} for them.
\end{remark}

\subsection{The second moment near the cusp}\label{sub:IX.5}

A field with $|\Delta(f)|<X$ and $Y\le H(f)<2Y$ has $\nu_Y(f)$ in $\mathcal B_2\smallsetminus\mathcal B_1$, a region
whose closure does not contain the origin, and $|\Delta(\nu_Y(f))|=n^2|\Delta(f)|/Y<n^2X/Y$. Proposition~\ref{V.thin}
therefore bounds the second moment on each dyadic range of heights, and the torsion bound of \cite{AAC} and the
power saving in Lemma~\ref{IX.4} handle the largest heights.

\begin{proposition}\label{IX.cusp}
For $\kappa\ge27n^2$,
\[
 \limsup_{X\to\infty}\ X^{-5/6}\sum_{\substack{|\Delta(K)|<X\\ H(K,\alpha)\ge\kappa X}}h(f)^2\ \ll_n\ \kappa^{-1/6}.
\]
\end{proposition}

\begin{proof}
For $i\ge0$ put $\kappa_i=2^i\kappa$, $X_i=\kappa_iX$ and $\tau_i=27n^2/\kappa_i\le1$. The fields with
$|\Delta(K)|<X$ and $X_i\le H(K,\alpha)<2X_i$ satisfy $27|\Delta(\nu_{X_i}(f))|<\tau_i$, so they lie in
$F_{\W_{\tau_i}}(X_i)$ for $\W=\mathcal B_2\smallsetminus\mathcal B_1$, with $\W_\tau=\W\cap\{27|\Delta|<\tau\}$ as in
Proposition~\ref{V.thin}, which bounds their contribution by
\[
 \ll\tau_iX_i^{5/6}+\tau_i^{-11}X_i^{5/6-1/480000}\ll_n\kappa_i^{-1/6}X^{5/6}+\kappa_i^{12}X^{5/6-1/480000}.
\]
The sum over the $i$ with $\kappa_i<X^{1/10^8}$ is $O_n(\kappa^{-1/6}X^{5/6}+X^{5/6-1/10^6})$, and these ranges
cover every field with $|\Delta(K)|<X$ and $\kappa X\le H(K,\alpha)<X^{1+1/10^8}$.

By Lemma~\ref{IX.4} with $X^{1/10^8}\ge27$ in place of $\kappa$, the fields with $|\Delta(K)|<X$ and $H(K,\alpha)\ge
X^{1+1/10^8}$ number $O_\epsilon(X^{5/6-1/(6\cdot10^8)}+X^{2/3+\epsilon})$. For each of them $h(f)\le
C_{N_1}X^{1/(N_1+1)}$ by the torsion bound of \cite{AAC} in \S\ref{sub:III.1}, with $\ell'=2$, $L=K$ and $N_1\ge3$.
Choosing $N_1$ with $2/(N_1+1)<1/10^9$, their contribution is $o(X^{5/6})$, as in the proof of
\cite[Lemma 3.2(c)]{Le2}.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:B} and~\ref{thm:strata}}\label{sub:IX.4}

We prove Theorem~\ref{thm:B}, and Theorem~\ref{thm:strata} for the ordering by absolute discriminant. Lemma~\ref{IX.count}
with $T=\varnothing$ gives the density $w(\varnothing)=\rho$ stated before Theorem~\ref{thm:strata}.

Fix a signature $\sigma$ and $\kappa\ge27n^2$. The fields with $\nu_X(f)\in\mathcal D^\sigma_\kappa$ are those of
signature $\sigma$ with $|\Delta(K)|<X$ and $H(K,\alpha)<\kappa X$. Fix $T\subseteq P_n$ and restrict the following
sums to the fields with $T(K,\alpha)=T$, the middle one over the fields counted by $N^\sigma(X)$. By positivity,
\[
 \sum_{F_{\mathcal D^\sigma_\kappa}(X),\,T}h^2\ \le\ \sum_{N^\sigma(X),\,T}h^2\ \le\
 \sum_{F_{\mathcal D^\sigma_\kappa}(X),\,T}h^2+\sum_{\substack{|\Delta(K)|<X\\ H(K,\alpha)\ge\kappa X}}h^2.
\]
By Theorem~\ref{thm:region} the left side is $M_\sigma(T)\,w(T)\,c_n\area(\mathcal D^\sigma_\kappa)X^{5/6}(1+o(1))$,
by Proposition~\ref{IX.cusp} the upper limit of $X^{-5/6}$ times the last sum is $O_n(\kappa^{-1/6})$, and by
Lemma~\ref{IX.count} the middle sum has $w(T)c_nA_\sigma X^{5/6}(1+o(1))$ terms. The lower and upper limits of their
second moment lie between $M_\sigma(T)\area(\mathcal D^\sigma_\kappa)/A_\sigma$ and
$M_\sigma(T)+O_n(\kappa^{-1/6})/(w(T)c_nA_\sigma)$ for every $\kappa\ge27n^2$, so letting $\kappa\to\infty$ and
using Lemma~\ref{IX.1} shows that it tends to $M_\sigma(T)$.
Summing over the finitely many $T$, the second moment over the fields counted by $N^\sigma(X)$ tends to
$\sum_Tw(T)M_\sigma(T)=M_\sigma(n)$. By \eqref{eq:M2} this is Theorem~\ref{thm:B}. Taking $T=\varnothing$ gives
Theorem~\ref{thm:strata}(a), and if $n$ is not a square, the sets $T\ne\varnothing$ have proportions $w(T)>0$ summing
to $1-\rho>0$ on which $M_\sigma(T)$ is constant, which gives Theorem~\ref{thm:strata}(b). Combining the two
signatures with the counts \eqref{eq:count}, the second moment over all fields with $|\Delta(K)|<X$ tends to
$(A_+M_+(n)+A_-M_-(n))/(A_++A_-)$, which by Lemma~\ref{IX.1} and \eqref{eq:M2} equals
\[
 \tfrac{\sqrt3-1}2\bigl(\tfrac{15}8+\tfrac98\rho\bigr)+\tfrac{3-\sqrt3}2(3+3\rho)
 =\tfrac{57-9\sqrt3}{16}+\tfrac{63-15\sqrt3}{16}\rho . \tag*{$\square$}
\]

\end{document}